\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array}
\usepackage{booktabs}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Euclidean prices for tensors and graphs},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\kk}{\Bbbk}
\newcommand{\Rt}{\widetilde{R}}
\newcommand{\FW}{\mathrm{FW}}
\newcommand{\Ds}{D^{*}}
\newcommand{\Exact}{\mathcal{E}}
\newcommand{\Sig}{\Sigma}
\newcommand{\cw}{\mathrm{cw}}
\newcommand{\Cq}{\mathcal{C}}
\newcommand{\maxcut}{\operatorname{maxcut}}
\newcommand{\Cb}[1]{\overline{C}_{#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Observation}

\title{Euclidean prices for tensors and graphs}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
Strassen conjectured that every tight three-tensor, and in an extended form every concise one, has asymptotic rank equal to its largest local rank. A recent preprint (OpenAI, 2026) refutes it; we ask where the extended conjecture survives. The first two parts use theorems of recent preprints on the asymptotic spectrum. First, a three-tensor with local ranks $D$, $D^a$ and $D^b$ has asymptotic rank exactly $D$, over every field, whenever $a^2+b^2\le 4/5$. The largest disk known before was $a^2+b^2\le5/8$; the whole disk $a^2+b^2\le1$ was proved by Yan and Gan and by Alman, Conner, Michałek and Vassilevska Williams. For every tetrahedron the Steiner lengths of the faces add up to at most four times its first intrinsic volume, settling the Euclidean case of Singh's conjecture on four overlapping tensors. Second, we determine the asymptotic rank of graph tensors for all graphs on at most six vertices, all but $3$ of the $853$ connected seven-vertex graphs, $9{,}634$ of the $11{,}117$ connected eight-vertex graphs, the complements of the odd cycles of length $7$ to $15$, and infinite families including Paley graphs of square order and line graphs of regular graphs of class one. For a cubic graph, the exponent of the graph tensor of its line graph detects $3$-edge-colourability, and its deficit from $\frac94|V|$ determines the resistance up to constant factors; so approximating the asymptotic rank of graph tensors with $n$-dimensional wires within a factor $n^{c|E|}$, for some $c>0$, is NP-hard. Third, an independent set of size $35$ in the fifth strong power of the complement of the $7$-cycle gives its Shannon capacity at least $35^{1/5}$, beyond the bound $17^{1/4}$ of Bohman and Holzman, and Zhu's lower bound for the complement of every odd cycle of length at least $7$ is not tight. Most results are formally verified in Lean, modulo named preprint results and named computations.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Asymptotic spectra and prices}
Let $\kk$ be a field and let $T\in\kk^{n_1}\otimes\kk^{n_2}\otimes\kk^{n_3}$. The \emph{local ranks} $r_1(T),r_2(T),r_3(T)$ are the ranks of the three flattenings of $T$, and the \emph{asymptotic rank} is $\Rt(T)=\lim_{m\to\infty}R(T^{\otimes m})^{1/m}$, where $R$ is tensor rank; the limit exists by submultiplicativity. Flattening ranks are multiplicative and bounded by rank, so
\begin{equation}\label{eq:trivial}
\max_j r_j(T)\ \le\ \Rt(T)\ \le\ \min_{i\ne j} r_i(T)\,r_j(T).
\end{equation}
Strassen's theory of asymptotic spectra~\cite{Strassen88,Strassen91} describes $\Rt$ by duality: $\Rt(T)$ is the maximum of $F(T)$ over the monotone semiring homomorphisms $F$ from tensors to the nonnegative reals, the \emph{spectral points}. Zuiddam's asymptotic spectrum of graphs~\cite{sh:Zuiddam19} describes the Shannon capacity in the same way. Explicit spectral points are scarce. Besides Strassen's support functionals, which are spectral points on oblique tensors, the quantum functionals of Christandl, Vrana and Zuiddam~\cite{CVZ} give an infinite family over the complex numbers.

A recent preprint by OpenAI~\cite{OAI:E} attaches a geometry to every spectral point. The parties become sites of a complete CAT(0) space. The distance between two sites is the price of a binary wire between them, and every tensor placed at the sites has a price that is convex along geodesics. Three sites span a hull in which the bit shared by all three costs $\delta$. On flat pieces of such a space $\delta$ is the mean width, and Euclidean spaces carry spectral prices~\cite[Theorem~1.1]{OAI:E}. The companion preprint \emph{The matrix multiplication exponent is nine fourths}~\cite{OAI:N} proves a lower bound for $\delta$ in terms of the shape of the triangle, the tripod principle, and deduces that the multiplication tensor $T_n$ of $n\times n$ matrices has $\Rt(T_n)=n^{9/4}$ over every field~\cite[Corollary~1.2]{OAI:N}. The matching upper bound is due to earlier work~\cite{OAI:upper,Lu26,AvdBZ26}.

This paper uses the price geometry to settle quantitative questions about tensors and graphs. Part~I shows that the region in which Strassen's asymptotic rank conjecture survives, for three-tensors with a dominant local rank, contains the quarter disk $a^2+b^2\le4/5$ and a staircase that reaches $0.95$; by~\cite{YG26,ACMV26} it is the whole quarter disk $a^2+b^2\le1$ (Section~\ref{subsec:intro-exact}). Part~I also proves an inequality for tetrahedra that settles the Euclidean case of a conjecture of Singh on four overlapping tensors~\cite{Sin26} (Section~\ref{subsec:tetra}). Part~II computes the asymptotic rank of graph tensors for all graphs on at most six vertices, for five odd-cycle complements and for infinite families of graphs that decompose into cliques, and it shows that for cubic graphs the exponent of the line graph detects $3$-edge-colourability (Section~\ref{subsec:intro-graphs}). Part~III gives a lower bound, $35^{1/5}$, for the Shannon capacity of the complement of the $7$-cycle, and a new lower bound, $2.00635\ldots$, for that of the complement of the $9$-cycle (Section~\ref{subsec:intro-shannon}). Parts~I and~II use external results, stated in Sections~\ref{subsec:inputs} and~\ref{gr:subsec:setup}, and each statement names those it uses (Section~\ref{subsec:dependence}).

\subsection{Where the asymptotic rank conjecture holds}\label{subsec:intro-exact}
Strassen conjectured that tight tensors have asymptotic rank equal to their largest local rank~\cite[Conjecture~5.3]{Strassen94}, and the conjecture was later extended to all concise tensors~\cite[Problem~15.5]{BCS97}. The tensor $T_n$ is tight with all local ranks $n^2$, so $\Rt(T_n)=n^{9/4}$ refutes both forms. The question becomes \emph{where} the extended form still holds.

We study tensors with one dominant local rank. Write the local ranks as $D,D^{a},D^{b}$ with $D\ge2$ and $0\le a,b\le1$. By~\eqref{eq:trivial}, $\Rt(T)=D$ when $a+b\le1$. Let $\Exact$ be the set of $(a,b)\in[0,1]^2$ such that $\Rt(T)=D$ for every three-tensor $T$ over $\kk$ with
\[
r_1(T)=D\ge2,\qquad r_2(T)\le D^{a},\qquad r_3(T)\le D^{b}.
\]
This set is closed under decreasing either coordinate and symmetric under $a\leftrightarrow b$. It concerns the extended conjecture, since it asks for $\Rt(T)=D$ for all tensors with these local ranks; for tight tensors alone the surviving region could be larger. Liu proved that $\Exact$ contains the region below the curve $u\mapsto(g(1-u),g(u))$ with $g(u)=\sqrt{u^3(4-3u)}$, by combining a star bound in the asymptotic spectrum with rectangular matrix multiplication~\cite[Corollary~3.4]{Liu26}, and Zuiddam obtained the same region independently~\cite[Theorem~1.3]{Zuiddam26}. This curve has distance $\sqrt{5/8}$ from the origin, attained at $a=b=\sqrt5/4$, so Liu's region contains exactly the quarter disk $a^2+b^2\le5/8$.

\begin{mainthm}[computer-assisted]\label{thm:A}
Assume~\ref{H:calc}--\ref{H:cat}, \ref{H:patch} and~\ref{H:tripod} of Section~\ref{subsec:inputs}. Over every field, every three-tensor with local ranks $D\ge2$, $r_2$ and $r_3$ satisfying
\[
(\log_D r_2)^2+(\log_D r_3)^2\ \le\ \tfrac45
\]
has asymptotic rank exactly $D$. That is, $\Exact$ contains the quarter disk $\{a,b\ge0,\ a^2+b^2\le4/5\}$.
\end{mainthm}

Theorem~\ref{thm:A} follows from a finite list of points at which a computation proves an inequality in cones (Section~\ref{sec:computation}). We call these points \emph{certified}.

\begin{mainthm}[computer-assisted]\label{thm:B}
Assume~\ref{H:calc}--\ref{H:cat}, \ref{H:patch} and~\ref{H:tripod}. The $23$ points of Table~\ref{tab:points} are certified, so $\Exact$ contains the rectangles $[0,a]\times[0,b]$ and $[0,b]\times[0,a]$ for each of them. Their union contains the quarter disk $a^2+b^2\le4/5$, and it contains points whose squared radius and angle from the $a$-axis are, to the printed precision, $0.850$ and $25.0^\circ$, $0.888$ and $17.3^\circ$, $0.900$ and $15.0^\circ$, and $0.950$ and $8.0^\circ$.
\end{mainthm}

\begin{proposition}\label{prop:outside}
Assume~\ref{H:calc}, \ref{H:star}--\ref{H:zariski} and~\ref{H:hull}. Let $\kk$ be infinite, $0<a,b\le1$ and $a^2+b^2>1$. There is $\varepsilon>0$ such that, for infinitely many $D$, generic tensors in $\kk^{D}\otimes\kk^{\lfloor D^{a}\rfloor}\otimes\kk^{\lfloor D^{b}\rfloor}$ have local ranks $D,\lfloor D^a\rfloor,\lfloor D^b\rfloor$ and asymptotic rank at least $D^{1+\varepsilon}$. In particular $(a,b)\notin\Exact$.
\end{proposition}

Over infinite fields, Theorem~\ref{thm:A} and Proposition~\ref{prop:outside} place the boundary of $\Exact$ in the band $4/5\le a^2+b^2\le1$. Zuiddam proves the conclusion of Proposition~\ref{prop:outside} under the hypothesis that a certain sums-of-squares exponent equals $\sqrt2$~\cite[Theorem~1.6]{Zuiddam26}, which Sra derives from Euclidean prices~\cite{Sra26}. Yan and Gan~\cite[Theorem~1.1 and Corollary~2.3]{YG26} and, independently, Alman, Conner, Michałek and Vassilevska Williams~\cite[Theorem~1.2]{ACMV26} determined the sharp exponent of every three-tensor format over every field. The largest asymptotic rank of a tensor in $\kk^{D}\otimes\kk^{\lfloor D^a\rfloor}\otimes\kk^{\lfloor D^b\rfloor}$, for $0\le a,b\le1$ and $a+b\ge1$, is $D^{U+o(1)}$, where $U=1$ if $a^2+b^2\le1$ and $U$ is the circumdiameter of the triangle with sides $1,a,b$ otherwise. Both upper bounds hold without an error term, $\Rt(T)\le D^{U}$~\cite[Theorem~1.2]{ACMV26}, \cite[(1.2)]{YG26}. In particular $\Exact$ is the whole quarter disk $a^2+b^2\le1$, over every field; it contains the regions of Theorems~\ref{thm:A} and~\ref{thm:B}, and~\cite[Corollary~1.3]{ACMV26} also gives the conclusion of Proposition~\ref{prop:outside}, for all large $D$. The computer-assisted proof of Theorems~\ref{thm:A} and~\ref{thm:B} uses only the tripod principle and flat blow-ups, and it gives an independent route to the part of the disk that it reaches. Table~\ref{tab:compare} compares the certified staircase with Liu's region and with the unit circle.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$a$ & $0.60$ & $0.65$ & $0.70$ & $0.75$ & $0.80$ & $0.85$ & $0.90$ & $0.95$\\
\midrule
certified (Thm.~\ref{thm:B}) & $0.669$ & $0.624$ & $0.575$ & $0.515$ & $0.450$ & $0.350$ & $0.280$ & $0.135$\\
Liu~\cite{Liu26} & $0.517$ & $0.465$ & $0.411$ & $0.356$ & $0.297$ & $0.237$ & $0.171$ & $0.099$\\
$\sqrt{1-a^2}$ (boundary of $\Exact$) & $0.800$ & $0.759$ & $0.714$ & $0.661$ & $0.600$ & $0.526$ & $0.435$ & $0.312$\\
\bottomrule
\end{tabular}
\caption{For the listed values of $a$, the largest $b$ such that $(a,b)$ lies in $\Exact$ by the certified staircase and by Liu's region, and the boundary value $\sqrt{1-a^2}$ of $\Exact$~\cite{YG26,ACMV26}. All values are rounded down. The staircase is a step function, and the table gives its values at these $a$.}\label{tab:compare}
\end{table}

\emph{Near balance and matrix stabilization.} A second lower bound for $\delta$, the quadratic height principle (Lemma~\ref{lem:qh}), sees how far one site lies from the geodesic through the other two. It gives the right order in several near-balance problems, stated without proof in Section~\ref{subsec:balanced}: the worst asymptotic rank of a $(2m+1)$-tensor with all local dimensions $n$ is $n^{m+\Theta(1/m)}$, which answers the first question of Zhou's Problem~8.3~\cite{Zhou26b}; the excess in Liu's theorem on nearly balanced formats~\cite[Theorem~4.1]{Liu26} is of order $\delta^2$; and the boundary of $\Exact$ near the corner $(1,0)$ has the shape $1-a=\Theta(b^2)$. The exact values are now known: Liu~\cite{Liu26b} proved that the worst exponent of $(2m+1)$-tensors is exactly $m^2/\sqrt{m^2-1/4}$, the value of Zhou's lower bound, and Yan and Gan~\cite{YG26} determined the sharp exponent of every format of every order (Section~\ref{subsec:balanced}). Lemma~\ref{lem:qh} also gives the rate $(\log M)^2/\log q$ in Liu's theorem on matrix stabilization (Proposition~\ref{prop:stab}), which is sharp under the hypotheses of a theorem of Wang, Cao, Li and Gao on graph tensors (Remark~\ref{rem:stabsharp}).

\subsection{Graph tensors}\label{subsec:intro-graphs}
For a graph $G=(V,E)$ and $n\ge2$, the graph tensor $T(G,n)$ has one party for each vertex and is the product of $n$-dimensional wires along the edges of $G$~\cite{CVZ19graph}. Its asymptotic rank is $n^{\tau(G)}$ for an invariant $\tau(G)$ between the maximum cut and $|E|$, and $\tau(K_3)=9/4$. Grouping the vertices into three classes and using the rectangular matrix multiplication exponents, which are known in all formats through the Lean library accompanying~\cite{OAI:N} (see~\ref{H:rect}), gives a lower bound $L(G)\le\tau(G)$. Upper bounds come from Zhou's quadratic mass inequality~\cite{gr:Zhou26} together with the curvature theorem of~\cite{OAI:E}: an inequality between the edge sum and a quadratic form in the distances that holds for all configurations in CAT(0) spaces bounds $\tau(G)$ from above. Section~\ref{sec:graphs} proves such inequalities with exact certificates.

\begin{mainthm}[partly computer-assisted]\label{thm:D}
Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Over every field, $\tau(G)=L(G)$ for every graph with at most six vertices, and
\begin{gather*}
\tau(\overline{C}_7)=\frac{81}{8},\qquad \tau(\overline{C}_9)=\frac{363}{20},\qquad \tau(\overline{C}_{11})=\frac{169}{6},\\
\tau(\overline{C}_{13})=\frac{1125}{28},\qquad \tau(\overline{C}_{15})=\frac{867}{16}.
\end{gather*}
\end{mainthm}

Theorem~\ref{thm:D} combines Theorem~\ref{gr:thm:six}, Corollary~\ref{gr:cor:six} and Theorem~\ref{gr:thm:cbar}. For three disconnected graphs, $K_3\sqcup K_2$, $K_3\sqcup P_3$ and $\mathrm{paw}\sqcup K_2$, it uses separate box certificates. Section~\ref{sec:graphs} also shows that this route does not reach every graph (Theorem~\ref{gr:thm:Kfalse}). Section~\ref{gr:subsec:seven} goes one vertex further: under the hypotheses of Theorem~\ref{thm:D}, $\tau(G)=L(G)$ for all but $3$ of the $853$ connected graphs on seven vertices (Theorem~\ref{gr:thm:seven}); Rumiantsev settled the other three~\cite{Rum26,Rum26b}. On eight vertices, $\tau(G)=L(G)$ under the same hypotheses for $9{,}634$ of the $11{,}117$ connected graphs (Theorem~\ref{gr:thm:eight}). Section~\ref{gr:subsec:seven} also shows that $\tau(G)\le|E|-1+\frac1{4(|E|-2)}$ for every graph with an odd cycle, with equality when deleting some vertex of degree $2$ leaves a bipartite graph (Corollary~\ref{gr:cor:degtwo}).

Section~\ref{gr:subsec:expanders} adds infinite families. Suppose that the edges of $G$ split into $t$ cliques of size $s$, and that some map from $V$ to three classes meets all of these cliques in the same numbers of vertices per class, balanced in the sense of Section~\ref{gr:subsec:expanders}, as happens when a proper colouring with $s$ colours gives every one of these cliques all $s$ colours. Then $L(G)$, the CAT(0), Ptolemaic and metric relaxations and the semidefinite relaxation of the maximum cut all equal $ts^2/4$, by a part of Corollary~\ref{gr:cor:rainbow} that uses none of~\ref{H:calc}--\ref{H:rect}. Under~\ref{H:field}, and for odd $s$ also~\ref{H:rect}, it follows that $\tau(G)=ts^2/4$; for example $\tau(P_q)=(q^2+q^{3/2})/8$ for the Paley graph of square order~$q$, and $\tau(\Lambda(X))=|V(X)|\,r^2/4$ for the line graph of an $r$-regular graph $X$ of class one, $r\ge2$, and, under~\ref{H:field} and~\ref{H:rect}, of every $r$-regular graph $X$ of even degree $r\ge4$. For the line graph of a cubic graph $X$ with $n$ vertices, these relaxations equal $\frac94n$ when $X$ is $3$-edge-colourable, while for every other cubic graph the Ptolemaic relaxation is at most $\frac94n-10^{-6}$, again without~\ref{H:calc}--\ref{H:rect} (Corollary~\ref{gr:cor:rainbow}, Theorem~\ref{gr:thm:colour} and Proposition~\ref{gr:prop:uniformgap}). Hence, under the hypotheses of Theorem~\ref{thm:D}, $\tau(\Lambda(X))=\frac94n$ exactly when $X$ is $3$-edge-colourable, a property that is NP-complete to decide (Corollary~\ref{gr:cor:colour}); the Petersen graph is an example of strict inequality (Proposition~\ref{gr:prop:petersen}). Moreover, $\frac94n-\tau(\Lambda(X))$ lies between $10^{-6}r(X)$ and $\frac94r(X)$, where the resistance $r(X)$ is the least number of edges whose deletion leaves a $3$-edge-colourable graph (Corollary~\ref{gr:cor:resistance}). Combined with known gap versions of the NP-hardness of $3$-colouring~\cite{gr:AOTW14} and of $3$-edge-colouring~\cite{gr:Petrank94}, it follows that it is NP-hard, under the hypotheses of Theorem~\ref{thm:D}, to approximate the asymptotic rank of graph tensors $T(G,n)$ within a factor $n^{c|E(G)|}$, for every fixed $n\ge2$ and some constant $c>0$ (Corollaries~\ref{gr:cor:hardness} and~\ref{gr:cor:cubichardness}). Section~\ref{gr:subsec:oddcliques} shows that the $3$-colourability converse of Theorem~\ref{gr:thm:colour} is sharp at clique size $s=3$: for spaces of strict negative type (real trees, Hilbert spaces and hyperbolic spaces) the equivalence with $L(G)$ persists for every odd $s\ge3$ (Theorem~\ref{gr:thm:sntks}), whereas for both CAT(0) spaces and Ptolemaic pseudometrics the converse fails at every odd $s\ge5$ on explicit line graphs of triangle-free $s$-regular graphs (Theorem~\ref{gr:thm:kssharp}). For the Johnson graph $J(7,3)$ ($s=5$), however, Ptolemaic rigidity of its $15$-vertex stars $\Lambda(K_6)$ (Proposition~\ref{gr:prop:lk6}) yields $\kappa(J(7,3))\le\kappa_P(J(7,3))<\frac{525}4=\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))$ without~\ref{H:calc}--\ref{H:rect}, and hence $\tau(J(7,3))<\frac{525}4$ over every field under the hypotheses of Proposition~\ref{gr:prop:upper} (Theorem~\ref{gr:thm:j73full}). For dense random graphs, under~\ref{H:field}, $\tau(G(n,p))=(\frac12+o(1))|E|$ with probability tending to one (Proposition~\ref{gr:thm:random}).

\subsection{Odd-cycle complements in the Shannon spectrum}\label{subsec:intro-shannon}
For the Shannon capacity $\Theta$ (Section~\ref{subsec:graphnotation}), independent sets in strong powers give lower bounds, and spectral points of the asymptotic spectrum of graphs, such as the Lov\'asz number, give upper bounds. For the complement $\overline{C}_7$ of the $7$-cycle the best published lower bound was $17^{1/4}=2.0305\ldots$, due to Bohman and Holzman~\cite{sh:BohmanHolzman03}, and Zhu's construction~\cite{sh:Zhu25} gives the same value. The Lov\'asz bound is $\vartheta(\overline{C}_7)=1+\sec(\pi/7)=2.1099\ldots$.

\begin{mainthm}\label{thm:E}
$\alpha(\overline{C}_7^{\boxtimes5})\ge35$. Consequently $\Theta(\overline{C}_7)\ge35^{1/5}=2.0361\ldots$.
\end{mainthm}

A $36$-word set, giving $36^{1/5}=2.0476\ldots$, was posted by He~\cite{sh:He26} on 3 December 2026 (Zenodo has removed the deposit), and the values $2.0389$ and $2.0559$, the latter again with a $36$-word set, were reported on the tracker~\cite{sh:Mergen26tracker} on 12 and 14 December 2026. The independent set of Theorem~\ref{thm:E} is an explicit union of five cosets of a cyclic subgroup of $\Z_7^5$ of order $7$, and it is not a product of smaller ones. Section~\ref{sec:shannon} also proves $\alpha(\overline{C}_7^{\boxtimes4})=17$ and $\alpha(\overline{C}_{2n+1}^{\boxtimes4})=16$ for $n\ge4$ (Theorem~\ref{sh:thm:4d}), so four dimensions cannot beat Bohman and Holzman. We also show that Zhu's box $B(4^k)$ is good exactly when $k\ge6$, so six dimensions are optimal for his method on $\overline{C}_9$ (Corollary~\ref{sh:cor:zhu}). Section~\ref{sh:subsec:stars} turns finite families of patterns into linear recursions for $\alpha(\overline{C}_q^{\boxtimes m})$. It gives $\Theta(\overline{C}_9)\ge2.00635\ldots$, above Zhu's $65^{1/6}=2.00517\ldots$ and the values for $\overline{C}_9$ reported on the tracker (Theorem~\ref{sh:thm:stars}), and, because such patterns survive Zhu's expansions, it shows that Zhu's lower bound for $\Theta(\overline{C}_{2n+1})$ is strict for every $n\ge3$ (Corollary~\ref{sh:cor:zhustrict}).

\subsection{The method of Part I}\label{subsec:method}
By the star formula of~\cite{OAI:E}, $\log_2F(T)$ is at most the weighted Fermat--Weber value $\min_p\sum_j\log_2(r_j)\,d(p,x_j)$ over the hull of the three sites, normalized so that $\delta=1$ (Section~\ref{sec:fw}). Thus $(a,b)\in\Exact$ as soon as $\FW_w\le\delta$ for the weights $w=(1,a,b)$ in every spectral space.

We reduce this inequality to configurations in cones (Section~\ref{sec:cone}). If the weighted Fermat point is a site, a flat blow-up and an inequality for Euclidean triangles finish the proof whenever $a^2+b^2\le1$. Otherwise we pass to the tangent cone at the Fermat point. There the three points are $p_i=r_iu_i$ with directions $u_i$ in a CAT(1) space $\Sig$, and minimality becomes a first-variation inequality on $\Sig$. The cone inequality to prove is $\delta(p_1,p_2,p_3)\ge r_1+ar_2+br_3$.

Two families of lower bounds for $\delta$ hold in every spectral cone (Section~\ref{sec:certificates}). The tripod principle bounds $\delta$ by a function of the three Gromov products. The \emph{side bounds} blow up twice, first at a point $y$ of a side of the triangle and then at a point of a ray of the tangent cone at $y$. There the configuration lies in a flat half-plane, and the mean-width formula gives its price exactly. The side bounds need link data at $y$ that we do not know. An adversary chooses it, subject to the triangle inequality, first variation and CAT(1) comparison.

Interval branch and bound proves the cone inequality at each certified point (Section~\ref{sec:computation}). The decisive regime is the limit in which the site of weight one recedes to infinity. We use a chart in which every quantity involving that site is a cancellation-free excess over its distance, so the limit belongs to the closed domain.

Section~\ref{sec:limit} shows how far the approach can go. In our computations, along each ray, certification fails beyond an explicit curve. Its squared radius is $0.83$ on the diagonal and rises to $0.985$ at $6^\circ$ from the axis, so Theorem~\ref{thm:A} is close to the best quarter disk the method allows. Numerical experiments indicate that the configurations that defeat our lower bounds occur in an actual cone, over the product of a tripod and a plane (Section~\ref{subsec:floor}). Spectral points with such hulls do not obstruct inside the unit disk~\cite[Section~2.2]{YG26}.

\subsection{Dependence on the preprints and status}\label{subsec:dependence}
We use three recent preprints, cited by title: \emph{Euclidean geometry in the asymptotic spectrum of tensors}~\cite{OAI:E}, \emph{The matrix multiplication exponent is nine fourths}~\cite{OAI:N} and \emph{Arithmetic tensor geometry}~\cite{OAI:ATG}. The results we take from them are stated once, as~\ref{H:calc}--\ref{H:square}, in Section~\ref{subsec:inputs}. Part~II also uses~\ref{H:rect}, a theorem of the Lean library accompanying~\cite{OAI:N}, stated in Section~\ref{gr:subsec:setup}. Zhou's quadratic mass inequality~\cite{gr:Zhou26}, Theorem~\ref{gr:thm:zhou}, is proved in Appendix~\ref{app:zhou}. Theorems~\ref{thm:A} and~\ref{thm:B} use~\ref{H:calc}--\ref{H:cat}, \ref{H:patch} and~\ref{H:tripod}. Proposition~\ref{prop:outside} uses~\ref{H:calc}, \ref{H:star}--\ref{H:zariski} and~\ref{H:hull}, and Remark~\ref{rem:cubic} uses~\ref{H:square}. Lemma~\ref{lem:qh} and Proposition~\ref{prop:stab} use~\ref{H:calc}, \ref{H:limits}, \ref{H:field}, \ref{H:geod}, \ref{H:cat}, \ref{H:patch} and~\ref{H:tripod}. Theorem~\ref{thm:tetra}, Lemma~\ref{lem:tetralocal} and Remark~\ref{rem:singhmatching} use none of~\ref{H:calc}--\ref{H:rect}, and Corollary~\ref{cor:tetra} uses~\ref{H:geod}, \ref{H:cat} and~\ref{H:patch}. Remark~\ref{rem:tetragluing} quotes~\cite[Theorem~10.1]{Gre26b} and~\cite[Theorems~6 and~7]{Sin26}, Section~\ref{subsec:tetra} quotes~\cite{Sin26}, \cite[Theorem~3.23]{Zhou26b} and~\cite[Theorem~1.1]{OAI:E}, Section~\ref{subsec:floor} quotes~\cite{YG26}, Section~\ref{subsec:balanced} quotes~\cite{Liu26b}, \cite{YG26}, \cite{ACMV26} and~\cite{Zhou26b}, Remark~\ref{rem:cubic} quotes~\cite{AMVW26}, \cite{ACMV26} and~\cite{YG26} for its upper bound on $\Rt(\cw_2)$, \cite{Sin26b} and~\cite{Wan26a} for lower bounds on $\Rt(\cw_q)$, and~\cite{ACMV26}, \cite{CGLV22} and~\cite{Wan26a} for the determinant and permanent tensors, Section~\ref{subsec:treeplane} and Question~\ref{q:book} quote~\cite{OAIbook}, \cite{Gre26b}, \cite{YG26} and~\cite{Sin26}, and Remark~\ref{rem:stabsharp} quotes~\cite[Theorem~34]{WCLG26} and~\cite{Win26b}, and Section~\ref{gr:subsec:open} quotes~\cite{Bro26b}, \cite{Gre26a,Gre26c,Gre26d,Gre26e}, \cite{Win26c,Win26d} and~\cite{Yor26}; no numbered result of this paper uses them. Theorem~\ref{thm:D} uses~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. In Section~\ref{gr:subsec:expanders}, Proposition~\ref{gr:thm:random} uses~\ref{H:field} for its upper bound. The value of $\tau$ in Corollary~\ref{gr:cor:rainbow} and its examples uses~\ref{H:field} and, for odd clique size and where the examples say so, \ref{H:rect}. Proposition~\ref{gr:prop:petersen} uses~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat} for its upper bound and~\ref{H:rect} for its lower bound. Corollary~\ref{gr:cor:colour} and Proposition~\ref{gr:prop:uniformgap} use~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat} for their bounds on $\tau$, and the equivalence in Corollary~\ref{gr:cor:colour} also uses~\ref{H:rect}. The statements on $\tau$ in Corollaries~\ref{gr:cor:resistance}, \ref{gr:cor:hardness} and~\ref{gr:cor:cubichardness} use~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. The other results of that subsection use none of~\ref{H:calc}--\ref{H:rect}; the examples after Corollary~\ref{gr:cor:rainbow} quote~\cite{Wan26b}, and Remark~\ref{gr:cor:negtype} and the discussions after Propositions~\ref{gr:prop:petersen} and~\ref{gr:prop:uniformgap} also quote results of~\cite{Zhou26b}, \cite{WCLG26}, \cite{gr:Erc26}, \cite{gr:Bronder26}, \cite{Bro26b}, \cite{gr:Lep26a,gr:Lep26b,Lep26c} and~\cite{Gre26f}. In Section~\ref{gr:subsec:seven}, Corollary~\ref{gr:cor:degtwo} and Theorem~\ref{gr:thm:seven}\textup{(iii)} use~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, and the other results use none of~\ref{H:calc}--\ref{H:rect}; Remark~\ref{gr:rem:sevenopen} also quotes results of~\cite{WCLG26}, \cite{Jiang26cut,Jiang26wheel}, \cite{Zhou26b} and~\cite{Rum26,Rum26b,Rum26c}. In Section~\ref{gr:subsec:eight}, Theorem~\ref{gr:thm:eight}\textup{(ii)} uses~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, part~\textup{(i)} uses none of~\ref{H:calc}--\ref{H:rect}, and Remark~\ref{gr:rem:eightopen} also quotes~\cite[Theorem~8]{WCLG26}. In Section~\ref{gr:subsec:oddcliques}, Theorem~\ref{gr:thm:j73full}\textup{(ii)} uses~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}; all other results of that subsection use none of~\ref{H:calc}--\ref{H:rect}, and the comment after Lemma~\ref{gr:lem:sixpt} also quotes~\cite{gr:Erc26}. The results of the paragraph on configurations in CAT(0) spaces and in $L_1$ in Section~\ref{gr:subsec:open}, Lemmas~\ref{gr:lem:twodist}, \ref{gr:lem:Lone}, \ref{gr:lem:srg} and~\ref{gr:lem:sqrttwo} and Theorems~\ref{gr:thm:rankthree}, \ref{gr:thm:qkneser} and~\ref{gr:thm:paley}, use none of~\ref{H:calc}--\ref{H:rect}; they use the classical results of~\cite{gr:BCN89}, \cite{gr:DL97} and~\cite{sh:MotzkinStraus65}, and Theorem~\ref{gr:thm:qkneser}\textup{(2)} uses the published results of~\cite{gr:FI19} and~\cite{gr:Ihr24}. Remark~\ref{gr:rem:netcode} uses none of~\ref{H:calc}--\ref{H:rect}; its part~(b) rests on~\cite[Theorem~7.1 and Corollary~8.2]{OAI:F}, and it quotes~\cite{gr:Pap76,gr:Lom85,gr:Sey80}, \cite{gr:KLNR09,gr:KLNR10}, \cite{gr:iQua26,gr:Whet26,gr:Wil26,gr:Pav26}, \cite{gr:CC26}, \cite{gr:AFKL19} and~\cite{gr:ZLL26}. Part~III uses none of~\ref{H:calc}--\ref{H:rect}. Strassen's duality theorem and the facts from metric geometry~\cite{BH} are classical, and Section~\ref{gr:subsec:expanders} also uses the published results of~\cite{gr:Holyer81}, \cite{gr:AOTW14}, \cite{gr:Petrank94} and~\cite[Theorem~7(iii)]{gr:FMS18}, and Section~\ref{gr:subsec:oddcliques} the classical results of~\cite{gr:Buneman74} and~\cite{gr:Cayley1850}.

Each result that relies on a computation says so in its header or statement, and results deduced from such a result, such as Corollaries~\ref{gr:cor:six} and~\ref{sh:cor:zhu}, inherit this. The computations are described in Sections~\ref{sec:computation}, \ref{sec:graphs} and~\ref{sec:shannon}. Certificates, checkers, programs, logs and run statistics are in the ancillary files. Most results of the paper are formally verified in Lean, modulo named hypotheses and three named computations. Appendix~\ref{app:lean} states which results are verified and which hypotheses the verification uses; four of the hypotheses, \ref{H:geod}, \ref{H:cat}, \ref{H:euclid} and~\ref{H:patch}, are derived there in Lean from restated theorems of OpenAI's Lean library, and Lean proves Theorem~\ref{gr:thm:zhou} from~\ref{H:field}, as Appendix~\ref{app:zhou} does. The file \texttt{FORMALIZATION.md} of the code repository gives the details.

\subsection{Related work}\label{subsec:related}
Strassen's theory of asymptotic spectra~\cite{Strassen88,Strassen91} underlies Parts~I and~II, and Zuiddam's asymptotic spectrum of graphs~\cite{sh:Zuiddam19} underlies Part~III. The survey of Wigderson and Zuiddam~\cite{WZ} covers both. The quantum functionals~\cite{CVZ} give explicit spectral points over $\mathbb C$, and the preprints~\cite{OAI:E,OAI:N,OAI:C} develop the price geometry that we use.

\emph{Tensors.} Liu~\cite{Liu26} proved the uniform bound $\Rt(T)\le q^{\omega/\sqrt3}$ for three-tensors with local ranks at most $q$, and the exact-rank region discussed above, with spectral duality and CAT(0) geometry; Zuiddam obtained both independently~\cite{Zuiddam26}. Alman, Michałek and Vassilevska Williams~\cite{AMVW26} improved the uniform exponent to $10161/8503<1.195$ and showed that no exponent below $2/\sqrt3$ is possible. With Conner they proved that $2/\sqrt3$ is the exact value~\cite{ACMV26} (Remark~\ref{rem:cubic}). For the sharp exponents of formats, due to~\cite{ACMV26}, to Yan and Gan~\cite{YG26} and to Liu~\cite{Liu26b}, see Sections~\ref{subsec:intro-exact} and~\ref{subsec:balanced}. Alman and Li~\cite{AL26} develop speedup theorems for asymptotic rank, prove $\Rt(\cw_2)<3.931$ and $\Rt(\cw_q)<q+2$ for the small Coppersmith--Winograd tensors, and asked whether the improvement of Strassen's bound $q^{2\omega/3}$ can be made uniform in~$q$~\cite[Problem~41]{AL26}; Holden improved the bound for $\cw_2$ to $3.87692$ over $\mathbb C$~\cite[Theorem~8.2]{Holden26}. Vrana and Zuiddam show that the asymptotic spectrum of complex tensors is path-connected, by interpolating between spectral points~\cite{VZ26}. Eto derives the mean-width law for shared labels from weaker axioms than those of~\cite{OAI:E}, without the sum law~\cite[Theorem~I]{Eto26}. Among works that predate this paper, none goes beyond Liu's region for $\Exact$.

\emph{Graph tensors.} Christandl, Vrana and Zuiddam introduced graph tensors and asked how their asymptotic rank compares with the largest flattening~\cite{CVZ19graph}. Zhou proved the quadratic mass inequality, the bound $\tau(K_N)\le N^2/4$ on which it rests, and the resulting upper bound by a copositive program with triangle inequalities~\cite{gr:Zhou26}. Khoruzhii proved the bound for $K_N$ independently~\cite{gr:Kho26}, and the matching lower bound for odd $N$ is a grouping bound~\cite{WCLG26,gr:Pok26}. Concurrently with this work, Wang, Cao, Li and Gao proved that $L$ is exact for all edge weightings supported on at most five vertices and for all weighted cycles, through the relaxation by Ptolemy's inequality and Zhou's inequality~\cite{WCLG26}. Their results also cover several of the six-vertex graphs of Part~II (Remark~\ref{gr:rem:concurrent}). Further exact cases of $L$ have been proved from spectral inputs of the kind used here: for weighted graphs with a dominant edge or a heavy bipartite set of edges~\cite{Win26b} (asymptotically already~\cite[Theorem~34]{WCLG26}), for large, nearly equal weight increments on the three pairs of a vertex triple~\cite{Win26a}, and for weighted graphs whose total weight is large compared with an explicit function of their deficit from the maximum cut and of the gap to the next cut value~\cite{Gre26a}. Jiang determined the exponents of all complete multipartite graphs and of all wheels~\cite{Jiang26cut,Jiang26wheel}, and Zhou those of wheels~\cite[Corollary~5.20]{Zhou26b}. Anand proved $\tau(C_5)=49/12$ by an inequality for pentagons in CAT(0) spaces~\cite{gr:Anand26}, and Pei proved that $\tau(C_m)$ lies strictly below the value $m^2/(m+1)$ of Zhou's conic relaxation for every odd $m\ge5$, with $\tau(C_5)\le25/6-1/200$, and gave the grouping lower bound $m-1+\frac1{4(m-2)}$~\cite{gr:Pei26}. New in Part~II are the following:
\begin{itemize}
\item the classification of all graphs on six vertices, in particular of $K_5$ with a pendant edge and of $K_1\vee(K_3\sqcup K_2)$; for the latter, Ptolemy's inequality does not suffice;
\item the odd-cycle complements;
\item a graph with unit weights for which the CAT(0) relaxation exceeds $L$;
\item the exact values for graphs that decompose into cliques with a common balanced profile, including Paley graphs of square order;
\item the characterization of the $3$-edge-colourable cubic graphs by the exponents of their line graphs;
\item the bounds on these exponents by the resistance, and the resulting hardness of approximation;
\item the sharpness of the triangle-decomposition converse at clique size $3$ (the CAT(0) and Ptolemaic converses fail at every odd $s\ge5$ on explicit line graphs of triangle-free $s$-regular graphs, whereas the converse survives for real trees, Hilbert spaces and hyperbolic spaces), together with the strict separation $\kappa(J(7,3))\le\kappa_P(J(7,3))<\frac{525}4=\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))$ (and hence, under the hypotheses of Proposition~\ref{gr:prop:upper}, $\tau(J(7,3))<\frac{525}4$);
\item the values for all but $3$ of the $853$ connected graphs on seven vertices, and for $9{,}634$ of the $11{,}117$ connected graphs on eight vertices;
\item graphs for which configurations that lie both in a CAT(0) space and in $L_1$ do not give $\tau=L$, including the $q$-Kneser graphs $KG_q(n,2)$ for $q\in\{3,4,5\}$ and $n\ge5$, and for every $q\ge3$ and all large $n$, together with the separations $\kappa_{L_1}<\kappa_{\mathrm{CAT}(0),\mathrm{neg}}=\mathrm{SDP}<\kappa$ on the Paley graphs of non-square order $q\ge37$ (Section~\ref{gr:subsec:open});
\item the comparison of network coding with tensor capacity (Remark~\ref{gr:rem:netcode}).
\end{itemize}
For weighted graphs, examples in which the CAT(0) relaxation exceeds $L$ appear in~\cite[Section~9.2]{WCLG26}, which also mentions further configurations without details, and, with a strict gap to the true exponent, in~\cite{Jiang26gap}.

\emph{Shannon capacity.} Lov\'asz~\cite{sh:Lovasz79} bounded $\Theta(\overline{C}_{2n+1})$ by $\vartheta$, and Bohman and Holzman~\cite{sh:BohmanHolzman03} proved $\Theta(\overline{C}_{2n+1})>2$ with independent sets of size $2^k+1$. Zhu~\cite{sh:Zhu25} lowered the dimension of their construction with good boxes, improving the records from $\overline{C}_9$ on. Packings of cubes in tori go back to Baumert et al.~\cite{sh:Baumert71}, and Buys, Polak and Zuiddam use subgroup and lattice constructions for fraction graphs~\cite{sh:BuysPolakZuiddam25}, of which $\overline{C}_7$ is the case $7/3$. For the odd cycles themselves, the most recent lower bounds are due to Polak and Schrijver~\cite{sh:PolakSchrijver19} and to Itty, Rosin, Carstensen and Reichman~\cite{sh:IttyEtAl26}.

\subsection{Organization}
Section~\ref{sec:prelim} fixes notation for tensors, spectral points, prices and the metric geometry we need. Sections~\ref{sec:fw}--\ref{sec:limit} form Part~I. Section~\ref{sec:fw} turns asymptotic rank into Fermat--Weber values. Section~\ref{sec:cone} reduces to cone configurations, and Section~\ref{sec:certificates} proves the lower bounds. Section~\ref{sec:computation} describes the verification and proves Theorems~\ref{thm:A} and~\ref{thm:B}. Section~\ref{sec:limit} proves Proposition~\ref{prop:outside}, analyzes the limit of the method, records the sharp results of Liu and of Yan and Gan on formats, proves the quadratic height principle and its consequence for matrix stabilization, and proves the inequality for tetrahedra. Section~\ref{sec:graphs} is Part~II, Section~\ref{sec:shannon} is Part~III, and Section~\ref{sec:open} collects open problems, with some partial results on configurations in CAT(0) spaces and in $L_1$. Appendix~\ref{app:formulas} lists the formulas used in the computation, and Appendix~\ref{app:lean} summarizes the formal verification in Lean. Appendix~\ref{app:zhou} proves Zhou's quadratic mass inequality, Theorem~\ref{gr:thm:zhou}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Tensors and spectral points}\label{subsec:spectral}
Local ranks and asymptotic rank are as in Section~\ref{sec:intro}. Fix a field $\kk$ and a finite set $J$ of parties. A tensor on $J$ has one finite-dimensional vector space at each party. We write $X\le Y$ if local linear maps take $Y$ to $X$ (restriction). Direct sum $\oplus$ and tensor product $\otimes$ are taken partywise, and $\langle r\rangle=\sum_{s=1}^r\bigotimes_{j\in J}e_s$ is the unit tensor of size $r$. A nonzero tensor $T$ satisfies $\langle1\rangle\le T\le\langle R(T)\rangle$.

A \emph{spectral point} is a map $F$ from tensors on $J$ to $\R_{\ge0}$ with $F(\langle r\rangle)=r$ that is monotone under restriction, additive under $\oplus$ and multiplicative under $\otimes$. Flattening ranks are spectral points. Every spectral point satisfies $F(T)\le\Rt(T)$, since $T^{\otimes m}\le\langle R(T^{\otimes m})\rangle$. Strassen's duality theorem~\cite{Strassen88} states that conversely
\begin{equation}\label{eq:duality}
\Rt(T)=\max_F F(T),
\end{equation}
the maximum over all spectral points on $J$. For three parties, $T$ is equivalent under restriction in both directions to a concise tensor in $\kk^{r_1}\otimes\kk^{r_2}\otimes\kk^{r_3}$, where $r_j=r_j(T)$, so $F(T)$ depends only on that concise tensor.

\subsection{Prices and spectral spaces}\label{subsec:prices}
We follow~\cite[Section~2.2]{OAI:E}. Logarithms are to base $2$. For a spectral point $F$ on $J$, the \emph{price} of a nonzero tensor is $H(T)=\log F(T)$. For $S\subseteq J$ let $\Delta_S(q)$ be the tensor sharing one $q$-valued label among the parties in $S$, with one-dimensional spaces elsewhere, and put
\[
\delta(S)=H(\Delta_S(2)),\qquad d(a,b)=H(\Delta_{\{a,b\}}(2)).
\]
Then $H(\Delta_S(q))=\delta(S)\log q$, and $d$ is a pseudometric. A \emph{spectral space} is a metric space $Y$ with a price $H(T;x)$ for every nonzero tensor $T$ and every placement $x$ of its indices at points of $Y$, such that binary wires cost their length, a nonzero tensor whose indices all sit at one site has price zero, and, on each finite set $S\subset Y$ of positive diameter, the prices have the form $\delta(S)\log F_S(T)$ for a spectral point $F_S$ on $S$. Multiplying all distances and prices by a constant $t>0$ gives a spectral space. A \emph{Hadamard spectral space} is a spectral space whose metric is complete and CAT(0). For three points $x$ of a Euclidean space, $W(x)=\frac12(|x_1x_2|+|x_2x_3|+|x_1x_3|)$ denotes half the perimeter. When $x_1,x_2,x_3$ are points of a spectral space with $\delta(x_1,x_2,x_3)=1$, the formula $\log F(T)=H(T;x)$ defines a spectral point $F$ on three parties, and we say that $x$ \emph{realizes} $F$.

\subsection{External results}\label{subsec:inputs}
The results of the three preprints that we use are the following. Each is stated once here and cited by its label. The source states~\ref{H:calc} for every field; Lemma~\ref{lem:tripod}, and through it Theorems~\ref{thm:A} and~\ref{thm:B}, use it both over the base field and over its algebraic closure. Part~II uses one further external result, \ref{H:rect}, which is stated in Section~\ref{gr:subsec:setup}. Section~\ref{subsec:dependence} lists which results each theorem uses. For $\alpha_1,\alpha_2,\alpha_3\ge0$ put
\begin{equation}\label{eq:Dstar}
\Ds(\alpha)=\alpha_1+\alpha_2+\alpha_3-\bigl(\alpha_1^{-1}+\alpha_2^{-1}+\alpha_3^{-1}\bigr)^{-1},
\end{equation}
where the last term is zero if some $\alpha_i=0$.
\begin{enumerate}[label=(H\arabic*)]
\item\label{H:calc} \emph{Price calculus}~\cite[Section~2.2]{OAI:E}. If a tree, possibly with auxiliary vertices, connects the parties of $S$, then
\begin{equation}\label{eq:diam}
\operatorname{diam}(S)\ \le\ \delta(S)\ \le\ \sum_{ab\ \text{in the tree}} d(a,b).
\end{equation}
Moving the indices of a tensor from sites $x_i$ to sites $y_i$ changes its price by at most $\sum_id(x_i,y_i)\log q_i$, where $q_i$ are the index dimensions~\cite[(2.2)]{OAI:E}. A nonzero tensor whose indices all sit at one site has price zero. A spectral point $F$ on $J$ is the same thing as a spectral space on the metric quotient of $(J,d_F)$ with $\delta(J)=1$, by the normalization on subsets of~\cite[Section~2.2]{OAI:E}; its diameter is positive by~\eqref{eq:diam}.
\item\label{H:limits} \emph{Limits}~\cite[Section~2.3]{OAI:E}. Metric completions and pointed ultralimits, possibly after rescaling, of spectral spaces are spectral spaces. The price of a configuration in the limit is the (ultra)limit of the prices of representing configurations.
\item\label{H:field} \emph{Scalar extension}~\cite[Lemma~2.3]{OAI:E}. For a field extension $\kk\subseteq K$, the possible joint values of spectral points on any family of tensors defined over $\kk$ are the same over $\kk$ and over $K$.
\item\label{H:star} \emph{Exact extension}~\cite[Theorem~3.1, part~2]{OAI:E}. Let $F$ be a spectral point on a set $J$ with $|J|\ge2$, and let $w\in\Z_{\ge0}^J$. Put
\[
g_F(w)=\sup\Bigl\{\tfrac1h\log F(T):\ h\in\Z,\ h\ge1,\ 0\ne T\in\textstyle\bigotimes_{j\in J}\kk^{2^{hw_j}}\Bigr\}.
\]
Then $g_F(w)=\min_{F'}\sum_j w_j\,d_{F'}(p,j)$, the minimum over the spectral points $F'$ on $J\cup\{p\}$ that extend $F$, that is, $F'(T)=F(T)$ for every tensor on $J$ (with a trivial leg at $p$). In particular $g_F(w)\le\sum_jw_jd_{F'}(p,j)$ for every such extension.
\item\label{H:geod} \emph{Geodesic extension}~\cite[Corollary~3.4]{OAI:E}. Every spectral space embeds, with prices unchanged, into a complete uniquely geodesic spectral space. Prices are convex along simultaneous constant-speed geodesics.
\item\label{H:cat} \emph{Curvature}~\cite[Theorem~4.3]{OAI:E}. Every complete geodesic spectral space is CAT(0).
\item\label{H:euclid} \emph{Euclidean prices}~\cite[Theorem~1.1]{OAI:E}. For every finite set $S\subset\R^2$ of positive diameter there is a spectral point $F_S$ on $S$ such that the plane, with the prices $W(S)\log F_S(T)$ on each such $S$, is a spectral space; there $\delta(S)=W(S)$ is the mean width of $S$, which for three points is $W$.
\item\label{H:zariski} \emph{Closure}~\cite[Lemma~2.1]{OAI:E}. In a fixed tensor format and at a fixed placement, a price bound that holds on a set of tensors holds on its Zariski closure.
\item\label{H:patch} \emph{Patch law}~\cite[Theorem~4.2]{OAI:ATG}; see also~\cite[proof of Lemma~2.2]{OAI:C}. Let $Q$ be a convex subset of a spectral space that is isometric to a convex subset of some $\R^m$ with nonempty interior. For every finite nonempty $V\subseteq Q$, $\delta(V)$ is the mean width of $V$, normalized as in~\cite[Section~5.2]{OAI:E} so that a segment has mean width equal to its length. For three points of a plane this is $W(V)$.
\item\label{H:tripod} \emph{Tripod principle}~\cite[Proposition~8.1, first assertion]{OAI:N}. Over an algebraically closed field, let three sites have pairwise distances $d_{ij}=\alpha_i+\alpha_j$ with $\alpha_i\ge0$. Then $\delta\ge\Ds(\alpha)$.
\item\label{H:hull} \emph{Hull determination}~\cite[Lemma~5.2]{OAI:N}. Price data on a subset of a complete CAT(0) spectral space determine all prices on its closed geodesic convex hull, up to a price-preserving isometry fixing the data.
\item\label{H:square} \emph{Square matrix multiplication}~\cite[Corollary~1.2]{OAI:N}. Over every field, $\Rt(T_n)=n^{9/4}$.
\end{enumerate}
By~\ref{H:field}, \ref{H:tripod} holds over every field. Indeed, three sites in a spectral space over $\kk$ define a spectral point on three parties, and~\ref{H:field} provides a spectral point over $\overline{\kk}$ with the same values on the three binary wires and on $\Delta(2)$; these four tensors are defined over the prime field. By~\ref{H:calc} over $\overline{\kk}$, this spectral point is a spectral space on the metric quotient of its three parties, and~\ref{H:tripod} applies to their images. The inequality~\eqref{eq:Dstar} is homogeneous, so the common scale $\delta(S)$ does not matter. We write $\alpha_i=\frac12(d_{ij}+d_{ik}-d_{jk})$ for the \emph{Gromov arms} of three sites.

\begin{lemma}[Hull points]\label{lem:hullpts}
Assume~\ref{H:calc} and~\ref{H:geod}. Let $V$ be a finite set of sites in a Hadamard spectral space and $z$ a point of the closed convex hull of $V$. Then $\delta(V\cup\{z\})=\delta(V)$.
\end{lemma}

\begin{proof}
This is the argument of the first paragraph of the proof of~\cite[Theorem~5.3]{OAI:E}, given there for flats; see also~\cite[proof of Lemma~2.2]{OAI:C}. Adjoin to $\Delta_V(2)$ a leg carrying the same label. Its price is $\delta(V)$ when the new leg sits at a point of $V$, it is convex in the position of the new leg by~\ref{H:geod}, and it is continuous by~\ref{H:calc}. Thus it is at most $\delta(V)$ on the closed convex hull, and contracting the new leg shows that it is at least $\delta(V)$.
\end{proof}

\subsection{Metric geometry}\label{subsec:metric}
We use~\cite{BH} for CAT($\kappa$) spaces. In a CAT(0) space geodesics are unique, the metric is convex~\cite[II.2.2]{BH}, and nearest-point projection onto a complete convex subset is $1$-Lipschitz~\cite[II.2.4]{BH}. Alexandrov angles between geodesics issuing from a point exist as limits of comparison angles, in the strict sense~\cite[II.3.1]{BH}, and satisfy the triangle inequality~\cite[I.1.14]{BH}. For a point $y$ of a CAT(0) space $Y$, the space of directions $\Sig_yY$ carries the angle metric, and its completion $\overline\Sig_yY$ is CAT(1)~\cite[II.3.19]{BH}. All its distances are at most $\pi$. In a CAT(1) space, points at distance less than $\pi$ are joined by a unique geodesic~\cite[II.1.4]{BH}, and for a geodesic triangle of perimeter less than $2\pi$ the Alexandrov angles are at most the angles of the comparison triangle in the unit sphere~\cite[II.1.7(4)]{BH}.

The \emph{Euclidean cone} $C(Z)$ over a metric space $Z$ of diameter at most $\pi$ is $[0,\infty)\times Z$ with $\{0\}\times Z$ collapsed to the apex $o$ and the metric
\[
|tu,t'u'|^2=t^2+t'^2-2tt'\cos d(u,u')
\]
\cite[I.5.6]{BH}. It is CAT(0) when $Z$ is CAT(1)~\cite[II.3.14]{BH}. Let $Z$ be CAT(1) and let $c$ be a geodesic of $Z$ of length $\beta<\pi$. The cone over $c$ is isometric to a planar sector of angle $\beta$, and it is convex in $C(Z)$, since $C(Z)$ is uniquely geodesic. Two points $tu,t'u'$ with $d(u,u')=\pi$ are joined by the path through the apex, of length $t+t'$.

The first variation formula~\cite[II.3.6]{BH} states that if $c$ is a geodesic issuing from $y$ in a CAT(0) space and $z\ne y$, then
\begin{equation}\label{eq:firstvar}
d(c(t),z)=d(y,z)-t\cos\angle_y\bigl(c,[y,z]\bigr)+o(t)\qquad(t\downarrow0).
\end{equation}

\begin{lemma}[Blow-up]\label{lem:blowup}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:geod} and~\ref{H:cat}. Let $Y$ be a Hadamard spectral space and $y\in Y$. Let $Y_y$ be the pointed ultralimit of $(Y,y)$ with distances and prices multiplied by $n$, along a nonprincipal ultrafilter. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y_y$ is a Hadamard spectral space;
\item there is an isometric embedding of $C(\overline\Sig_yY)$ into $Y_y$ with convex image, which sends $t\cdot[c]$ to the class of $\bigl(c(t/n)\bigr)_n$ for every geodesic $c$ issuing from $y$;
\item let $p_1,\dots,p_k\in Y$ and $r_m=d(y,p_m)$; if $p_m\ne y$ let $u_m\in\Sig_yY$ be the direction of $[y,p_m]$, and if $p_m=y$ read $r_mu_m$ as the apex $o$. Then $H_{Y_y}(T;(r_mu_m)_m)\le H_Y(T;(p_m)_m)$ for every nonzero tensor $T$ placed at these points.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\ref{H:limits} $Y_y$ is a spectral space. Ultralimits of complete geodesic spaces are complete and geodesic, so $Y_y$ is CAT(0) by~\ref{H:cat}.
(ii) For geodesics $c,c'$ from $y$ with angle $\theta$ and $s,s'\ge0$, the strict-sense limit~\cite[II.3.1]{BH} gives $n\,d(c(s/n),c'(s'/n))\to(s^2+s'^2-2ss'\cos\theta)^{1/2}$. Therefore the map is an isometry on the cone over $\Sig_yY$. It extends to the completion, which is $C(\overline\Sig_yY)$, because $Y_y$ is complete. The image is a complete geodesic subspace of the uniquely geodesic space $Y_y$, hence convex.
(iii) Let $x(t)=(c_m(tr_m))_m$, where $c_m$ is the unit-speed geodesic from $y$ to $p_m$ (constant if $p_m=y$). By~\ref{H:geod} and~\ref{H:calc}, $H_Y(T;x(t))\le(1-t)H_Y(T;(y,\dots,y))+tH_Y(T;p)=tH_Y(T;p)$. Hence the rescaled prices satisfy $nH_Y(T;x(1/n))\le H_Y(T;p)$, and~\ref{H:limits} gives the claim.
\end{proof}

We call $Y_y$ the \emph{tangent space} of $Y$ at $y$ and identify $C(\overline\Sig_yY)$ with its image. A geodesic of $Y$ through an interior point $y$ has its two halves at angle $\pi$ at $y$.

\begin{lemma}[Join formula]\label{lem:join}
Let $\Sig$ be a complete CAT(1) space and $y=\rho v\in C(\Sig)$ with $\rho>0$. For $m=1,2$ let $z_m=t_mv_m\ne y$ with $\zeta_m=d(v,v_m)<\pi$, and let $a_m$ be the angle at $y$ between the geodesic $[y,z_m]$ and the outward radial direction. Then
\[
h_m:=|y,z_m|=\bigl(\rho^2+t_m^2-2\rho t_m\cos\zeta_m\bigr)^{1/2},\qquad \cos a_m=\frac{t_m\cos\zeta_m-\rho}{h_m},\qquad \sin a_m=\frac{t_m\sin\zeta_m}{h_m}.
\]
If $\zeta_1,\zeta_2>0$, let $\psi$ be the angle at $v$ in $\Sig$ between the geodesics $[v,v_1]$ and $[v,v_2]$. Then the angle $\beta$ at $y$ between $[y,z_1]$ and $[y,z_2]$ satisfies
\begin{equation}\label{eq:join}
\cos\beta=\cos a_1\cos a_2+\sin a_1\sin a_2\cos\psi.
\end{equation}
If $\zeta_m=0$ for some $m$, then $\sin a_m=0$ and $\cos\beta=\cos a_1\cos a_2$. If $\zeta_m=\pi$, the same holds with $a_m=\pi$.
\end{lemma}

\begin{proof}
The geodesic $[y,z_m]$ lies in the flat sector over $[v,v_m]$, so the formulas for $h_m$ and $a_m$ are planar. If $\zeta_m\in\{0,\pi\}$, then $[y,z_m]$ is radial and the claims are immediate. Otherwise parametrize $[y,z_m]$ by arc length $t$. In polar coordinates of the sector, its point at time $t$ is $\rho_m(t)\,c_m(\varphi_m(t))$, where $c_m$ is the unit-speed geodesic from $v$ to $v_m$, $\rho_m(t)=\rho+t\cos a_m+O(t^2)$ and $\varphi_m(t)=t\sin a_m/\rho+O(t^2)$. By~\cite[II.3.1]{BH} in $\Sig$, the distance $\Delta(t)$ between $c_1(\varphi_1(t))$ and $c_2(\varphi_2(t))$ satisfies $\Delta^2=\varphi_1^2+\varphi_2^2-2\varphi_1\varphi_2\cos\psi+o(t^2)$. The cone metric gives
\[
|\gamma_1(t),\gamma_2(t)|^2=(\rho_1-\rho_2)^2+2\rho_1\rho_2(1-\cos\Delta)=t^2\bigl(2-2\cos a_1\cos a_2-2\sin a_1\sin a_2\cos\psi\bigr)+o(t^2).
\]
By~\cite[II.3.1]{BH} in the CAT(0) space $C(\Sig)$, the left side is $t^2(2-2\cos\beta)+o(t^2)$.
\end{proof}

\subsection{Graphs}\label{subsec:graphnotation}
Graphs are finite and simple. For a graph $G$ we write $\overline G$ for its complement, $\alpha(G)$ for its independence number and $G\boxtimes H$ for the strong product. The Shannon capacity~\cite{sh:Shannon56} is $\Theta(G)=\sup_d\alpha(G^{\boxtimes d})^{1/d}$, and by Zuiddam's duality theorem~\cite{sh:Zuiddam19} it is the minimum over the asymptotic spectrum of graphs; $\vartheta(G)$ is the Lov\'asz number~\cite{sh:Lovasz79}. $C_n$ is the cycle of length $n$ and $K_n$ the complete graph. For tensors we keep $\otimes$ for the tensor product, so $\boxtimes$ always denotes the strong product of graphs.

\section{From asymptotic rank to Fermat--Weber values}\label{sec:fw}

For three points $x=(x_1,x_2,x_3)$ of a metric space $Y$ and weights $w\in\R^3_{\ge0}$ put
\[
f_w(p)=\sum_{i=1}^3w_i\,d(p,x_i),\qquad \FW_w(x)=\inf_{p\in Y}f_w(p).
\]

\begin{lemma}\label{lem:fermat}
Let $Y$ be a complete CAT(0) space and $X$ the closed convex hull of $x_1,x_2,x_3$. Then $f_w$ attains its infimum over $Y$ at a point of $X$.
\end{lemma}

\begin{proof}
Projection onto $X$ is $1$-Lipschitz and fixes the $x_i$, so it does not increase $f_w$, and it suffices to minimize over $X$. The function $f_w$ is convex and continuous, and $X$ is bounded. Let $c_n\downarrow\inf_Xf_w$ and $X_n=\{p\in X:f_w(p)\le c_n\}$, a decreasing sequence of nonempty bounded closed convex sets. Fix $o\in Y$, let $q_n$ be the projection of $o$ to $X_n$ and $\rho_n=d(o,q_n)$, which is nondecreasing and bounded. For $m>n$ the midpoint $q$ of $[q_n,q_m]$ lies in $X_n$, so $d(o,q)\ge\rho_n$. The CAT(0) inequality for the triangle $(o,q_n,q_m)$ and the median formula in its comparison triangle give $\rho_n^2\le\frac12\rho_n^2+\frac12\rho_m^2-\frac14d(q_n,q_m)^2$. Hence $(q_n)$ is Cauchy, and its limit lies in every $X_n$.
\end{proof}

A minimizer of $f_w$ is a \emph{weighted Fermat point} of $x$.

\begin{proposition}[Star bound]\label{prop:star}
Assume~\ref{H:calc}, \ref{H:star} and~\ref{H:geod}. Let $x_1,x_2,x_3$ realize the spectral point $F$ in a Hadamard spectral space $Y$, let $X$ be their closed convex hull and $p\in X$. Every three-tensor $T$ with local ranks $r_1,r_2,r_3$ satisfies
\[
\log F(T)\ \le\ \sum_{i=1}^3\log(r_i)\,d(p,x_i).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:hullpts}, $\delta(x_1,x_2,x_3,p)=\delta(x_1,x_2,x_3)=1$. So the prices at the four points define a spectral point $F'$ on four parties, with the fourth party at $p$, and $F'$ extends $F$ with $d_{F'}(p,i)=d(p,x_i)$. (If $p$ coincides with a site, group the corresponding indices.) By~\ref{H:star}, $g_F(w)\le\sum_iw_id(p,x_i)$ for every $w\in\Z^3_{\ge0}$.

We may assume that $T$ is concise in $\kk^{r_1}\otimes\kk^{r_2}\otimes\kk^{r_3}$. For $m\ge1$ the tensor $T^{\otimes m}$ lies in a subspace of $\bigotimes_i\kk^{2^{w_i}}$ with $w_i=\lceil m\log r_i\rceil$. By the definition of $g_F$ with $h=1$,
\[
m\log F(T)=\log F(T^{\otimes m})\le g_F(w)\le\sum_i\lceil m\log r_i\rceil\, d(p,x_i).
\]
Divide by $m$ and let $m\to\infty$.
\end{proof}

\begin{corollary}[Fermat--Weber criterion]\label{cor:fw}
Assume~\ref{H:calc}, \ref{H:star}, \ref{H:geod} and~\ref{H:cat}. Let $w\in\R^3_{\ge0}$ and suppose that
\begin{equation}\label{eq:FWdelta}
\FW_w(x)\le\delta(x)
\end{equation}
for every three sites $x$ in every Hadamard spectral space over $\kk$. Then, for every real $D\ge1$, every three-tensor $T$ over $\kk$ with $r_i(T)\le D^{w_i}$ for $i=1,2,3$ satisfies $\Rt(T)\le D$.
\end{corollary}

\begin{proof}
Let $F$ be a spectral point on three parties. It is a spectral space on at most three points with $\delta=1$. By~\ref{H:geod} and~\ref{H:cat} this space embeds, with prices, into a Hadamard spectral space $Y$, in which three sites $x_i$ realize $F$. Let $p\in X$ be a weighted Fermat point (Lemma~\ref{lem:fermat}). Proposition~\ref{prop:star} gives
\[
\log F(T)\le\sum_i\log(r_i)\,d(p,x_i)\le\log D\cdot f_w(p)=\log D\cdot\FW_w(x)\le\log D.
\]
Now apply~\eqref{eq:duality}.
\end{proof}

The condition~\eqref{eq:FWdelta} is monotone in $w$ and invariant under permuting the weights together with the sites. Since flattening gives $\Rt(T)\ge r_1(T)$, Corollary~\ref{cor:fw} with $w=(1,a,b)$ shows that $(a,b)\in\Exact$ whenever~\eqref{eq:FWdelta} holds for $(1,a,b)$, and then also $[0,a]\times[0,b]\subseteq\Exact$. The rest of Part~I proves~\eqref{eq:FWdelta} for the points of Table~\ref{tab:points}.

At Euclidean spectral points the star bound is sharp.

\begin{lemma}\label{lem:euclid}
Assume~\ref{H:calc}, \ref{H:star}--\ref{H:euclid} and~\ref{H:hull}. Let $x_1,x_2,x_3\in\R^2$ have positive diameter and let $F$ be the spectral point on three parties obtained from~\ref{H:euclid} by placing party $i$ at $x_i$. Then $g_F(w)\ge\FW_w(x)/W(x)$ for every $w\in\Z^3_{\ge0}$.
\end{lemma}

\begin{proof}
By~\ref{H:euclid} the plane, with distances and prices divided by $W(x)$, is a Hadamard spectral space in which the points $x_i/W(x)$ realize $F$. By~\ref{H:star} there is an extension $F'$ of $F$ to $J\cup\{p\}$ with $g_F(w)=\sum_iw_id_{F'}(p,i)$. By~\ref{H:geod} and~\ref{H:cat}, $F'$ is realized by four points $x_1',x_2',x_3',p'$ of a Hadamard spectral space $Y'$, and $x'$ realizes $F$. By~\ref{H:hull} the price data of $F$ determine the closed convex hull of the realizing sites up to a price-preserving isometry fixing them. Hence the closed convex hull $X'$ of $x'$ in $Y'$ is isometric to the triangle with vertices $x_i/W(x)$. Projection to $X'$ is $1$-Lipschitz and fixes the $x_i'$, hence
\[
g_F(w)=\sum_iw_i\,d(p',x_i')\ \ge\ \min_{q\in X'}\sum_iw_i\,d(q,x_i')=\frac{\FW_w(x)}{W(x)}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:generic}
Assume~\ref{H:calc} and~\ref{H:zariski}, and let $\kk$ be infinite. For every format and every $c\ge0$, the set of tensors $T$ in that format with $\Rt(T)\le c$ is Zariski closed. Consequently, if $T_0$ is a tensor in the format and $c<\Rt(T_0)$, then generic tensors $T$ in the format satisfy $\Rt(T)>c$.
\end{lemma}

\begin{proof}
For each spectral point $F$ the set $\{T:F(T)\le c\}$ is Zariski closed by~\ref{H:zariski}, applied to $F$ viewed as a spectral space on its three parties. By~\eqref{eq:duality}, $\{T:\Rt(T)\le c\}$ is the intersection of these sets. Its complement is open and contains $T_0$.
\end{proof}

\section{Reduction to cone configurations}\label{sec:cone}

\subsection{Euclidean triangles}
Recall that $W(x)$ is half the perimeter of three points of a Euclidean space. We call $w\in\R^3_{\ge0}$ \emph{flat-admissible} if every triangle in $\R^2$, possibly degenerate, whose side lengths are at most $w_1$, $w_2$ and $w_3$ lies in a closed disk of radius $1/2$.

\begin{lemma}\label{lem:flatadm}
The weights $(1,a,b)$ with $a,b\in[0,1]$ and $a^2+b^2\le1$ are flat-admissible.
\end{lemma}

\begin{proof}
A triangle that is not acute lies in the disk whose diameter is its longest side, of radius at most $\max_iw_i/2\le1/2$. An acute triangle lies in its circumscribed disk, of radius $\rho$. Let $A_2,A_3$ be the angles opposite the sides $\ell_2\le a$ and $\ell_3\le b$. They are less than $\pi/2$ and $A_2+A_3>\pi/2$, so $\sin^2A_2+\sin^2A_3=1-\cos(A_2+A_3)\cos(A_2-A_3)>1$. The law of sines gives $\ell_2^2+\ell_3^2=4\rho^2(\sin^2A_2+\sin^2A_3)>4\rho^2$, hence $4\rho^2<a^2+b^2\le1$.
\end{proof}

\begin{lemma}[Flat inequality]\label{lem:flat}
If $w$ is flat-admissible, then $\FW_w(x)\le W(x)$ for all $x_1,x_2,x_3$ in a Euclidean space.
\end{lemma}

\begin{proof}
Projecting to the affine plane of the $x_i$ does not increase $f_w$, so we may work in $\R^2$. Let $J$ be the rotation by $\pi/2$. By the minimax theorem~\cite{Sion58}, applied to the function $\sum_i\langle y_i,x_i-p\rangle$, which is linear in $y$ on a compact convex set and linear in $p$,
\[
\FW_w(x)=\min_p\max_{|y_i|\le w_i}\sum_i\langle y_i,x_i-p\rangle=\max\Bigl\{\sum_i\langle y_i,x_i\rangle:\ \sum_iy_i=0,\ |y_i|\le w_i\Bigr\}.
\]
Fix a feasible $y$. Since $\sum_iy_i=0$ there are $z_1,z_2,z_3\in\R^2$ with $y_i=J(z_{i+2}-z_{i+1})$, indices modulo $3$, and then $|z_{i+2}-z_{i+1}|=|y_i|\le w_i$. Using $\langle Ju,v\rangle=-\langle u,Jv\rangle$ and reindexing,
\[
\sum_i\langle y_i,x_i\rangle=\sum_i\langle e_i,z_i\rangle,\qquad e_i:=J(x_{i+2}-x_{i+1}).
\]
Now $\sum_ie_i=0$ and $|e_i|=|x_{i+1}x_{i+2}|$. Choose $c$ with $|z_i-c|\le\frac12$ for all $i$, by flat-admissibility. Then $\sum_i\langle e_i,z_i\rangle=\sum_i\langle e_i,z_i-c\rangle\le\frac12\sum_i|e_i|=W(x)$.
\end{proof}

For $w=(1,a,b)$ with $a^2+b^2>1$ the inequality fails; see Lemma~\ref{lem:flatfail}.

\subsection{The vertex case}

\begin{proposition}\label{prop:vertex}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:geod}, \ref{H:cat} and~\ref{H:patch}. Let $w\in[0,1]^3$ be flat-admissible and let $x$ be three sites of a Hadamard spectral space $Y$. If some site $x_k$ is a weighted Fermat point of $x$, then $\FW_w(x)\le\delta(x)$.
\end{proposition}

\begin{proof}
Let $\{i,j,k\}=\{1,2,3\}$. If $x_k$ coincides with another site, then $\FW_w(x)$ is at most the largest distance from $x_k$ to a site, which is at most $\delta(x)$ by~\eqref{eq:diam}. Otherwise let $e_i,e_j\in\Sig_{x_k}Y$ be the directions of $[x_k,x_i]$ and $[x_k,x_j]$, let $\alpha$ be their angle and $d_{km}=d(x_k,x_m)$. Then $\FW_w(x)=w_id_{ki}+w_jd_{kj}$.

If $\alpha=\pi$, the tangent space at $x_k$ contains $d_{ki}e_i$ and $d_{kj}e_j$ at distance $d_{ki}+d_{kj}$. Lemma~\ref{lem:blowup} and~\eqref{eq:diam} give $\delta(x)\ge d_{ki}+d_{kj}\ge\FW_w(x)$.

Let $\alpha<\pi$. For a geodesic issuing from $x_k$ in a direction $\xi$, the first variation formula~\eqref{eq:firstvar} and minimality give $w_k-w_i\cos\angle(\xi,e_i)-w_j\cos\angle(\xi,e_j)\ge0$. By density and continuity this holds for all $\xi\in\overline\Sig_{x_k}Y$. Apply it to the points of the geodesic from $e_i$ to $e_j$ in $\overline\Sig_{x_k}Y$. The maximum of $w_i\cos\varphi+w_j\cos(\alpha-\varphi)$ over $\varphi\in[0,\alpha]$ is $|w_i\bar e_i+w_j\bar e_j|$, where $\bar e_i,\bar e_j$ are unit vectors in $\R^2$ at angle $\alpha$. Hence $|w_i\bar e_i+w_j\bar e_j|\le w_k$. For the planar points $\bar x_i=d_{ki}\bar e_i$, $\bar x_j=d_{kj}\bar e_j$, $\bar x_k=0$ this says that $\bar x_k$ is a weighted Fermat point of $\bar x$, so $\FW_w(\bar x)=w_id_{ki}+w_jd_{kj}=\FW_w(x)$.

By Lemma~\ref{lem:blowup}, $\delta(x)$ is at least the price of the shared bit at the points $d_{ki}e_i$, $d_{kj}e_j$ and $o$ of the tangent space at $x_k$. These three points lie in the cone over the geodesic $[e_i,e_j]$, a convex planar sector of angle $\alpha$, and they form a triangle congruent to $\bar x$. If $\alpha>0$,~\ref{H:patch} gives $\delta=W(\bar x)$. If $\alpha=0$, the points lie on a ray and~\eqref{eq:diam} gives $\delta\ge W(\bar x)$. In both cases Lemma~\ref{lem:flat} gives $\FW_w(x)=\FW_w(\bar x)\le W(\bar x)\le\delta(x)$.
\end{proof}

\subsection{The interior case}
\begin{definition}\label{def:cone}
Let $w\in\R^3_{\ge0}$. A \emph{$w$-admissible cone configuration} consists of a Hadamard spectral space $T$, a complete CAT(1) space $\Sig$ of diameter at most $\pi$ with $C(\Sig)$ embedded isometrically as a convex subset of $T$, points $u_1,u_2,u_3\in\Sig$ and radii $r_1,r_2,r_3>0$, such that
\begin{equation}\label{eq:FV}
\sum_{i=1}^3w_i\cos d(v,u_i)\le0\qquad\text{for all }v\in\Sig.
\end{equation}
Its points are $p_i=r_iu_i\in C(\Sig)$, and we write $\theta_{ij}=d(u_i,u_j)\in[0,\pi]$.
\end{definition}

\begin{proposition}\label{prop:interior}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:geod} and~\ref{H:cat}. Let $x$ be three sites of a Hadamard spectral space $Y$ and $q$ a weighted Fermat point of $x$ that is not a site. Let $u_i$ be the direction of $[q,x_i]$ and $r_i=d(q,x_i)$. Then $(Y_q,\overline\Sig_qY,u,r)$ is a $w$-admissible cone configuration, $\FW_w(x)=\sum_iw_ir_i$, and $\delta(x)\ge\delta(r_1u_1,r_2u_2,r_3u_3)$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:blowup} provides the embedding and the price inequality. For a geodesic issuing from $q$ in the direction $\xi$, the first variation formula and minimality give $-\sum_iw_i\cos\angle(\xi,u_i)\ge0$. Density and continuity give~\eqref{eq:FV} on $\overline\Sig_qY$.
\end{proof}

We say that the \emph{cone inequality} holds for $w$ if
\begin{equation}\label{eq:coneineq}
\delta(p_1,p_2,p_3)\ \ge\ w_1r_1+w_2r_2+w_3r_3
\end{equation}
for every $w$-admissible cone configuration.

\begin{theorem}\label{thm:reduction}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:star}--\ref{H:cat} and~\ref{H:patch}. Let $w\in[0,1]^3$ be flat-admissible and suppose the cone inequality holds for $w$. Then~\eqref{eq:FWdelta} holds for every three sites of every Hadamard spectral space. Consequently, for every real $D\ge1$, every three-tensor $T$ with $r_i(T)\le D^{w_i}$ satisfies $\Rt(T)\le D$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:fermat} a weighted Fermat point exists. Apply Proposition~\ref{prop:vertex} or Proposition~\ref{prop:interior} together with~\eqref{eq:coneineq}, and then Corollary~\ref{cor:fw}.
\end{proof}

\subsection{Consequences of first variation}\label{subsec:FVcons}
Let $(T,\Sig,u,r)$ be $w$-admissible and let $\{i,j,k\}=\{1,2,3\}$. Taking $v=u_k$ in~\eqref{eq:FV} gives
\begin{equation}\label{eq:N1}
w_k+w_i\cos\theta_{ki}+w_j\cos\theta_{kj}\le0.
\end{equation}
If $\theta_{ij}<\pi$, let $v$ be the point at distance $\varphi$ from $u_i$ on the geodesic $[u_i,u_j]$. Then $d(v,u_k)\le\min(\varphi+\theta_{ik},\theta_{ij}-\varphi+\theta_{jk},\pi)$, and since $\cos$ decreases on $[0,\pi]$,
\begin{equation}\label{eq:N2}
w_i\cos\varphi+w_j\cos(\theta_{ij}-\varphi)+w_k\cos\min\bigl(\varphi+\theta_{ik},\ \theta_{ij}-\varphi+\theta_{jk},\ \pi\bigr)\le0.
\end{equation}
For $w=(1,a,b)$ with $a+b\ge1$,~\eqref{eq:N1} at $u_1$, $u_2$ and $u_3$ gives
\begin{equation}\label{eq:anglebounds}
\cos\theta_{12}\le\frac{b-1}{a},\qquad \cos\theta_{13}\le\frac{a-1}{b},\qquad \cos\theta_{23}\le\min\Bigl(\frac{1-a}{b},\frac{1-b}{a}\Bigr).
\end{equation}

\section{Lower bounds for the shared bit in a cone}\label{sec:certificates}

Throughout this section $(T,\Sig,u,r)$ is a cone configuration as in Definition~\ref{def:cone}, and $\delta=\delta(p_1,p_2,p_3)$ is computed in $T$. Since $C(\Sig)$ is convex in $T$, the distances are
\[
d_{ij}=|p_ip_j|=\bigl((r_i-r_j)^2+2r_ir_j(1-\cos\theta_{ij})\bigr)^{1/2}.
\]
First variation~\eqref{eq:FV} is used only in Proposition~\ref{prop:sidecert}.

\subsection{Distances and the tripod principle}
\begin{lemma}\label{lem:dist}
Assume~\ref{H:calc}. Then $\delta\ge\max_{i<j}d_{ij}$.
\end{lemma}
\begin{proof}
This is~\eqref{eq:diam}.
\end{proof}

\begin{lemma}\label{lem:tripod}
Assume~\ref{H:calc}, \ref{H:field} and~\ref{H:tripod}. Then $\delta\ge\Ds(\alpha)$, where $\alpha$ are the Gromov arms of $p_1,p_2,p_3$. Moreover $\Ds$ is nondecreasing in each $\alpha_m$ on $\R^3_{>0}$, with
\begin{equation}\label{eq:Dstarderiv}
\frac{\partial\Ds}{\partial\alpha_m}=1-\Bigl(\frac{H}{\alpha_m}\Bigr)^2\in[0,1],\qquad H=\bigl(\alpha_1^{-1}+\alpha_2^{-1}+\alpha_3^{-1}\bigr)^{-1}\le\min_m\alpha_m.
\end{equation}
\end{lemma}
\begin{proof}
The bound is~\ref{H:tripod}, valid over every field as explained in Section~\ref{subsec:inputs}. The derivative is direct, and $H\le\alpha_m$ because $H^{-1}\ge\alpha_m^{-1}$.
\end{proof}

\subsection{Side bounds}
For $R_a,R_b,h\ge0$ and $c\in[-1,1]$ put
\begin{equation}\label{eq:W}
\mathcal W(R_a,R_b,h,c)=\tfrac12\Bigl[R_a+R_b+\bigl(R_a^2+h^2+2R_ahc\bigr)^{1/2}+\bigl(R_b^2+h^2-2R_bhc\bigr)^{1/2}\Bigr].
\end{equation}
This is half the perimeter of the planar triangle with vertices $(-R_a,0)$, $(R_b,0)$ and $h(c,\sqrt{1-c^2})$.

\begin{lemma}\label{lem:Wmono}
$\mathcal W$ is nondecreasing in $R_a$, $R_b$ and $h$, concave in $c$, and its partial derivatives in $R_a$, $R_b$ and $h$ lie in $[0,1]$ wherever they exist.
\end{lemma}
\begin{proof}
Write $v_a=(-R_a,0)$, $v_b=(R_b,0)$ and $e=(c,\sqrt{1-c^2})$. Then $2\mathcal W=R_a+R_b+|he-v_a|+|he-v_b|$. The derivative of $R_a+|he-v_a|$ in $R_a$ is $1$ plus the cosine of an angle, so $\partial\mathcal W/\partial R_a\in[0,1]$, and similarly for $R_b$. The function $h\mapsto|he-v_a|+|he-v_b|$ is convex, and its right derivative at $h=0$ is $\langle e,-v_a/|v_a|\rangle+\langle e,-v_b/|v_b|\rangle=0$ when $R_a,R_b>0$, and nonnegative when $R_a$ or $R_b$ vanishes. Thus it is nondecreasing on $[0,\infty)$, and each term has $h$-derivative at most $1$. The two square roots in~\eqref{eq:W} are concave functions of $c$, because their arguments are affine in $c$.
\end{proof}

\begin{lemma}[Side bound]\label{lem:side}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:geod}, \ref{H:cat} and~\ref{H:patch}. Let $\{i,j,k\}=\{1,2,3\}$ and let $y$ be a point of the open geodesic segment $(p_i,p_j)$ of $T$. Put $R_i=|yp_i|$, $R_j=|yp_j|$ and $h=|yp_k|$. If $h>0$, let $\beta_j$ and $\beta_i$ be the angles at $y$ between $[y,p_k]$ and $[y,p_j]$, respectively $[y,p_i]$. Then
\[
\delta\ \ge\ \max\bigl(\mathcal W(R_i,R_j,h,\cos\beta_j),\ \mathcal W(R_j,R_i,h,\cos\beta_i)\bigr).
\]
If $h=0$, then $\delta\ge R_i+R_j$.
\end{lemma}

\begin{proof}
If $h=0$ the claim is Lemma~\ref{lem:dist}. Let $h>0$. By symmetry we prove the bound with $\beta_j$. Let $e_i,e_j,\omega\in\overline\Sig_yT$ be the directions at $y$ of $[y,p_i]$, $[y,p_j]$ and $[y,p_k]$. Then $d(e_i,e_j)=\pi$ and $d(e_j,\omega)=\beta_j$. By Lemma~\ref{lem:blowup}, $\delta$ is at least the price $\delta'$ of the shared bit at $p_i'=R_ie_i$, $p_j'=R_je_j$ and $p_k'=h\omega$ in the tangent space $T'=T_y$.

If $\beta_j=\pi$, then $|p_j'p_k'|=R_j+h$ and $|p_i'p_j'|=R_i+R_j$, so~\eqref{eq:diam} gives $\delta'\ge R_j+\max(R_i,h)=\mathcal W(R_i,R_j,h,-1)$. If $\beta_j=0$, then $\omega=e_j$ and similarly $\delta'\ge R_i+\max(R_j,h)=\mathcal W(R_i,R_j,h,1)$.

Let $0<\beta_j<\pi$. The cone $S\subset C(\overline\Sig_yT)\subset T'$ over the geodesic $[e_j,\omega]$ is a convex planar sector of angle $\beta_j$. Use coordinates in which the apex $o$ is the origin, $e_j=(1,0)$ and $p_k'=h(\cos\beta_j,\sin\beta_j)$. Fix $0<s<R_j$ and let $z=(s,0)\in S$. The geodesics of $T'$ from $z$ to the three points start inside $S$. Toward $p_j'$ and $p_k'$ this holds because $S$ is convex. Toward $p_i'$ the geodesic is the path through $o$, because $d(e_i,e_j)=\pi$, and it starts along $[z,o]\subset S$. The directions at $z$ of geodesics in $S$ form a geodesic of length $\pi$ in $\overline\Sig_zT'$, because $z$ lies on an edge of $S$ away from its apex and angles between geodesics of $S$ are planar angles. The cone $P$ over this geodesic is a closed half-plane. It is convex in $C(\overline\Sig_zT')$, hence in the tangent space $T'_z$. Apply Lemma~\ref{lem:blowup} in $T'$ at $z$. The blown-up points lie in $P$, and in coordinates of $P$ centered at $z$ they are
\[
p_i''=(-s-R_i,0),\qquad p_j''=(R_j-s,0),\qquad p_k''=(h\cos\beta_j-s,\ h\sin\beta_j).
\]
They form a nondegenerate triangle with side lengths $R_i+R_j$, $(R_i^2+h^2+2R_ih\cos\beta_j)^{1/2}$ and $(R_j^2+h^2-2R_jh\cos\beta_j)^{1/2}$. By~\ref{H:patch} on $P$, its shared bit costs $\mathcal W(R_i,R_j,h,\cos\beta_j)$, and Lemma~\ref{lem:blowup} gives $\delta\ge\delta'\ge\mathcal W(R_i,R_j,h,\cos\beta_j)$.
\end{proof}

\subsection{The side certificate}\label{subsec:sidecert}
The angles $\beta_i,\beta_j$ in Lemma~\ref{lem:side} depend on the link of $\Sig$ at the point of $\Sig$ below $y$, which we do not know. We parametrize $y$ by its position on the link geodesic and let an adversary choose the unknown data.

Let $\theta=\theta_{ij}<\pi$ and $0<\varphi<\theta$. Let $v\in\Sig$ be the point at distance $\varphi$ from $u_i$ on the geodesic $[u_i,u_j]$, and let $y=\rho v$ be the point where the ray through $v$ meets the segment $[p_i,p_j]$, which lies in the flat sector over $[u_i,u_j]$. Planar geometry in that sector gives
\begin{equation}\label{eq:sidegeom}
\begin{gathered}
\rho=\frac{r_ir_j\sin\theta}{r_i\sin\varphi+r_j\sin(\theta-\varphi)},\qquad R_i=|\rho v,r_iu_i|,\qquad R_j=|\rho v,r_ju_j|,\\
\cos a_j=\frac{r_j\cos(\theta-\varphi)-r_i\cos\varphi}{d_{ij}},\qquad \sin a_j=\frac{r_j\sin(\theta-\varphi)+r_i\sin\varphi}{d_{ij}},
\end{gathered}
\end{equation}
where $a_j$ is the angle at $y$ between the outward radial direction and $[y,p_j]$. The angle for $[y,p_i]$ is $\pi-a_j$. The unknown data are
\[
\zeta=d(v,u_k)\in[0,\pi]
\]
and, when $0<\zeta<\pi$, the angles $\psi_i,\psi_j$ at $v$ in $\Sig$ between $[v,u_k]$ and $[v,u_i]$, respectively $[v,u_j]$. Given them, Lemma~\ref{lem:join} determines $h=(\rho^2+r_k^2-2\rho r_k\cos\zeta)^{1/2}$, the angle $a_k$ with $\cos a_k=(r_k\cos\zeta-\rho)/h$ and $\sin a_k=r_k\sin\zeta/h$, and
\begin{equation}\label{eq:betas}
\cos\beta_j=\cos a_j\cos a_k+\sin a_j\sin a_k\cos\psi_j,\qquad \cos\beta_i=-\cos a_j\cos a_k+\sin a_j\sin a_k\cos\psi_i.
\end{equation}
If $\zeta\in\{0,\pi\}$, then $\sin a_k=0$ and~\eqref{eq:betas} holds for every choice of $\psi_i,\psi_j$.

\begin{proposition}[Side certificate]\label{prop:sidecert}
Assume the hypotheses of Lemma~\ref{lem:side}, and let $(T,\Sig,u,r)$ be $w$-admissible. In the notation above, the data $(\zeta,\psi_i,\psi_j)$ satisfy:
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item\label{A:tri} $\max(|\theta_{ik}-\varphi|,\ |\theta_{jk}-(\theta-\varphi)|)\le\zeta\le\min(\varphi+\theta_{ik},\ \theta-\varphi+\theta_{jk},\ \pi)$;
\item\label{A:fv} $w_i\cos\varphi+w_j\cos(\theta-\varphi)+w_k\cos\zeta\le0$;
\item\label{A:anti} $\psi_i+\psi_j\ge\pi$;
\item\label{A:cat} if $0<\zeta<\pi$, $\theta_{jk}<\pi$ and $(\theta-\varphi)+\zeta+\theta_{jk}<2\pi$, then $\psi_j\le\gamma(\theta-\varphi,\zeta;\theta_{jk})$, and if $0<\zeta<\pi$, $\theta_{ik}<\pi$ and $\varphi+\zeta+\theta_{ik}<2\pi$, then $\psi_i\le\gamma(\varphi,\zeta;\theta_{ik})$.
\end{enumerate}
Here $\gamma(A,B;C)=\arccos\frac{\cos C-\cos A\cos B}{\sin A\sin B}$ is the angle opposite $C$ in the spherical triangle with sides $A,B,C$. Consequently
\[
\delta\ \ge\ \min\Bigl\{\max\bigl(\mathcal W(R_i,R_j,h,\cos\beta_j),\ \mathcal W(R_j,R_i,h,\cos\beta_i)\bigr)\Bigr\},
\]
the minimum over all $(\zeta,\psi_i,\psi_j)\in[0,\pi]^3$ satisfying~\ref{A:tri}--\ref{A:cat}, with $h,\beta_i,\beta_j$ given by~\eqref{eq:betas}.
\end{proposition}

\begin{proof}
\ref{A:tri} is the triangle inequality in $\Sig$, together with $\zeta\le\pi$. \ref{A:fv} is~\eqref{eq:FV} at $v$. For~\ref{A:anti}, the directions at $v$ of $[v,u_i]$ and $[v,u_j]$ are at angle $\pi$, since $v$ is an interior point of the geodesic $[u_i,u_j]$, and angles satisfy the triangle inequality. For~\ref{A:cat}, the points $v,u_j,u_k$ span a geodesic triangle of perimeter less than $2\pi$, and~\cite[II.1.7(4)]{BH} bounds its angle at $v$ by the spherical comparison angle. The last assertion is Lemma~\ref{lem:side}.
\end{proof}

Two structural facts make the minimum computable. First, $\mathcal W(R_j,R_i,h,\cos\beta_i)$ is concave in $\cos\psi_i$ by Lemma~\ref{lem:Wmono}, since $\cos\beta_i$ is affine in $\cos\psi_i$. Therefore for fixed $(\zeta,\psi_j)$ the adversary's best $\psi_i$ is an endpoint of the interval allowed by~\ref{A:anti} and~\ref{A:cat}. Second,~\ref{A:tri}--\ref{A:cat} depend only on the angles $\theta_{ij},\theta_{ik},\theta_{jk}$ and on $\varphi$, not on the radii.

We use side points with $\varphi=s\theta_{ij}$ for $s$ in the fixed list
\[
S=\{0.12,\,0.2,\,0.3,\,0.38,\,0.44,\,0.5,\,0.56,\,0.62,\,0.67,\,0.72,\,0.82,\,0.9\}
\]
on each of the sides $[p_2,p_3]$, $[p_2,p_1]$ and $[p_3,p_1]$, with the first-named endpoint as $p_i$. On the two sides that end at $p_1$, each side point stays at bounded distance from the other endpoint as $r_1\to\infty$. These \emph{ray points} are decisive for the computation.

\section{The computation and the proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}\label{sec:computation}

Fix $w=(1,a,b)$ with $a,b\le1$ and $a^2+b^2\le1$, so that $w$ is flat-admissible (Lemma~\ref{lem:flatadm}). By Theorem~\ref{thm:reduction} it suffices to prove the cone inequality~\eqref{eq:coneineq}. We prove the stronger statement that one of the lower bounds of Section~\ref{sec:certificates} is at least $r_1+ar_2+br_3$ at every $w$-admissible configuration. This statement depends only on the angles $\theta_{ij}$ and the radii, through explicit functions, and the computer proves it on a compact parameter domain.

\subsection{The parameter domain}\label{subsec:domain}
All lower bounds of Section~\ref{sec:certificates} are positively homogeneous of degree one in $r$ at fixed angles and fixed adversary data, and so is $r_1+ar_2+br_3$. Conditions~\eqref{eq:FV} and~\ref{A:tri}--\ref{A:cat} do not involve the radii. So we may normalize $r_2+r_3=1$ and write
\[
r_2=1-\sigma,\qquad r_3=\sigma,\qquad \sigma\in[0,1].
\]
Two charts cover $r_1\in(0,\infty)$:
\begin{itemize}
\item chart~F: $r_1=\lambda$ with $\lambda\in[0,1]$;
\item chart~B: $r_1=1/\mu$ with $\mu\in[0,1]$.
\end{itemize}
In chart~B we write every quantity that involves $p_1$ as an excess over $r_1$, in a form without cancellation. For example, for a point $x$ with $|x|=r$ and $\cos\angle(x,p_1)=c$ at the apex,
\begin{equation}\label{eq:excess}
|x\,p_1|-r_1=\frac{r(\mu r-2c)}{1+\sqrt{(1-\mu r)^2+2\mu r(1-c)}}.
\end{equation}
These expressions extend continuously to $\mu=0$, the limit in which $p_1$ recedes to infinity, and we include $\mu=0$ in the domain. Appendix~\ref{app:formulas} lists all the formulas. The quantity to bound from below is
\[
G=L-(r_1+ar_2+br_3),
\]
where $L$ is one of the lower bounds. In chart~B both terms are reduced by $r_1$ first. By~\eqref{eq:anglebounds} and~\eqref{eq:N1}, every $w$-admissible configuration has $\theta_{ij}\ge\theta_{ij}^{\min}$, where
\[
\theta_{12}^{\min}=\arccos\tfrac{b-1}{a},\qquad \theta_{13}^{\min}=\arccos\tfrac{a-1}{b},\qquad \theta_{23}^{\min}=\arccos\min\bigl(\tfrac{1-a}{b},\tfrac{1-b}{a},1\bigr),
\]
rounded down by $10^{-12}$ relative and absolute. The domain of each chart is the box
\[
K=[\theta_{12}^{\min},\pi]\times[\theta_{23}^{\min},\pi]\times[\theta_{13}^{\min},\pi]\times[0,1]\times[0,1]
\]
in the coordinates $(\theta_{12},\theta_{23},\theta_{13},\sigma,\nu)$, with $\nu=\lambda$ or $\nu=\mu$. The checker uses the double-precision number just above $\pi$ as the upper end of the angle intervals, so that the configurations with some $\theta_{ij}=\pi$ lie in a box. A sub-box of $K$ is \emph{certified} if one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item\label{leaf:inf} one of the conditions~\eqref{eq:N1}, or~\eqref{eq:N2} with $\theta_{ij}<\pi$ and $\varphi=s\theta_{ij}$ for one of the $13$ values $s\in\{0.02,0.10,\dots,0.98\}$, fails at every point of the box;
\item\label{leaf:dstar} $G\ge0$ on the box for $L=\max(\Ds(\alpha),d_{12},d_{13},d_{23})$;
\item\label{leaf:side} $G\ge0$ on the box for the side certificate $L$ of Proposition~\ref{prop:sidecert} at one side and one $s\in S$.
\end{enumerate}
A finite cover of $K$ by certified boxes, in both charts, proves the cone inequality for $w$. Indeed, every $w$-admissible configuration, after normalization, has a parameter point in some box. If that box is of type~\ref{leaf:inf}, there is no such configuration. Otherwise Lemma~\ref{lem:dist}, Lemma~\ref{lem:tripod} or Proposition~\ref{prop:sidecert} gives $\delta\ge L\ge r_1+ar_2+br_3$. We certify a box by enclosing $G$ from below with interval arithmetic.

\subsection{Interval arithmetic}\label{subsec:ia}
Intervals are pairs of IEEE~754 double-precision numbers. Every arithmetic operation and square root is computed in round-to-nearest and then widened outward by $4\cdot10^{-15}$ relative plus $10^{-300}$ absolute. This covers the rounding error of correctly rounded operations, including subnormal results. The functions $\cos$ and $\sin$ on $[0,\pi]$ and $\arccos$ on $[-1,1]$ are evaluated on monotone pieces and widened by $10^{-13}$ relative plus $10^{-15}$ absolute. This assumes that the platform library computes them to within these tolerances, which exceed the documented error bounds of standard libraries by several orders of magnitude. All decisions are NaN-safe: an enclosure containing NaN or an infinity never certifies a box and never discards one.

\subsection{Enclosures}\label{subsec:enclosures}
Three devices give enclosures tight enough near the extremal configurations.

\emph{Mean-value forms.} For a function $G$ of the five box coordinates we evaluate $G$ at the center $m$ of the box with interval arithmetic and enclose its gradient over the whole box with interval-valued forward-mode dual numbers. Then
\[
\min_{\text{box}}G\ \ge\ G(m)-\sum_k\sup_{\text{box}}|\partial_kG|\cdot\tfrac12\operatorname{width}_k.
\]
Here the half-width of coordinate $k$ is $\max(m_k-\mathrm{lo}_k,\mathrm{hi}_k-m_k)$, rounded up, which accounts for the rounding of the center. We always take the maximum of this bound and the plain interval enclosure. The dual numbers give the square root an infinite derivative enclosure when the enclosure of its argument reaches $0$, so the mean-value form is then discarded. For $\Ds$ the gradient uses the exact range~\eqref{eq:Dstarderiv}: the factor $\partial\Ds/\partial\alpha_m$ is enclosed by $1-\min(1,\max(0,H/\alpha_m))^2$, with $H/\alpha_m$ evaluated in interval arithmetic, and it multiplies the dual-number gradient of $\alpha_m$. This avoids divisions by small arms. Lower bounds of arms are clipped at $10^{-300}$, which is valid for the bound on $H$ since true arms are nonnegative and $H$ increases with each arm. In chart~B, $\alpha_1=r_1(1+\mu k_1)$ with $k_1$ bounded, and $H=\bigl(\mu/(1+\mu k_1)+\alpha_2^{-1}+\alpha_3^{-1}\bigr)^{-1}$ extends continuously to $\mu=0$. The term $\Ds-r_1$ then has gradient $\sum_mq_m\nabla\kappa_m+(H/(1+\mu k_1))^2\nabla\mu$, where $q_m\in[0,1]$ are the factors~\eqref{eq:Dstarderiv} and $\kappa=(k_1,\alpha_2,\alpha_3)$.

\emph{Cancellation-free radicands.} Every law-of-cosines radicand is written as $x^2+y^2-2xyc=(x-y)^2+2xy(1-c)$, and the radicands of the excess forms as in~\eqref{eq:excess}. Evaluated naively with independent intervals, the original forms can produce spurious zero radicands near degenerate configurations, which destroys derivative enclosures. On some large boxes of chart~B the original forms are nevertheless tighter. The library therefore evaluates every such quantity in both forms and uses the intersection of the two enclosures, for the value and for each gradient component; both are valid enclosures of the same function.

\emph{Low-corner bounds.} By Lemma~\ref{lem:Wmono}, on a box
\[
\mathcal W(R_a,R_b,h,c)\ \ge\ \min_{c\in\{c^{\mathrm{lo}},c^{\mathrm{hi}}\}}\mathcal W\bigl(R_a^{\mathrm{lo}},R_b^{\mathrm{lo}},h^{\mathrm{lo}},c\bigr),
\]
where the superscripts denote enclosure endpoints. In chart~B the side bounds are written as $\mathcal W-r_1$ in terms of excesses. On the side $[p_2,p_3]$ the site $p_1$ enters through $h=r_1+e_h$, and on the sides $[p_i,p_1]$ through $R_j=r_1+e_j$. Since the partial derivatives of $\mathcal W$ in $h$, $R_a$ and $R_b$ lie in $[0,1]$ (Lemma~\ref{lem:Wmono}), $\mathcal W-r_1$ is nondecreasing in $\mu$ at fixed excesses, so the low corner uses $\mu^{\mathrm{lo}}$. It is used only where the enclosures of $1+\mu e_h$, respectively $1+\mu e_j$, are positive. This cures adversary pieces on which two developed vertices nearly coincide.

\subsection{The side certificate on a box}\label{subsec:sidebox}
For a side $[p_i,p_j]$ and $s\in S$, put $\varphi=s\theta_{ij}$. The side certificate is used only if $\theta_{ij}^{\mathrm{hi}}<\pi-10^{-9}$, since Proposition~\ref{prop:sidecert} needs the geodesic $[u_i,u_j]$, and only if the enclosures of $\rho$, of $h$ and of the denominators in~\eqref{eq:sidegeom} and Appendix~\ref{app:formulas} are bounded away from $0$ ($\rho^{\mathrm{lo}}>10^{-7}$, the others above $10^{-9}$). The adversary's range for $\zeta$ is the interval $[Z^{\mathrm{lo}},Z^{\mathrm{hi}}]$ obtained from~\ref{A:tri} and~\ref{A:fv} with interval arithmetic over the box. If it is empty, the box contains no admissible configuration and it is certified. Otherwise we cover $[Z^{\mathrm{lo}},Z^{\mathrm{hi}}]\times[0,\pi]\ni(\zeta,\psi_j)$ by $6\times12$ pieces. On each piece we compute upper bounds $g_j,g_i$ for the comparison angles of~\ref{A:cat}, using the double above $\pi$ where~\ref{A:cat} does not apply, in particular on pieces whose range of $\zeta$ meets $0$ or $\pi$. The pieces in $\psi_j$ cover $[0,\pi]$, up to the double above $\pi$. The piece is discarded if $\psi_j^{\mathrm{lo}}>g_j$ or $\psi_j^{\mathrm{hi}}<\pi-g_i$, by~\ref{A:anti} and~\ref{A:cat}. Otherwise $\psi_i$ ranges over a subset of $[\pi-\psi_j^{\mathrm{hi}},g_i]$, and by concavity it suffices to evaluate $\mathcal W(R_j,R_i,h,\cos\beta_i)$ at the two endpoints. The lower bound for the piece is the larger of the bound for $\mathcal W(R_i,R_j,h,\cos\beta_j)$ and the smaller of the two endpoint bounds. Each bound is the best of a mean-value form in $(\sigma,\nu,\theta_{ij})$, a plain enclosure and the low-corner bound. The adversary data of a piece are constants, valid for the whole box, so only the geometry~\eqref{eq:sidegeom} depends on the box coordinates. A piece whose bound is negative is split into four, up to depth $7$. The box is certified if every piece is discarded or has a nonnegative bound.

\subsection{Certificates and the checker}\label{subsec:checker}
A \emph{certificate} for $(a,b)$ and a chart is a forest of binary trees over the initial grid of $K$, which splits $K$ into $6\times8\times6\times4\times2=2304$ equal boxes. An internal node records the coordinate at whose midpoint its box is bisected. A leaf records the reason its box is certified: type~\ref{leaf:inf}, type~\ref{leaf:dstar}, or type~\ref{leaf:side} with its side and its $s$. The file stores one byte per node in depth-first order, lower half first, after a one-line header with $a$, $b$ and the chart, and it is compressed.

A stand-alone checker reads a certificate, rebuilds every box from the initial grid by the recorded bisections, verifies that the byte stream is consumed exactly, and re-verifies every leaf with the certificate library. It accepts only if every leaf verifies, and it does not use the program that produced the tree. The checker verifies the weights $(1,\hat a,\hat b)$, where $\hat a$ and $\hat b$ are the smallest double-precision numbers that are at least the decimals $a$ and $b$ of the header, so the verified weights dominate the stated ones. It also checks that the library files are those recorded in the certificate. Its correctness rests on its own code and on four library files: the certificate library, the interval arithmetic, the dual numbers and the file format. To check the proof, one needs to read only these five files. The checker shares the library with the program that produced the trees, but not the search.

The trees come from branch-and-bound runs, which tried the certificates in an order suggested by a floating-point pre-screen and bisected the widest coordinate of every box that failed. A separate program reconstructs each tree from the saved boxes of the runs and re-verifies every leaf with the final library, so every certificate refers to the single library shipped with the paper. The pre-screen and the search heuristics are not part of the proof.

\subsection{Tests and audits}\label{subsec:audits}
Errors in the library would not be caught by the checker, so we tested it separately: the interval arithmetic and the enclosures against high-precision evaluations, the side certificate against a floating-point adversary at point boxes, the feasibility test at sample configurations, and certified boxes against floating-point audits. No test found a violation. The ancillary README lists the tests and their sample sizes, and says which of them were run on the final library.

\subsection{Results}\label{subsec:results}
Table~\ref{tab:points} lists the certified points. For each point both charts are certified, and the checker passes on all $46$ certificates.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lcc@{\qquad}lcc@{}}
\toprule
point $(a,b)$ & $a^2+b^2$ & angle & point $(a,b)$ & $a^2+b^2$ & angle\\
\midrule
$(0.64,\,0.64)$ & $0.8192$ & $45.0^\circ$ & $(0.7247,\,0.5261)$ & $0.8020$ & $36.0^\circ$\\
$(0.641,\,0.6253)$ & $0.8019$ & $44.3^\circ$ & $(0.7471,\,0.5256)$ & $0.8344$ & $35.1^\circ$\\
$(0.6545,\,0.6248)$ & $0.8187$ & $43.7^\circ$ & $(0.75,\,0.515)$ & $0.8277$ & $34.5^\circ$\\
$(0.6555,\,0.6101)$ & $0.8019$ & $42.9^\circ$ & $(0.7747,\,0.4917)$ & $0.8419$ & $32.4^\circ$\\
$(0.665,\,0.61)$ & $0.8143$ & $42.5^\circ$ & $(0.8,\,0.45)$ & $0.8425$ & $29.4^\circ$\\
$(0.6695,\,0.6096)$ & $0.8198$ & $42.3^\circ$ & $(0.8093,\,0.4471)$ & $0.8549$ & $28.9^\circ$\\
$(0.6705,\,0.5936)$ & $0.8019$ & $41.5^\circ$ & $(0.8356,\,0.3897)$ & $0.8501$ & $25.0^\circ$\\
$(0.6857,\,0.5931)$ & $0.8220$ & $40.9^\circ$ & $(0.85,\,0.35)$ & $0.8450$ & $22.4^\circ$\\
$(0.7,\,0.575)$ & $0.8206$ & $39.4^\circ$ & $(0.9,\,0.28)$ & $0.8884$ & $17.3^\circ$\\
$(0.7038,\,0.5743)$ & $0.8252$ & $39.2^\circ$ & $(0.9164,\,0.2455)$ & $0.9001$ & $15.0^\circ$\\
$(0.7048,\,0.5525)$ & $0.8020$ & $38.1^\circ$ & $(0.9652,\,0.1357)$ & $0.9500$ & $8.0^\circ$\\
$(0.7237,\,0.5519)$ & $0.8283$ & $37.3^\circ$ &  & & \\
\bottomrule
\end{tabular}
\caption{The certified points. The angle is measured from the $a$-axis.}\label{tab:points}
\end{table}

\begin{lemma}[Coverage]\label{lem:coverage}
Let $P$ be the $21$ points of Table~\ref{tab:points} with $a^2+b^2<0.9$. If $a,b\ge0$ and $a^2+b^2\le4/5$, then $(a,b)\le p$ or $(b,a)\le p$ coordinatewise for some $p\in P$.
\end{lemma}

\begin{proof}
Order $P$ as $(a_0,b_0),\dots,(a_{20},b_{20})$ with $a_0<\dots<a_{20}$. Then $b_0>\dots>b_{20}$, and every inner corner satisfies $a_k^2+b_{k+1}^2\ge4/5$. The smallest value is $0.7237^2+0.5261^2=0.80052290$, at $k=11$. Also $a_{20}^2=0.81>4/5$. By symmetry assume $b\le a$. If $a\le a_0=b_0=0.64$, then $(a,b)\le(a_0,b_0)$. If $a_k<a\le a_{k+1}$, then $b^2\le4/5-a^2<4/5-a_k^2\le b_{k+1}^2$, so $(a,b)\le(a_{k+1},b_{k+1})$. Finally $a>a_{20}$ is impossible.
\end{proof}

The corner inequalities are exact rational inequalities between decimals. Lemma~\ref{lem:coverage} is checked in Lean like the other results (Appendix~\ref{app:lean}).

\begin{proof}[Proof of Theorems~\ref{thm:A} and~\ref{thm:B}]
Let $(a,b)$ be a point of Table~\ref{tab:points}, and let $\hat a\ge a$ and $\hat b\ge b$ be the weights verified by the checker. They differ from $a,b$ by less than $10^{-16}$, so $\hat a^2+\hat b^2\le1$ and $(1,\hat a,\hat b)$ is flat-admissible by Lemma~\ref{lem:flatadm}. The certificates prove the cone inequality for $(1,\hat a,\hat b)$, as explained in Section~\ref{subsec:domain}. Theorem~\ref{thm:reduction} gives~\eqref{eq:FWdelta} for $(1,\hat a,\hat b)$, hence for $(1,a,b)$ by monotonicity in $w$, and Corollary~\ref{cor:fw} gives $\Rt(T)\le D$ whenever $r_2(T)\le D^a$ and $r_3(T)\le D^b$. Then $\Rt(T)=D$ when $r_1(T)=D$. Hence $[0,a]\times[0,b]\subseteq\Exact$, and $[0,b]\times[0,a]\subseteq\Exact$ by symmetry. This proves the first part of Theorem~\ref{thm:B}. Lemma~\ref{lem:coverage} gives the quarter disk, which is Theorem~\ref{thm:A}. The points of large radius are in Table~\ref{tab:points}. All hypotheses hold over every field, so the conclusions do too.
\end{proof}

\section{Outside the disk, the limit of the method, and further results}\label{sec:limit}

\subsection{Euclidean points and the unit disk}
\begin{lemma}\label{lem:flatfail}
Let $0<a,b\le1$ and $a^2+b^2>1$. There is a planar triangle $x$ with $\FW_{(1,a,b)}(x)>W(x)$.
\end{lemma}

\begin{proof}
Put $s=a^2+b^2$. Since $a+b>1$, there are unit vectors with $u_1+au_2+bu_3=0$. Then $\cos\angle(u_2,u_3)=(1-s)/(2ab)$, $\langle u_1,u_2\rangle=-(a+b\cos\angle(u_2,u_3))$ and $\langle u_1,u_3\rangle=-(b+a\cos\angle(u_2,u_3))$. For $x_1=Ru_1$, $x_2=atu_2$, $x_3=btu_3$ the origin is a weighted Fermat point, because the weighted unit vectors sum to zero, so $\FW_{(1,a,b)}(x)=R+st$. Also $|x_2x_3|=t\sqrt{2s-1}$ and $|x_1x_m|=R-\langle u_1,x_m\rangle+O(t^2/R)$ for $m=2,3$. Hence
\[
\begin{aligned}
W(x)&=R+\tfrac t2\bigl(1+\sqrt{2s-1}\bigr)+O(t^2/R),\\
\FW_{(1,a,b)}(x)-W(x)&=\tfrac t2\bigl(2s-1-\sqrt{2s-1}\bigr)+O(t^2/R).
\end{aligned}
\]
Since $2s-1>1$, the main term is positive, and the difference is positive for $R$ large.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:outside}]
Choose rationals $0<a'\le a$ and $0<b'\le b$ with $a'^2+b'^2>1$, and write $a'=A/N$, $b'=B/N$ with integers $A,B,N$. Lemma~\ref{lem:flatfail} gives a planar triangle $x$ and $\eta>0$ with $\FW_{(1,a',b')}(x)\ge(1+2\eta)W(x)$. Let $F$ be the Euclidean spectral point of Lemma~\ref{lem:euclid}. Then $g_F(N,A,B)\ge N(1+2\eta)$, so there are $h\ge1$ and $T_0\in\kk^{2^{hN}}\otimes\kk^{2^{hA}}\otimes\kk^{2^{hB}}$ with $\log F(T_0)\ge hN(1+\eta)$. Put $D=2^{hN}$. Then $2^{hA}=D^{a'}\le\lfloor D^a\rfloor$ and $2^{hB}\le\lfloor D^b\rfloor$, so $T_0$ is a tensor of format $D\times\lfloor D^a\rfloor\times\lfloor D^b\rfloor$ with $\Rt(T_0)\ge F(T_0)\ge D^{1+\eta}$. Tensor powers of $T_0$ give infinitely many such $D$. For $D$ large, $D\le\lfloor D^a\rfloor\lfloor D^b\rfloor$, so generic tensors of this format are concise, with local ranks $D,\lfloor D^a\rfloor,\lfloor D^b\rfloor$. By Lemma~\ref{lem:generic}, generic tensors have $\Rt>D^{1+\eta/2}$.
\end{proof}

Inside the unit disk Euclidean points obstruct nowhere. Their hulls are flat triangles by~\ref{H:hull}, and Lemmas~\ref{lem:flatadm} and~\ref{lem:flat} give $\FW_{(1,a,b)}\le W=\delta$ there.

\subsection{The limit of the certificates}\label{subsec:floor}
Fix a ray in the $(a,b)$-plane. The certificates of Section~\ref{sec:certificates} can prove the cone inequality at $(a,b)$ only if, at every admissible configuration, the best lower bound is at least $r_1+ar_2+br_3$. Against the adversary of Proposition~\ref{prop:sidecert} this fails beyond a certain radius. We located this radius numerically in the first-order regime $r_1\to\infty$, where the margin is smallest. The computation bisects on the radius at which the worst ratio of $r_1+ar_2+br_3$ to the best certificate crosses $1$, using side points on $48$-point grids on all three sides and a fine adversary. Table~\ref{tab:floor} gives the result.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
ray (degrees from the $a$-axis) & $45$ & $40$ & $35$ & $30$ & $25$ & $20$ & $15$ & $10$ & $6$\\
\midrule
floor, squared radius (lower bracket) & $0.829$ & $0.833$ & $0.842$ & $0.856$ & $0.874$ & $0.898$ & $0.926$ & $0.960$ & $0.983$\\
(upper bracket) & $0.833$ & $0.837$ & $0.848$ & $0.863$ & $0.881$ & $0.904$ & $0.932$ & $0.965$ & $0.986$\\
certified, squared radius & $0.819$ & $0.801$ & $0.831$ & $0.810$ & $0.850$ & $0.818$ & $0.899$ & $0.865$ & $0.941$\\
\bottomrule
\end{tabular}
\caption{Brackets for the squared radius beyond which the certificate family cannot succeed (numerical), and the squared radius reached by the certified staircase on each ray, rounded down. The certified values dip between the directions of certified points.}\label{tab:floor}
\end{table}

Beyond the floor there are explicit admissible first-order configurations at which every certificate falls below $r_1+ar_2+br_3$. They are stable under refinement of the grids, so the floor is a property of the certificate family itself. Near the $a$-axis the floor behaves like $1-a\approx1.25\,b^2$, while the unit circle is $1-a\approx\frac12b^2$. The gap is of second order in $b$, so a perturbation argument at the axis cannot close it.

The worst configurations are first-order saddles. The site $p_1$ is at infinity, the link angles are $\theta_{12}\approx\theta_{13}\approx150^\circ$--$158^\circ$ and $\theta_{23}\approx100^\circ$--$108^\circ$, and the link triangle has perimeter about $410^\circ$--$420^\circ$. At these points $\Ds$, the side certificate on $[p_2,p_3]$ and the ray points on both long sides are nearly tied. The adversary places the midpoint $v$ of $[u_2,u_3]$ at link distance $\zeta\approx145^\circ$ from $u_1$. In a CAT(1) metric graph this is impossible, since it closes a loop of length about $350^\circ<2\pi$. Heuristically, such a loop must be filled by a spherical $2$-cell, so the dangerous link data needs a two-dimensional link, that is, a three-dimensional tangent cone of the hull. Such configurations occur in an actual cone.

On cones over a circle of length at least $2\pi$, the link data is determined, so there is no adversary. Evaluated with the true data, these certificates succeed on the diagonal up to squared radius $0.980$, and in numerical evaluations off the diagonal up to about $0.97$. Hence the obstruction does not come from circle links. Restricting the adversary's angles $\psi$ to $\{0,\pi\}$, as in graph-like links, moves the diagonal floor only from $0.83$ to about $0.87$.

Let $\Pi$ be a tripod, the metric tree with three infinite rays from a vertex, and consider $\Pi\times\R^2$. Its tangent cone at the vertex line is $\Pi\times\R^2$ itself, and its link is the spherical join of three points with a circle: three closed round hemispheres glued along a common equator, any two of which form a round $2$-sphere. First variation at the apex splits into exact balance $\sum_iw_i\sin t_i\,e^{\mathrm{i}x_i}=0$ in the plane factor, where $u_i$ has polar distance $t_i$ from its pole and longitude $x_i$, and a tree condition in the tripod factor.

\begin{observation}[numerical]\label{obs:treeplane}
On the cone $\Pi\times\R^2$, with the true link data, the best of the certificates of Section~\ref{sec:certificates} fails at first order inside the unit disk. The worst ratios of $r_1+ar_2+br_3$ to the best certificate are $1.0226$ at $(0.66,0.66)$ (squared radius $0.871$), $1.087$ at $(0.70,0.70)$, $1.078$ at $(0.80,0.58)$ and $1.061$ at $(0.90,0.42)$. Against the free adversary the diagonal values are $1.0243$ and $1.0876$, at the same link angles.
\end{observation}

Hence the floor is attained, up to numerical accuracy, by a cone in which all constraints~\ref{A:tri}--\ref{A:cat} hold with the true data. No sharper use of these constraints can move it. Whether the configurations obstruct depends on prices, which the geometry alone does not fix. For a configuration on this cone the price $\delta$ lies between the best certificate and the half-perimeter $W$ of the three points, by~\cite[Section~5.1]{OAI:E}. At the worst configurations, $r_1+ar_2+br_3$ sits $7\%$ of the way up this interval at squared radius $0.871$ on the diagonal, and $23\%$--$27\%$ of the way near the unit circle.

By the theorem of Yan and Gan~\cite[Theorem~2.1 and Corollary~2.3]{YG26}, no spectral point has a hull with these configurations and a price below $r_1+ar_2+br_3$ when $a^2+b^2\le1$; they note this for the configurations above~\cite[Section~2.2]{YG26}. Thus the floor reflects a limitation of the certificates of Section~\ref{sec:certificates} rather than of the spectrum.

\subsection{Cubic formats}\label{subsec:cubic}
\begin{remark}\label{rem:cubic}
The price geometry also bounds the worst-case exponent $\alpha_\kk$, the infimum of the $\alpha$ such that every three-tensor over $\kk$ with local ranks at most $q$ has asymptotic rank at most $q^\alpha$. Liu proved $\alpha_\kk\le\omega/\sqrt3$~\cite[Theorem~1.1]{Liu26}. Using the price geometry of~\cite{OAI:E} and further recent preprints, Alman, Michałek and Vassilevska Williams proved $2/\sqrt3\le\alpha_\kk\le10161/8503<1.195$ over every field~\cite{AMVW26}, and with Conner they proved $\alpha_\kk=2/\sqrt3$~\cite[Theorem~1.1]{ACMV26}; Yan and Gan obtained the same value as a case of their three-group formula~\cite{YG26}. The lower bound $2/\sqrt3$ also appears in~\cite[Theorem~1.7]{Zhou26b}, and, under the sums-of-squares hypothesis of Section~\ref{subsec:intro-exact}, in~\cite[Theorem~1.5]{Zuiddam26}. Let $\cw_q=\sum_{i=1}^q(e_0\otimes e_i\otimes e_i+e_i\otimes e_0\otimes e_i+e_i\otimes e_i\otimes e_0)$ be the small Coppersmith--Winograd tensor, which is tight with all local ranks $q+1$. For $q=2$ the exact value gives $\Rt(\cw_2)\le3^{2/\sqrt3}<3.557$. Without the price geometry, Holden proved $\Rt(\cw_2)<3.87692$ over $\mathbb C$~\cite[Theorem~8.2]{Holden26}, improving the bound $3.931$ of Alman and Li~\cite{AL26}. In the other direction, the laser method of Coppersmith and Winograd~\cite{CW90} restricts $\cw_q^{\otimes3n}$ to a direct sum of $(27/4)^{n-o(n)}$ copies of $T_{q^n}$. Thus, classically once $\omega=9/4$ is known, \ref{H:square} gives $\Rt(\cw_q)^3\ge\frac{27}{4}q^{9/4}$; hence $\Rt(\cw_2)>3.178$, and $\cw_q$ violates the asymptotic rank conjecture for $2\le q\le7$. The qualitative statement $\Rt(\cw_2)>3$ was noted in the same catalogue as Holden's bound. Wang combined the exact rectangular exponents with an asymmetric laser distribution and proved $\Rt(\cw_q)\ge(q+1)\,q^{1/(4(q^2-1))}>q+1$ for every $q\ge2$ over every field~\cite{Wan26a}. Over $\mathbb C$, Singh's conversion rates improve the constant $3/2^{2/3}$ in $\Rt(\cw_q)\ge(\frac{27}4q^{9/4})^{1/3}$ to $2^{9w/4}>1.946$, where $w>0.4271$ is his certified rate for the $W$ tensor; this gives $\Rt(\cw_2)>3.273$ and $\Rt(\cw_q)>q+1$ for $q\le9$~\cite[Theorem~5.2]{Sin26b}. By~\cite[Theorem~1.1]{ACMV26}, every tensor in $(\kk^9)^{\otimes3}$ has asymptotic rank at most $9^{2/\sqrt3}<12.65$. This applies to the $3\times3$ determinant and permanent tensors of Conner, Gesmundo, Landsberg and Ventura~\cite{CGLV22}; for the determinant tensor the previous upper bound was its border rank, at most $17$~\cite[Theorem~1.3]{CGLV22}, and Wang's lower bound $9\cdot2^{1/6}>10.1$ holds for both~\cite{Wan26a}.
\end{remark}

\subsection{A quadratic height principle}\label{subsec:qh}
The tripod principle sees only the three distances of a triple. The next lemma sees how far the third site lies from the geodesic through the other two, and it holds in every Hadamard spectral space.

\begin{lemma}[Quadratic height]\label{lem:qh}
Assume \ref{H:calc}, \ref{H:limits}, \ref{H:field}, \ref{H:geod}, \ref{H:cat}, \ref{H:patch} and \ref{H:tripod}. Let $x_1,x_2,x_3$ be sites of a Hadamard spectral space, let $p$ be the nearest point of the geodesic $[x_1,x_2]$ to $x_3$, and put $h=d(p,x_3)$, $R_i=d(p,x_i)$ for $i=1,2$ and $d=d(x_1,x_2)=R_1+R_2$. Then
\begin{equation}\label{eq:qh}
\delta(x_1,x_2,x_3)\ \ge\ d+\frac{g_0}{4}\,h^2\Bigl(\frac1{R_1+h}+\frac1{R_2+h}\Bigr)\ \ge\ d+\frac{g_0\,h^2}{d+2h},
\end{equation}
where $g_0=1-\mu_0^2=0.64625\ldots$ and $\mu_0=0.59476\ldots$ is the root of $2\mu^3+5\mu^2-2\mu-1$ in $(0,1)$.
\end{lemma}

\begin{proof}
If $h=0$ there is nothing to prove. Suppose first that $p$ is an interior point of $[x_1,x_2]$. Let $e_1,e_2,w$ be the directions at $p$ of $[p,x_1]$, $[p,x_2]$ and $[p,x_3]$ in the completed space of directions $\overline\Sigma_p$, which is CAT(1)~\cite[II.3.19]{BH}. Then $\angle(e_1,e_2)=\pi$. Write $\beta_i=\angle(e_i,w)$. Since $p$ is a nearest point, $\beta_i\ge\pi/2$~\cite[II.2.4]{BH}; put $c_i=-\cos\beta_i\in[0,1]$ and $s_i=\sin\beta_i$.

\emph{Blow-up at $p$.} Let $Y_p$ be the tangent space at $p$ (Lemma~\ref{lem:blowup}); it is a Hadamard spectral space. The Euclidean cone over $\overline\Sigma_p$ sits isometrically and convexly in $Y_p$, and the sites map to $x_i'=R_ie_i$ ($i=1,2$) and $x_3'=hw$. Let $\gamma_i(\tau)$ be the point of $[p,x_i]$ at fraction $\tau$. By \ref{H:geod}, convexity from $(p,p,p)$ gives $\delta(\gamma(\tau))\le\tau\,\delta(x_1,x_2,x_3)$, and by \ref{H:limits} the price in $Y_p$ satisfies $\delta_{Y_p}(x')=\lim_{\tau\to0}\delta(\gamma(\tau))/\tau\le\delta(x_1,x_2,x_3)$.

\emph{A second blow-up inside a flat sector.} Assume $\beta_2<\pi$; otherwise the bound obtained below for $W_2$ is just $\delta\ge d$. The cone $S$ over the $\overline\Sigma_p$-geodesic from $e_2$ to $w$ is a planar sector of angle $\beta_2$, convex in $Y_p$. In $S$ put $e_2$ on the positive $x$-axis, so $x_2'=(R_2,0)$ and $x_3'=h(\cos\beta_2,\sin\beta_2)$. Take $y=(\rho,0)$ with $0<\rho<R_2$. Because $\angle(e_2,e_1)=\pi$, the geodesic of $Y_p$ from $y$ to $x_1'$ passes through the apex, so it starts along $[y,0]\subset S$. Hence for small $\tau$ the three points of the simultaneous constant-speed geodesics from $(y,y,y)$ to $x'$ lie in $S$, and by \ref{H:patch} their price is $\tau\,W(v)$, the half-perimeter of
\[
v_1=(-(\rho+R_1),0),\qquad v_2=(R_2-\rho,0),\qquad v_3=x_3'-y.
\]
Convexity along these geodesics, starting from the price $0$ at $(y,y,y)$, gives $\delta_{Y_p}(x')\ge W(v)$. Letting $\rho\to0$,
\[
W_2:=\tfrac12\Bigl[R_1+R_2+\sqrt{R_2^2+h^2+2R_2hc_2}+\sqrt{R_1^2+h^2-2R_1hc_2}\Bigr]\le\delta(x_1,x_2,x_3),
\]
and by symmetry the same holds for $W_1$, with the roles of $1$ and $2$ exchanged.

\emph{Elementary estimates.} For real $X$, $\sqrt{X^2+Y^2}\ge X+Y^2/(2\sqrt{X^2+Y^2})$. Writing $R_2^2+h^2+2R_2hc_2=(R_2+hc_2)^2+h^2s_2^2\le(R_2+h)^2$ and $R_1^2+h^2-2R_1hc_2=(R_1-hc_2)^2+h^2s_2^2\le(R_1+h)^2$, we get
\[
W_2-d\ \ge\ \frac{h^2s_2^2}{4}\,S_0,\qquad S_0:=\frac1{R_1+h}+\frac1{R_2+h},
\]
and likewise $W_1-d\ge\frac14h^2s_1^2S_0$.

\emph{Tripod part.} Alexandrov angles are at most comparison angles, so $d(x_i,x_3)^2\ge R_i^2+h^2+2R_ihc_i$, and the Gromov arm $\alpha_3=\frac12(d_{13}+d_{23}-d)$ satisfies $\alpha_3\ge\frac12h\gamma$ with $\gamma=c_1+c_2$. Also $\alpha_1+\alpha_2=d$ and $\alpha_i\le R_i+h/2$, so $1/\alpha_1+1/\alpha_2\ge S_0$. Since $\Ds(\alpha)-d=\alpha_3^2S/(\alpha_3S+1)$ with $S=1/\alpha_1+1/\alpha_2$ is increasing in $\alpha_3$ and in $S$, and $\frac12h\gamma S_0\le\gamma$, the tripod principle (valid over every field by the remark after the list in Section~\ref{subsec:inputs}) gives
\[
\delta(x_1,x_2,x_3)-d\ \ge\ \Ds(\alpha)-d\ \ge\ \frac{h^2S_0}{4}\cdot\frac{\gamma^2}{1+\gamma}.
\]

\emph{Combining.} With $\mu=\min(c_1,c_2)$, we have $\max\bigl(s_1^2,s_2^2,\gamma^2/(1+\gamma)\bigr)\ge\max\bigl(1-\mu^2,4\mu^2/(1+2\mu)\bigr)\ge g_0$, because $x^2/(1+x)$ is increasing; the minimum over $\mu\in[0,1]$ of the middle expression is attained at $\mu=\mu_0$. Finally $S_0\ge4/(d+2h)$.

If $p$ is an endpoint, say $p=x_2$, then $\theta:=\angle_{x_2}(x_1,x_3)\ge\pi/2$ if $x_1\ne x_2$. If $x_1=x_2$ or $\theta=\pi$, then $\delta-d\ge\operatorname{diam}\{x_1,x_2,x_3\}-d\ge h/2$ by~\eqref{eq:diam}. Otherwise, blowing up at $x_2$ and applying \ref{H:patch} on the flat sector spanned by the two directions gives $2\delta\ge d+h+\sqrt{d^2+h^2-2dh\cos\theta}\ge d+h+\sqrt{d^2+h^2}$, so again $\delta-d\ge h/2$. In both cases this is more than~\eqref{eq:qh}, whose right-hand side is at most $d+g_0h/2$ here.
\end{proof}

For comparison, the tripod principle alone gives only $\delta-d\gtrsim\alpha_3^2/d$, and in a fat triangle $\alpha_3$ can be as small as $h^2/d$. Lemma~\ref{lem:qh} gives the order $h^2/d$ of the patch law without any flatness assumption. The reason is that $e_1$ and $e_2$ are antipodal at $p$, so the link geodesic from $e_2$ to $w$ spans a flat sector in every space. The blow-up at the nearest point and the flat sector also appear in Grenfell's proof that, in every geodesic spectral space other than a real tree, the ratio of the price of three sites to its tree lower bound has supremum at least $9/8$~\cite{Gre26b}; Lemma~\ref{lem:qh} is the quantitative statement we need, and Wang, Cao, Li and Gao use a related comparison-angle estimate for graph tensors~\cite{WCLG26}. The constant $g_0$ is not optimal. For this combination of certificates the best constant is $4/5$, attained as $h\to0$ with $c_1=c_2=1/\sqrt5$.

\subsection{Formats: the sharp exponents}\label{subsec:balanced}
For a format $(n_1,\dots,n_k)$ let $U_\kk(n_1,\dots,n_k)$ be the supremum of the asymptotic ranks of $k$-tensors over $\kk$ in this format, and let $\sigma_k(\kk)$ be the exponent of the cubical format, $U_\kk(n,\dots,n)=n^{\sigma_k(\kk)+o(1)}$. A balanced flattening gives $\sigma_k(\kk)\ge\lfloor k/2\rfloor$. Zhou showed that equality holds for even $k$, the upper bound coming from an estimate of Khoruzhii, and that $\sigma_{2m+1}(\kk)\ge m^2/\sqrt{m^2-1/4}=m+\frac1{8m}+O(m^{-3})$, and he asked for the order of $\sigma_{2m+1}(\kk)-m$~\cite[Theorems~5.23 and~5.26, Problem~8.3]{Zhou26b}. Lemma~\ref{lem:qh}, with Zhou's lower bound, gives $\sigma_{2m+1}(\kk)=m+\Theta(1/m)$, together with bounds of order $\delta^2$ for formats at distance $\delta$ from balance and of order $\varepsilon^2$ for the format $(D,D,D^\varepsilon)$, improving the order $\frac43$ of Liu's bounds~\cite[Theorem~4.1]{Liu26}; we omit these derivations, since the exact values below supersede them. Liu proved $\sigma_{2m+1}(\kk)=m^2/\sqrt{m^2-1/4}$ for every field and every $m\ge1$~\cite[Theorem~1]{Liu26b}; the same value is also a case of the formula of Yan and Gan below~\cite[(1.3)]{YG26}. Yan and Gan determined $U$ for every format, over every nonzero commutative ring~\cite[Theorem~1.1]{YG26}: up to a factor $2^{o(\sum_i\log n_i)}$, $\log U(n_1,\dots,n_k)$ is the largest diameter of the smallest disk containing a triangle whose sides are the sums of $\log n_i$ over the parts of a partition of $[k]$ into at most three parts, a side longer than the sum of the other two being shortened to that sum. For three factors the same formula is due, independently, to Alman, Conner, Michałek and Vassilevska Williams~\cite[Theorem~1.2]{ACMV26}, who also proved $\sigma_3(\kk)=2/\sqrt3$~\cite[Theorem~1.1]{ACMV26}.

\subsection{Matrix stabilization}\label{subsec:corner}
For a tensor $T$ on $k\ge2$ parties let $M(T)$ be its largest flattening rank, and let $E_q$ be a rank-$q$ matrix on two new parties. Christandl, Jensen and Zuiddam showed that tensor rank is not multiplicative under the tensor product~\cite{CJZ}. For asymptotic rank and products with a matrix, Liu proved $\Rt(T\otimes E_q)/q\to M(T)$, with rate $O((k\log M)^{4/3}(\log q)^{-1/3})$ for the logarithm~\cite[Theorem~5.1]{Liu26}. For graph tensors, Wang, Cao, Li and Gao determine the asymptotics of the excess~\cite[Theorem~34]{WCLG26}, and Winters its exact value beyond a threshold~\cite{Win26b}. The next proposition gives an upper bound of this order for all tensors.

\begin{proposition}\label{prop:stab}
Assume~\ref{H:calc}, \ref{H:limits}, \ref{H:field}, \ref{H:geod}, \ref{H:cat}, \ref{H:patch} and~\ref{H:tripod}. Let $T\neq0$ be a tensor on $k\ge2$ parties with $M=M(T)\ge2$, over any field. If $\log q\ge12.4\,k\log M$, then
\[
0\ \le\ \log\frac{\Rt(T\otimes E_q)}{q\,M}\ \le\ \frac{3.1\,k^2(\log M)^2}{\log q}.
\]
\end{proposition}

\begin{proof}
We follow~\cite[proof of Theorem~5.1]{Liu26} up to the estimate of the altitudes. Let $A,B$ be the sites of the two new parties, $D=d(A,B)=1-\eta$, and for each original site $x$ let $y_x=d(x,[A,B])$. Lemma~\ref{lem:qh} for $A,B,x$ with $\delta(A,B,x)\le1$ gives $g_0y_x^2/(D+2y_x)\le\eta$, hence $y_x\le2\eta/g_0+\sqrt{\eta/g_0}$. Ordering the sites by their nearest points on $[A,B]$ gives a path of length at most $D+2\sum_xy_x\le D+2k(2\eta/g_0+\sqrt{\eta/g_0})$. Liu's tensor train along this path has bonds of dimension at most $M$, so by~\ref{H:calc} $\log\varphi(T)$ is at most this length times $\log M$, while $\log\varphi(E_q)=D\log q$. Therefore
\[
\log\frac{\varphi(T\otimes E_q)}{qM}\le2k\sqrt{\eta/g_0}\,\log M-\eta\Bigl(\log q-\frac{4k}{g_0}\log M\Bigr)\le\frac{2k^2(\log M)^2}{g_0\log q},
\]
using $\log q\ge(8k/g_0)\log M$ in the last step, and Strassen's duality~\eqref{eq:duality} completes the proof since $2/g_0<3.1$ and $8/g_0<12.4$.
\end{proof}

\begin{remark}\label{rem:stabsharp}
The order $(\log M)^2/\log q$ is sharp. For $T_n=\langle n,n,n\rangle$ the tensor $T_n\otimes E_q$ is the graph tensor of a triangle with $n$-dimensional wires and a disjoint heavy edge, and Theorem~34 of Wang, Cao, Li and Gao~\cite{WCLG26} gives $\log q\cdot\log\bigl(\Rt(T_n\otimes E_q)/(qn^2)\bigr)\to(\log n)^2/4$ as $q\to\infty$; Winters~\cite{Win26b} gives the exact value for dominant edges beyond a threshold. Our certificates give an independent route to the order, if there are spectral points whose three sites form a tripod with arms $(D/2,D/2,y)$ and $\delta=\Ds$ for all small $y$. Contact points of this kind occur in~\cite[Section~8]{OAI:N}, and~\cite[Proposition~8.1, second assertion]{OAI:N} propagates contact along a homogeneous tripod. But there the tripod is produced, inside the proof of~\cite[Theorem~7.1]{OAI:N}, from a nonconstant family of sites, which that theorem assumes. The paper~\cite{OAI:N} applies the theorem only contrapositively: in~\cite[Section~12]{OAI:N}, under the standing assumption that the exponent of matrix multiplication is below $9/4$, which~\cite{OAI:N} refutes (see~\ref{H:square}), it shows that certain families of sites are constant, and it never constructs a nonconstant family. And~\cite[Corollary~11.1]{OAI:N} gives contact only at three equal arms, without the three homogeneous rays that the second assertion of~\cite[Proposition~8.1]{OAI:N} needs. We therefore do not know whether such spectral points exist. Placing $A$ and the first party of $T_n=\langle n,n,n\rangle$ at one tip, $B$ and the third party at the second tip, and the second party at the third tip gives $\log(\varphi(T_n\otimes E_q)/(qn^2))=2(y-\eta)\log n-\eta\log q$ with $\eta=4y^2/(4y+D)$, and maximizing over $y$ gives at least $(\log n)^2/(8(2\log n+\log q))$.
\end{remark}

\subsection{Four overlapping tensors}\label{subsec:tetra}
Singh places a three-tensor on each face of a tetrahedron, with every index of dimension at most $D$, bundles the three indices that meet at each vertex, and conjectures that the resulting four-party tensor has asymptotic rank at most $D^4$; the four single-face bounds give only $D^{8/\sqrt3}$. More generally, for $2m$ parties and one tensor on each set of $2m-1$ of them, he conjectures the bound $D^{2m(m-1)}$ and shows that it cannot be lowered~\cite[Conjecture~1 and Proposition~2]{Sin26}. Through Zhou's capacity formula~\cite[Theorem~3.23]{Zhou26b}, the conjecture for $2m$ parties over $\kk$ is equivalent to the inequality
\begin{equation}\label{eq:singh}
B(X):=\sum_{i=1}^{2m}\min_{z}\sum_{j\ne i}d(x_j,z)\ \le\ 2m(m-1)\,\delta(X)
\end{equation}
at every normalized spectral point over $\kk$ with sites $X=(x_1,\dots,x_{2m})$, where each center $z$ ranges over Zhou's spectral convex hull, the closed geodesic convex hull of the sites in a complete CAT(0) realization~\cite[Definition~3.17]{Zhou26b}, \cite[Proposition~3]{Sin26}. This hull is a complete geodesic spectral space, so Corollary~\ref{cor:tetra} below applies to it. Singh proves~\eqref{eq:singh} when the sites lie in a Euclidean plane and when the hull is a real tree, and reduces the first open Euclidean case to a question about tetrahedra~\cite[Theorems~6 and~7, Question~8]{Sin26}, which the following theorem settles.

\begin{theorem}[computer-assisted]\label{thm:tetra}
Let $T\subset\R^3$ be a tetrahedron, let $S(f)$ be the length of a shortest Steiner tree of the vertices of a face $f$, and for an edge $e$ let $\ell_e$ be its length and $\theta_e$ the angle between the outward normals of the two faces at $e$. Then
\[
\sum_{f}S(f)\ \le\ \frac2\pi\sum_e\ell_e\theta_e\ =\ 4\,V_1(T),
\]
where $V_1$ is the first intrinsic volume, normalized so that a segment has $V_1$ equal to its length. Equality holds for no tetrahedron, degenerate or not, except when its vertices coincide in two pairs; the ratio of the two sides tends to $1$ only when the vertices coalesce into two pairs.
\end{theorem}

\begin{corollary}\label{cor:tetra}
Assume~\ref{H:geod}, \ref{H:cat} and~\ref{H:patch}. If four sites of a spectral space lie in a convex subset isometric to a convex subset of some $\R^m$ with nonempty interior, then $B(X)\le4\,\delta(X)$, the centers in $B$ ranging over any complete geodesic spectral space that contains the sites with their prices.
\end{corollary}

\begin{proof}
Let $Z$ be a complete geodesic spectral space that contains the sites with their prices; by~\ref{H:geod} such spaces exist, and $Z$ is CAT(0) by~\ref{H:cat}. Three of the sites span a Euclidean triangle in the flat convex set, which is therefore their comparison triangle. By Reshetnyak's majorization theorem~\cite{gr:Reshetnyak68,gr:AKP} there is a $1$-Lipschitz map from this triangle to $Z$ that fixes its vertices, and the image of its Fermat point shows that each minimum in $B$ is at most the Steiner length of the triangle. (If $Z$ contains the flat convex set, the nearest-point projection onto the closed convex hull~\cite[II.2.4]{BH} shows that equality holds.) By~\ref{H:patch}, $\delta(X)$ is the mean width $V_1$ of the four sites. Four points of $\R^m$ span an affine space of dimension at most $3$, where Theorem~\ref{thm:tetra} applies; coplanar, collinear and coincident points are limits of tetrahedra, and both sides are continuous.
\end{proof}

By~\cite[Theorem~1.1]{OAI:E}, every Hilbert space, in particular $\R^3$, carries spectral prices over every field with these mean widths. Thus Theorem~\ref{thm:tetra} is the four-party Euclidean case of Singh's conjecture, and with~\cite[Theorem~7]{Sin26} it leaves open the four-party inequality at spectral points whose hull is neither flat nor a tree (Question~\ref{q:book}).

\emph{Proof of Theorem~\ref{thm:tetra}.} Write $F(T)=\sum_fS(f)-4V_1(T)$. It is continuous in the vertices and homogeneous of degree one, and it is invariant under similarities. Label the vertices $A,B,C,D$ so that $AB$ is a longest edge, scale it to length $1$, and place $A=0$, $B=e_1$, $C=(c_1,c_2,0)$ with $c_2\ge0$ and $D=(d_1,d_2,d_3)$ with $d_3\ge0$. Since all edges have length at most $1$, the vector $x=(c_1,c_2,d_1,d_2,d_3)$ lies in the box $Q_0=[0,1]\times[0,h]\times[0,1]\times[-h,h]\times[0,h]$, with $h$ the floating-point number just above $\sqrt3/2$.

Each $S(f)=\min_z\sum_{p\in f}|p-z|$ is a partial minimum of a jointly convex function of the vertices and $z$, and the vertices depend linearly on $x$; so $\Sigma S:=\sum_fS(f)$ is convex in $x$. So is $V_1(T)=\frac1\kappa\mathbb E_u\bigl[\max_p\langle u,p\rangle-\min_p\langle u,p\rangle\bigr]$, with $u$ uniform on the unit sphere and $\kappa=\mathbb E|u_1|$. At a nondegenerate tetrahedron, Schläfli's formula $\sum_e\ell_e\,d\theta_e=0$ gives $\nabla V_1=\frac1{2\pi}\sum_e\theta_e\nabla\ell_e$. Hence, for a box $Q\subseteq Q_0$ whose centre $x_0$ is a nondegenerate tetrahedron, and $g=\nabla V_1(x_0)$,
\begin{equation}\label{eq:tetrabox}
\max_{x\in Q}F\ \le\ \max_{v}\bigl[\Sigma S(v)-4\langle g,v-x_0\rangle\bigr]-4V_1(x_0),
\end{equation}
the maximum over the $32$ vertices $v$ of $Q$, because $\Sigma S-4\langle g,\cdot-x_0\rangle$ is convex and $V_1\ge V_1(x_0)+\langle g,\cdot-x_0\rangle$.

The program bisects $Q_0$ along longest sides. It certifies a box when the right side of~\eqref{eq:tetrabox} is negative and discards it when, for one of $|C|$, $|C-B|$, $|D|$, $|D-B|$ and $|C-D|$, the least value over the box exceeds $1$; it leaves a box to Lemma~\ref{lem:tetralocal} when $|C-A|,|D-B|\le\frac1{20}$ on all of it, or $|C-B|,|D-A|\le\frac1{20}$. The run ends with $1646$ certified, $44$ discarded and $10$ local boxes, out of $3399$ examined. Every certified box was checked again in interval arithmetic with $30$ significant digits. There the Fermat formula for $S(f)$ is used only when all three angle conditions hold rigorously, and otherwise the smallest sum of two sides, which is always an upper bound. The largest certified bound is $-8.94\cdot10^{-5}$. A check in exact rational arithmetic shows that the volumes of the $1700$ final boxes add up to that of $Q_0$, that every discarded box contains no admissible point, and that the local boxes lie in the region of Lemma~\ref{lem:tetralocal}. An independent implementation of the interval check, which bounds each $S(f)$ by the cost of an approximate median point and so avoids the angle conditions, gives the same largest bound. The programs, the boxes and the logs are in the ancillary files (\texttt{tetra/}). Together with Lemma~\ref{lem:tetralocal} this proves $F<0$ for every tetrahedron except when the vertices coincide in two pairs, where $F=0$. The last assertion follows by compactness of the normalized configurations.

\begin{lemma}\label{lem:tetralocal}
Let $A,B,C,D\in\R^3$ with $|AB|=1$, $r=|AC|\le\frac1{20}$ and $s=|BD|\le\frac1{20}$, and let $F$ be as above. Then $F\le(r+s)\bigl[-(2-\sqrt3)+0.643\,(r+s)/(1-r-s)\bigr]$, which is negative unless $r=s=0$.
\end{lemma}

\begin{proof}
Let $M,N$ be the midpoints of $AC$ and $BD$, let $\Lambda=|N-M|\ge1-\frac{r+s}2$, and let $\varphi_0$ be the angle between $C-A$ and $N-M$ and $\psi_0$ that between $D-B$ and $N-M$. Put $g(\varphi)=\frac{\sqrt3}2\sin\varphi$ if $|\cos\varphi|\le\frac12$ and $g(\varphi)=1-\frac12|\cos\varphi|$ otherwise. Then $g(\pi-\varphi)=g(\varphi)$, $g\le\frac{\sqrt3}2$, and $g$ is $\frac{\sqrt3}4$-Lipschitz.

For a unit vector $u$ with $\langle u,N-M\rangle\ge0$, the width of $T$ in direction $u$ is at least $\max(\langle u,B\rangle,\langle u,D\rangle)-\min(\langle u,A\rangle,\langle u,C\rangle)=\langle u,N-M\rangle+\frac s2|\langle u,\hat v\rangle|+\frac r2|\langle u,\hat w\rangle|$, where $\hat w,\hat v$ are the directions of $C-A$ and $D-B$. The width is even in $u$, and $\mathbb E\bigl[|\langle u,\hat w\rangle|\,\mathbf 1\{\langle u,N-M\rangle\ge0\}\bigr]=\kappa/2$ by the symmetry $u\mapsto-u$. Averaging gives $V_1(T)\ge\Lambda+\frac{r+s}2$.

Next, let $p,p'$ be points at distance $r$ with midpoint $m$ and direction $\hat w$, and let $q$ be a point with $L=|q-m|>r/2$, at angle $\varphi$ from $\hat w$ as seen from $m$. The function $y\mapsto|y-\frac12\hat w|+|y+\frac12\hat w|-\langle y,\hat q\rangle$ on the plane of $p,p',q$, with $\hat q=(q-m)/L$, attains its minimum $g(\varphi)$ at a point $y^*$ with $|y^*|\le\frac12$: at a Fermat point on the arc over the segment $[-\frac12\hat w,\frac12\hat w]$ that sees it under $120^\circ$ when $|\cos\varphi|<\frac12$, and at the endpoint nearer to $q$ otherwise. With the centre $z=m+ry^*$ and $|L\hat q-ry|\le L-r\langle y,\hat q\rangle+\frac{r^2|y|^2}{2(L-r|y|)}$, this gives
\[
S(p,p',q)\ \le\ L+r\,g(\varphi)+\frac{r^2}{8(L-r/2)}.
\]
Apply this to the four faces $ACB$, $ACD$, $BDA$ and $BDC$. We have $|B-M|+|D-M|\le2\sqrt{\Lambda^2+s^2/4}\le2\Lambda+\frac{s^2}{4\Lambda}$, and likewise $|A-N|+|C-N|\le2\Lambda+\frac{r^2}{4\Lambda}$. The angles of the faces differ from $\varphi_0$ or $\pi-\psi_0$ by at most $\arcsin\frac{s}{2\Lambda}\le\frac{\pi s}{4\Lambda}$ or $\frac{\pi r}{4\Lambda}$. All denominators are at least $\Lambda-\frac{r+s}2\ge1-r-s$. Summing, the terms in $\Lambda$ cancel against $4V_1\ge4\Lambda+2(r+s)$, and
\[
F\le-2r\bigl(1-g(\varphi_0)\bigr)-2s\bigl(1-g(\psi_0)\bigr)+\frac{\frac12(r^2+s^2)+\frac\pi2rs}{1-r-s}.
\]
Finally $1-g\ge1-\frac{\sqrt3}2$, and $\frac12(r^2+s^2)+\frac\pi2rs=\frac{2+\pi}8(r+s)^2-\frac{\pi-2}8(r-s)^2\le0.643\,(r+s)^2$.
\end{proof}

\begin{remark}\label{rem:tetragluing}
Grenfell glues spectral spaces at points: the wedge of two spectral spaces carries a compatible price system in which the shared label costs the sum of the costs of its projections to the two pieces, and iterating along a tree glues finitely many pieces~\cite[Theorem~10.1 and the remark after~(10.4)]{Gre26b}. In such a space built from Euclidean spaces and segments, distances add over the pieces, and for an odd number of sites a median is a median of the projections on every piece, because at least half of the sites lie on its side of every other piece. So Theorem~\ref{thm:tetra} and~\cite[Theorems~6 and~7]{Sin26} give~\eqref{eq:singh} for four sites in every such space, and, when every Euclidean piece has dimension at most $2$, for every $m$. These glued systems are, however, the largest compatible ones on such spaces, by monotonicity and the submodularity of prices at the gluing point, so the remark says nothing about other price systems on the same spaces.
\end{remark}

\begin{remark}\label{rem:singhmatching}
Singh's proof of the planar case~\cite[Theorem~6]{Sin26} extends to every dimension under a combinatorial condition. Let $X$ consist of $2m$ points of $\R^d$ with Euclidean prices, and let $p$ be a perfect matching of $X$. Suppose that every affine hyperplane that misses $X$ and cuts off $s\le m$ of its points separates at least $m-(m-s)^2$ matched pairs. Take $x_{p(i)}$ as the center for the face missing~$i$ and integrate over hyperplanes as in~\cite{Sin26}. A hyperplane that cuts off $s$ points separates $2s(2m-s)-2\sigma$ of the pairs $(x_j,x_{p(i)})$ with $j\ne i$, where $\sigma$ is the number of separated matched pairs, and this is at most $2m(m-1)$ exactly when $\sigma\ge m-(m-s)^2$. So~\eqref{eq:singh} holds for $X$. The condition holds for every centrally symmetric $X$, with each point matched to its mirror image. An open half-space that cuts off $s\le m$ points and does not contain the center contains no matched pair, so $\sigma=s\ge m-(m-s)^2$, since $(m-s)(m-s-1)\ge0$; points at the center are matched among themselves. One that contains the center cuts off exactly $m$ points and separates all pairs. Since $m$ antipodal pairs span at most $m$ dimensions, this is new only for $m\ge3$. The condition fails for every $2m$ affinely independent points, so it does not reach the general case, whose first instance is Theorem~\ref{thm:tetra}.
\end{remark}

\section{Graph tensors}\label{sec:graphs}

For a graph $G=(V,E)$ and $n\ge2$, the \emph{graph tensor} $T(G,n)$ has one party for each vertex and is the tensor product of $n$-dimensional wires along the edges of $G$~\cite{CVZ19graph}. Its asymptotic rank is $n^{\tau(G)}$ for a graph invariant $\tau(G)$, and for the triangle $\tau(K_3)=9/4$ by~\ref{H:square}. Grouping the vertices into three classes turns $T(G,n)$ into a rectangular matrix multiplication tensor. The exact rectangular exponents therefore give a lower bound $L(G)\le\tau(G)$, which is the best such grouping bound. Upper bounds come from the asymptotic spectrum. Zhou's quadratic mass inequality~\cite{gr:Zhou26} bounds a quadratic form in the wire prices of a spectral point by the price of its shared label, and the curvature theorem of~\cite{OAI:E} places these prices in a CAT(0) space. Hence an inequality between the edge sum and this quadratic form that holds for all finite configurations in CAT(0) spaces bounds $\tau(G)$ from above. With Ptolemy's inequality in place of the full CAT(0) condition, this is the framework of Wang, Cao, Li and Gao~\cite{WCLG26}.

This section proves such inequalities, with exact certificates, and draws the following conclusions. Theorem~\ref{gr:thm:six} and Corollary~\ref{gr:cor:six} show that $\tau(G)=L(G)$ for every graph on at most six vertices. Theorem~\ref{gr:thm:cbar} shows $\tau(\Cb7)=81/8$, $\tau(\Cb9)=363/20$, $\tau(\Cb{11})=169/6$, $\tau(\Cb{13})=1125/28$ and $\tau(\Cb{15})=867/16$ for the complements of the odd cycles, and Proposition~\ref{gr:prop:Lcbar} computes the grouping bound $L(\Cb n)=(n-3)(n+2)^2/(4(n+1))$ for every odd $n\ge5$. Theorem~\ref{gr:thm:Kfalse} marks the limit of this approach: for $K_1\vee(K_4\sqcup K_2)$ the inequality with constant $L$ fails for a configuration in a product of two trees, so $\tau=L$ for this graph cannot be proved from Zhou's inequality and CAT(0) geometry alone. Section~\ref{gr:subsec:open} states a conjecture for all odd cycle complements and reduces it to a planar inequality.

\subsection{The two bounds}\label{gr:subsec:setup}
Logarithms are to base $2$ and $\kk$ is a field. For distinct parties $a,b$ of a finite set $V$ and $q\ge1$, the wire $E_{ab}(q)=\Delta_{\{a,b\}}(q)$ is the identity matrix of size $q$ shared by $a$ and $b$, with one-dimensional spaces at the other parties. For a graph $G=(V,E)$ we write
\[
T(G,n)=\bigotimes_{ab\in E}E_{ab}(n)\qquad(n\ge2),
\]
a tensor on the party set $V$. Then $T(G,n)^{\otimes m}\cong T(G,n^m)$. We write $G\vee H$ for the join of two graphs and $G\sqcup H$ for their disjoint union.

In the notation of Section~\ref{subsec:prices}, a spectral point $F$ on $V$ has wire prices $d_F=d$ and shared-label prices $\delta_F=\delta$, so that $F(E_{ab}(q))=q^{d_F(a,b)}$ and $d_F$ is a pseudometric. A shared label restricts to a wire between any two of its parties, and $\Delta_V(2)=\langle2\rangle$, so $d_F\le\delta_F(V)=1$. By Strassen's duality~\eqref{eq:duality} and multiplicativity,
\begin{equation}\label{gr:eq:tau}
\Rt(T(G,n))=\max_F\prod_{ab\in E}F(E_{ab}(n))=n^{\tau(G)},\qquad \tau(G)=\max_F\sum_{e\in E}d_F(e),
\end{equation}
the maximum over the spectral points on $V$ over $\kk$. In particular $\tau(G)$ does not depend on $n$. All statements below hold over every field. Since $d_F\le1$, we have $\tau(G)\le|E|$. Flattening along a bipartition of the vertices gives $\tau(G)\ge\maxcut(G)$, the largest number of edges across a cut. In particular $\tau(G)=|E|$ for bipartite $G$.

\begin{definition}\label{gr:def:L}
For $x,y,z\ge0$, let $a\ge b\ge c$ be their values in decreasing order, and put
\[
\omega(x,y,z)=\begin{cases}\dfrac{(xy+yz+zx)^2}{4xyz}, & \text{if } (a+b)c>ab,\\[1.5ex] a+b, & \text{otherwise.}\end{cases}
\]
For a map $\pi\colon V\to\{1,2,3\}$ let $w_{ij}(\pi)$ be the number of edges of $G$ between $\pi^{-1}(i)$ and $\pi^{-1}(j)$, and put
\[
L(G)=\max_\pi\,\omega\bigl(w_{12}(\pi),w_{13}(\pi),w_{23}(\pi)\bigr).
\]
\end{definition}

The first case occurs exactly when $c>0$ and $1/x,1/y,1/z$ satisfy the strict triangle inequality. In the second case $\omega$ is the largest flattening exponent of the three-party tensor with wires of dimensions $n^x,n^y,n^z$. The function $\omega$ is symmetric, continuous and positively homogeneous, and $\omega(1,1,1)=9/4$. A map $\pi$ with an empty class shows $\maxcut(G)\le L(G)$.

\emph{Dependence.} Besides the hypotheses~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat} of Section~\ref{subsec:inputs}, the results of this section assume exactly one further external result:
\begin{enumerate}[label=(H\arabic*),start=13]\sloppy
\item\label{H:rect} \emph{Rectangular matrix multiplication}, a theorem of the Lean library~\cite{gr:OAILean} accompanying~\cite{OAI:N}. Over every field, for all positive integers $i,j,k$, the matrix multiplication tensor whose three wires have dimensions $i,j,k$ has asymptotic rank $\exp\omega(\ln i,\ln j,\ln k)$. We use only the lower bound $\ge\exp\omega(\ln i,\ln j,\ln k)$ contained in this statement, and only for graphs with $L(G)>\maxcut(G)$.
\end{enumerate}
The prose of~\cite{OAI:N} proves the square case of~\ref{H:rect}~\cite[Corollary~1.2]{OAI:N} and the bounds $1/2\le\alpha\le2/3$ for the dual exponent~\cite[Corollary~1.3]{OAI:N}. The formula for all formats is proved in the Lean library, and~\cite{gr:Pullagurla26} gives an exposition of its proof. Zhou's quadratic mass inequality, Theorem~\ref{gr:thm:zhou} below, and the bound $\tau(K_N)\le N^2/4$ of~\cite[Theorem~4.10]{gr:Zhou26} from which it is derived, are proved in Appendix~\ref{app:zhou}. Over infinite fields the proof uses no hypothesis; over finite fields it uses~\ref{H:field}. Every use of~\ref{H:field} in this section comes from Theorem~\ref{gr:thm:zhou} or from this bound, so over infinite fields~\ref{H:field} can be dropped from every statement of this section. Lower bounds use only~\ref{H:rect}, and no hypothesis at all when $L(G)=\maxcut(G)$. Among the $143$ connected graphs with at most six vertices this holds for $82$, including the $28$ bipartite graphs and the net. The other $61$, and $\Cb7$, $\Cb9$, $\Cb{11}$, $\Cb{13}$ and $\Cb{15}$, whose maximum cuts $10$, $18$, $28$, $40$ and $54$ are smaller than $L$, use~\ref{H:rect}. Upper bounds from metric certificates use only~\ref{H:field}; this covers the $133$ connected graphs with at most six vertices outside Table~\ref{gr:tab:ten}. Upper bounds from CAT(0) or Ptolemy certificates use~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}. Every inequality between distances that this section proves is proved without any of these hypotheses. The inequalities~\eqref{gr:eq:thmB} of Remark~\ref{gr:rem:thmB} are stated without proof and are used only in conditional statements. In the running text, the hypotheses of Proposition~\ref{gr:prop:upper} are~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}, and the hypotheses of Theorem~\ref{thm:D} are these four together with~\ref{H:rect}. The text and the remarks of this section also quote further results, such as those of~\cite{Zhou26b,WCLG26,gr:Erc26,gr:Bronder26,gr:Lep26a,gr:Lep26b,Jiang26cut,Jiang26wheel,gr:Anand26,gr:Kor26}. The proofs in Section~\ref{gr:subsec:expanders} also use the published hardness results of~\cite{gr:Holyer81,gr:AOTW14,gr:Petrank94} and the identity of~\cite[Theorem~7(iii)]{gr:FMS18}.

\begin{proposition}[Lower bound]\label{gr:prop:lower}
Assume~\ref{H:rect}. Then $\tau(G)\ge L(G)$ for every graph $G$. If $L(G)=\maxcut(G)$, no assumption is needed.
\end{proposition}

\begin{proof}
Fix $\pi$. Grouping the parties of each class $\pi^{-1}(i)$ into one party turns a rank decomposition of $T(G,n)^{\otimes m}$ into one of the grouped tensor, so it does not increase asymptotic rank. The wires inside a class become a nonzero local vector, which does not change the asymptotic rank. What remains is $E_{12}(n^{w_{12}})\otimes E_{13}(n^{w_{13}})\otimes E_{23}(n^{w_{23}})$, the matrix multiplication tensor with wires of dimensions $n^{w_{12}},n^{w_{13}},n^{w_{23}}$. By~\ref{H:rect} and homogeneity of $\omega$ its asymptotic rank is $n^{\omega(w_{12},w_{13},w_{23})}$. The last sentence is the flattening bound.
\end{proof}

For a pseudometric $d$ on $V$ put
\[
\Cq(d)=2\max_\lambda\sum_{u,v\in V}\lambda_u\lambda_v\,d(u,v),
\]
the maximum over the probability vectors $\lambda$ on $V$.

\begin{theorem}[Zhou~{\cite[Lemma~5.1]{gr:Zhou26}}]\label{gr:thm:zhou}
For every spectral point $F$ on a finite set $V$ over an infinite field, $\Cq(d_F)\le1=\delta_F(V)$. Assuming~\ref{H:field}, the same holds over every field.
\end{theorem}

Appendix~\ref{app:zhou} gives a complete proof (Corollary~\ref{cor:H14-quadratic} and Remark~\ref{rem:H14-fields}). Zhou's own proof treats every field directly~\cite[Lemmas~2.17 and~2.18]{gr:Zhou26}; ours uses interpolation over an infinite field, and~\ref{H:field} serves only to transfer the result. Zhou states this as the copositivity of $J-2P$, where $J$ is the all-ones matrix and $P$ the matrix of the prices $d_F$. He derives it from his bound $\tau(K_N)\le N^2/4$~\cite[Theorem~4.10]{gr:Zhou26} by grouping the vertices of $K_N$ into classes of prescribed sizes. For three parties the inequality is the tripod principle~\ref{H:tripod}. Indeed, if $d_{ij}=\alpha_i+\alpha_j$ with Gromov arms $\alpha_i\ge0$, then $2\sum_{i,j}\lambda_i\lambda_jd_{ij}=4\sum_i\alpha_i\lambda_i(1-\lambda_i)$. If all arms are positive, this concave function is maximal at $\lambda_i=\frac12(1-h/\alpha_i)$ with $h=(\sum_i\alpha_i^{-1})^{-1}$, where it equals $\sum_i\alpha_i-h$. So
\begin{equation}\label{gr:eq:tripodC}
\Cq(d)=\Ds(\alpha),
\end{equation}
with $\Ds$ as in~\eqref{eq:Dstar}, and~\eqref{gr:eq:tripodC} remains true if some arm vanishes.

A \emph{configuration} of $V$ in a metric space $Y$ is a map $x\colon V\to Y$, not necessarily injective. It induces the pseudometric $d(u,v)=d_Y(x(u),x(v))$ on $V$. A pseudometric is \emph{Ptolemaic} if every four points satisfy Ptolemy's inequality
\begin{equation}\label{gr:eq:ptolemy}
d(a,b)\,d(c,e)\le d(a,c)\,d(b,e)+d(a,e)\,d(b,c)
\end{equation}
for each of their three pairings. Configurations in CAT(0) spaces induce Ptolemaic pseudometrics~\cite[Theorem~1.3]{gr:FLS07}, see also~\cite{gr:BFW09}. For a graph $G$ let $\kappa(G)$, $\kappa_P(G)$ and $\kappa_m(G)$ be the suprema of $\sum_{e\in E}d(e)/\Cq(d)$ over the nonzero pseudometrics $d$ on $V$ induced by configurations in CAT(0) spaces, over the nonzero Ptolemaic pseudometrics, and over all nonzero pseudometrics, respectively. Then $\kappa\le\kappa_P\le\kappa_m$. The value $\kappa_m(G)$ is Zhou's bound~\cite[Corollary~1.3]{gr:Zhou26}, and $\kappa_P(G)$ is the bound $B_{\mathrm{PZ}}$ of~\cite{WCLG26}.

\begin{proposition}[Upper bound]\label{gr:prop:upper}
Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}. Then $\tau(G)\le\kappa(G)$ for every graph $G$. Assuming~\ref{H:field} alone, $\tau(G)\le\kappa_m(G)$.
\end{proposition}

\begin{proof}
Let $F$ be a spectral point on $V$. By~\ref{H:calc}, identifying the parties at $d_F$-distance zero gives a spectral space with distances $d_F$. By~\ref{H:geod} it embeds with prices into a complete uniquely geodesic spectral space, which is CAT(0) by~\ref{H:cat}. Thus $d_F$ is induced by a configuration in a CAT(0) space. By Theorem~\ref{gr:thm:zhou}, $\sum_Ed_F\le\kappa(G)\,\Cq(d_F)\le\kappa(G)$ if $d_F\ne0$, and the sum vanishes otherwise. Now apply~\eqref{gr:eq:tau}. Without~\ref{H:calc}, \ref{H:geod} and~\ref{H:cat} the same argument gives the bound $\kappa_m(G)$.
\end{proof}

The bound $\tau\le\kappa_m$ is Zhou's~\cite[Corollary~1.3]{gr:Zhou26}. The bound $\tau\le\kappa_P$, which follows from Proposition~\ref{gr:prop:upper} since $\kappa\le\kappa_P$, is the framework of~\cite[Section~2.3]{WCLG26}. Proposition~\ref{gr:prop:upper} uses the full CAT(0) condition, which Theorem~\ref{gr:thm:six} needs for $K_1\vee(K_3\sqcup K_2)$.

The next lemma shows that $L(G)\le\kappa(G)$. By Propositions~\ref{gr:prop:lower} and~\ref{gr:prop:upper}, $\tau(G)=L(G)$ as soon as $\sum_Ed\le L(G)\,\Cq(d)$ for all configurations in CAT(0) spaces; the lemma also shows that such an inequality is tight, so certificates for it must be exact. Wang, Cao, Li and Gao obtain a tight configuration on a tripod by pulling back an optimal spectral point on three parties~\cite[Theorem~4 and Section~2.3]{WCLG26}. The configuration below is explicit.

\begin{lemma}[Tripod configurations]\label{gr:lem:tripod}
Let $G$ have at least one edge, and let $\pi$ attain $L(G)$. Some configuration of $V$ in a metric tree, which maps each class of $\pi$ to one point, satisfies $\sum_{e\in E}d(e)=L(G)\,\Cq(d)>0$.
\end{lemma}

\begin{proof}
Write $x=w_{12}(\pi)$, $y=w_{13}(\pi)$, $z=w_{23}(\pi)$, and let $c_1=x+y$, $c_2=x+z$, $c_3=y+z$ be the numbers of edges leaving the three classes. If $L(G)=a+b$ is the second case of Definition~\ref{gr:def:L}, the two pairs of classes with weights $a$ and $b$ share a class $i$, and $c_i=a+b$. Put class $i$ at one point and the rest at another point at distance $1$. Then $\sum_Ed=c_i$ and $\Cq(d)=\max4\lambda(1-\lambda)=1$.

Otherwise $x,y,z>0$ and the classes are nonempty. Put $s=xy+yz+zx$ and $r=L(G)=s^2/(4xyz)$. Expanding gives $s^2-4xyz(x+y)=(s-2xy)^2$, so $r-c_1=(s-2xy)^2/(4xyz)$, and likewise $r-c_2=(s-2xz)^2/(4xyz)$ and $r-c_3=(s-2yz)^2/(4xyz)$. The three numbers $s-2xy=xz+yz-xy$, $s-2xz$ and $s-2yz$ are positive by the triangle inequality for $1/x,1/y,1/z$, and their sum is $s$. Hence
\begin{equation}\label{gr:eq:sqrtsum}
\textstyle\sum_i\sqrt{r-c_i}=s/(2\sqrt{xyz})=\sqrt r.
\end{equation}
Place class $i$ at the end of a leg of length $\alpha_i=(r-c_i)^{-1/2}$ of a metric tripod. An edge between classes $i$ and $j$ has length $\alpha_i+\alpha_j$, so $\sum_Ed=\sum_i\alpha_ic_i$. A probability vector on $V$ enters $\Cq$ only through its class masses, so $\Cq(d)=\Ds(\alpha)$ by~\eqref{gr:eq:tripodC}. With $t_i=\sqrt{r-c_i}$ we get $\sum_i\alpha_ic_i-r\,\Ds(\alpha)=\sum_i(r-t_i^2)/t_i-r\sum_i1/t_i+r/\sum_it_i=-\sum_it_i+r/\sum_it_i$, which vanishes by~\eqref{gr:eq:sqrtsum}.
\end{proof}

\subsection{Graphs on at most six vertices}\label{gr:subsec:six}

\begin{theorem}\label{gr:thm:six}
Let $G$ be a connected graph with at most six vertices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every configuration of $V(G)$ in a CAT(0) space satisfies
\[
\sum_{e\in E}d(e)\ \le\ L(G)\,\Cq(d).
\]
For every graph not in Table~\ref{gr:tab:ten} this holds for all pseudometrics $d$ on $V(G)$, and for the graphs of Table~\ref{gr:tab:ten} other than $K_1\vee(K_3\sqcup K_2)$ it holds for all Ptolemaic pseudometrics.
\item Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Then $\tau(G)=L(G)$ over every field.
\end{enumerate}
Part~\textup{(i)} is computer-assisted: the identities for the $104$ non-bipartite graphs on four to six vertices outside Table~\ref{gr:tab:ten} are checked by machine, and the ten graphs of Table~\ref{gr:tab:ten} have box certificates.
\end{theorem}

There are $143$ connected graphs with at most six vertices, $112$ of them with six vertices. The hypotheses used for each of them are listed in the dependence paragraph of Section~\ref{gr:subsec:setup}. Table~\ref{gr:tab:map} summarizes the proof of~(i), and Table~\ref{gr:tab:ten} lists the ten graphs whose certificates use Ptolemy or CAT(0) rows.

\begin{table}[t]
\centering
\small
\caption{Proof map for Theorem~\ref{gr:thm:six}\textup{(i)}.}\label{gr:tab:map}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.3cm}c>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
graphs & number & inequality holds for & certificate\\
\midrule
bipartite & $28$ & all pseudometrics & $d(u,v)\le\Cq(d)$\\
non-bipartite, not in Table~\ref{gr:tab:ten} & $105$ & all pseudometrics & one or two vectors $\lambda$ and triangle inequalities (for $K_3$ the uniform vector, in the text)\\
Table~\ref{gr:tab:ten}, first nine rows & $9$ & Ptolemaic pseudometrics & box certificates with triangle and Ptolemy rows\\
$K_1\vee(K_3\sqcup K_2)$ & $1$ & CAT(0) configurations & box certificates, also with Berg--Nikolaev and book rows\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\small
\caption{The ten connected graphs with at most six vertices whose metric relaxation $\kappa_m$ exceeds $L$: exactly for $C_5$ (Proposition~\ref{gr:prop:metriccbar}), and numerically for the other nine. Vertex labels are those of the ancillary files. The column $\kappa_m$ gives the value of the metric relaxation, exact for $C_5$ and numerical for the others. The sizes of their box certificates (Section~\ref{gr:subsec:box}) are recorded in the ancillary files.}\label{gr:tab:ten}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.7cm}ccc@{}}
\toprule
graph & edges & $L$ & $\maxcut$ & $\kappa_m$\\
\midrule
$C_5$ & 03, 04, 12, 14, 23 & $49/12$ & $4$ & $25/6$\\
$G_5$: triangle with a pendant path of length $2$ & 01, 04, 12, 13, 23 & $49/12$ & $4$ & $4.1111$\\
net: triangle with three pendant edges & 01, 02, 05, 12, 14, 23 & $5$ & $5$ & $5.0057$\\
$C_5$ with a pendant edge & 03, 04, 05, 12, 14, 23 & $81/16$ & $5$ & $5.0918$\\
triangle with a pendant path of length $3$ & 04, 05, 12, 13, 14, 23 & $81/16$ & $5$ & $5.1111$\\
$G_5$ with a pendant edge at the middle of its path & 01, 04, 05, 12, 13, 23 & $81/16$ & $5$ & $5.1111$\\
bowtie with a pendant edge & 01, 04, 05, 12, 13, 14, 23 & $16/3$ & $5$ & $5.3750$\\
$K_1\vee(K_4-e)$ with a pendant edge at the apex & 01, 02, 03, 04, 05, 12, 13, 14, 23, 24 & $36/5$ & $7$ & $7.2250$\\
$K_5$ with a pendant edge & 01, 02, 03, 04, 05, 12, 13, 14, 23, 24, 34 & $36/5$ & $7$ & $7.2500$\\
$K_1\vee(K_3\sqcup K_2)$ & 01, 02, 03, 04, 05, 15, 23, 24, 34 & $49/8$ & $6$ & $6.2500$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{gr:thm:six}]
(i) If $G$ is bipartite, then $L(G)=|E|$, and $d(u,v)\le\Cq(d)$ for every pair, by the vector with mass $\frac12$ at $u$ and at $v$. For $K_3$ the uniform vector gives $\sum_Ed\le\frac94\Cq(d)$.

For each of the $104$ non-bipartite graphs on four to six vertices that are not in Table~\ref{gr:tab:ten}, the ancillary files contain an identity of linear forms in variables $\Delta$ and $d_{uv}$,
\begin{equation}\label{gr:eq:cert}
L(G)\,\Delta-\sum_{e\in E}d_e=\sum_i\beta_i\Bigl[\Delta-4\sum_{u<v}\lambda^{(i)}_u\lambda^{(i)}_vd_{uv}\Bigr]+\sum_t\mu_t\,\bigl[d_{xz}+d_{zy}-d_{xy}\bigr]_t+\sum_{u<v}\rho_{uv}d_{uv},
\end{equation}
with rational probability vectors $\lambda^{(i)}$, rational $\beta_i,\mu_t,\rho_{uv}\ge0$, and triangle inequalities indexed by $t$. Substituting $\Delta=\Cq(d)$ makes every term on the right nonnegative, which proves the inequality for every pseudometric. Each identity uses one or two vectors $\lambda$. For example, for the paw, the triangle $012$ with the pendant edge $03$, the vector $\lambda=\frac15(2,1,1,1)$ gives
\[
\tfrac{25}8\Delta-(d_{01}+d_{02}+d_{03}+d_{12})=\tfrac{25}8\Bigl[\Delta-4\sum_{u<v}\lambda_u\lambda_vd_{uv}\Bigr]+\tfrac12(d_{13}+d_{23}-d_{12}).
\]
The verifier in the ancillary files checks that the $139$ stored graphs are connected and pairwise non-isomorphic, and that $6$, $21$ and $112$ of them have four, five and six vertices; these are the numbers of connected graphs~\cite{gr:OEIS}. It recomputes their values $L(G)$ and $\maxcut(G)$ and checks every identity~\eqref{gr:eq:cert} as a polynomial identity in exact arithmetic, and it also confirms, by an independent exact linear program, that the triangle inequalities together with the vectors $\lambda^{(i)}$ of the certificate bound $\sum_Ed$ by exactly $L(G)\,\Delta$.

For the ten graphs of Table~\ref{gr:tab:ten} the inequality is proved by the box certificates of Section~\ref{gr:subsec:box}, with one certificate tree for each orbit of the automorphism group on the edges. For the first nine graphs the certificates use only triangle rows and Ptolemy rows (Definition~\ref{gr:def:rows}), so they prove the inequality for every Ptolemaic pseudometric. For $K_1\vee(K_3\sqcup K_2)$ they also use Berg--Nikolaev and book rows, which hold for configurations in CAT(0) spaces.

(ii) By~(i), $\kappa(G)\le L(G)$. Propositions~\ref{gr:prop:upper} and~\ref{gr:prop:lower} give $\tau(G)\le\kappa(G)\le L(G)\le\tau(G)$.
\end{proof}

The first nine graphs of Table~\ref{gr:tab:ten} have $\kappa_P(G)=L(G)$, by Theorem~\ref{gr:thm:six}(i) and Lemma~\ref{gr:lem:tripod}. For $K_1\vee(K_3\sqcup K_2)$ this fails: an exact Ptolemaic pseudometric on six points with $\sum_Ed/\Cq(d)=6.1262\ldots>49/8$ is given in the ancillary files. It violates a Berg--Nikolaev inequality, so it is not induced by a CAT(0) configuration. Hence the bound $B_{\mathrm{PZ}}=\kappa_P$ of~\cite{WCLG26} exceeds $L$ for this graph, and its certificate needs the four-point conditions of CAT(0) spaces beyond Ptolemy's inequality.

\begin{corollary}\label{gr:cor:six}
Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Then $\tau(G)=L(G)$ for every graph $G$ with at most six vertices, connected or not. For the three graphs $K_3\sqcup K_2$, $K_3\sqcup P_3$ and $\mathrm{paw}\sqcup K_2$ the proof uses box certificates (Section~\ref{gr:subsec:box}).
\end{corollary}

\begin{proof}
An isolated vertex changes neither $\tau$, since it carries no wire, nor $L$, since it can join any class. Bipartite graphs have $\tau=|E|=L$. A disconnected non-bipartite graph with at most six vertices and no isolated vertex has a component with an odd cycle and another component with at least two vertices. So it is $K_3\sqcup K_2$, $K_3\sqcup K_3$, $K_3\sqcup P_3$, $\mathrm{paw}\sqcup K_2$, $\mathrm{diamond}\sqcup K_2$ or $K_4\sqcup K_2$. For $K_3\sqcup K_3$, $\mathrm{diamond}\sqcup K_2$ and $K_4\sqcup K_2$, the value $L$ is the sum of the values of the two components, namely $9/2$, $5$ and $5$. The sum of the identities~\eqref{gr:eq:cert} of the components is an identity~\eqref{gr:eq:cert} for the union, and Proposition~\ref{gr:prop:upper} applies. For the remaining three graphs, $K_3\sqcup K_2$, $K_3\sqcup P_3$ and $\mathrm{paw}\sqcup K_2$, we have $L=\omega(|E|-2,1,1)$, equal to $25/8$, $49/12$ and $49/12$. For them the box certificates of Section~\ref{gr:subsec:box}, with the normalization by a diameter pair described there, prove $\sum_Ed\le L(G)\,\Cq(d)$ for every Ptolemaic pseudometric $d$ on $V(G)$, using only triangle rows, Ptolemy rows and mass rows. Proposition~\ref{gr:prop:upper} and Proposition~\ref{gr:prop:lower} apply as before.
\end{proof}

\begin{remark}[Related results]\label{gr:rem:concurrent}
Several graphs of Table~\ref{gr:tab:ten} are also covered by results of~\cite{WCLG26}. Its Theorem~8 on five vertices covers $C_5$ and $G_5$. Its Theorem~25 covers $C_5$ with a pendant edge, the triangle with a pendant path of length $3$, $G_5$ with a pendant edge, and the net. Its Theorem~26 covers the bowtie with a pendant edge. Its Theorem~8 together with its Proposition~7 covers $K_1\vee(K_4-e)$ with a pendant edge, since the two vertices of degree $3$ of this graph are non-adjacent and have the same neighbours. Special families among the graphs of Theorem~\ref{gr:thm:six} are also treated elsewhere: all complete multipartite graphs~\cite{Jiang26cut}, all wheels $W_k=K_1\vee C_k$~\cite{Jiang26wheel}, \cite[Corollary~5.20]{Zhou26b} (in particular $W_4$ and $W_5$), and the cycles and complete graphs credited in Section~\ref{subsec:related}. Zhou~\cite[Theorem~1.9]{Zhou26b} also places the exponent in a chain of geometric bounds, in his notation $L_3\le\Gamma_F\le U_{\mathrm{CAT}}$ with $L_3=L$ and $\Gamma_F=\tau$, and proves a semidefinite upper bound $\Gamma_F\le U_{\mathrm{SDP}}$ for graphs on at most seven vertices. Corollary~21 of~\cite{WCLG26} gives $\tau=L$ for the three disconnected graphs $K_3\sqcup K_2$, $K_3\sqcup P_3$ and $\mathrm{paw}\sqcup K_2$ of Corollary~\ref{gr:cor:six}. We know of no other proof for $K_5$ with a pendant edge or for $K_1\vee(K_3\sqcup K_2)$. Anand~\cite{gr:Anand26} gives another proof for $C_5$.
\end{remark}

\subsection{Odd cycle complements}\label{gr:subsec:cbar}
For $n\ge4$, the complement $\Cb n$ of the $n$-cycle has vertex set $\Z/n$, and two vertices are adjacent when their cyclic distance is at least $2$. Its non-edges form the Hamiltonian cycle $(0,1,\dots,n-1)$, whose edges we call \emph{sides}. Note that $\Cb4=2K_2$ and $\Cb5\cong C_5$. For $m\ge2$ put
\[
L_m=\frac{(m-1)(2m+3)^2}{4(m+1)},\qquad\text{so } L_2=\tfrac{49}{12},\ L_3=\tfrac{81}8,\ L_4=\tfrac{363}{20},\ L_5=\tfrac{169}6,\ L_6=\tfrac{1125}{28},\ L_7=\tfrac{867}{16}.
\]

\begin{lemma}\label{gr:lem:cbarpart}
For $m\ge2$, the map $\pi$ with classes $A=\{0,\dots,m-1\}$, $B=\{m,\dots,2m-1\}$ and $\{2m\}$ has weights $(m^2-1,m-1,m-1)$ on $\Cb{2m+1}$. Hence $L(\Cb{2m+1})\ge(m-1)\,\omega(m+1,1,1)=L_m$.
\end{lemma}

\begin{proof}
The only side between $A$ and $B$ is $\{m-1,m\}$, and the vertex $2m$ lies on the sides $\{2m-1,2m\}$ and $\{2m,0\}$. Hence $m^2-1$ edges join $A$ and $B$, and $m-1$ edges join $2m$ to each block. Since $1/(m+1),1,1$ satisfy the strict triangle inequality, $\omega(m+1,1,1)=(2m+3)^2/(4(m+1))$, and $\omega$ is homogeneous.
\end{proof}

The partition of Lemma~\ref{gr:lem:cbarpart} is optimal for every $m$.

\begin{proposition}\label{gr:prop:Lcbar}
For every $m\ge2$, $L(\Cb{2m+1})=L_m$. A map $\pi$ attains this value if and only if its three classes are arcs of the cycle of sides $(0,1,\dots,2m)$ with $m$, $m$ and $1$ vertices.
\end{proposition}

\begin{proof}
Put $n=2m+1$. Let $\pi$ have classes of sizes $a_1,a_2,a_3$, and let $c_k$ be the number of edges of $\Cb n$ that leave the $k$-th class. Note that $(m-1)(m+2)<L_m$, since $L_m-(m-1)(m+2)=\frac{m-1}{4(m+1)}$. A nonempty proper subset of $\Z/n$ is left by at least two sides, and by exactly two if and only if it is an arc. Thus a class that is a nonempty proper subset satisfies $c_k\le\bar c_k:=a_k(n-a_k)-2\le(m-1)(m+2)$, with equality in the first inequality if and only if the class is an arc.

If a class is empty, then $\omega(w(\pi))$ is in its second case and equals $0$ or the number of edges of a cut, which is at most $m(m+1)-2<L_m$. If all classes are nonempty and $\omega$ is in its second case, it is the sum of the two largest weights, which is $c_k$ for the class $k$ common to both pairs, so it is less than $L_m$. In the first case, $r=\omega(w(\pi))$ satisfies $r\ge c_k$ for all $k$ and $\sum_k\sqrt{r-c_k}=\sqrt r$, by the computation in the proof of Lemma~\ref{gr:lem:tripod}, which uses only that $\omega$ is in its first case. The function $t\mapsto\sum_k\sqrt{t-c_k}-\sqrt t$ is strictly increasing for $t\ge\max_kc_k$. Therefore $r\le L_m$ as soon as
\begin{equation}\label{gr:eq:Lcbar}
\textstyle\sum_k\sqrt{L_m-\bar c_k}\ \ge\ \sqrt{L_m}.
\end{equation}
Put $u_k=a_k-n/2$ and $\eta=1/(2(m+1))$. Then $L_m-\bar c_k=u_k^2-\eta$, the $u_k$ are half-integers with $|u_k|\ge\frac12$, and $u_1+u_2+u_3=-n/2$. Let $t_k=|u_k|$ and $\varepsilon(t)=t-\sqrt{t^2-\eta}=\eta/(t+\sqrt{t^2-\eta})$, which is positive, decreasing and strictly convex for $t\ge\frac12$. The left side of~\eqref{gr:eq:Lcbar} is $\sum_k(t_k-\varepsilon(t_k))$. If all $a_k\le m$, then $\sum_kt_k=n/2$, and by strict convexity $\sum_k\varepsilon(t_k)$ attains its maximum on the triangle $\{t_k\ge\frac12,\ \sum_kt_k=n/2\}$ only at the vertices, which correspond to the sizes $m$, $m$, $1$. Otherwise some $u_k\ge\frac12$, so $\sum_jt_j\ge u_k+\bigl|\sum_{j\ne k}u_j\bigr|=n/2+2u_k\ge n/2+1$, and the left side is at least $n/2+1-3\varepsilon(\frac12)$. This exceeds the value $n/2-2\varepsilon(\frac12)-\varepsilon(m-\frac12)$ at the sizes $m$, $m$, $1$, since $\varepsilon(\frac12)<\frac12$. At the sizes $m$, $m$, $1$ the left side equals $\sqrt{L_m}$: for the partition of Lemma~\ref{gr:lem:cbarpart} we have $c_k=\bar c_k$, the weights are in the first case, and $\omega=L_m$. This proves~\eqref{gr:eq:Lcbar}, with equality only for the sizes $m$, $m$, $1$, and hence $L(\Cb n)\le L_m$. Lemma~\ref{gr:lem:cbarpart} gives equality.

If $\pi$ attains $L_m$, then all classes are nonempty, $\omega$ is in its first case, and $\sum_k\sqrt{L_m-c_k}=\sqrt{L_m}$. Since $c_k\le\bar c_k$ and~\eqref{gr:eq:Lcbar} holds, every class is an arc and the sizes are $m$, $m$, $1$. Conversely, up to the labels of the classes, on which $\omega$ does not depend, every partition into arcs with $m$, $m$ and $1$ vertices is a rotation of the partition of Lemma~\ref{gr:lem:cbarpart}.
\end{proof}

The metric relaxation decides the even case and fails in the odd case.

\begin{proposition}\label{gr:prop:metriccbar}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $m\ge2$, every pseudometric $d$ on $\Z/2m$ satisfies $\sum_{E(\Cb{2m})}d\le(m^2-2)\,\Cq(d)$. Consequently $\tau(\Cb{2m})=L(\Cb{2m})=\maxcut(\Cb{2m})=m^2-2$, where the upper bound assumes~\ref{H:field} and the lower bound assumes nothing.
\item For $m\ge2$, $\kappa_m(\Cb{2m+1})=\dfrac{(2m+1)^2(m-1)(m+2)}{4m(m+1)}=L_m+\dfrac{m-1}{2m(m+1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $n$ be the number of vertices, $S$ the sum of $d$ over the sides and $D=\sum_{u<v}d(u,v)$, so that $\sum_{E(\Cb n)}d=D-S$. Route each pair of vertices along a shorter arc of the cycle, and a pair at distance $n/2$ half along each arc. By the triangle inequality, $d(u,v)$ is at most the length of its route.

(a) For $n=2m$, each side carries $k$ pairs at distance $k$ for $k<m$, and half of each of the $m$ pairs at distance $m$. So its load is $\binom m2+\frac m2=\frac{n^2}8$, and $D\le\frac{n^2}8S$. For the uniform vector $\lambda$, $4(m^2-2)\sum_{u<v}\lambda_u\lambda_vd(u,v)=(1-8/n^2)D$, and $(1-8/n^2)D-(D-S)=S-8D/n^2\ge0$. This proves the inequality, and Lemma~\ref{gr:lem:tripod} gives $L(\Cb{2m})\le m^2-2$. Two arcs of $m$ consecutive vertices form a cut with $m^2-2$ edges, since only two of the $m^2$ pairs across are sides. Now apply Propositions~\ref{gr:prop:upper} and~\ref{gr:prop:lower}.

(b) For $n=2m+1$, each side carries load $1+2+\dots+m=\frac{m(m+1)}2$, so $D\le\frac{m(m+1)}2S$. With the uniform vector this gives $\sum_Ed\le U\,\Cq(d)$ for $U=\frac{n^2}4\bigl(1-\frac2{m(m+1)}\bigr)$, which is the stated value. Conversely, let $d$ be the cyclic distance on $\Z/n$. It is half the sum of the $n$ cut pseudometrics of the arcs $\{s,s+1,\dots,s+m\}$, since a pair at cyclic distance $k$ is separated by exactly $2k$ of these arcs. A cut pseudometric $\delta_A$ has $\sum_{u,v}\lambda_u\lambda_v\delta_A(u,v)=2\lambda(A)(1-\lambda(A))$, a concave function of $\lambda$. Hence $\lambda\mapsto\sum_{u,v}\lambda_u\lambda_vd(u,v)$ is concave and invariant under rotation, and it is maximal at the uniform vector. There $\Cq(d)=\frac4{n^2}\cdot n\cdot\frac{m(m+1)}2$, while $\sum_Ed=n\bigl(\frac{m(m+1)}2-1\bigr)$, and the ratio is $U$. Finally $U-L_m=\frac{m-1}{2m(m+1)}$ by direct computation.
\end{proof}

Thus for odd $n$ the bound $\kappa_m$ of~\cite{gr:Zhou26} exceeds $L$, and constraints from CAT(0) geometry are needed. Ptolemy's inequality suffices for the next five cases.

\begin{theorem}\label{gr:thm:cbar}
Let $m\in\{3,4,5,6,7\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every Ptolemaic pseudometric $d$ on $\Z/(2m+1)$ satisfies $\sum_{E(\Cb{2m+1})}d\le L_m\,\Cq(d)$.
\item $L(\Cb{2m+1})=L_m$.
\item Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Then, over every field,
\[
\tau(\Cb7)=\frac{81}8,\quad \tau(\Cb9)=\frac{363}{20},\quad \tau(\Cb{11})=\frac{169}6,\quad \tau(\Cb{13})=\frac{1125}{28},\quad \tau(\Cb{15})=\frac{867}{16}.
\]
\end{enumerate}
Part~\textup{(i)} is computer-assisted.
\end{theorem}

In the terminology of~\cite{WCLG26}, part~(i) says $B_{\mathrm{PZ}}(\Cb{2m+1})=L(\Cb{2m+1})$ for $m=3,4,5,6,7$.

\begin{proof}
(i) The automorphism group of $\Cb{2m+1}$ is the dihedral group, and its orbits on the edges are the sets of pairs at cyclic distance $k$, for $k=2,\dots,m$. For each orbit, a certificate tree of Section~\ref{gr:subsec:box} covers the case that the edge $\{0,k\}$ is a longest edge, with the pair frame $\{0,k\}$ and $2(2m-1)$ coordinates. Besides the mass rows~\ref{gr:R:mass}, they use only triangle rows, Ptolemy rows with McCormick bounds, and the difference rows of Lemma~\ref{gr:lem:pd}. The data, both verifiers and the sizes of the trees are in the ancillary files.
(ii) This is the case $m\in\{3,4,5,6,7\}$ of Proposition~\ref{gr:prop:Lcbar}. It also follows from part~(i) and Lemma~\ref{gr:lem:cbarpart}, since Lemma~\ref{gr:lem:tripod} and part~(i) give $L(\Cb{2m+1})\le\kappa(\Cb{2m+1})\le\kappa_P(\Cb{2m+1})\le L_m$.
(iii) Propositions~\ref{gr:prop:upper} and~\ref{gr:prop:lower}.
\end{proof}

By Lemma~\ref{gr:lem:tripod}, equality holds in~(i) at the tripod configuration of the partition of Lemma~\ref{gr:lem:cbarpart}, with legs proportional to $2m+1$, $2m+1$ and $1$ for the classes $A$, $B$ and $\{2m\}$. The certificate trees resolve these equality cases exactly, in leaves whose certified bound is exactly $0$.

\subsection{The box method}\label{gr:subsec:box}
Let $G$ be a connected graph (three disconnected graphs are treated at the end of the next paragraph) and $L=L(G)$. A family of certificate trees proves $\sum_Ed\le L\,\Cq(d)$ for all pseudometrics $d$ on $V$ in a class $\mathcal D$ that is closed under scaling and under relabelling by automorphisms of $G$. In our applications $\mathcal D$ is the class of Ptolemaic pseudometrics or the class of pseudometrics induced by configurations in CAT(0) spaces.

\emph{Normalization and cases.} Both sides of the inequality are invariant under automorphisms of $G$ and positively homogeneous in $d$. If every edge has length $0$, then $d=0$, because $G$ is connected. Otherwise we move a longest edge by an automorphism to a fixed representative $e^*$ of its orbit and scale so that $d(e^*)=1$. Then $d(e)\le1$ for every edge $e$, and $d(u,v)\le\operatorname{dist}_G(u,v)$ for all vertices by the triangle inequality along a shortest path. Each orbit of the automorphism group on the edges is one case, with its own certificate tree. For the three disconnected graphs of Corollary~\ref{gr:cor:six} the graph distance is infinite between components, so we normalize a diameter pair instead. If $d=0$ there is nothing to prove. Otherwise an automorphism moves a pair $\{u,v\}$ with $d(u,v)=\max d$ to a fixed representative $e^*$ of its orbit under the automorphism group on unordered pairs of vertices, edges and non-edges alike, and we scale so that $d(e^*)=1$. Then every distance lies in $[0,1]$, the coordinates below are the distances from the two ends of $e^*$ to the other vertices, the root box is $[0,1]$ in every coordinate, and each orbit of pairs is one case.

\emph{Frames and boxes.} A \emph{frame} is a set $F\subseteq V$. We use $F=e^*$, except for $K_1\vee(K_3\sqcup K_2)$, where $F=\{0,1,5\}$ for every edge orbit, and for some cases and the local trees (see below) of fifteen seven-vertex graphs of Theorem~\ref{gr:thm:seven}\textup{(ii)}, where $F$ consists of $e^*$ and one or two further vertices, as recorded in the headers of the files. The \emph{coordinates} are the distances $d(u,v)$ with $\{u,v\}\cap F\ne\emptyset$ and $\{u,v\}\ne e^*$. The root box is the product of the intervals $[0,\operatorname{dist}_G(u,v)]$ over the coordinates, so it contains every normalized pseudometric of the case. A \emph{certificate tree} is a subdivision of the root box by successive cuts into boxes with rational endpoints, the \emph{leaves}, each with a certificate. For $K_1\vee(K_3\sqcup K_2)$ the trees also impose \emph{symmetry chains} $d(a,x_1)\le d(a,x_2)\le\cdots$ between coordinates, with an anchor $a$, several chains at a time. This is valid when the vertex sets $\{x_1,x_2,\dots\}$ of the chains are pairwise disjoint, the anchors lie outside all of them, and every permutation of the vertex set of a chain that fixes all other vertices is an automorphism of $G$ mapping $F$ and $e^*$ to themselves. Then a relabelling moves every normalized pseudometric of the case into the region where all chains hold. The trees use the chains $d_{02}\le d_{03}\le d_{04}$ and $d_{01}\le d_{05}$ for $e^*=\{1,5\}$, the chains $d_{02}\le d_{03}$ and $d_{01}\le d_{05}$ for $e^*=\{2,3\}$, the chain $d_{02}\le d_{03}\le d_{04}$ for $e^*=\{0,1\}$, and the chains $d_{03}\le d_{04}$ and $d_{01}\le d_{05}$ for $e^*=\{0,2\}$, as recorded in the headers of the files.

\emph{Delegated leaves.} Some trees of Theorem~\ref{gr:thm:seven}\textup{(ii)} also have \emph{delegated} leaves: boxes without a certificate, each covered by a \emph{local tree} for the same graph, the same pair $e^*$ and the same class $\mathcal D$, without symmetry chains. A local tree has a frame $F'\supseteq F$. Its root box is the product of a box on the coordinates of $F$ that contains the delegated leaf and of the intervals $[0,\operatorname{dist}_G(u,v)]$ on the coordinates of $F'$ that are not coordinates of $F$. Its leaves subdivide this root box, and each of them carries a certificate or contains no pseudometric; a local tree has no delegated leaves. Every normalized pseudometric of the case lies in a leaf of the tree for $F$. If this leaf is delegated, the coordinates of the pseudometric for $F'$ lie in the root box of the local tree, since every distance lies in $[0,\operatorname{dist}_G(u,v)]$, so the pseudometric lies in a leaf of the local tree, and this leaf carries a certificate. The local trees are separate files whose headers record $F'$ and the root box.

\begin{definition}[Rows]\label{gr:def:rows}
For a leaf, the linear program has as variables all distances $d_{uv}$, the products $p_{kl}=d_kd_l$ of distances that occur in~\eqref{gr:eq:ptolemy}, the squares $q_k=d_k^2$ (only in the trees of $K_1\vee(K_3\sqcup K_2)$ and of four graphs of Theorem~\ref{gr:thm:seven}\textup{(ii)}), and a variable $z$ that stands for $\Cq(d)$. Every distance has an interval $[\mathrm{lo}_{uv},\mathrm{hi}_{uv}]$: the leaf interval for a coordinate, and for the other pairs an enclosure obtained by propagating the triangle inequalities and the bounds $d(e)\le1$ (under the normalization by a diameter pair, $d\le1$ for all pairs). The rows are of the following types.
\begin{enumerate}[label=(R\arabic*)]
\item\label{gr:R:tri} \emph{Triangle rows}: the triangle inequalities, $d(e)\le1$ for $e\in E$ (for all pairs under the normalization by a diameter pair), and $d(e^*)=1$.
\item\label{gr:R:pt} \emph{Ptolemy rows}: Ptolemy's inequality~\eqref{gr:eq:ptolemy} for every quadruple and pairing, written as $p_{ab,ce}\le p_{ac,be}+p_{ae,bc}$; the four McCormick inequalities that bound each product $p_{kl}$ by the intervals of $d_k$ and $d_l$~\cite{gr:McCormick76}, such as $p_{kl}\ge\mathrm{lo}_ld_k+\mathrm{lo}_kd_l-\mathrm{lo}_k\mathrm{lo}_l$; and the difference rows of Lemma~\ref{gr:lem:pd}.
\item\label{gr:R:cat} \emph{CAT(0) rows}: the Berg--Nikolaev inequalities $q_{xz}+q_{yw}\le q_{xy}+q_{yz}+q_{zw}+q_{wx}$~\cite{gr:BN08}, secant and tangent bounds for each $q_k$, and the \emph{book rows}
\begin{equation}\label{gr:eq:book}
d_{cc'}\le\sum_{v\in\{c,c'\}}\frac{(1-t)\,q_{va}+t\,q_{vb}-t(1-t)\,q_{ab}+m_v^2}{2m_v},
\end{equation}
for points $a,b,c,c'$ and rationals $t\in(0,1)$ and $m_c,m_{c'}>0$.
\item\label{gr:R:mass} \emph{Mass rows}: $4\sum_{u<v}\lambda_u\lambda_vd_{uv}\le z$ for finitely many rational probability vectors $\lambda$ on $V$.
\item\label{gr:R:three} \emph{Three-point rows}: $\alpha\,d_{ab}+\beta\,d_{ac}+\gamma\,d_{bc}\le\omega(\alpha,\beta,\gamma)\,z$ for distinct vertices $a,b,c$ and rationals $\alpha,\beta,\gamma\ge0$ (only in the trees of three graphs of Theorem~\ref{gr:thm:seven}\textup{(ii)}).
\end{enumerate}
\end{definition}

At the point $x^*$ given by an admissible pseudometric $d$ in the leaf, with its products, squares and $z=\Cq(d)$, all rows hold. For~\ref{gr:R:tri} this is the normalization. The McCormick inequalities are products of two nonnegative factors such as $(d_k-\mathrm{lo}_k)(d_l-\mathrm{lo}_l)$. Ptolemy's inequality holds by assumption on $\mathcal D$, and Lemma~\ref{gr:lem:pd} derives the difference rows from it. In a CAT(0) space, the Berg--Nikolaev inequality holds for any four points~\cite{gr:BN08}. For~\eqref{gr:eq:book}, let $m_t$ be the point at fraction $t$ of the geodesic from $a$ to $b$. Comparison with a Euclidean triangle and Stewart's theorem give $d(v,m_t)^2\le(1-t)d(v,a)^2+t\,d(v,b)^2-t(1-t)d(a,b)^2$~\cite[II.1.1]{BH}, and $\sqrt X\le(X+m^2)/(2m)$ for $m>0$. Together with $d(c,c')\le d(c,m_t)+d(m_t,c')$ this gives~\eqref{gr:eq:book}. The mass rows hold since $2\lambda^{\mathsf T}D\lambda\le\Cq(d)$. The three-point rows hold by Lemma~\ref{gr:lem:three} at the end of this section, applied to the restriction of $d$ to $\{a,b,c\}$, whose value of $\Cq$ is at most $\Cq(d)$.

\begin{lemma}[Difference form of Ptolemy's inequality]\label{gr:lem:pd}
Let $a,b,c,e$ be points of a Ptolemaic pseudometric space with $d(a,c)\in[\mu-r,\mu+r]$, $d(b,c)\in[\mu'-r',\mu'+r']$ and $d(a,b)\le h$. Then
\[
\mu\,\bigl(d(b,e)-d(b,c)\bigr)-\mu'\bigl(d(a,e)-d(a,c)\bigr)\ \le\ (h+r+r')\,d(c,e).
\]
\end{lemma}

\begin{proof}
Put $\alpha=d(a,e)-d(a,c)$ and $\beta=d(b,e)-d(b,c)$. Then $|\alpha|,|\beta|\le d(c,e)$ by the triangle inequality. Ptolemy's inequality $d(a,c)\,d(b,e)\le d(a,b)\,d(c,e)+d(a,e)\,d(b,c)$ reads $d(a,c)\beta-d(b,c)\alpha\le d(a,b)\,d(c,e)\le h\,d(c,e)$. Since $|\mu-d(a,c)|\le r$ and $|\mu'-d(b,c)|\le r'$, we get $\mu\beta-\mu'\alpha\le h\,d(c,e)+r|\beta|+r'|\alpha|\le(h+r+r')\,d(c,e)$.
\end{proof}

The difference row is exact to first order as $e$ approaches $c$, whereas the McCormick bounds lose a term of the order of the box width. This matters near the equality cases of Lemma~\ref{gr:lem:tripod}, where whole classes of vertices coincide.

\emph{Certificates.} Write the rows of a leaf as $Ax\le b$ and the objective as $c\cdot x=\sum_Ed-L\,z$. Every variable ranges over a known interval: products and squares over the products and squares of the intervals of the distances, and $z$ over $[0,2\max_{uv}\mathrm{hi}_{uv}]$, since $\Cq(d)\le2\max d$. A \emph{certificate} for the leaf is a rational vector $y\ge0$ with
\[
y\cdot b+\sum_j\max_{x_j}\,(c-A^{\mathsf T}y)_j\,x_j\ \le\ 0,
\]
each maximum over the interval of $x_j$. By weak duality $c\cdot x^*\le0$, that is, $\sum_Ed\le L\,\Cq(d)$ for every admissible $d$ in the leaf. A leaf whose intervals contradict the propagated triangle inequalities contains no pseudometric and needs no certificate. Floating-point linear programs propose the multipliers, and an exact rational computation accepts them. At the equality cases of Lemma~\ref{gr:lem:tripod} the bound is exactly $0$. There the mass rows carry vectors $\lambda$ whose masses on the three classes are $\mu_1=xy/s$, $\mu_2=xz/s$ and $\mu_3=yz/s$, in the notation of the proof of Lemma~\ref{gr:lem:tripod}. These satisfy $4L\mu_i\mu_j=w_{ij}$, so $\sum_Ed=4L\sum_{u<v}\lambda_u\lambda_vd_{uv}$ at every configuration that maps each class to a point.

\emph{Verification.} Two programs check every certificate tree in exact rational arithmetic. The first checks the header of each file (graph, frame, normalized pair, root box), checks that the leaves tile the root box, by reconstructing a guillotine partition and by the volume identity, and checks every leaf: the stored intervals contain the verifier's own enclosures, every row is rebuilt from its label and is of one of the types~\ref{gr:R:tri}--\ref{gr:R:three} permitted by the row classes declared in the file, which correspond to $\mathcal D$ (the McCormick, mass, secant and tangent rows hold for every pseudometric and are always permitted), the multipliers are nonnegative, and the bound is at most $0$. An assembly script checks that every edge orbit is covered. The second program shares no code with the first. It recomputes the automorphism group, $L(G)$, the enclosures and the rows from the definitions, checks the tiling by the volume identity and the disjointness of the interiors of all pairs of leaves, and re-verifies every leaf. Both accept all certificate trees of Theorems~\ref{gr:thm:six} and~\ref{gr:thm:cbar}. For Theorem~\ref{gr:thm:seven}\textup{(ii)} the first program and an independently written second checker, which checks the same items, accept all trees; for the trees with delegated leaves both also check that every delegated leaf lies in the root box of a local tree as described above, and both rebuild the three-point rows from their labels. The first program and another separately written checker also accept the certificate trees of the three disconnected graphs of Corollary~\ref{gr:cor:six}; this checker and a separate script check that every orbit of pairs of vertices is covered. In the files, the conditions $d(e)\le1$ and $d(e^*)=1$ of~\ref{gr:R:tri} are imposed as bounds on the variables (for these three graphs, $d\le1$ for all pairs).

\subsection{A gap in the CAT(0) relaxation}\label{gr:subsec:Kfalse}
By Theorems~\ref{gr:thm:six} and~\ref{gr:thm:cbar} and Lemma~\ref{gr:lem:tripod}, $\kappa(G)=L(G)$ for all connected graphs on at most six vertices and for $\Cb7$, $\Cb9$, $\Cb{11}$, $\Cb{13}$ and $\Cb{15}$. If $\kappa(G)=L(G)$ held for every graph, Proposition~\ref{gr:prop:upper} would give $\tau(G)=L(G)$ for every graph. The next theorem shows that $\kappa(G)=L(G)$ fails for some graph.

\begin{theorem}\label{gr:thm:Kfalse}
Let $G=K_1\vee(K_4\sqcup K_2)$, with the complete graph on $a_1,\dots,a_4$, the edge $b_1b_2$, and a vertex $c$ joined to all others. Then $L(G)=169/20$ and $\kappa(G)\ge70676542/8356035=8.4581\ldots$. Explicitly, let $T_4$ and $T_3$ be metric stars with four and three legs of length $10^3$, and let $X=T_4\times T_3$ with the $\ell_2$ product metric. Place $a_i$ at the point at distance $360$ from the center on leg $i$ of $T_4$, times the center of $T_3$. Place $b_j$ at the center of $T_4$ times the point at distance $325$ on leg $j$ of $T_3$, and $c$ at the center of $T_4$ times the point at distance $627$ on leg $3$ of $T_3$. Then
\[
\sum_{e\in E}d(e)=9766,\qquad \Cq(d)=\frac{8356035}{7237},\qquad \frac{\sum_Ed}{\Cq(d)}=\frac{70676542}{8356035}>\frac{169}{20}.
\]
The value of $L(G)$ and the concavity step below are checked by computer.
\end{theorem}

\begin{proof}
Metric trees are CAT(0), and so are $\ell_2$ products of CAT(0) spaces~\cite[II.1.15, II.1.16]{BH}. Since $360^2+325^2=485^2$ and $360^2+627^2=723^2$, the distances are $d(a_i,a_j)=720$, $d(b_1,b_2)=650$, $d(a_i,b_j)=485$, $d(a_i,c)=723$ and $d(b_j,c)=325+627=952$. Hence $\sum_Ed=6\cdot720+650+4\cdot723+2\cdot952=9766$. Let $D$ be the distance matrix and $\lambda^*$ the probability vector with mass $8737/57896$ at each $a_i$, $1071/14474$ at each $b_j$ and $3595/14474$ at $c$. A direct computation gives $D\lambda^*=v\mathbf 1$ with $v=8356035/14474$. The quadratic form of $D$ is negative definite on the vectors with coordinate sum zero, since the leading principal minors of $-B^{\mathsf T}DB$ are positive for a basis $B$ of this space. Therefore $\lambda\mapsto\lambda^{\mathsf T}D\lambda$ is strictly concave on the simplex, its maximum is at the stationary point $\lambda^*$, and $\Cq(d)=2\lambda^{*\mathsf T}D\lambda^*=2v$. Finally $L(G)=169/20$ by enumeration of the $3^7$ maps $\pi$. It is attained by the classes $\{a_1,a_2,b_1\}$, $\{a_3,a_4,b_2\}$, $\{c\}$, with weights $(5,3,3)$.
\end{proof}

The ancillary files contain two independent exact checks of Theorem~\ref{gr:thm:Kfalse}. The same construction in products of two stars, with the parameters given there, also gives $\kappa(G)>L(G)$ for the graphs $\overline{K_2}\vee(K_3\sqcup K_2)$ and $K_2\vee(K_3\sqcup K_2)$, both with $L=81/8$ and ratio at least $10.1465$, for $K_1\vee(K_4\sqcup K_3)$, with $L=81/8$, and for $K_1\vee(K_6\sqcup K_2)$, with $L=289/20$. For an edge weighting $w$, with $\sum_Ew_ed(e)$ in place of $\sum_Ed(e)$ and the grouping bound $L(G,w)$ defined as in Definition~\ref{gr:def:L} with total weights between the classes, it also gives a violation for the weighting of $K_1\vee(K_3\sqcup K_2)$ with weight $3/2$ on the five edges at the apex, where $L(G,w)=8$. The obstruction is local: the two stars branch at the point $o$ where both coordinates are centers, and the space of directions of $X$ at $o$ is the spherical join of four points and three points, a complete bipartite graph $K_{4,3}$ with edges of length $\pi/2$.

\emph{What Theorem~\ref{gr:thm:Kfalse} does and does not say about $\tau$.} It shows $\kappa(G)>L(G)$, so no inequality that holds for all configurations in CAT(0) spaces, combined with Theorem~\ref{gr:thm:zhou}, can prove $\tau(G)=L(G)$. It does not show $\tau(G)>L(G)$. Spectral spaces are CAT(0), but they satisfy further constraints: Korten~\cite{gr:Kor26} gives a compact finite-dimensional CAT(0) space with a finite subset whose distances are not, after any scaling, the wire prices of a spectral point over any field. That example does not decide the question for the configurations above: it is not known whether a spectral point on $V$ can have wire prices proportional to such a configuration with the price $\delta_F(V)$ of the shared label close to $\Cq(d)$. Rumiantsev proved $\tau(G)=169/20$ over every field~\cite{Rum26b}, using the price of a label shared by four sites (Remark~\ref{gr:rem:sevenopen}). With the methods of this paper alone one gets only the following bounds. Under~\ref{H:rect}, $\tau(G)\ge169/20$. Under~\ref{H:field}, $\tau(G)\le17/2$: the graph is the union of a $K_5$ on $c,a_1,\dots,a_4$ and a triangle on $c,b_1,b_2$, so $T(G,n)$ is the tensor product of the two graph tensors, and $\tau(K_5)+\tau(K_3)\le25/4+9/4$ by Theorem~\ref{thm:H14-main} (cf.~\cite[Theorem~4.10]{gr:Zhou26}). A numerical computation gives $\kappa_m(G)\approx8.5000$, so the metric relaxation does not improve this bound.

\emph{Relation to the bound $B_{\mathrm{PZ}}$ of~\cite{WCLG26}.} The pseudometric $d$ of Theorem~\ref{gr:thm:Kfalse} is Ptolemaic (Section~\ref{gr:subsec:setup}), so $d/\Cq(d)$ satisfies both conditions that define $B_{\mathrm{PZ}}$, and $B_{\mathrm{PZ}}(G)=\kappa_P(G)\ge\kappa(G)>L(G)$. Ptolemy's inequality does not exclude the configuration. For $K_1\vee(K_3\sqcup K_2)$, even $\kappa_P>L=\kappa$, as noted after Theorem~\ref{gr:thm:six}. Section~9.2 of~\cite{WCLG26} gives six points in an $\ell_2$ product of metric trees and an edge weighting of $K_1\vee(K_3\sqcup K_2)$, seen there as a $K_4$ and a triangle sharing a vertex, for which the weighted edge sum exceeds $L$ by $27/1846$ under the normalization of $B_{\mathrm{PZ}}$. Since that configuration is CAT(0), it already shows $\kappa>L$ for a weighted graph on six vertices. The same section of~\cite{WCLG26} mentions, without details, a second nonuniform six-point configuration and a uniform-mass seven-point configuration that violate metric domination when three or more deletions are permitted. Jiang~\cite{Jiang26gap} proves, for $K_1\vee(K_3\sqcup K_2)$ with the edge weighting $w$ that puts weight $22$ on the two edges from the apex to the $K_2$, weight $12$ on the edge of the $K_2$, weight $44$ on the three edges from the apex to the $K_3$ and weight $24$ on the three edges of the $K_3$, that $729/4=L(G,w)\le\tau(G,w)\le3651013/20000<2852354/15625\le B_{\mathrm{PZ}}(G,w)$. Here $\tau(G,w)$ is the exponent of the graph tensor with an $n^{w_e}$-dimensional wire on each edge $e$, and $B_{\mathrm{PZ}}(G,w)$ is the weighted bound of~\cite{WCLG26}. The witness for the last inequality lies in an $\ell_2$ product of two tripods, a CAT(0) space, so for this weighting even $\kappa$ exceeds the exponent itself. That is more than Theorem~\ref{gr:thm:Kfalse} claims for its graph, which is unweighted and has seven vertices; there only $\kappa>L$ is shown. By Theorem~\ref{gr:thm:six} no connected unweighted graph on at most six vertices has $\kappa>L$.

\subsection{Random graphs and clique decompositions}\label{gr:subsec:expanders}
For every graph the exponent satisfies $|E|/2\le\maxcut(G)\le\tau(G)\le|E|$: a uniformly random cut contains half of the edges in expectation, and Section~\ref{gr:subsec:setup} gives the other two inequalities. Christandl, Vrana and Zuiddam asked whether $\tau(G)$ always equals the flattening bound $\maxcut(G)$~\cite{CVZ19graph}. Under~\ref{H:rect}, it does not for odd complete graphs~\cite{WCLG26,gr:Pok26}, but under~\ref{H:field} Zhou's bound $\tau(K_N)\le N^2/4$~\cite{gr:Zhou26} (Theorem~\ref{thm:H14-main}) gives $\tau(K_N)/\maxcut(K_N)\to1$. This subsection treats dense random graphs, graphs whose edges split into equal cliques compatibly with a colouring, the line graph of the Petersen graph, and graphs whose edges split into triangles, among them the line graphs of all cubic graphs. Much of the semidefinite material below is due to Zhou~\cite{gr:Zhou26,Zhou26b}, as indicated.

\emph{Clique covers.} A \emph{fractional clique cover} of $G$ assigns weights $w_K\ge0$ to the cliques $K$ of $G$ so that $\sum_{K\ni e}w_K\ge1$ for every edge $e$, the sum over the cliques that contain both ends of~$e$.

\begin{lemma}\label{gr:lem:cliquecover}
Let $w$ be a fractional clique cover of $G$. Every pseudometric $d$ on $V$ satisfies $\sum_Ed\le\bigl(\sum_Kw_K|K|^2/4\bigr)\Cq(d)$. Hence $\kappa_m(G)\le\sum_Kw_K|K|^2/4$.
\end{lemma}

\begin{proof}
For a clique $K$, the probability vector that is uniform on $K$ gives
\[
\Cq(d)\ge\frac2{|K|^2}\sum_{u\ne v\in K}d(u,v)=\frac4{|K|^2}\sum_{e\subseteq K}d(e).
\]
Since $d\ge0$, $\sum_Ed\le\sum_Kw_K\sum_{e\subseteq K}d(e)\le\sum_Kw_K\frac{|K|^2}4\Cq(d)$.
\end{proof}

Covering arguments for graph tensors go back to~\cite{CVZ19graph}. Lemma~\ref{gr:lem:cliquecover} is the special case of Zhou's completely positive covering bound~\cite[Section~5.2]{gr:Zhou26} in which every factor is a multiple of the indicator vector of a clique. For $G=K_N$, covered by itself, it gives $\kappa_m(K_N)\le N^2/4$. For dense random graphs, the cover by all cliques of a fixed size with equal weights is nearly optimal. We write $G(n,p)$ for the random graph on $n$ vertices whose edges are present independently with probability~$p$.

\begin{proposition}\label{gr:thm:random}
Fix $p\in(0,1)$ and $\eta>0$, and let $G=G(n,p)$. With probability tending to $1$ as $n\to\infty$,
\[
\tfrac12|E|\le\maxcut(G)\le\tau(G)\le\kappa_m(G)\le\bigl(\tfrac12+\eta\bigr)|E|,
\]
where the third inequality assumes~\ref{H:field} and the others assume nothing. In particular, assuming~\ref{H:field}, $\tau(G(n,p))/|E|\to1/2$ and $\tau(G(n,p))/\maxcut(G(n,p))\to1$ in probability, over every field.
\end{proposition}

\begin{proof}
The first two inequalities hold for every graph, as recalled above, and the third is Proposition~\ref{gr:prop:upper}. For the last, choose $k\ge3$ with $k/(2(k-1))\le\frac12+\frac\eta2$ and then $\varepsilon\in(0,\frac12)$ with $\frac k{2(k-1)}\cdot\frac{1+\varepsilon}{1-\varepsilon}\le\frac12+\eta$. Put $\mu=\binom{n-2}{k-2}p^{\binom k2-1}$. For distinct vertices $u,v$ let $Y_{uv}$ be the number of $(k-2)$-sets $S\subseteq V\setminus\{u,v\}$ such that every pair in $S\cup\{u,v\}$ other than $uv$ is an edge; for an edge $e=uv$ it is the number $X_e$ of $k$-cliques containing~$e$. It is a function of the $\binom n2-1$ independent indicators of the pairs other than~$uv$, and its mean is $\mu$, since $2(k-2)+\binom{k-2}2=\binom k2-1$. Changing the indicator of a pair that contains $u$ or $v$ changes $Y_{uv}$ by at most $\binom{n-3}{k-3}\le n^{k-3}$, and changing that of any other pair changes it by at most $\binom{n-4}{k-4}\le n^{k-4}$, so the squares of these bounds sum to at most $2n\cdot n^{2k-6}+n^2\cdot n^{2k-8}\le3n^{2k-5}$. Since $\mu\ge c'n^{k-2}$ with $c'=c'(p,k)>0$, the bounded differences inequality~\cite{gr:McDiarmid89} gives $\Pr(|Y_{uv}-\mu|>\varepsilon\mu)\le2\exp(-c\,n)$ for a constant $c=c(p,k,\varepsilon)>0$ and all large $n$, and a union bound over the $\binom n2$ pairs shows that, with probability tending to $1$, every edge lies in at least $(1-\varepsilon)\mu>0$ and at most $(1+\varepsilon)\mu$ cliques of size~$k$. Give every $k$-clique the weight $1/((1-\varepsilon)\mu)$. This is a fractional clique cover. Its total weight is $\sum_eX_e\big/\bigl(\binom k2(1-\varepsilon)\mu\bigr)\le\frac{1+\varepsilon}{1-\varepsilon}|E|\big/\binom k2$. Lemma~\ref{gr:lem:cliquecover} gives $\kappa_m(G)\le\frac{k^2}4\cdot\frac{1+\varepsilon}{1-\varepsilon}\cdot\frac{|E|}{\binom k2}=\frac k{2(k-1)}\cdot\frac{1+\varepsilon}{1-\varepsilon}|E|\le(\frac12+\eta)|E|$.
\end{proof}

So, under~\ref{H:field}, the question of Christandl, Vrana and Zuiddam has a positive answer to first order for dense random graphs. The second-order behaviour is open: Proposition~\ref{gr:thm:random} bounds $\tau(G)-|E|/2$ only by $o(|E|)$, whereas Remark~\ref{gr:cor:negtype} below would give $O(n^{3/2})$ under its hypothesis.

\emph{Prices of negative type.} A pseudometric $d$ on a finite set $V$ is of \emph{negative type} if
\[
\sum_{u,v\in V}a_ua_vd(u,v)\le0\qquad\text{for every }a\in\R^V\text{ with }\textstyle\sum_ua_u=0.
\]
By Schoenberg's theorem this holds exactly when there are points $x_u$, $u\in V$, in a Euclidean space with $d(u,v)=\|x_u-x_v\|^2$~\cite{gr:Schoenberg38,gr:DL97}. Euclidean distances and the pseudometrics of $L_1$, such as all metric trees and all nonnegative combinations of cut pseudometrics, are of negative type~\cite{gr:DL97}. In particular, the configurations of Lemma~\ref{gr:lem:tripod} are of negative type. Let
\[
\mathrm{SDP}(G)=\max\Bigl\{\sum_{uv\in E}\frac{1-\langle y_u,y_v\rangle}2:\ y_u\in\R^V,\ \|y_u\|=1\Bigr\}
\]
be the semidefinite relaxation of the maximum cut~\cite{gr:GW95}, and let $\lambda_{\min}(G)$ be the smallest eigenvalue of the adjacency matrix $A_G$ of $G$.

\begin{theorem}\label{gr:thm:negtype}
Every pseudometric $d$ of negative type on $V$ satisfies $\sum_Ed\le\mathrm{SDP}(G)\,\Cq(d)$. Moreover, $\mathrm{SDP}(G)\le\frac{|E|}2-\frac n4\lambda_{\min}(G)$, where $n=|V|$. If $G$ is $r$-regular, this bound equals $\frac{|E|}2\bigl(1-\frac{\lambda_{\min}(G)}r\bigr)$.
\end{theorem}

\begin{proof}
Write $d(u,v)=\|x_u-x_v\|^2$. For a probability vector $\lambda$ with barycentre $\bar x_\lambda=\sum_u\lambda_ux_u$,
\[
\sum_{u,v}\lambda_u\lambda_vd(u,v)=2\sum_u\lambda_u\|x_u-\bar x_\lambda\|^2=2\min_c\sum_u\lambda_u\|x_u-c\|^2.
\]
The function $(\lambda,c)\mapsto\sum_u\lambda_u\|x_u-c\|^2$ is linear in $\lambda$ on the simplex and convex and continuous in $c$, so by Sion's minimax theorem~\cite{gr:Sion58}
\[
\Cq(d)=4\max_\lambda\min_c\sum_u\lambda_u\|x_u-c\|^2=4\min_c\max_u\|x_u-c\|^2=4R^2,
\]
where $R$ is the radius of the smallest ball containing all $x_u$. If $R=0$ then $d=0$. Otherwise translate so that this ball is centred at~$0$, and put $y_u=x_u/R$, so that $\|y_u\|\le1$. Enlarging the Euclidean space, let $e_u$, $u\in V$, be orthonormal vectors orthogonal to all $y_v$, and put $z_u=y_u+(1-\|y_u\|^2)^{1/2}e_u$. The $z_u$ are unit vectors, their Gram matrix is that of unit vectors in $\R^V$, and $\langle z_u,z_v\rangle=\langle y_u,y_v\rangle$ for $u\ne v$, so that $\|z_u-z_v\|^2=2-2\langle y_u,y_v\rangle\ge\|y_u-y_v\|^2$. Hence
\[
\sum_Ed=R^2\sum_{uv\in E}\|y_u-y_v\|^2\le R^2\sum_{uv\in E}\|z_u-z_v\|^2\le4R^2\,\mathrm{SDP}(G)=\mathrm{SDP}(G)\,\Cq(d).
\]
For the second assertion, let $Y$ be the Gram matrix of unit vectors $y_u$. Since $Y$ is positive semidefinite,
\[
\sum_{uv\in E}\langle y_u,y_v\rangle=\tfrac12\operatorname{tr}(A_GY)\ge\tfrac12\lambda_{\min}(G)\operatorname{tr}Y=\tfrac n2\lambda_{\min}(G),
\]
so $\sum_E(1-\langle y_u,y_v\rangle)/2\le\frac{|E|}2-\frac n4\lambda_{\min}(G)$. If $G$ is $r$-regular, then $|E|=nr/2$.
\end{proof}

The proof applies verbatim to nonnegative edge weights. By the proof of~\cite[Proposition~5.3]{Zhou26b}, the first assertion in weighted form is equivalent to a decomposition of $J-2d/\Cq(d)$ into a positive semidefinite and an entrywise nonnegative matrix, and for pseudometrics of negative type it also follows from~\cite[Lemma~5.5]{Zhou26b}. The second assertion is a special case of the eigenvalue bound of Delorme and Poljak~\cite{gr:DP93}; for regular graphs it is the bound of Mohar and Poljak~\cite{gr:MP90}, and it appears in~\cite[Remark~5.14]{gr:Zhou26}. Every cut pseudometric $\delta_S$ with $\emptyset\ne S\ne V$ is of negative type and has $\Cq(\delta_S)=1$, so Theorem~\ref{gr:thm:negtype} contains $\maxcut(G)\le\mathrm{SDP}(G)$. The theorem is tight for $K_N$: the constant pseudometric is of negative type and has $\sum_Ed/\Cq(d)=N^2/4=\mathrm{SDP}(K_N)$~\cite[Proposition~5.13 and Remark~5.14]{gr:Zhou26}. Since the configurations of Lemma~\ref{gr:lem:tripod} are of negative type, $L(G)\le\mathrm{SDP}(G)$ for every graph~$G$.

\begin{remark}[Expanders]\label{gr:cor:negtype}
Let $\kk$ be a field and suppose that $\tau(G)\le\mathrm{SDP}(G)$ over $\kk$, as Zhou asks for every graph~\cite{gr:Zhou26}, where the bounds by $\alpha_{\mathrm{GW}}$ below are also noted (see also~\cite[Problem~8.1]{Zhou26b}). Then $\maxcut(G)\le\tau(G)\le\maxcut(G)/\alpha_{\mathrm{GW}}$, since $\mathrm{SDP}(G)\le\maxcut(G)/\alpha_{\mathrm{GW}}$ with $\alpha_{\mathrm{GW}}=0.87856\ldots$ by the analysis of random-hyperplane rounding~\cite{gr:GW95}, and $\tau(G)\le\frac{|E|}2-\frac n4\lambda_{\min}(G)$ by Theorem~\ref{gr:thm:negtype}. In particular, if $G$ is $r$-regular and its adjacency eigenvalues other than $r$ lie in $[-\sigma,\sigma]$, then $\frac12|E|\le\tau(G)\le\frac12\bigl(1+\frac\sigma r\bigr)|E|$. The hypothesis $\tau(G)\le\mathrm{SDP}(G)$ holds in the following cases, among others: (i) under~\ref{H:field}, whenever the wire prices over $\kk$ of all spectral points on $V$ are of negative type, by Theorem~\ref{gr:thm:zhou}, Theorem~\ref{gr:thm:negtype} and~\eqref{gr:eq:tau}; (ii) under the hypotheses of Proposition~\ref{gr:prop:upper}, for every graph with at most seven vertices~\cite[Theorem~5.6]{Zhou26b}, which rests on Ercan's theorem that Ptolemaic metric spaces with at most six points are of negative type~\cite[Theorem~9.1]{gr:Erc26}; (iii) under the hypotheses of Proposition~\ref{gr:prop:upper}, whenever $\kappa(G)=L(G)$, since then $\tau(G)\le\kappa(G)=L(G)\le\mathrm{SDP}(G)$ by Proposition~\ref{gr:prop:upper}, for instance for $\Cb{2m+1}$ with $2\le m\le7$ (Theorems~\ref{gr:thm:six}(i) and~\ref{gr:thm:cbar}(i)); and (iv) under~\ref{H:field}, for every graph that becomes bipartite after deleting at most two edges~\cite[Proposition~33]{WCLG26}. For $G=G(n,p)$ with fixed $p$, the bound $\frac{|E|}2-\frac n4\lambda_{\min}(G)$ is $|E|/2+O(n^{3/2})$ with high probability~\cite{gr:FK81}. Nonbipartite Ramanujan graphs, with $\sigma=2\sqrt{r-1}$, exist with degree $r=q+1$ for every prime $q\equiv1\pmod4$ and arbitrarily many vertices~\cite{gr:LPS88}, and for every fixed $r\ge3$ random $r$-regular graphs have $\sigma\le2\sqrt{r-1}+o(1)$ with high probability~\cite{gr:Friedman08}; if the hypothesis holds for them, they satisfy $\tau(G)=(\frac12+O(r^{-1/2}))|E|$. Without it we know no such bound for sparse graphs. They have no large cliques, and Zhou's metric bound satisfies $\kappa_m(G)\ge\frac23|E|$ for every triangle-free graph~$G$~\cite[Remark~5.14]{gr:Zhou26}. Zhou compares this with the bound on $\mathrm{SDP}(G)$ for the nonbipartite Lubotzky--Phillips--Sarnak graphs of degree~$38$, which have arbitrarily large girth (loc.\ cit.). The same comparison works for every degree $r\ge35$ and girth at least four: then $\frac23|E|>\frac12(1+\frac{2\sqrt{r-1}}r)|E|$, since $r^2-36r+36>0$. In particular, Theorem~\ref{gr:thm:negtype} fails for general pseudometrics.
\end{remark}

\emph{Rainbow decompositions.} Let $H$ be a graph. An \emph{$H$-rainbow decomposition} of a graph $G$ consists of subgraphs $H_1,\dots,H_t$ of $G$, each isomorphic to $H$, whose edge sets partition $E(G)$, together with a homomorphism $\varphi\colon G\to H$ whose restriction to each $H_i$ is an isomorphism onto~$H$. For $H=K_s$ this means that $E(G)$ is partitioned into $t$ cliques of size $s$ and that some proper $s$-colouring of $G$ gives the $s$ vertices of every one of these cliques distinct colours.

\begin{proposition}\label{gr:prop:rainbow}
If $G$ has an $H$-rainbow decomposition with $t$ parts, then $\tau(G)=t\,\tau(H)$ over every field.
\end{proposition}

\begin{proof}
As tensors on the party set $V(G)$, $T(G,n)$ is the tensor product of the tensors $T(H_i,n)$, each extended by one-dimensional factors at the parties outside $V(H_i)$. Asymptotic rank is submultiplicative under this product and does not change under the extensions, so $n^{\tau(G)}\le\prod_in^{\tau(H_i)}=n^{t\tau(H)}$.
Conversely, group the parties of $G$ along the fibres of $\varphi$. Grouping parties does not increase rank, and it commutes with tensor powers, so it does not increase asymptotic rank. The grouped tensor is $\bigotimes_{ab\in E(G)}E_{\varphi(a)\varphi(b)}(n)$, a tensor on the party set $V(H)$. Since $\varphi$ is a homomorphism, $\varphi(a)\varphi(b)$ is an edge of $H$ for every edge $ab$ of $G$. Each edge $xy$ of $H$ is the image of exactly one edge of each $H_i$, hence of exactly $t$ edges of $G$, and $E_{xy}(n)^{\otimes t}\cong E_{xy}(n^t)$. Hence the grouped tensor is $T(H,n^t)$, and $n^{\tau(G)}\ge(n^t)^{\tau(H)}$ by~\eqref{gr:eq:tau}, since $\tau(H)$ does not depend on the edge dimension.
\end{proof}

The lower bound is the grouping argument by which Zhou proves his identity for independent blowups~\cite[Proposition~6.9]{gr:Zhou26}. For cliques the lower bound only needs a weaker structure. The \emph{profile} of a set $Q\subseteq V$ under a map $\pi\colon V\to\{1,2,3\}$ is the triple $(|Q\cap\pi^{-1}(1)|,|Q\cap\pi^{-1}(2)|,|Q\cap\pi^{-1}(3)|)$. For $s\ge2$, call a profile $(k_1,k_2,k_3)$ with $k_1+k_2+k_3=s$ \emph{balanced} if either $s$ is odd and $k_i<s/2$ for $i=1,2,3$, or $s$ is even and the profile is a permutation of $(s/2,s/2,0)$.

\begin{corollary}\label{gr:cor:rainbow}
Let $s\ge2$, let $E(G)$ be partitioned into $t$ cliques of size $s$, and suppose that some $\pi\colon V\to\{1,2,3\}$ gives all of these cliques the same balanced profile. This holds, for example, if $G$ has a $K_s$-rainbow decomposition with these cliques. Then
\[
L(G)=\kappa(G)=\kappa_P(G)=\kappa_m(G)=\mathrm{SDP}(G)=\tfrac{t s^2}4.
\]
Assuming~\ref{H:field}, and for odd $s$ also~\ref{H:rect}, $\tau(G)=ts^2/4$ over every field.
\end{corollary}

\begin{proof}
Lemma~\ref{gr:lem:cliquecover}, applied to the $t$ cliques with weight~$1$, gives $\kappa_m(G)\le ts^2/4$. We have $L(G)\le\kappa(G)$ by Lemma~\ref{gr:lem:tripod}, and $\kappa(G)\le\kappa_P(G)\le\kappa_m(G)$ (Section~\ref{gr:subsec:setup}). For unit vectors $y_u$ and a clique $Q$ of size $s$,
\[
\sum_{\{u,v\}\subseteq Q}\frac{1-\langle y_u,y_v\rangle}2=\frac{s^2-\|\sum_{u\in Q}y_u\|^2}4\le\frac{s^2}4,
\]
so $\mathrm{SDP}(G)\le ts^2/4$. Moreover $L(G)\le\mathrm{SDP}(G)$ by the remark after Theorem~\ref{gr:thm:negtype}. It remains to show $L(G)\ge ts^2/4$.
Let $(k_1,k_2,k_3)$ be the common profile. Each clique contributes $k_ik_j$ edges between the classes $i$ and $j$ of $\pi$, so $w(\pi)=t\,(k_1k_2,k_1k_3,k_2k_3)$. Since $\omega$ is homogeneous of degree one, $L(G)\ge t\,\omega(k_1k_2,k_1k_3,k_2k_3)$. If $s$ is even, $\omega(s^2/4,0,0)=s^2/4$ by the second case of Definition~\ref{gr:def:L}. If $s$ is odd, order the profile so that $k_1\le k_2\le k_3$; all $k_i$ are positive because $k_3<s/2$. The weights in decreasing order are $a=k_2k_3$, $b=k_1k_3$, $c=k_1k_2$, and $(a+b)c-ab=k_1k_2k_3(k_1+k_2-k_3)>0$. Since $xy+yz+zx=k_1k_2k_3\,s$ and $xyz=(k_1k_2k_3)^2$ for these weights, the first case gives $\omega=s^2/4$.

Given a $K_s$-rainbow decomposition with colouring $\chi$, take $\pi=\chi$ followed by a map from the $s$ colours to $\{1,2,3\}$ with fibres of sizes $s/2,s/2,0$ if $s$ is even and $m,m,1$ if $s=2m+1$. Every clique then has this balanced profile.
Under~\ref{H:field}, Proposition~\ref{gr:prop:upper} gives $\tau(G)\le\kappa_m(G)=ts^2/4$. Under~\ref{H:rect}, Proposition~\ref{gr:prop:lower} gives $\tau(G)\ge L(G)=ts^2/4$. For even $s$ no assumption is needed for the lower bound, since then the profile $(s/2,s/2,0)$ defines a cut of size $ts^2/4$, so $\maxcut(G)=L(G)$.
\end{proof}

Thus, under~\ref{H:field}, the inequality $\tau(G)\le\mathrm{SDP}(G)$ asked about in~\cite{gr:Zhou26,Zhou26b} holds for these graphs, with equality if $s$ is even or if~\ref{H:rect} is also assumed. Under~\ref{H:rect}, whenever $s$ is odd, $\tau(G)-\maxcut(G)\ge t/4$, because each clique contributes at most $\maxcut(K_s)=(s^2-1)/4$ edges to a cut. In the following examples the values of $\tau$ assume~\ref{H:field}, and also~\ref{H:rect} when the clique size is odd and where stated.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{gr:item:paley} \emph{Paley graphs of square order.} Let $q=r^2$ with $r$ an odd prime power, and let $P_q$ be the graph on $\mathbb F_q$ in which $x\ne y$ are adjacent when $x-y$ is a square. Every element of $\mathbb F_r^\times$ is a square in $\mathbb F_q$, since $(q-1)/(r-1)=r+1$ is even. Therefore each line $b+a\mathbb F_r$ with $a$ a nonzero square is a clique, and these $t=r(r+1)/2$ lines partition $E(P_q)$. For a non-square $\beta$, the $r$ cosets of $\beta\mathbb F_r$ are independent sets, and each of them meets every such line exactly once. Hence
\begin{gather*}
\tau(P_q)=\mathrm{SDP}(P_q)=\frac{r^3(r+1)}8=\frac{q^2+q^{3/2}}8,\\
\maxcut(P_q)=\frac{r(r+1)(r^2-1)}8=\tau(P_q)-\frac{q+\sqrt q}8.
\end{gather*}
The cut is attained by $\{x:\psi(x)\in U\}$, where $\psi\colon\mathbb F_q\to\mathbb F_r$ is $\mathbb F_r$-linear with kernel $\beta\mathbb F_r$ and $|U|=(r-1)/2$. It splits every line into $(r-1)/2$ and $(r+1)/2$ points, which is optimal for $K_r$. For $q=9$ this is the rook's graph $K_3\square K_3$, with $\tau=27/2$.
\item\label{gr:item:latin} \emph{Latin square graphs.} Take a net of order $\ell$ with $h+1$ parallel classes, that is, $\ell^2$ points and $h+1$ classes of $\ell$ disjoint lines with $\ell$ points each, two lines of different classes meeting in exactly one point; for instance the affine plane over $\mathbb F_\ell$ for a prime power $\ell$ and $h\le\ell$. Join two points if they lie on a common line of one of the first $h$ classes. The $t=h\ell$ lines of these classes partition the edges, and the lines of the last class serve as colour classes. So the graph has $\tau=h\ell^3/4$. The Paley graphs in~\ref{gr:item:paley} are the case $\ell=r$, $h=(r+1)/2$.
\item\label{gr:item:line} \emph{Line graphs.} Let $X$ be an $r$-regular graph with $r\ge2$, and let $\Lambda(X)$ be its line graph. The stars at the vertices of $X$ are cliques of size $r$ that partition $E(\Lambda(X))$. A map $E(X)\to\{1,2,3\}$ gives every star the same balanced profile in each of the following cases.
\begin{itemize}
\item $X$ is of class one, that is, it has chromatic index $r$: compose a proper $r$-edge-colouring with a map from the colours to $\{1,2,3\}$ as in the proof above.
\item $r$ is even and every component of $X$ has an even number of edges: alternate two colours along an Euler circuit of each component. This holds for every $X$ if $r\equiv0\pmod4$.
\item $r\equiv1\pmod4$, $r\ge5$, and $X$ has a perfect matching $M$: by Petersen's $2$-factor theorem, $X-M$ is the union of $(r-1)/2$ edge-disjoint $2$-factors. Give $M$ one colour and half of the $2$-factors each of the other two colours. This yields the profile $(1,\frac{r-1}2,\frac{r-1}2)$.
\item $r\equiv3\pmod4$, $r\ge7$, and $X$ has a $3$-factor: similarly, with profile $(3,\frac{r-3}2,\frac{r-3}2)$.
\end{itemize}
In each case $\tau(\Lambda(X))=|V(X)|\,r^2/4$. Let $r\equiv2\pmod4$ with $r\ge6$. By Petersen's $2$-factor theorem, every $r$-regular graph $X$ is the union of $r/2$ edge-disjoint $2$-factors. Give each colour at most $(r-2)/4$ of them; this is possible since $3(r-2)/4\ge r/2$. Every star then gets the same profile, with entries positive and less than $r/2$ (Wang~\cite{Wan26b}). This profile is not balanced in the sense above, but the proof of Corollary~\ref{gr:cor:rainbow} for odd $s$ uses only $k_i<s/2$. So $L(\Lambda(X))$, $\kappa$, $\kappa_P$, $\kappa_m$ and $\mathrm{SDP}$ again equal $|V(X)|\,r^2/4$, and $\tau(\Lambda(X))=|V(X)|\,r^2/4$ under~\ref{H:field} and~\ref{H:rect}. If a component of $X$ has an odd number of edges, a parity count at its vertices gives $\maxcut(\Lambda(X))<|V(X)|\,r^2/4$~\cite{Wan26b}, so this argument then needs~\ref{H:rect}. The cases above include the line graphs of all regular bipartite graphs, for example the rook's graphs $K_\ell\square K_\ell$, and $\Lambda(K_\ell)$ for every $\ell\ge4$, the case $\ell\equiv3\pmod4$ by the argument just given. For every $r\ge4$ it also includes graphs of class two: $K_{r+1}$ if $r\equiv0\pmod4$; two copies of $K_{r+1}$ minus an edge, joined by two edges between the ends of the removed edges, if $r\equiv2\pmod4$; and, for odd $r\ge5$, two copies of $K_{r+2}$ minus a path with three vertices and $(r-1)/2$ further disjoint edges, joined by an edge between the middle vertices of the two paths. Each colour class of an $r$-edge-colouring of one of these graphs would be a perfect matching. There is none in $K_{r+1}$, and in the other two graphs it would contain an odd number of the edges between the two halves, which have odd order, so the $r\ge4$ pairwise disjoint colour classes would each need one of at most two such edges. The first two graphs have an even number of edges in each component. The third has a perfect matching containing the edge between the halves, by Dirac's theorem on each half minus its middle vertex, and so, by Petersen's $2$-factor theorem applied to the rest, also a $3$-factor.
For cubic $X$ the only balanced profile is $(1,1,1)$. Conversely, $L(\Lambda(X))=\frac94|V(X)|$ holds only if $X$ is of class one. Indeed, by Lemma~\ref{gr:lem:tripod} a map $\pi$ attaining $L(\Lambda(X))$ gives a configuration $d$ on at most three points with $\sum_Ed=L(\Lambda(X))\,\Cq(d)>0$. The uniform vector on a star $Q$ gives $\sum_{e\subseteq Q}d(e)\le\frac94\Cq(d)$. Summing over the $|V(X)|$ stars, which partition the edges, and using $L(\Lambda(X))=\frac94|V(X)|$, equality holds for every star. Then the uniform vector on $Q$ maximizes $\sum_{u,v}\lambda_u\lambda_vd(u,v)$, so the three sums $\sum_{v\in Q}d(u,v)$, $u\in Q$, agree and $Q$ is equilateral with positive side. Then its three vertices lie at three distinct points, so its profile is $(1,1,1)$. As this holds for every star, $\pi$ is a proper $3$-edge-colouring of $X$.
\item\label{gr:item:johnson} \emph{Johnson graphs.} Let $J(v,3)$ be the graph on the $3$-subsets of a $v$-set, two subsets adjacent if they share two elements. The cliques formed by the $3$-subsets containing a fixed pair partition the edges into $t=\binom v2$ cliques of size $v-2$. A rainbow colouring with $v-2$ colours is exactly a partition of all $3$-subsets into $v-2$ Steiner triple systems, a large set. Large sets exist for every $v\equiv1,3\pmod 6$ with $v\ge9$~\cite{gr:Lu83,gr:Lu84,gr:Teirlinck91}. Hence $\tau(J(v,3))=\mathrm{SDP}(J(v,3))=\binom v2(v-2)^2/4$ for these $v$. For $v=6$ and every $v\ge9$, Wang splits the designs of a large set of simple $2$-$(v,3,\lambda)$ designs, whose existence he takes from the design-theory literature, into three colour classes. Every clique then gets the same profile, with all entries at most $(v-2)/2$~\cite{Wan26b}. For odd $v$ and for $v\equiv2\pmod4$ this profile is balanced. For $v\equiv0\pmod4$ its entries are positive and less than $(v-2)/2$, and the proof of Corollary~\ref{gr:cor:rainbow} for odd $s$ applies. Hence $\tau(J(v,3))=\mathrm{SDP}(J(v,3))=\binom v2(v-2)^2/4$ also for these $v$. This uses~\ref{H:rect} when $v$ is odd or $v\equiv0\pmod4$; for those $v$ Wang shows $\maxcut(J(v,3))<\binom v2(v-2)^2/4$. For $v\in\{4,5,7,8\}$ he shows $L(J(v,3))<\binom v2(v-2)^2/4$~\cite{Wan26b}; for $v=7$ this also follows from Theorem~\ref{gr:thm:j73full}.
\end{enumerate}
The complete multipartite graph with $s$ parts of size $\ell$ is a further example whenever a transversal design $\mathrm{TD}(s,\ell)$, equivalently a set of $s-2$ mutually orthogonal Latin squares of order $\ell$, exists. Its exponent $(s\ell)^2/4$ is known in general~\cite{Jiang26cut}.

For a cubic graph $X$, under~\ref{H:field}, Lemma~\ref{gr:lem:cliquecover}, applied to the stars, and Proposition~\ref{gr:prop:upper} give $\tau(\Lambda(X))\le\kappa_m(\Lambda(X))\le\frac94|V(X)|$. Under~\ref{H:field} and~\ref{H:rect}, item~\ref{gr:item:line} shows that equality holds throughout when $X$ is of class one. Moreover, $L(\Lambda(X))=\frac94|V(X)|$ only in that case. The Petersen graph $P$ is not $3$-edge-colourable.

\begin{proposition}\label{gr:prop:petersen}
Let $P$ be the Petersen graph. Then $\kappa_P(\Lambda(P))<\frac{45}2=\kappa_m(\Lambda(P))$. Consequently, assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}, $\tau(\Lambda(P))<\frac{45}2=\frac94|V(P)|$ over every field. On the other hand $L(\Lambda(P))=\frac{64}3$, so $\tau(\Lambda(P))\ge\frac{64}3$ assuming~\ref{H:rect}. The value of $L(\Lambda(P))$ is checked by computer.
\end{proposition}

\begin{proof}
Write $\Lambda=\Lambda(P)$. It has $15$ vertices and $30$ edges and is $4$-regular. Its triangles are the $10$ stars of $P$, and each edge of $\Lambda$ lies in exactly one of them, since $P$ is triangle-free. Two vertices of $\Lambda$ at distance~$2$ have exactly one common neighbour, since $P$ has girth~$5$. For a pseudometric $d$ on $V(\Lambda)$ let $D=(d(u,v))_{u,v}$.

\emph{The value of $\kappa_m$.} Lemma~\ref{gr:lem:cliquecover}, applied to the stars, gives $\kappa_m(\Lambda)\le45/2$. Let $A$, $A_2$, $A_3$ be the adjacency matrices of $\Lambda$ for distances $1$, $2$, $3$. Then $A^2=4I+A+A_2$ and $A_3=J-I-A-A_2$, and $A$ has the eigenvalues $4,2,-1,-2$, the all-ones vector spanning the eigenspace of~$4$. Let $\Pi$ be the orthogonal projection onto the eigenspace of $-2$, which has dimension~$5$. The matrix $\frac43I-\frac23A+\frac13A_2-\frac23A_3$ equals $(A-2I)(A+I)-\frac23J$. It vanishes on the eigenspaces of $4$, $2$ and $-1$ and is $4$ on that of $-2$, so it equals $4\Pi$. Now let $d'=3/4$ on the edges of $\Lambda$ and on the pairs at distance~$3$, and $d'=3/8$ on the pairs at distance~$2$. This is a metric with $\sum_{E(\Lambda)}d'=45/2$, and
\[
J-2D'=I-\tfrac12A+\tfrac14A_2-\tfrac12A_3=3\Pi
\]
is positive semidefinite. Hence $d'$ is of negative type and $\Cq(d')\le1$, and $\kappa_m(\Lambda)=45/2$.

\emph{Attainment.} The ratio $\sum_Ed/\Cq(d)$ is invariant under scaling. The uniform probability vector on $\{u,v\}$ gives $d(u,v)\le\Cq(d)$. Thus the Ptolemaic pseudometrics with $\Cq(d)=1$ form a closed and bounded set, and $\kappa_P(\Lambda)$ is attained. Suppose that a Ptolemaic pseudometric $d$ with $\Cq(d)=1$ has $\sum_{E(\Lambda)}d=45/2$; we derive a contradiction.

\emph{Stars.} The uniform vector on a star $Q$ gives $\sum_{e\subseteq Q}d(e)\le\frac94\Cq(d)=\frac94$. Summing over the $10$ stars, equality holds for each of them. Therefore the uniform vector on $Q$ maximizes $\sum_{u,v}\lambda_u\lambda_vd(u,v)$. On the face of $Q$ this forces the three entries of $D\lambda$ indexed by $Q$ to agree, so every star is equilateral with side $3/4$, that is, $d=3/4$ on every edge of $\Lambda$.

\emph{Bowties.} For a vertex $x$ of $\Lambda$, let $\lambda$ give mass $1/3$ to $x$ and $1/6$ to each of its four neighbours. These neighbours form two adjacent pairs $\{a,b\}$ and $\{c,e\}$, one in each star through $x$, and four non-adjacent pairs $ac,ae,bc,be$, the \emph{cross pairs} at~$x$. Then
\[
1=\Cq(d)\ge2\sum_{u,v}\lambda_u\lambda_vd(u,v)=\frac56+\frac19\,\sigma_x,
\]
where $\sigma_x$ is the sum of $d$ over the cross pairs at~$x$. So $\sigma_x\le3/2$. Every pair at distance~$2$ in $\Lambda$ is a cross pair at its unique common neighbour, and at no other vertex. Summing over the $15$ vertices, the sum $\Sigma_2$ of $d$ over the $60$ pairs at distance~$2$ satisfies $\Sigma_2\le45/2$.

\emph{Triangle inequalities.} For an edge $yy'$ of $\Lambda$ and a vertex $w$ at distance $2$ from both $y$ and $y'$, we have $d(y,w)+d(w,y')\ge d(y,y')=3/4$. There are $4$ such $w$ for each of the $30$ edges, and each pair at distance~$2$ occurs in exactly $4$ of these $120$ inequalities. Summing them gives $4\,\Sigma_2\ge120\cdot\frac34$, so $\Sigma_2\ge45/2$. Hence $\Sigma_2=45/2$, and all $120$ triangle inequalities and all $15$ bowtie inequalities hold with equality.
The equalities force $d=3/8$ on every pair at distance~$2$. The edges $e_0,\dots,e_4$ of a pentagon of $P$ induce a $5$-cycle in $\Lambda$, and $e_{i+3}$ is at distance $2$ from both $e_i$ and $e_{i+1}$ (indices mod~$5$). Hence $d(e_i,e_{i+3})+d(e_{i+1},e_{i+3})=3/4$ for all~$i$. This is an odd cycle of equations in the five values $d(e_j,e_{j+2})$, so all five are $3/8$. Every pair at distance~$2$ consists of two non-consecutive edges of a pentagon of $P$, since any two non-adjacent vertices of $P$ have exactly one common neighbour and $P$ has girth~$5$. As a check, the $120$ equations alone have rank $60$ in exact arithmetic.

\emph{Ptolemy.} Let $x$, $a,b$ and $c,e$ be as in the bowtie step. Then $ab$ and $ce$ are edges of $\Lambda$, and $ac,ae,bc,be$ are at distance~$2$. Ptolemy's inequality for the four points requires
\[
d(a,b)\,d(c,e)\le d(a,c)\,d(b,e)+d(a,e)\,d(b,c),\qquad\text{that is,}\qquad\tfrac9{16}\le\tfrac9{64}+\tfrac9{64},
\]
which is false. Thus $\kappa_P(\Lambda)<45/2$.

The second assertion follows from Proposition~\ref{gr:prop:upper}, since $\tau\le\kappa\le\kappa_P$. The value $L(\Lambda)=64/3$ was found by exhaustive search over the $3^{15}$ maps $V(\Lambda)\to\{1,2,3\}$, with $\omega$ evaluated exactly. It is attained only at the permutations of $w=(12,8,8)$, the next value being $169/8$. The lower bound is Proposition~\ref{gr:prop:lower}; here $\maxcut(\Lambda)=20<64/3$.
\end{proof}

The proof gives no explicit gap; Theorem~\ref{gr:thm:colour} below gives $45/2-\kappa_P(\Lambda(P))\ge1/20000$, and Lepiarz improved this to $5/32$~\cite{gr:Lep26a} and then to $\kappa_P(\Lambda(P))\le1241/56$~\cite{gr:Lep26b}. In fact $\kappa_P(\Lambda(P))=\kappa(\Lambda(P))=64/3$, by a theorem of Bronder~\cite{Bro26b} (see Section~\ref{gr:subsec:open}). The relaxation by negative type does not see the difference either, since the metric $d'$ of the proof is of negative type; also $\mathrm{SDP}(\Lambda(P))=45/2$, attained by the Gram matrix $3\Pi$, where the upper bound comes from the partition of $E(\Lambda(P))$ into the $10$ stars, as in the proof of Corollary~\ref{gr:cor:rainbow}. Therefore neither the triangle inequality nor negative type suffices, while Ptolemy's four-point inequality does. A related argument, Ptolemy's inequality on induced copies of $2K_2$, gives, under the hypotheses of Proposition~\ref{gr:prop:upper}, $\tau(P)=12$ for the Petersen graph itself~\cite{gr:Bronder26}.

Under~\ref{H:field} and~\ref{H:rect}, each $3$-edge-colourable cubic graph $X$ with ten vertices satisfies $\tau(\Lambda(X))=45/2$. So, under the hypotheses of Theorem~\ref{thm:D}, the exponent of the line graph separates $P$ from those graphs, by Proposition~\ref{gr:prop:petersen}. Corollary~\ref{gr:cor:colour} below extends this to all cubic graphs: under the hypotheses of Theorem~\ref{thm:D}, $\tau(\Lambda(X))=\frac94|V(X)|$ exactly when $X$ is $3$-edge-colourable. The Petersen graph is not the only cubic graph of class two on ten vertices. Two copies of $K_4$ with one edge subdivided, joined by an edge between the two subdivision vertices, form another. For it $L(\Lambda(X))=64/3$ as well, by the same search. Under the hypotheses of Proposition~\ref{gr:prop:upper}, Corollary~\ref{gr:cor:colour} below gives $\tau(\Lambda(X))<45/2$.

\emph{Triangle decompositions and $3$-colourability.} The argument of Proposition~\ref{gr:prop:petersen} has a local form. It applies to every graph whose edges split into triangles, including the line graphs of all cubic graphs.

\begin{theorem}\label{gr:thm:colour}
Let $G$ be a graph whose edge set is partitioned into $t\ge1$ triangles. Then $L(G)\le\kappa(G)\le\kappa_P(G)\le\kappa_m(G)\le\frac94t$, and the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ is $3$-colourable;
\item $L(G)=\frac94t$;
\item $\kappa(G)=\frac94t$;
\item $\kappa_P(G)=\frac94t$.
\end{enumerate}
If $G$ is not $3$-colourable, then $\kappa_P(G)\le\frac94t-\frac1{200t^2}$.
\end{theorem}

\begin{proof}
As in the proof of Corollary~\ref{gr:cor:rainbow}, now with the $t$ triangles, $L(G)\le\kappa(G)\le\kappa_P(G)\le\kappa_m(G)\le\frac94t$. A proper $3$-colouring $\pi$ makes every triangle of the partition rainbow, so $w(\pi)=(t,t,t)$ and $L(G)\ge\omega(t,t,t)=\frac94t$. Hence (i) implies (ii), (ii) implies (iii), and (iii) implies (iv). It remains to prove the last assertion, which also shows that (iv) implies (i).

Let $d\ne0$ be a Ptolemaic pseudometric on $V(G)$, scaled so that $\Cq(d)=1$; then $d\le1$, since the uniform vector on two points $u,v$ gives $d(u,v)\le\Cq(d)$. Write $D=(d(u,v))_{u,v}$ and $\varepsilon=\frac94t-\sum_Ed$. For a triangle $Q$ of the partition let $s_Q=\sum_{e\subseteq Q}d(e)$ and $\delta_Q=\frac94-s_Q$. The uniform vector on $Q$ gives $\frac49s_Q\le\Cq(d)$, so $\delta_Q\ge0$, and $\sum_Q\delta_Q=\varepsilon$ since the triangles partition~$E$.

\emph{(a) Sides.} Every side of $Q$ differs from $\frac34$ by at most $\eta_Q=2\sqrt{\delta_Q}+\delta_Q/3$. For $u\in Q$ let $r_u=\sum_{v\in Q}d(u,v)$, let $\bar r$ be the mean of the $r_u$, and let $R=\sum_{u\in Q}(r_u-\bar r)^2$. For $Q=\{u,v,w\}$ we have $r_u-\bar r=(d(u,v)+d(u,w)-2d(v,w))/3=s_Q/3-d(v,w)$, so $|r_u-\bar r|\le\frac23$, and the vector $\lambda=\frac13\mathbf 1_Q+\frac16(r-\bar r)$ on $Q$ is a probability vector. Since the symmetric $3\times3$ matrix $D_Q$ has zero diagonal and entries in $[0,1]$, its eigenvalues are at least $-2$, and
\[
\lambda^{\mathsf T}D\lambda=\tfrac29s_Q+\tfrac19R+\tfrac1{36}(r-\bar r)^{\mathsf T}D_Q(r-\bar r)\ge\tfrac29s_Q+\tfrac1{18}R.
\]
Thus $1\ge2\lambda^{\mathsf T}D\lambda\ge\frac49s_Q+\frac19R$, that is, $R\le4\delta_Q$. Hence every side differs from $s_Q/3=\frac34-\delta_Q/3$ by at most $2\sqrt{\delta_Q}$.

\emph{(b) Bowties.} Let $Q=\{x,a,b\}$ and $Q'=\{x,c,e\}$ be triangles of the partition with a common vertex~$x$; their other vertices are distinct, since $Q$ and $Q'$ have no common edge. Put $A=d(a,b)$, $B=d(c,e)$, $\Delta=\delta_Q+\delta_{Q'}$ and $\sigma=d(a,c)+d(a,e)+d(b,c)+d(b,e)$. The vector with mass $1/3$ at $x$ and $1/6$ at each of $a,b,c,e$ gives
\[
1\ge2\lambda^{\mathsf T}D\lambda=\tfrac29(s_Q+s_{Q'})-\tfrac19(A+B)+\tfrac19\sigma,
\]
that is, $\sigma\le2\Delta+A+B$. By the triangle inequality the numbers $\theta_1=d(a,c)+d(c,b)-A$, $\theta_2=d(a,e)+d(e,b)-A$, $\theta_3=d(c,a)+d(a,e)-B$ and $\theta_4=d(c,b)+d(b,e)-B$ are nonnegative, and $\theta_1+\theta_2+\theta_3+\theta_4=2\sigma-2A-2B\le4\Delta$.

\emph{(c) Ptolemy.} Put $p=d(a,c)$. Then $d(b,c)=A-p+\theta_1$, $d(a,e)=B-p+\theta_3$ and $d(b,e)=A-B+p+\theta_2-\theta_3$. Ptolemy's inequality $d(a,b)\,d(c,e)\le d(a,c)\,d(b,e)+d(a,e)\,d(b,c)$ becomes
\[
2p(B-p)\le p(\theta_2-\theta_3)+(B-p)\theta_1+(A-p)\theta_3+\theta_1\theta_3\le16\Delta+16\Delta^2,
\]
since all distances lie in $[0,1]$. Suppose $B\ge\frac12$. If $p\le B$, the larger of $p$ and $B-p$ is at least $\frac14$, so the smaller is at most $32(\Delta+\Delta^2)$. If $p>B$, then $p-B\le\theta_3\le4\Delta$ because $d(a,e)\ge0$. Let $\eta=\max(\eta_Q,\eta_{Q'})$, so that $|A-B|\le2\eta$ by~(a), and put $\mu=2\eta+32(\Delta+\Delta^2)+4\Delta$. In the case $p\le32(\Delta+\Delta^2)$ we get $d(a,c)\le\mu$ and $d(b,e)\le|A-B|+p+\theta_2\le\mu$. Otherwise $|B-p|\le32(\Delta+\Delta^2)$, and we get $d(a,e)\le|B-p|+\theta_3\le\mu$ and $d(b,c)\le|A-B|+|B-p|+\theta_1\le\mu$. Either way, the vertices $c,e$ of $Q'$ lie within $\mu$ of the vertices $a,b$ of $Q$ in some order.

\emph{(d) Colouring.} Suppose that $\varepsilon<1/(200t^2)$; we show that $G$ is $3$-colourable. Every $\delta_Q$ and every $\Delta$ is at most $\varepsilon$. Thus every $\eta_Q$ is at most $\eta^*=2\sqrt\varepsilon+\varepsilon/3<\frac14$, every $B$ in~(c) is at least $\frac12$, and every $\mu$ in~(c) is at most $\mu^*=2\eta^*+36\varepsilon+32\varepsilon^2$.
Fix a component of $G$ with an edge and a triangle $Q_0=\{z_1,z_2,z_3\}$ of the partition in it. Every vertex of the component lies in a triangle of the partition, and every such triangle is joined to $Q_0$ by a chain of at most $t$ triangles of the partition in which consecutive ones share a vertex. By~(c) and induction along the chain, every vertex of the component lies within $\rho=(t-1)\mu^*$ of some $z_i$. Colour each vertex $v$ of the component by the least $i$ with $d(v,z_i)\le\rho$.
Two adjacent vertices $u,v$ lie in a triangle of the partition, so $d(u,v)\ge\frac34-\eta^*$ by~(a), while equal colours would give $d(u,v)\le2\rho$. With $\gamma=1/200$ and $\varepsilon<\gamma/t^2$,
\[
2\rho=2(t-1)\mu^*\le8\sqrt\gamma-\bigl(8\sqrt\gamma-\tfrac{220}3\gamma-64\gamma^2\bigr)/t<8\sqrt\gamma=\tfrac{2\sqrt2}5<\tfrac34-2\sqrt\gamma-\tfrac\gamma3<\tfrac34-\eta^*,
\]
so the colouring is proper. Colouring all components this way, and isolated vertices arbitrarily, colours $G$. Hence, if $G$ is not $3$-colourable, every Ptolemaic $d$ satisfies $\sum_Ed\le(\frac94t-\frac1{200t^2})\,\Cq(d)$.
\end{proof}

The proof shows more. If a Ptolemaic pseudometric $d$ satisfies $\sum_Ed=\frac94t\,\Cq(d)>0$, then on each component with an edge it is the pullback, along a proper $3$-colouring, of an equilateral triangle with side $\frac34\Cq(d)$. Ptolemy's inequality is used only for the pairing $\{ab\,|\,ce\}$ of each bowtie, and it cannot be dropped. With $d=\frac34$ on the six edges of a bowtie, and the values $p,\frac34-p,\frac34-p,p$ on the cross pairs $ac,bc,ae,be$, one gets a pseudometric with $\Cq(d)=1$ and edge sum $\frac92$ for every $p\in[0,\frac34]$, and it is Ptolemaic only for $p\in\{0,\frac34\}$. This is the mechanism behind $\kappa_m(\Lambda(P))=\frac{45}2$ in Proposition~\ref{gr:prop:petersen}.

\begin{corollary}\label{gr:cor:colour}
Let $X$ be a cubic graph with $n$ vertices. Then $\kappa_P(\Lambda(X))=\frac94n$ if $X$ is $3$-edge-colourable, and $\kappa_P(\Lambda(X))\le\frac94n-\frac1{200n^2}$ otherwise. Consequently, assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}, every cubic graph $X$ of class two satisfies $\tau(\Lambda(X))<\frac94n$. Assuming also~\ref{H:rect}, $\tau(\Lambda(X))=\frac94n$ if and only if $X$ is $3$-edge-colourable.
\end{corollary}

\begin{proof}
The stars at the vertices of $X$ are triangles that partition the edges of $\Lambda(X)$, so $t=n$. A proper $3$-colouring of $\Lambda(X)$ is a proper $3$-edge-colouring of $X$. Apply Theorem~\ref{gr:thm:colour}, together with Proposition~\ref{gr:prop:upper} ($\tau\le\kappa$) and the chain of the theorem ($\kappa\le\kappa_P$) for class two, and item~\ref{gr:item:line} for class one.
\end{proof}

The gap in Theorem~\ref{gr:thm:colour} shrinks as $t$ grows. A direct comparison of two triangles of the partition, instead of chains of bowties, makes it uniform.

\begin{proposition}\label{gr:prop:uniformgap}
Let $G$ be a graph whose edge set is partitioned into $t\ge1$ triangles. If $G$ is not $3$-colourable, then $\kappa_P(G)\le\frac94t-10^{-6}$. In particular, for every cubic graph $X$ of class two with $n$ vertices, $\kappa_P(\Lambda(X))\le\frac94n-10^{-6}$, and $\tau(\Lambda(X))\le\frac94n-10^{-6}$ assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}.
\end{proposition}

\begin{proof}
Let $d\ne0$ be a Ptolemaic pseudometric on $V(G)$ with $\Cq(d)=1$ and $\frac94t-\sum_Ed<10^{-6}$; we show that $G$ is $3$-colourable. Fix $\varepsilon$ with $\frac94t-\sum_Ed<\varepsilon<10^{-6}$. As in the proof of Theorem~\ref{gr:thm:colour}, $d\le1$, every triangle $Q$ of the partition has $0\le\delta_Q<\varepsilon$, and by step~(a) every side of every such triangle differs from $\frac34$ by at most $\eta=2\sqrt\varepsilon+\varepsilon/3$.

\emph{Row sums.} Let $Q_0=\{z_1,z_2,z_3\}$ be a triangle of the partition and $v$ a vertex, and put $r_v=\sum_jd(v,z_j)$. For $0<h<1$, the probability vector $\frac{1-h}3\mathbf 1_{Q_0}+h\,\mathbf 1_{\{v\}}$ gives
\[
1\ge\tfrac49(1-h)^2s_{Q_0}+\tfrac43h(1-h)\,r_v.
\]
With $s_{Q_0}\ge\frac94-\varepsilon$ and $h=\frac23\sqrt\varepsilon\in(0,\frac12]$ this gives $r_v\le\frac34\cdot\frac{2-h}{1-h}+\frac{(1-h)\varepsilon}{3h}\le\frac32+\rho$, where $\rho=\sqrt\varepsilon+\frac23\varepsilon$.

\emph{Two triangles.} Let $Q_1=\{y_1,y_2,y_3\}$ be a triangle of the partition, possibly with vertices in common with $Q_0$, and put $M_{ij}=d(y_i,z_j)$. By the row-sum bound, applied to $Q_0$ and to $Q_1$, every row sum and every column sum of $M$ is at most $\frac32+\rho$. Since $d(y_i,z_k)+d(y_i,z_l)\ge d(z_k,z_l)\ge\frac34-\eta$, every entry of $M$ is at most $\frac34+\rho+\eta$. For $i\ne k$ and $j\ne l$, Ptolemy's inequality for the four points $y_i,y_k,z_j,z_l$ gives
\[
M_{ij}M_{kl}+M_{il}M_{kj}\ge d(y_i,y_k)\,d(z_j,z_l)\ge(\tfrac34-\eta)^2.
\]
Let $x=\frac43M$, with entry sum $S$, sum of squares $W$, row sums $r'_i$ and column sums $c'_j$. The nine $2\times2$ submatrices of $x$ have permanents summing to $\frac12\bigl(S^2-\sum_ir_i'^2-\sum_jc_j'^2+W\bigr)$, and each permanent is at least $(1-\frac43\eta)^2\ge1-p$, where $p=\frac83\eta$. Since $\sum_ir_i'^2$ and $\sum_jc_j'^2$ are at least $S^2/3$, this gives $\frac13S^2+W\ge18(1-p)$. Put $a=\frac43(\rho+\eta)$ and $b=\frac43\rho$, so that $0\le x_{ij}\le1+a$ and $S\le6+3b$. Then
\[
\sum_{i,j}x_{ij}(1+a-x_{ij})=(1+a)S-W\le(1+a)S+\tfrac13S^2-18(1-p)\le K,
\]
where $K=6a+15b+18p+3ab+3b^2$. Every term on the left is nonnegative and at least $\frac12\min(x_{ij},1+a-x_{ij})$. Therefore every entry satisfies $x_{ij}\le2K$ or $x_{ij}\ge1+a-2K$.
Since $\varepsilon<10^{-6}$, we have $\eta<0.0021$, $b<0.0014$ and $K<0.141$. Then two entries of a row or of a column cannot both be at most $2K$, since their sum is at least $1-\frac43\eta$ by the triangle inequality. Nor can all three entries of a row or column be at least $1-2K$, since its sum is at most $2+b$. Hence there is a bijection $\sigma\colon Q_1\to Q_0$ with $d(y,\sigma(y))\le\frac34\cdot2K<0.212$ for $y\in Q_1$.

\emph{Colouring.} Since $2\cdot0.212<\frac34-\eta$, the point $\sigma(y)$ is the unique point of $Q_0$ nearest to $y$, for every vertex $y$ of every triangle $Q_1$ of the partition. Colour each vertex by the index of its nearest point among $z_1,z_2,z_3$; isolated vertices get any colour. Two adjacent vertices lie in a common triangle $Q_1$, and $\sigma$ is injective on it, so they get different colours. Hence $G$ is $3$-colourable.
For the last assertions, apply this to $\Lambda(X)$, as in Corollary~\ref{gr:cor:colour}, and use Proposition~\ref{gr:prop:upper} and the chain of Theorem~\ref{gr:thm:colour}.
\end{proof}

If $\sum_Ed=\frac94t$, letting $\varepsilon\to0$ in the proof shows directly that every triangle of the partition is mapped onto $Q_0$ at distance zero. Since the proof does not use connectivity, this gives the description of the equality case after Theorem~\ref{gr:thm:colour} in a global form: on the vertices that lie on edges, $d$ is the pullback, along a proper $3$-colouring, of a single equilateral triangle. The constants are checked in exact rational arithmetic; they have not been optimized. Lepiarz~\cite{gr:Lep26a} improved the constant $10^{-6}$ to $\frac5{32}$, and then to $\frac{11}{20}$, which four triangles attain~\cite{Lep26c}, and he showed that $\frac94t-\kappa_P(G)\ge\frac{11}{20}\nu$, sharply, where $\nu$ is the fractional packing number of minimal obstructions to $3$-colouring among the triangles of the decomposition~\cite{Lep26d}; Grenfell showed that the least gap for $t$ triangles is $\frac34-\frac1t+o(\frac1t)$~\cite{Gre26f}.

For a graph with a triangle decomposition, the statement $\kappa_P(G)=\frac94t$ is thus equivalent to $3$-colourability. Deciding it, given $G$ together with the triangles of a decomposition, is NP-complete, already for line graphs of cubic graphs: it lies in NP, since by Theorem~\ref{gr:thm:colour} a proper $3$-colouring certifies it, and it is NP-hard because deciding whether a cubic graph is $3$-edge-colourable is NP-complete~\cite{gr:Holyer81}. Under the hypotheses of Theorem~\ref{thm:D}, the same holds for the statement $\tau(G)=\frac94t$, by Propositions~\ref{gr:prop:lower} and~\ref{gr:prop:upper} together with Theorem~\ref{gr:thm:colour}; for $3$-colourable $G$ this is also Corollary~\ref{gr:cor:rainbow} with $s=3$. For the Petersen graph, Theorem~\ref{gr:thm:colour} gives $\frac{45}2-\kappa_P(\Lambda(P))\ge\frac1{20000}$, while under~\ref{H:rect}, $\tau(\Lambda(P))\ge L(\Lambda(P))=\frac{64}3$. For a cubic graph $X$ of class two with $n$ vertices, every map from $E(X)$ to three colours leaves at least two vertices whose three edges do not receive three distinct colours, by a parity count. If some map leaves exactly two such vertices, each with two edges of a colour $i$ and one edge of a colour $j$, with the same $i$ and $j$ at both, then its weights are $(n+2,n-2,n-2)$ up to order and $L(\Lambda(X))\ge\frac94n-\frac{3n-2}{2(n+2)}$. A computer search finds such maps for the Petersen graph, the two Blanu\v sa snarks and the flower snarks $J_5$, $J_7$ and $J_9$.

The steps of the proof of Proposition~\ref{gr:prop:uniformgap} that compare two triangles of the partition use the bound $\delta_Q<\varepsilon$ only for the two triangles being compared.

\begin{lemma}\label{gr:lem:twotriangles}
Let $G$ be a graph whose edge set is partitioned into triangles, let $d$ be a Ptolemaic pseudometric on $V(G)$ with $\Cq(d)=1$, and define $\delta_Q$ as in the proof of Theorem~\ref{gr:thm:colour}. If $Q_0$ and $Q_1$ are triangles of the partition with $\delta_{Q_0},\delta_{Q_1}<10^{-6}$, then every $y\in Q_1$ has a unique nearest point $\sigma(y)$ in $Q_0$, and $\sigma\colon Q_1\to Q_0$ is a bijection.
\end{lemma}

\begin{proof}
Choose $\varepsilon$ with $\max(\delta_{Q_0},\delta_{Q_1})<\varepsilon<10^{-6}$. In the proof of Proposition~\ref{gr:prop:uniformgap}, the steps \emph{Row sums} and \emph{Two triangles} and the first sentence of the step \emph{Colouring} use the bound $\delta_Q<\varepsilon$ only through $s_{Q_0},s_{Q_1}\ge\frac94-\varepsilon$ and through step~(a) of the proof of Theorem~\ref{gr:thm:colour} for $Q_0$ and $Q_1$, and otherwise only the hypotheses on $d$ (Ptolemy's inequality and $\Cq(d)=1$, hence $d\le1$). So they apply here and give the bijection $\sigma$.
\end{proof}

The lemma applies also to configurations in which some triangles are far from extremal, and Proposition~\ref{gr:prop:resistance} uses it to measure how far $G$ is from being $3$-colourable.

\begin{proposition}\label{gr:prop:resistance}
Let $G$ be a graph whose edge set is partitioned into $t\ge1$ triangles, and let $\beta(G)$ be the least number of triangles of the partition that are not rainbow under a map $V(G)\to\{1,2,3\}$ (it depends on the partition). Then
\[
10^{-6}\,\beta(G)\le\tfrac94t-\kappa_P(G)\le\tfrac94t-L(G)\le\tfrac94\,\beta(G).
\]
\end{proposition}

\begin{proof}
The middle inequality is $L(G)\le\kappa_P(G)$, from Theorem~\ref{gr:thm:colour}.

\emph{The last inequality.} The function $\omega$ of Definition~\ref{gr:def:L} is non-decreasing in each argument. Indeed, on a line on which one argument varies and the other two are positive, the first case of the definition holds on an open interval whose finite endpoints have positive coordinates and satisfy $(a+b)c=ab$, and on a line on which another argument vanishes it never holds. Since $(a+b)c=ab$ with $c>0$ gives $(ab+bc+ca)^2/(4abc)=a+b$, the two formulas agree at these endpoints, so $\omega$ is continuous along such lines. Where the second case applies, $\omega$ is the sum of the two largest arguments. Where the first case applies, $c>0$ and
\[
\frac{\partial}{\partial x}\,\frac{(xy+yz+zx)^2}{4xyz}=\frac{(xy+yz+zx)(xy+xz-yz)}{4x^2yz}\ge0,
\]
because $x(y+z)\ge yz$ when $x$ is not the smallest argument, and $x(y+z)>yz$ is the defining inequality of the first case when it is. Now let $\pi$ attain $\beta(G)$. A rainbow triangle has one edge between any two classes of $\pi$, and the triangles partition $E(G)$, so $w_{ij}(\pi)\ge t-\beta(G)$ for all $i<j$. Hence $L(G)\ge\omega(w(\pi))\ge\omega(t-\beta(G),t-\beta(G),t-\beta(G))=\frac94\bigl(t-\beta(G)\bigr)$.

\emph{The first inequality.} Let $d\ne0$ be a Ptolemaic pseudometric on $V(G)$ with $\Cq(d)=1$. Then $\delta_Q\ge0$ for every triangle $Q$ of the partition and $\sum_Q\delta_Q=\frac94t-\sum_Ed$, as in the proof of Theorem~\ref{gr:thm:colour}. Call $Q$ good if $\delta_Q<10^{-6}$, and let $b$ be the number of triangles that are not good, so that $10^{-6}b\le\frac94t-\sum_Ed$. If no triangle is good, then $\beta(G)\le t=b$. Otherwise fix a good triangle $Q_0=\{z_1,z_2,z_3\}$. Colour each vertex that lies in a good triangle by the index of its nearest point among $z_1,z_2,z_3$, which is unique by Lemma~\ref{gr:lem:twotriangles}, and the other vertices arbitrarily. By the lemma every good triangle is then rainbow, so $\beta(G)\le b\le10^6\bigl(\frac94t-\sum_Ed\bigr)$. Since $d$ was arbitrary, $\kappa_P(G)\le\frac94t-10^{-6}\beta(G)$.
\end{proof}

For a cubic graph $X$, a map $E(X)\to\{1,2,3\}$ is a map $V(\Lambda(X))\to\{1,2,3\}$, and the star at a vertex $x$ of $X$ is rainbow exactly when the three edges at $x$ receive three distinct colours. Hence, for the partition into stars, $\beta(\Lambda(X))$ is the least number of vertices of $X$ at which the three edges do not receive three distinct colours, under a map $E(X)\to\{1,2,3\}$. This is the vertex resistance of $X$, the least number of vertices whose deletion leaves a $3$-edge-colourable graph. Indeed, deleting the vertices at which the colours are not distinct leaves a properly $3$-edge-coloured graph; conversely, a proper $3$-edge-colouring of $X-S$ extends to $E(X)$ so that every vertex outside $S$ sees three colours, by giving the edges from such a vertex to $S$ the colours missing at it. For subcubic graphs the vertex resistance equals the resistance $r(X)$, the least number of edges whose deletion leaves a $3$-edge-colourable graph~\cite[Theorem~7(iii)]{gr:FMS18}; the resistance was introduced by Steffen~\cite{gr:Steffen98}, there called the colour number.

\begin{corollary}\label{gr:cor:resistance}
Let $X$ be a cubic graph with $n$ vertices and resistance $r(X)$. Then
\[
10^{-6}\,r(X)\le\tfrac94n-\kappa_P(\Lambda(X))\le\tfrac94n-L(\Lambda(X))\le\tfrac94\,r(X).
\]
Consequently, assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, the same bounds hold for $\frac94n-\tau(\Lambda(X))$.
\end{corollary}

\begin{proof}
The stars at the vertices of $X$ partition the edges of $\Lambda(X)$ into $n$ triangles, and $\beta(\Lambda(X))=r(X)$ for this partition, as just shown. Apply Proposition~\ref{gr:prop:resistance}. For $\tau$, Proposition~\ref{gr:prop:upper} and Theorem~\ref{gr:thm:colour} give $\tau\le\kappa\le\kappa_P$ under the hypotheses of Proposition~\ref{gr:prop:upper}, and Proposition~\ref{gr:prop:lower} gives $\tau\ge L$ under~\ref{H:rect}.
\end{proof}

Under the hypotheses of Theorem~\ref{thm:D}, the exponent of the line graph of a cubic graph thus determines the resistance up to a constant factor. For the snarks mentioned above, $r(X)=2$ and $\frac94n-L(\Lambda(X))\le\frac{3n-2}{2(n+2)}<\frac32$, by a computer search. The constant $10^{-6}$ has not been optimized. With the uniform constant $\frac5{32}$ of~\cite{gr:Lep26a}, $\frac94t-\kappa_P(G)\ge\frac5{32}$ whenever $\beta(G)\ge1$, but that bound does not grow with $\beta$; Lepiarz's bound $\frac{11}{20}\nu$ grows with the fractional packing number $\nu$ of minimal obstructions~\cite{Lep26d}.

Proposition~\ref{gr:prop:resistance} also turns hardness of approximation for $3$-colouring into hardness of approximation for $\kappa_P$ and, under the hypotheses of Theorem~\ref{thm:D}, for the exponent.

\begin{corollary}\label{gr:cor:hardness}
For every $\varepsilon\in(0,\frac1{153})$ it is NP-hard, given a graph $G$ together with a partition of $E(G)$ into $t$ triangles, to distinguish between $\kappa_P(G)=\frac94t$ and $\kappa_P(G)<\frac94t-10^{-6}\bigl(\frac1{153}-\varepsilon\bigr)t$. Assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, the same holds with $\tau(G)$ in place of $\kappa_P(G)$.
\end{corollary}

\begin{proof}
Austrin, O'Donnell, Tan and Wright proved that for every $\varepsilon'>0$ it is NP-hard to distinguish, for graphs $H$ with nonnegative edge weights of total weight $1$, the case that some map $V(H)\to\{1,2,3\}$ makes all edges of positive weight bichromatic from the case that every such map makes the bichromatic edges carry total weight less than $\frac{16}{17}+\varepsilon'$~\cite[Theorem~1.1]{gr:AOTW14}. Take $\varepsilon'=3\varepsilon$, let $N$ be the number of edges of $H$, and replace each edge by as many parallel copies as the integer part of $M=\lceil N/(3\varepsilon)\rceil$ times its weight. In the resulting multigraph $H'$ every edge has positive weight in $H$, so in the first case $H'$ is $3$-colourable. It has at least $M-N\ge(1-3\varepsilon)M$ edges, and in the second case every map leaves fewer than $(\frac{16}{17}+3\varepsilon)M$ of them bichromatic, hence fewer than $(\frac{16}{17}+9\varepsilon)|E(H')|$, as $3\varepsilon\le\frac6{17}$.

For each edge $e=uv$ of $H'$, counted with multiplicity, take two octahedra $K_{2,2,2}$, one containing $u$ and one containing $v$, with all their other vertices new; let $u_e$ and $v_e$ be the vertices opposite $u$ and $v$, and add a triangle on $u_e$, $v_e$ and a new vertex $w_e$. The resulting graph $G$ is simple, and it is constructed in polynomial time. The octahedron is the line graph of $K_4$, so its edges are partitioned into four triangles, the stars of $K_4$; together with the triangles $\{u_e,v_e,w_e\}$ these partition $E(G)$, and $t=9|E(H')|$. If the four triangles of an octahedron are rainbow under a map $V(G)\to\{1,2,3\}$, the octahedron is properly coloured, so opposite vertices get the same colour. Hence each edge $e$ of $H'$ whose ends get the same colour leaves a triangle that is not rainbow among the nine triangles built for $e$. Conversely, a map on $V(H')$ extends to $V(G)$ so that exactly one of these nine triangles fails to be rainbow for each such edge and none fails for the other edges. Thus $\beta(G)$ is the least number of monochromatic edges of $H'$ under a map $V(H')\to\{1,2,3\}$.

If $H'$ is $3$-colourable, then so is $G$, and $\kappa_P(G)=\frac94t$ by Theorem~\ref{gr:thm:colour}. In the other case $\beta(G)>(\frac1{17}-9\varepsilon)|E(H')|=(\frac1{153}-\varepsilon)t$, and Proposition~\ref{gr:prop:resistance} gives $\kappa_P(G)\le\frac94t-10^{-6}\beta(G)<\frac94t-10^{-6}(\frac1{153}-\varepsilon)t$. For $\tau$: if $G$ is $3$-colourable, then $L(G)=\frac94t\ge\kappa_m(G)$ by Theorem~\ref{gr:thm:colour}, so $\tau(G)=\frac94t$ by Propositions~\ref{gr:prop:lower} and~\ref{gr:prop:upper}, assuming~\ref{H:field} and~\ref{H:rect}; in the other case $\tau(G)\le\kappa_P(G)$, under the hypotheses of Proposition~\ref{gr:prop:upper}.
\end{proof}

Since $\Rt(T(G,n))=n^{\tau(G)}$, under the hypotheses of Theorem~\ref{thm:D} it is NP-hard to approximate the asymptotic rank of the graph tensors $T(G,n)$ within a factor $n^{c|E(G)|}$, for every fixed $n\ge2$ and some constant $c>0$. Zhou proved that approximating $\tau(G)$ within additive error $1/8$ is NP-hard for simple graphs~\cite[Theorem~5.22]{Zhou26b}; here the additive error grows linearly with the number of edges.

For line graphs of cubic graphs, Corollary~\ref{gr:cor:resistance} gives the same conclusion from a gap version of Holyer's theorem~\cite{gr:Holyer81}, which is known: Petrank proved that, for some constant $\delta>0$, it is NP-hard to distinguish cubic graphs that are $3$-edge-colourable from cubic graphs $X$ in which every map $E(X)\to\{1,2,3\}$ leaves at least $\delta|V(X)|$ vertices whose three edges do not receive three distinct colours~\cite[Theorem~5.4]{gr:Petrank94}; his proof applies Holyer's reduction~\cite{gr:Holyer81}, whose output graphs are cubic, to the version of $3$-SAT with a bounded number of occurrences of each variable. In the second case $r(X)\ge\delta|V(X)|$, by the discussion before Corollary~\ref{gr:cor:resistance}.

\begin{corollary}\label{gr:cor:cubichardness}
There is a constant $c>0$ such that it is NP-hard, given a cubic graph $X$ with $n$ vertices, to distinguish between $\kappa_P(\Lambda(X))=\frac94n$ and $\kappa_P(\Lambda(X))\le\frac94n-cn$. Assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, the same holds with $\tau(\Lambda(X))$ in place of $\kappa_P(\Lambda(X))$.
\end{corollary}

\begin{proof}
Take $c=10^{-6}\delta$. If $X$ is $3$-edge-colourable, then $\kappa_P(\Lambda(X))=\frac94n$ by Corollary~\ref{gr:cor:colour}, and $\tau(\Lambda(X))=\frac94n$ assuming~\ref{H:field} and~\ref{H:rect}, by item~\ref{gr:item:line}. If $r(X)\ge\delta n$, Corollary~\ref{gr:cor:resistance} gives $\kappa_P(\Lambda(X))\le\frac94n-10^{-6}\delta n$, and the same bound for $\tau(\Lambda(X))$ under the hypotheses of Theorem~\ref{thm:D}.
\end{proof}

\subsection{Graphs on seven vertices}\label{gr:subsec:seven}

We first bound the exponent of every graph with an odd cycle. For $N\ge3$ put $L_N=N-1+\frac1{4(N-2)}=\omega(N-2,1,1)$.

\begin{theorem}[computer-assisted]\label{gr:thm:degtwo}
Let $G$ be a graph with $N$ edges that contains an odd cycle. Then $\sum_{e\in E}d(e)\le L_N\,\Cq(d)$ for every Ptolemaic pseudometric $d$ on $V(G)$, so $\kappa_P(G)\le L_N$. Unless $G$ is $K_3\sqcup K_2$ with isolated vertices, it suffices that Ptolemy's inequality~\eqref{gr:eq:ptolemy} holds on the quadruples that contain one longest edge of $G$.
\end{theorem}

\begin{corollary}\label{gr:cor:degtwo}
Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}, and let $G$ contain an odd cycle. Then $\tau(G)\le|E|-1+\frac1{4(|E|-2)}$ over every field. If $G$ has a vertex $c$ of degree $2$ such that $G-c$ is bipartite, then $\tau(G)=L(G)=\kappa_P(G)=|E|-1+\frac1{4(|E|-2)}$.
\end{corollary}

\begin{proof}
Proposition~\ref{gr:prop:upper} and Theorem~\ref{gr:thm:degtwo} give $\tau(G)\le\kappa(G)\le\kappa_P(G)\le L_{|E|}$. Let $c$ be as stated, with $G-c$ bipartite with classes $X$ and $Y$. Since $G$ is not bipartite, the two neighbours of $c$ lie in one component of $G-c$ and in different classes. Therefore the map with classes $\{c\}$, $X$ and $Y$ has weights $(|E|-2,1,1)$, and $L(G)\ge L_{|E|}$. By Lemma~\ref{gr:lem:tripod}, $L(G)\le\kappa_P(G)$, and Proposition~\ref{gr:prop:lower} gives $\tau(G)\ge L(G)$.
\end{proof}

The bound of Theorem~\ref{gr:thm:degtwo} for Ptolemaic pseudometrics, together with the equality case of Corollary~\ref{gr:cor:degtwo}, is also the case $b=1$ of~\cite[Theorem~23]{WCLG26}, proved there by an analytic argument; for connected graphs the equality case is also~\cite[Theorem~25(i)]{WCLG26}. Our proof is computer-assisted and independent of theirs. Without the vertex $c$ the bound need not be sharp: for $K_4$, Lemma~\ref{gr:lem:cliquecover} gives $\kappa_m(K_4)=L(K_4)=4<L_6=\frac{81}{16}$.

\begin{proof}[Sketch of the proof of Theorem~\ref{gr:thm:degtwo}]
Isolated vertices do not change $\sum_Ed$ and can only increase $\Cq(d)$. For $K_3$ the inequality is part of Theorem~\ref{gr:thm:six}, and for $K_3\sqcup K_2$ it is proved by the box certificates used for Corollary~\ref{gr:cor:six}. Let now $N\ge4$, let $e^*=ab$ be a longest edge, and scale so that $d(e^*)=1$; then every edge has length at most $1$. If some vertex $x$ has $d(x,a)+d(x,b)\ge2$, the uniform probability vector on $\{a,b,x\}$ gives $\Cq(d)\ge\frac43$, while $\sum_Ed\le N\le\frac43L_N$. Otherwise choose an odd cycle $C$: a shortest odd cycle through $e^*$ if there is one, and otherwise a shortest odd cycle of $G$, which then contains at most one end of $e^*$. The proof uses a mixture, with weights $\theta_i$, of probability vectors $\lambda^{(i)}$ that put masses $(N-2-M_0)/(2N-3)$ and $(N-2-M_1)/(2N-3)$ on $a$ and $b$ and fixed masses on a \emph{window}: at most six vertices of $C$, or all of $C\setminus\{a,b\}$ when $|C|\le7$. For such a mixture, $\sum_i\theta_i\bigl(2L_N\lambda^{(i)\mathsf T}D\lambda^{(i)}\bigr)-\sum_Ed$ equals $F(d)+\sum_e(1-d(e))$, where the last sum runs over all edges of $G$ except $e^*$ and certain edges at the window, and $F$ depends on $G$ only through $\kappa=1/(N-2)$ and the edges at the window. Since $2\lambda^{\mathsf T}D\lambda\le\Cq(d)$, it suffices to show $F\ge0$. The signs of $d(x,a)-d(x,b)$ along $C$ select one of finitely many window patterns. For each, a certificate writes $F$, at $\kappa=0$ and at the top of its range of $\kappa$, as a nonnegative combination of triangle inequalities, Ptolemy's inequality on quadruples containing $e^*$, the bounds $d(e)\le1$ for edges at the window, and a multilinear polynomial that is nonnegative at the vertices of a box. Since $F$ is affine in $\kappa$, the two certificates combine to one for every $N$ in the range. There are $90$ leaf certificates in all, and $23$ more for the cycles $C_5$ and $C_7$ themselves. An exact program checks the $90$ leaf certificates, the coverage of the sign patterns (exhaustively for cycles of length up to $19$; the general argument is elementary) and the full functional on explicit graphs; a second exact program, written separately, re-checks the $14$ windows of the case in which $e^*$ lies on $C$ and their coverage, and checks the $23$ certificates for $C_5$ and $C_7$. Notes in the ancillary files write out the window step and the case analysis by the position of $e^*$.
\end{proof}

There are $853$ connected graphs on seven vertices~\cite{gr:OEIS}. We number them $\mathrm{G}7.0,\dots,\mathrm{G}7.852$ as in the ancillary files, which record each graph by its edge list and its graph6 code. For a graph with edge weights $w$ we use $\sum_Ew_ed(e)$ and the grouping bound $L(G,w)$, as after Theorem~\ref{gr:thm:Kfalse}. Section~\ref{gr:subsec:box} applies verbatim to such graphs, with these in place of $\sum_Ed$ and $L(G)$ and with the automorphisms that preserve $w$. Two vertices are \emph{false twins} if they are non-adjacent and have the same neighbours.

\begin{lemma}[Twin reduction]\label{gr:lem:twin}
Let $\mathcal D$ be the class of all pseudometrics, of the Ptolemaic pseudometrics, or of the pseudometrics induced by configurations in CAT(0) spaces. Let $G$ have edge weights $w$, and let $T\subseteq V$ be a set of pairwise non-adjacent vertices with a common set $N$ of neighbours such that $w(t,x)=w(t',x)$ for all $t,t'\in T$ and $x\in N$. Let $Q$ be obtained by identifying the vertices of $T$ to one vertex $t$, with $w_Q(t,x)=\sum_{t'\in T}w(t',x)$. If $\sum_{E(Q)}w_Qd\le L(Q,w_Q)\,\Cq(d)$ for every $d\in\mathcal D$ on $V(Q)$, then $\sum_{E(G)}w\,d\le L(G,w)\,\Cq(d)$ for every $d\in\mathcal D$ on $V(G)$.
\end{lemma}

\begin{proof}
Let $T=\{t_1,\dots,t_k\}$, write $w_x$ for the common weight $w(t_i,x)$, and let $A$ be the weighted length of the edges that do not meet $T$. Fix $d\in\mathcal D$ on $V(G)$. For each $i$, the restriction $d_i$ of $d$ to $(V\setminus T)\cup\{t_i\}$, with $t_i$ in the role of $t$, lies in $\mathcal D$ on $V(Q)$, and $\sum_{E(Q)}w_Qd_i=A+k\sum_{x\in N}w_xd(t_i,x)$. The average of these sums over $i$ is $A+\sum_i\sum_{x\in N}w_xd(t_i,x)=\sum_{E(G)}w\,d$. Every probability vector on $(V\setminus T)\cup\{t_i\}$ is one on $V$, so $\Cq(d_i)\le\Cq(d)$, and hence $\sum_{E(G)}w\,d\le L(Q,w_Q)\,\Cq(d)$. Finally $L(Q,w_Q)\le L(G,w)$: a map $V(Q)\to\{1,2,3\}$ extends to $V(G)$ by giving every vertex of $T$ the value at $t$, with the same total weights between the classes.
\end{proof}

For Ptolemaic pseudometrics, Lemma~\ref{gr:lem:twin} is a special case of~\cite[Proposition~7]{WCLG26}, which also shows $\tau(G)=\tau(Q)$; the argument is the same for the other two classes. If $G$ has no edge weights, then after $T$ is identified every other class of false twins of $G$ satisfies the hypothesis of the lemma in $Q$: a vertex adjacent to one vertex of $T$ is adjacent to all of them, so the vertices of such a class have equal weights to $t$. So the lemma can be applied to several classes in turn. In our applications $L(Q,w_Q)=L(G)$.

\begin{theorem}\label{gr:thm:seven}
Let $G$ be a connected graph on seven vertices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ is one of the $752$ graphs with status \emph{bipartite} or \emph{certified} in the ancillary census file, then $\sum_{e\in E}d(e)\le L(G)\,\Cq(d)$ for all pseudometrics $d$ on $V(G)$.
\item If $G$ is one of the $83$ graphs listed in the ancillary files, then the same inequality holds for all Ptolemaic pseudometrics, except that for $\mathrm{G}7.30$, $\mathrm{G}7.40$, $\mathrm{G}7.145$ and $\mathrm{G}7.382$ it is proved for configurations in CAT(0) spaces.
\item Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Then $\tau(G)=L(G)$ over every field for all graphs $G$ in~(i) and~(ii), for $\mathrm{G}7.816=\Cb7$, for $\mathrm{G}7.27$, $\mathrm{G}7.225$ and $\mathrm{G}7.768$, and for the eleven graphs $\mathrm{G}7.26$, $\mathrm{G}7.41$, $\mathrm{G}7.44$, $\mathrm{G}7.57$, $\mathrm{G}7.91$, $\mathrm{G}7.222$, $\mathrm{G}7.223$, $\mathrm{G}7.224$, $\mathrm{G}7.291=C_7$, $\mathrm{G}7.295$ and $\mathrm{G}7.377$. That is, for all but $3$ of the $853$ graphs; Remark~\ref{gr:rem:sevenopen} lists the other $3$.
\end{enumerate}
Parts~\textup{(i)} and~\textup{(ii)} are computer-assisted.
\end{theorem}

\begin{proof}
(i) For the $44$ bipartite graphs, $\sum_Ed\le|E|\,\Cq(d)$ follows as in~\eqref{gr:eq:cert}, with one vector $\lambda$ for each edge, of mass $1/2$ at its two ends. For each of the $708$ certified graphs the file contains an identity of the form~\eqref{gr:eq:cert}, with one to five vectors $\lambda$. The verifier in the ancillary files checks the census as in Section~\ref{gr:subsec:six}: the $853$ stored graphs are connected and pairwise non-isomorphic, the values $L(G)$ and $\maxcut(G)$ are recomputed by enumeration, and every identity is checked in exact arithmetic.

(ii) The certificate trees are built as in Section~\ref{gr:subsec:box}, without symmetry chains, and with rows~\ref{gr:R:tri}, \ref{gr:R:pt} and~\ref{gr:R:mass}; the trees for the four graphs named in~(ii) also use rows~\ref{gr:R:cat}, with the squares $q_k$ as variables, in some leaves, and the trees for $\mathrm{G}7.471$, $\mathrm{G}7.521$ and $\mathrm{G}7.620$ also use rows~\ref{gr:R:three}. The frame is $F=e^*$ except in some cases and in the local trees of the fifteen graphs $\mathrm{G}7.240$, $\mathrm{G}7.275$, $\mathrm{G}7.358$, $\mathrm{G}7.446$, $\mathrm{G}7.473$, $\mathrm{G}7.487$, $\mathrm{G}7.729$, $\mathrm{G}7.751$, $\mathrm{G}7.757$, $\mathrm{G}7.771$, $\mathrm{G}7.777$, $\mathrm{G}7.780$, $\mathrm{G}7.781$, $\mathrm{G}7.804$ and $\mathrm{G}7.813$, where it consists of $e^*$ and one or two further vertices; some trees of these fifteen graphs have delegated leaves, and the files record the frames, the local trees and their root boxes. For $17$ of the graphs the trees are for the weighted graph $Q$ obtained by identifying classes of false twins, and Lemma~\ref{gr:lem:twin} transfers the inequality to $G$. Two programs check the $887$ trees, $335$ of them local trees, with $999\,245$ leaves in total, $8314$ of them delegated: the first program of Section~\ref{gr:subsec:box} with its assembly script, and the second checker of Section~\ref{gr:subsec:box}. Each checks every leaf in exact arithmetic, that the leaves tile the root box of each case and of each local tree, that every delegated leaf lies in the root box of a local tree as in Section~\ref{gr:subsec:box}, that every edge orbit of the automorphism group of $Q$ is a case, and, where $Q\ne G$, that $Q$ arises from $G$ by identifying false twins and that $L(Q,w_Q)=L(G)$.

(iii) For the graphs in~(i), Proposition~\ref{gr:prop:upper} gives $\tau(G)\le\kappa_m(G)=L(G)$, and for the graphs in~(ii) it gives $\tau(G)\le\kappa(G)\le L(G)$. In both cases Proposition~\ref{gr:prop:lower} gives $\tau(G)\ge L(G)$. For $\Cb7$ this is Theorem~\ref{gr:thm:cbar}. The edge sets of $\mathrm{G}7.27$ and $\mathrm{G}7.225$ are disjoint unions of a net and an edge, and that of $\mathrm{G}7.768$ is the disjoint union of a $K_4$ and a net. If $E(G)=E_1\sqcup E_2$, then $T(G,n)$ is the tensor product of the graph tensors of $(V,E_1)$ and $(V,E_2)$, so $\tau(G)\le\tau(V,E_1)+\tau(V,E_2)$, and isolated vertices do not change $\tau$. By Theorem~\ref{gr:thm:six}\textup{(ii)} this gives $\tau\le5+1=6$ for the first two graphs and $\tau\le4+5=9$ for the third. By enumeration, $L(G)=\maxcut(G)$, with values $6$, $6$ and $9$, so $\tau(G)\ge L(G)$ holds without assumption. Each of the eleven graphs has a vertex of degree $2$ whose deletion leaves a bipartite graph, so Corollary~\ref{gr:cor:degtwo} applies; for them the metric relaxation exceeds $L$.
\end{proof}

\begin{remark}[The open graphs]\label{gr:rem:sevenopen}
Theorem~\ref{gr:thm:seven} leaves only $3$ graphs open:
$\mathrm{G}7.753=K_1\vee(K_4\sqcup K_2)$, $\mathrm{G}7.763=\overline{K_2}\vee(K_3\sqcup K_2)$ and $\mathrm{G}7.764=K_2\vee(K_3\sqcup K_2)$. For all three we have $\kappa(G)>L(G)$ by Theorem~\ref{gr:thm:Kfalse} and the configurations in products of two stars given in the ancillary files. Hence no inequality valid on all CAT(0) configurations proves $\tau=L$ for them; every other connected graph on seven vertices is settled by Theorem~\ref{gr:thm:seven}. Rumiantsev proved $\tau(\mathrm{G}7.763)=\tau(\mathrm{G}7.764)=\frac{81}8$, the value of $L$ for both graphs, over every field~\cite{Rum26}, using beyond CAT(0) comparison a constraint on the price of a label shared by four sites. He also proved $\tau(\mathrm{G}7.753)=\frac{169}{20}=L(\mathrm{G}7.753)$~\cite{Rum26b}, which, together with Theorem~\ref{gr:thm:seven}\textup{(iii)}, completes the exponents of all connected graphs on seven vertices under the hypotheses of Theorem~\ref{thm:D}, and he has given a proof in Lean of the values of all $853$~\cite{Rum26c}. His classification also shows that Ptolemy's inequality suffices for all $98$ graphs outside the metric part other than these three, among them $\mathrm{G}7.30$, $\mathrm{G}7.40$, $\mathrm{G}7.145$ and $\mathrm{G}7.382$, for which Theorem~\ref{gr:thm:seven}\textup{(ii)} uses CAT(0) comparison.

Families that contain some seven-vertex graphs are also treated elsewhere: the complete multipartite graphs and the wheels~\cite{Jiang26cut,Jiang26wheel}, \cite[Corollary~5.20]{Zhou26b}, the weighted cycles~\cite{WCLG26} (in particular $C_7=\mathrm{G}7.291$), and, by~\cite[Theorem~8 and Proposition~7]{WCLG26}, the graphs whose false-twin quotient has at most five vertices, such as $\mathrm{G}7.41$, $\mathrm{G}7.65$, $\mathrm{G}7.78$, $\mathrm{G}7.145$ and $\mathrm{G}7.382$, and, by~\cite[Theorems~25 and~26]{WCLG26}, the connected graphs that become bipartite after deleting one edge and some of those that become bipartite after deleting two. Zhou's semidefinite bound~\cite[Theorem~1.9]{Zhou26b} holds for all graphs on at most seven vertices; it is not equal to $L$ in general, since for $C_5$ it is $(25+5\sqrt5)/8>49/12$.
\end{remark}

The three-point rows~\ref{gr:R:three}, which the trees of three graphs of Theorem~\ref{gr:thm:seven}\textup{(ii)} use, are valid by the following lemma.

\begin{lemma}[Three points]\label{gr:lem:three}
Let $\alpha,\beta,\gamma\ge0$ and let $d$ be a pseudometric on $\{a,b,c\}$. Then $\alpha\,d(a,b)+\beta\,d(a,c)+\gamma\,d(b,c)\le\omega(\alpha,\beta,\gamma)\,\Cq(d)$.
\end{lemma}

\begin{proof}
Let $r_a,r_b,r_c\ge0$ be the Gromov arms of $d$, so that $d(a,b)=r_a+r_b$, $d(a,c)=r_a+r_c$ and $d(b,c)=r_b+r_c$, put $c_a=\alpha+\beta$, $c_b=\alpha+\gamma$, $c_c=\beta+\gamma$ and $\omega=\omega(\alpha,\beta,\gamma)$. The left side is $\sum_ic_ir_i$, where the sums run over $i\in\{a,b,c\}$. First, $\omega\ge\max_ic_i$: in the second case of Definition~\ref{gr:def:L} this is an equality, and in the first case $\omega-c_a=(\alpha\beta-\gamma(\alpha+\beta))^2/(4\alpha\beta\gamma)$ as in the proof of Lemma~\ref{gr:lem:tripod}, and likewise for $b$ and $c$. If some arm vanishes, say $r_c=0$, the probability vector with mass $\frac12$ at $a$ and at $b$ gives $\Cq(d)\ge r_a+r_b$, and the claim follows from $c_a,c_b\le\omega$. Otherwise, by~\eqref{gr:eq:tripodC} it suffices that $\sum_i(\omega-c_i)r_i\ge\omega\bigl(\sum_ir_i^{-1}\bigr)^{-1}$, and by the Cauchy--Schwarz inequality it suffices that $\sum_i\sqrt{\omega-c_i}\ge\sqrt\omega$. In the first case of Definition~\ref{gr:def:L} this is an equality, by the computation that gives~\eqref{gr:eq:sqrtsum}, with $(x,y,z)=(\alpha,\beta,\gamma)$. In the second case we may assume, by symmetry, that $\gamma$ is a smallest weight, so that $\omega=\alpha+\beta$, $(\alpha+\beta)\gamma\le\alpha\beta$ and $\sum_i\sqrt{\omega-c_i}=\sqrt{\beta-\gamma}+\sqrt{\alpha-\gamma}$; then $(\sqrt{\beta-\gamma}+\sqrt{\alpha-\gamma})^2=\alpha+\beta-2\gamma+2\sqrt{(\alpha-\gamma)(\beta-\gamma)}\ge\alpha+\beta$, since $(\alpha-\gamma)(\beta-\gamma)\ge\gamma^2$.
\end{proof}

Lemma~\ref{gr:lem:three} is also the case of a weighted triangle of~\cite[Theorem~8]{WCLG26}, which gives $\sum_Ew\,d\le L(G,w)\,\Cq(d)$ for all Ptolemaic pseudometrics $d$ whenever the edges of positive weight meet at most five vertices: every pseudometric on three points is Ptolemaic, and the triangle with weights $\alpha,\beta,\gamma$ has $L=\omega(\alpha,\beta,\gamma)$.

\subsection{Graphs on eight vertices}\label{gr:subsec:eight}
There are $11{,}117$ connected graphs on eight vertices~\cite{gr:OEIS}; the ancillary files number them $\mathrm{G}8.0,\dots,\mathrm{G}8.11116$ and record each by its graph6 code. We treated them as in Section~\ref{gr:subsec:seven}. For each graph, $L(G)$ and $\maxcut(G)$ are computed by enumeration. A numerical cutting-plane computation of the metric relaxation $\kappa_m(G)$, with exact separation of $\Cq(d)$, sorts the graphs. For the $9{,}503$ graphs that are not bipartite and whose numerical relaxation exceeds $L(G)$ by less than a factor $1+8\cdot10^{-5}$, the exact search of Section~\ref{gr:subsec:seven} then produced certificates of the form~\eqref{gr:eq:cert}, with one to $14$ vectors $\lambda$, for $9{,}402$ of them and exact witnesses of $\kappa_m(G)>L(G)$ for $38$; it left $60$ undecided and failed on $3$. A second exact run, with $40$ instead of $10$ rounds of exact cutting planes and rational cuts with denominators up to $10^4$, on these $63$ graphs and on the $3$ graphs on which the numerical computation had failed, certified $15$ of the $66$, among them those $3$. Table~\ref{gr:tab:eight} gives the outcome.

\begin{theorem}[computer-assisted]\label{gr:thm:eight}
Let $G$ be a connected graph on eight vertices.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ is one of the $9{,}599$ graphs with status \emph{bipartite} or \emph{certified} in the ancillary census file, then $\sum_{e\in E}d(e)\le L(G)\,\Cq(d)$ for all pseudometrics $d$ on $V(G)$.
\item Assume~\ref{H:calc}, \ref{H:field}, \ref{H:geod}, \ref{H:cat} and~\ref{H:rect}. Then $\tau(G)=L(G)$ over every field for the graphs in~\textup{(i)} and for the $35$ graphs with a vertex $c$ of degree $2$ such that $G-c$ is bipartite. That is, $\tau(G)=L(G)$ for $9{,}634$ of the $11{,}117$ graphs.
\end{enumerate}
Part~\textup{(i)} is computer-assisted.
\end{theorem}

\begin{proof}
(i) For the $182$ bipartite graphs the argument is that of Theorem~\ref{gr:thm:seven}\textup{(i)}. For each of the $9{,}417$ certified graphs the census file contains an identity~\eqref{gr:eq:cert}. A checker in the ancillary files, written independently of the programs that produced the census, verifies that the $11{,}117$ graphs are connected and pairwise non-isomorphic, recomputes $L(G)$ and $\maxcut(G)$, checks every identity in exact arithmetic, enumerates the connected graphs on at most eight vertices from scratch, and checks the classification of the remaining graphs.

(ii) For the graphs in~(i), Propositions~\ref{gr:prop:upper} and~\ref{gr:prop:lower} give $L(G)\le\tau(G)\le\kappa_m(G)\le L(G)$, as in the proof of Theorem~\ref{gr:thm:seven}\textup{(iii)}. For the other $35$ graphs this is Corollary~\ref{gr:cor:degtwo}.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr@{}}
\toprule
class & graphs & of which $L>\maxcut$\\
\midrule
bipartite & $182$ & $0$\\
certificate~\eqref{gr:eq:cert} & $9{,}417$ & $4{,}666$\\
vertex of degree $2$ (Corollary~\ref{gr:cor:degtwo}) & $35$ & $35$\\
false-twin quotient on five vertices (Remark~\ref{gr:rem:eightopen}) & $7$ & $6$\\
\midrule
exact witness of $\kappa_m>L$ & $38$ & $26$\\
numerical gap at least $8\cdot10^{-5}$, no exact data & $1{,}387$ & $1{,}329$\\
exact search undecided & $45$ & $18$\\
computation failed & $6$ & $0$\\
\midrule
total & $11{,}117$ & $6{,}080$\\
\bottomrule
\end{tabular}
\caption{The connected graphs on eight vertices. The four classes above the middle rule are settled under the hypotheses of Theorem~\ref{thm:D}: the first three by Theorem~\ref{gr:thm:eight}, and the false-twin class by Remark~\ref{gr:rem:eightopen}, from~\cite[Theorem~8]{WCLG26}. A numerical gap is the relative excess of the numerical metric relaxation over $L$. The six failures are exact searches that stopped on an unbounded linear program.}\label{gr:tab:eight}
\end{table}

\begin{remark}[The open graphs]\label{gr:rem:eightopen}
For the $7$ graphs whose false-twin quotient has five vertices, Lemma~\ref{gr:lem:twin} and the theorem of Wang, Cao, Li and Gao on weighted graphs with at most five vertices~\cite[Theorem~8]{WCLG26} give $\tau(G)=L(G)$ under the hypotheses of Theorem~\ref{thm:D}; with Theorem~\ref{gr:thm:eight}\textup{(ii)}, this settles $9{,}641$ graphs in all. The $38$ exact witnesses show that the metric relaxation exceeds $L$ by relative amounts from $4.9\cdot10^{-8}$ to $7.6\cdot10^{-5}$, so for these graphs any proof of $\tau=L$ needs more than the triangle inequality. On seven vertices, CAT(0) or Ptolemaic box certificates settled all but three of the $101$ graphs outside the metric part (Theorem~\ref{gr:thm:seven}\textup{(ii)}). On eight vertices, with $28$ distances, this is beyond the present method, and the exponents of $1{,}476$ graphs, $13.3\%$, remain undetermined here.
\end{remark}

\subsection{Odd clique decompositions beyond triangles}\label{gr:subsec:oddcliques}

Theorem~\ref{gr:thm:colour} characterizes equality $\kappa(G)=\kappa_P(G)=\frac94t$ for triangle decompositions ($s=3$). For odd $s\ge5$ the picture splits. Theorem~\ref{gr:thm:sntks} shows that, in spaces of strict negative type, the equivalence with $L(G)$ holds for every odd $s\ge3$; Theorem~\ref{gr:thm:kssharp} shows that, for CAT(0) spaces and for Ptolemaic pseudometrics alike, the converse fails at every odd $s\ge5$. Nevertheless, for the Johnson graph $J(7,3)$ ($s=5$), the local structure of its $15$-vertex stars $\Lambda(K_6)$ forces complete Ptolemaic rigidity (Proposition~\ref{gr:prop:lk6}), answering the question about $J(7,3)$ discussed in Section~\ref{gr:subsec:open}: $\kappa(J(7,3))\le\kappa_P(J(7,3))<\frac{525}4$ without~\ref{H:calc}--\ref{H:rect}, and $\tau(J(7,3))<\frac{525}4$ over every field under the hypotheses of Proposition~\ref{gr:prop:upper} (Theorem~\ref{gr:thm:j73full}). All clique sizes, the Johnson graphs $J(n,k)$ and quantitative gaps are treated in~\cite{Tom26cl}; for CAT(0) spaces and Ptolemaic pseudometrics the converse holds there exactly for $s\in\{2,3,4\}$.

For a class $\mathcal M$ of metric spaces and a finite graph $G=(V,E)$, write $\kappa_{\mathcal M}(G)$ for the supremum of $\sum_{e\in E}d(e)/\Cq(d)$ over all nonzero pseudometrics $d=f^*d_Y$ induced by maps $f\colon V\to Y$ with $(Y,d_Y)\in\mathcal M$. Write $\kappa_{\mathrm{tree}}(G)$, $\kappa_{\mathrm{Hilb}}(G)$ and $\kappa_{\mathbb H}(G)$ when $\mathcal M$ is the class of all real trees, all real Hilbert spaces, and all real hyperbolic spaces $\mathbb H^N$ ($N\ge2$, of sectional curvature $-1$), respectively. By Lemma~\ref{gr:lem:tripod}, $L(G)$ is attained by a three-point tripod pseudometric $d(p_i,p_j)=\alpha_i+\alpha_j$ ($\alpha_i\ge0$), which embeds isometrically into a finite metric tree and into $\R^2$, and is approximated after $1/\varepsilon$ rescaling in $\mathbb H^2$ via $\exp_o(\varepsilon p_i)$ as $\varepsilon\to0^+$. Since real trees, Hilbert spaces and hyperbolic spaces are CAT(0), for every graph $G$ whose edge set is partitioned into $t\ge1$ cliques of size $s\ge2$ we have
\[
L(G)\le\kappa_{\mathrm{tree}}(G),\,\kappa_{\mathrm{Hilb}}(G),\,\kappa_{\mathbb H}(G)\le\kappa(G)\le\kappa_P(G)\le\kappa_m(G)\le\frac{s^2}4\,t,
\]
where the last bound is Lemma~\ref{gr:lem:cliquecover}.

A metric space $(Y,d_Y)$ has \emph{strict negative type} if $\sum_{x,y\in S}w_xw_y\,d_Y(x,y)\le0$ for every finite $S\subset Y$ and every $w\in\R^S$ with $\sum_{x\in S}w_x=0$, with equality only when $w=0$.

\begin{lemma}\label{gr:lem:snt}
Every real Hilbert space, every real hyperbolic space $\mathbb H^N$ ($N\ge1$), and every real tree has strict negative type.
\end{lemma}

\begin{proof}
Let $S\subset Y$ be a finite set of distinct points and $w\in\R^S$ with $\sum_{x\in S}w_x=0$. If $|S|\le1$ then $w=0$; assume $|S|\ge2$.

\emph{Hilbert spaces.} The set $S$ spans an affine subspace isometric to $\R^m$ ($1\le m\le|S|-1$). By Crofton's formula for affine hyperplanes in $\R^m$, there is a constant $c_m>0$ such that $\|x-y\|_2=c_m\int_{S^{m-1}}\int_{-\infty}^{\infty}\mathbf 1_{H_{u,t}\text{ separates }x,y}\,dt\,d\sigma(u)$, where $\sigma$ is the uniform probability measure on $S^{m-1}$ and $H_{u,t}=\{z\in\R^m:\langle u,z\rangle=t\}$. For any subset $A\subseteq S$, the identity $-\sum_{x,y\in S}w_xw_y(\mathbf 1_A(x)\mathbf 1_{A^c}(y)+\mathbf 1_{A^c}(x)\mathbf 1_A(y))=2\bigl(\sum_{x\in A}w_x\bigr)^2$ integrates to
\[
-\sum_{x,y\in S}w_xw_y\|x-y\|_2=2c_m\int_{S^{m-1}}\int_{-\infty}^{\infty}\Bigl(\sum_{x\in S:\,\langle u,x\rangle\le t}w_x\Bigr)^2 dt\,d\sigma(u)\ge0.
\]
If this vanishes, the nonnegative integrand vanishes on the open set of pairs $(u,t)$ with $t\notin\{\langle u,x\rangle:x\in S\}$, where it is locally constant. Choosing $u\in S^{m-1}$ so that the values $t_1<\dots<t_{|S|}$ of $\langle u,x\rangle$ ($x\in S$, ordered as $x_1,\dots,x_{|S|}$) are distinct, and comparing $t\in(t_{j-1},t_j)$ with $t\in(t_j,t_{j+1})$ (with $t_0=-\infty$ and $t_{|S|+1}=+\infty$), gives $w_{x_j}=0$ for every $j$.

\emph{Hyperbolic spaces.} The set $S$ lies in a totally geodesic $\mathbb H^m$ ($1\le m\le|S|-1$). If $m=1$, then $\mathbb H^1\cong\R$ is handled above. For $m\ge2$, let $\mu$ be the $\operatorname{Isom}(\mathbb H^m)$-invariant Radon measure on the space $\mathcal H_m$ of totally geodesic hyperplanes of $\mathbb H^m$, normalized so that hyperplanes meeting a unit segment have measure~$1$. Hyperplanes through a fixed point form a codimension-$1$ submanifold of $\mu$-measure~$0$; because $\mathbb H^m$ is uniquely geodesic, additivity along geodesics and isometry invariance give $d_{\mathbb H^m}(x,y)=\mu(\{H\in\mathcal H_m:H\text{ separates }x,y\})$. For any $H$ avoiding $S$, the square $\bigl(\sum_{x\in H^+}w_x\bigr)^2$ is independent of the choice of open half-space $H^+$ bounded by $H$, and integrating yields
\[
-\sum_{x,y\in S}w_xw_y\,d_{\mathbb H^m}(x,y)=2\int_{\mathcal H_m}\Bigl(\sum_{x\in H^+}w_x\Bigr)^2 d\mu(H)\ge0.
\]
If this vanishes, then $\sum_{x\in H^+}w_x=0$ for every hyperplane $H$ avoiding $S$, since $\mu$ has full support on $\mathcal H_m$. In the Klein projective ball model $\mathbb B^m=\{z\in\R^m:\|z\|_2<1\}$, totally geodesic hyperplanes are the nonempty intersections $\{z\in\mathbb B^m:\langle u,z\rangle=t\}$ ($u\in S^{m-1}$, $t\in(-1,1)$). Choosing $u\in S^{m-1}$ so that $-1<t_1<\dots<t_{|S|}<1$ where $t_j=\langle u,x_j\rangle$, and taking $t\in(t_j,t_{j+1})\subset(-1,1)$, gives $\sum_{i=1}^j w_{x_i}=0$ for $1\le j\le|S|-1$, hence $w=0$.

\emph{Real trees.} The convex hull of $S$ is a finite metric tree $T_S$ with positive edge lengths $\ell(e)>0$ (subdividing edges at points of $S$ lying in their interiors so that $S\subseteq V(T_S)$). Every edge $e$ separates $S$ into two nonempty parts $C(e)$ and $S\setminus C(e)$, and $d_T(x,y)=\sum_{e\in E(T_S)}\ell(e)\,\mathbf 1_{e\text{ separates }x,y}$, so
\[
-\sum_{x,y\in S}w_xw_y\,d_T(x,y)=2\sum_{e\in E(T_S)}\ell(e)\Bigl(\sum_{x\in C(e)}w_x\Bigr)^2\ge0.
\]
If this vanishes, then $\sum_{x\in C(e)}w_x=0$ for every $e\in E(T_S)$. Every leaf of $T_S$ belongs to $S$. Giving weight~$0$ to vertices in $V(T_S)\setminus S$ and pruning leaves of $T_S$ inductively forces $w_v=0$ at each leaf $v$, hence $w=0$.
\end{proof}

\begin{theorem}\label{gr:thm:sntks}
Let $G=(V,E)$ be a finite graph without isolated vertices whose edge set is partitioned into $t\ge1$ cliques $K_1,\dots,K_t$ of odd size $s\ge3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $f\colon V\to Y$ maps $V$ into a metric space $(Y,d_Y)$ of strict negative type and $d=f^*d_Y\ne0$ satisfies $\sum_{e\in E}d(e)=\frac{s^2}4t\,\Cq(d)$, then the pushforward uniform measures $\tilde\mu_a=\frac1s\sum_{u\in K_a}\delta_{f(u)}$ ($1\le a\le t$) are all equal. Writing $S=f(V)=\{p_1,\dots,p_r\}$ and $k_i=|K_a\cap f^{-1}(p_i)|$, the ordered profile $(k_1,\dots,k_r)$ is the same for every $K_a$ and satisfies $1\le k_i\le\frac{s-1}2$ (so $3\le r\le s$).
\item The following six conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L(G)=\frac{s^2}4t$;
\item $\kappa_{\mathrm{tree}}(G)=\frac{s^2}4t$;
\item $\kappa_{\mathrm{Hilb}}(G)=\frac{s^2}4t$;
\item $\kappa_{\mathbb H}(G)=\frac{s^2}4t$;
\item some map $\varphi\colon V\to\{1,\dots,r\}$ ($3\le r\le s$) gives every $K_a$ the same ordered profile $(k_1,\dots,k_r)$ with $1\le k_i\le\frac{s-1}2$;
\item some map $\pi\colon V\to\{1,2,3\}$ gives every $K_a$ the same balanced profile $(m_1,m_2,m_3)$ with $1\le m_i\le\frac{s-1}2$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Write $D=(d(u,v))_{u,v\in V}$. Since $d\ne0$, taking $\lambda=\frac12(e_u+e_v)$ for $d(u,v)>0$ gives $\Cq(d)\ge d(u,v)>0$; scale $d_Y$ so that $\Cq(d)=1$, which preserves strict negative type. For each $a$, let $\mu_a=\frac1s\mathbf 1_{K_a}$ be the uniform probability vector on $K_a$. Then $2\mu_a^{\mathsf T}D\mu_a=\frac4{s^2}\sum_{e\in E(K_a)}d(e)\le1$, and summing over $a$ with $\sum_Ed=\frac{s^2}4t$ forces $2\mu_a^{\mathsf T}D\mu_a=1$ for every $a$.

For $a,b\in\{1,\dots,t\}$ and $\varepsilon\in(0,1)$, expanding $2\lambda_\varepsilon^{\mathsf T}D\lambda_\varepsilon\le1=2\mu_a^{\mathsf T}D\mu_a$ along $\lambda_\varepsilon=(1-\varepsilon)\mu_a+\varepsilon\mu_b$, dividing by $2\varepsilon$ and letting $\varepsilon\to0^+$ gives $\mu_a^{\mathsf T}D\mu_b\le\frac12$ (and taking $\lambda_\varepsilon=(1-\varepsilon)\mu_a+\varepsilon e_v$ gives $(D\mu_a)_v\le\frac12$ for all $v\in V$). Setting $w=\tilde\mu_a-\tilde\mu_b\in\R^S$, we have $\sum_{x\in S}w_x=0$ and
\[
\sum_{x,y\in S}w_xw_y\,d_Y(x,y)=\mu_a^{\mathsf T}D\mu_a+\mu_b^{\mathsf T}D\mu_b-2\mu_a^{\mathsf T}D\mu_b=1-2\mu_a^{\mathsf T}D\mu_b\ge0.
\]
Strict negative type forces $w=0$, so $\tilde\mu_a=\tilde\mu_b$. Since $G$ has no isolated vertices, every $p\in S$ meets some $K_a$, hence meets every $K_a$ in the same number $k_p\ge1$ of vertices, with $\sum_{p\in S}k_p=s$. Because $\sum_{v\in K_a}\mu_a(v)(D\mu_a)_v=\frac12$ and $(D\mu_a)_v\le\frac12$, we have $(D\mu_a)_v=\frac12$ for all $v\in K_a$. Picking $v\in K_a\cap f^{-1}(p)$ and using $d_Y(p,q)\le\Cq(d)=1$ and $d_Y(p,p)=0$ gives $\frac12=\sum_{q\ne p}\frac{k_q}s d_Y(p,q)\le\frac{s-k_p}s$, so $k_p\le\frac{s-1}2$ (as $s$ is odd) and $3\le r\le s$.

\emph{Part~\textup{(2)}.} From the chain above, (i) implies (ii), (iii) and (iv). Let $n=|V|\ge s\ge3$.

To see that each of (ii), (iii) and (iv) implies (v), let $f^{(m)}\colon V\to Y_m\in\mathcal M$ have induced pseudometric $d^{(m)}\ne0$ with $\sum_Ed^{(m)}/\Cq(d^{(m)})\to\frac{s^2}4t$. Put $c_m=\Cq(d^{(m)})>0$ and $\bar d^{(m)}=d^{(m)}/c_m$, so $0\le\bar d^{(m)}\le\Cq(\bar d^{(m)})=1$. Passing to a subsequence, $\bar d^{(m)}\to\bar d$ with $\Cq(\bar d)=1$ and $\sum_E\bar d=\frac{s^2}4t$.
\begin{itemize}
\item For real trees, the $0$-hyperbolic four-point condition passes from $\bar d^{(m)}$ to $\bar d$, so the metric quotient of $(V,\bar d)$ embeds isometrically into a finite metric tree~\cite{gr:Buneman74}, which has strict negative type by Lemma~\ref{gr:lem:snt}.
\item For Hilbert spaces, $n$ points lie in an affine subspace isometric to $\R^{n-1}$. Translating $f^{(m)}(v_1)=0$ and scaling by $1/c_m$ puts $f^{(m)}(V)$ inside the compact ball $\overline B(0,1)\subset\R^{n-1}$, so a subsequence yields $f\colon V\to\R^{n-1}$ realizing $\bar d$.
\item For hyperbolic spaces, any $n$ points in $\mathbb H^{N_m}$ map isometrically into $\mathbb H^{n-1}$ ($n-1\ge2$) with $f^{(m)}(v_1)=o$. Passing to a further subsequence, $c_m\to c\in[0,\infty]$. If $c\in(0,\infty)$, then $f^{(m)}(V)$ stays in a compact ball of $\mathbb H^{n-1}$ and a limit realizes $\bar d$ in $(\mathbb H^{n-1},c^{-1}d_{\mathbb H^{n-1}})$. If $c=0$, the vectors $u^{(m)}_v=c_m^{-1}\exp_o^{-1}(f^{(m)}(v))\in T_o\mathbb H^{n-1}\cong\R^{n-1}$ lie in $\overline B(0,1)$ and $d_{\mathbb H^{n-1}}(\exp_o(c_mx),\exp_o(c_my))/c_m\to\|x-y\|_2$ uniformly on $\overline B(0,1)^2$, so a subsequential limit realizes $\bar d$ in $\R^{n-1}$. If $c=\infty$, Gromov hyperbolicity of $\mathbb H^{n-1}$~\cite[III.H.1.22]{BH} gives a universal $\Delta>0$ such that
\[
d^{(m)}(a,b)+d^{(m)}(c',d')\le\max\bigl(d^{(m)}(a,c')+d^{(m)}(b,d'),\,d^{(m)}(a,d')+d^{(m)}(b,c')\bigr)+\Delta
\]
for all $a,b,c',d'\in V$; dividing by $c_m\to\infty$ makes $\bar d$ $0$-hyperbolic, so its metric quotient embeds isometrically into a finite metric tree~\cite{gr:Buneman74}.
\end{itemize}
In every case $\bar d$ comes from a metric space of strict negative type by Lemma~\ref{gr:lem:snt}, so part~(1) gives~(v).

\emph{\textup{(v)} implies \textup{(vi)}.} Relabel $\{1,\dots,r\}$ so that $k_1\ge\dots\ge k_r\ge1$, and assign $k_1,\dots,k_r$ greedily to three bins, each time placing $k_j$ in a bin of smallest current sum. Suppose step $j$ first creates a bin sum $s_1+k_j\ge\frac{s+1}2$, where $s_1\le s_2\le s_3$ are the bin sums before step $j$. Since $k_j\le k_1\le\frac{s-1}2$, we have $s_1\ge1$, so bin~$1$ already received some $k_i\ge k_j$ ($i<j$), whence $s_1\ge k_j$. Then
\[
s+1\le 2(s_1+k_j)\le 3s_1+k_j\le s_1+s_2+s_3+k_j\le\sum_{i=1}^r k_i=s,
\]
a contradiction. Thus the final bin sums $(m_1,m_2,m_3)$ satisfy $m_1+m_2+m_3=s$ and $m_i\le\frac{s-1}2$ (hence $m_i=s-\sum_{l\ne i}m_l\ge1$). Composing $\varphi$ with this bin assignment gives~(vi).

\emph{\textup{(vi)} implies \textup{(i)}.} Given $\pi$ with constant balanced profile $(m_1,m_2,m_3)$ ($m_1\ge m_2\ge m_3\ge1$, $m_1\le\frac{s-1}2$), the cross-class edge counts are $(x,y,z)=(tm_1m_2,tm_1m_3,tm_2m_3)$, which satisfy $(x+y)z-xy=t^2m_1m_2m_3(s-2m_1)>0$. Definition~\ref{gr:def:L} (or Corollary~\ref{gr:cor:rainbow}) gives $L(G)\ge\omega(x,y,z)=\frac{(xy+yz+zx)^2}{4xyz}=\frac{s^2}4t$, hence~(i).
\end{proof}

\begin{corollary}[computer-assisted]\label{gr:cor:j73}
For the Johnson graph $J(7,3)$,
\[
\kappa_{\mathrm{tree}}(J(7,3))<\frac{525}4,\qquad \kappa_{\mathrm{Hilb}}(J(7,3))<\frac{525}4,\qquad \kappa_{\mathbb H}(J(7,3))<\frac{525}4,
\]
strictly below $\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))=\frac{525}4$. In particular, the strictness hypothesis in Theorem~\ref{gr:thm:sntks} cannot be weakened to ordinary negative type.
\end{corollary}

\begin{proof}
The $210$ edges of $J(7,3)$ partition into $t=21$ pair cliques $K_{ab}=\{T\in\binom{[7]}3:\{a,b\}\subset T\}\cong K_5$ ($s=5$), and $J(7,3)$ has no isolated vertices. As in Section~\ref{gr:subsec:open}, the negative-type metric $d_0$ equal to $5/8$ on pairs of triples meeting in $0$ or $2$ points and $5/12$ on pairs meeting in $1$ point gives $\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))=\frac{525}4$. By Theorem~\ref{gr:thm:sntks}\textup{(2)}, attaining $\frac{525}4$ in real trees, Hilbert spaces or hyperbolic spaces is equivalent to admitting a map $\pi\colon\binom{[7]}3\to\{1,2,3\}$ giving every $K_{ab}$ the same ordered balanced profile, which up to relabelling colours can only be $(2,2,1)$. Then $\pi^{-1}(3)$ is a Fano plane $F$ (Steiner triple system $STS(7)$, unique up to $S_7$), and $\pi^{-1}(1),\pi^{-1}(2)$ split every $K_{ab}\setminus F$ into $(2,2)$. No such partition exists, as backtracking and an $\mathbb F_2$ nullspace enumeration in the ancillary script \texttt{verify\_ks\_odd.py} confirm, independently of the search mentioned in Section~\ref{gr:subsec:open} (the script also confirms that varying permutations of $(2,2,1)$ do admit a map $V(J(7,3))\to\{1,2,3\}$, and directly rules out the finer profiles $(1,1,1,1,1)$ and $(2,1,1,1)$ by Cayley's theorem~\cite{gr:Cayley1850} that at most two Fano planes in $\binom{[7]}3$ can be pairwise disjoint).
\end{proof}

\begin{corollary}\label{gr:cor:oddline}
Let $X$ be a finite nonempty simple $s$-regular graph ($s\ge3$ odd). Then $\kappa_{\mathrm{tree}}(\Lambda(X))=\frac{s^2}4|V(X)|$ (equivalently $L$, $\kappa_{\mathrm{Hilb}}$ or $\kappa_{\mathbb H}$ equals $\frac{s^2}4|V(X)|$) if and only if $E(X)$ partitions into three edge-disjoint $m_i$-factors with $m_1+m_2+m_3=s$ and $1\le m_i\le\frac{s-1}2$. In particular, equality implies that $X$ has a $k$-factor for some odd $k$ with $1\le k\le\frac{s-1}2$.
\end{corollary}

\begin{proof}
The vertex stars $K_v=\{e\in E(X):v\in e\}\cong K_s$ partition $E(\Lambda(X))$ into $t=|V(X)|$ cliques, and $\Lambda(X)$ is $2(s-1)$-regular. Apply Theorem~\ref{gr:thm:sntks}\textup{(2)}: the fibres of $\pi$ are edge-disjoint $m_i$-factors, and since $s$ is odd, some $m_i$ is odd.
\end{proof}

We now show that for both $\kappa$ and $\kappa_P$, the converse of Theorem~\ref{gr:thm:sntks} fails for every odd $s\ge5$. For a finite simple graph $X=(V,E)$ with $E\ne\emptyset$ and a probability vector $\lambda$ on $E$, write $y_v=\sum_{e\ni v}\lambda_e$, so that $\sum_{v\in V}y_v=2$ and $0\le y_v\le1$.

\begin{lemma}\label{gr:lem:tfquad}
Let $X=(V,E)$ be a finite simple triangle-free graph with $E\ne\emptyset$ and maximum degree $\Delta(X)\le s$, and let $1<\beta\le s$. Then for every probability vector $\lambda$ on $E$,
\[
f(\lambda):=\sum_{v\in V}y_v^2-\beta\sum_{e\in E}\lambda_e^2\le 1-\frac{\beta-1}s,
\]
with equality on the uniform distribution of any vertex star of degree~$s$.
\end{lemma}

\begin{proof}
Let $\lambda^*$ maximize $f$ over the simplex of probability vectors on $E$, with value $M=f(\lambda^*)$. First-order optimality on this simplex gives a multiplier $\mu\in\R$ such that $\frac12\frac{\partial f}{\partial\lambda_e}(\lambda^*)=y_u+y_v-\beta\lambda_e^*\le\mu$ for every $e=uv\in E$, with equality whenever $\lambda_e^*>0$. Multiplying by $\lambda_e^*$ and summing over $e\in E$ gives $\mu=f(\lambda^*)=M$.

Choose $v_0\in V$ maximizing $y_v$; then $y_{v_0}>0$ since $\sum_vy_v=2$. Let $e_1=v_0u_1,\dots,e_d=v_0u_d$ be the edges at $v_0$ with $\lambda_{e_i}^*>0$, so $1\le d\le\deg_X(v_0)\le s$ and $\sum_{i=1}^d\lambda_{e_i}^*=y_{v_0}$. Summing $M=y_{v_0}+y_{u_i}-\beta\lambda_{e_i}^*$ over $i=1,\dots,d$ yields $dM=(d-\beta)y_{v_0}+\sum_{i=1}^dy_{u_i}$. Because $X$ is triangle-free, the neighbours $u_1,\dots,u_d$ form an independent set, so every edge of $X$ meets at most one $u_i$ and $\sum_{i=1}^dy_{u_i}\le\sum_{e\in E}\lambda_e^*=1$. Hence
\[
dM\le(d-\beta)y_{v_0}+1.
\]
If $d\ge\beta$, then $y_{v_0}\le1$ gives $M\le 1-\frac{\beta-1}d\le 1-\frac{\beta-1}s$. Suppose now that $d<\beta$. Maximality of $y_{v_0}$ gives $y_{u_i}\le y_{v_0}$, so summing $M\le2y_{v_0}-\beta\lambda_{e_i}^*$ gives $dM\le(2d-\beta)y_{v_0}$. If $2d\le\beta$, then $M\le0<1-\frac{\beta-1}s$. Otherwise $y_{v_0}\ge\frac d{2d-\beta}M$, and substituting this into $dM\le(d-\beta)y_{v_0}+1$ (using $\beta-d>0$) yields $\frac{d^2}{2d-\beta}M\le1$, so
\[
M\le\frac{2d-\beta}{d^2}=\frac1\beta-\frac{(\beta-d)^2}{\beta d^2}\le\frac1\beta=1-\frac{\beta-1}\beta\le 1-\frac{\beta-1}s.
\]
On the uniform distribution of a star of degree~$s$, we have $f(\lambda)=1+\frac1s-\frac\beta s=1-\frac{\beta-1}s$.
\end{proof}

For a finite simple graph $X=(V,E)$ with vertex--edge incidence matrix $B\in\{0,1\}^{V\times E}$, the adjacency matrix of $\Lambda(X)$ is $A_{\Lambda(X)}=B^{\mathsf T}B-2I_E$. For any two-value metric $d$ on $E$ with distance matrix $D=d_2A_{\Lambda(X)}+d_1(J-I-A_{\Lambda(X)})$ ($0<d_1<d_2\le2d_1$) and any probability vector $\lambda$ on $E$ ($y=B\lambda$),
\[
2\lambda^{\mathsf T}D\lambda=2d_1+2(d_2-d_1)\Bigl(\sum_{v\in V}y_v^2-\beta\sum_{e\in E}\lambda_e^2\Bigr),\qquad \beta=2+\frac1{d_2/d_1-1}.
\]
With $d_2=\frac s{2(s-1)}$, every vertex star $K_v\cong K_s$ has edge sum $\binom s2 d_2=\frac{s^2}4$ and $2d_1+2(d_2-d_1)\bigl(1-\frac{\beta-1}s\bigr)=2d_2\bigl(1-\frac1s\bigr)=1$. By Lemma~\ref{gr:lem:tfquad}, whenever $X$ is simple, triangle-free ($E\ne\emptyset$) with $\Delta(X)\le s$ and $s\ge\beta$, we have $\Cq(d)\le1$, with equality $\Cq(d)=1$ whenever $\Delta(X)=s$.

\begin{proposition}\label{gr:prop:cubical}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $H=(W,F)$ be a finite simple graph and $r>0$. Endow the finite cubical subcomplex
\[
K_H:=\bigcup_{\substack{Q\subseteq W\\ Q\text{ independent in }H}}[0,r]^Q\subset[0,r]^W,
\]
where $[0,r]^Q=\{x\in[0,r]^W:x_w=0\text{ for all }w\notin Q\}$, with its induced Euclidean path metric $d_{K_H}$. Then $(K_H,d_{K_H})$ is a CAT(0) space, and the points $\{re_w:w\in W\}\subset K_H$ satisfy $d_{K_H}(re_u,re_v)=2r$ if $uv\in F$ and $d_{K_H}(re_u,re_v)=r\sqrt2$ if $uv\notin F$ ($u\ne v$).
\item For every finite nonempty simple triangle-free $s$-regular graph $X$ on $t$ vertices with $s\ge5$, taking $H=\Lambda(X)$ and $r=\frac s{4(s-1)}$ embeds $V(\Lambda(X))=E(X)$ into $K_{\Lambda(X)}$ with induced metric $d$ satisfying $\Cq(d)=1$ and $\sum_{e\in E(\Lambda(X))}d(e)=\frac{s^2}4t$. Hence $\kappa(\Lambda(X))=\kappa_P(\Lambda(X))=\frac{s^2}4t$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~\textup{(1)}.} As a finite subcomplex of $[0,r]^W$, $K_H$ is a complete geodesic cubical complex~\cite[I.7.19]{BH}. The radial homotopy $(x,\tau)\mapsto\tau x$ preserves each cube $[0,r]^Q$ and contracts $K_H$ to $0$, so $K_H$ is connected and simply connected.

At any vertex $v_S=r\mathbf 1_S\in\{0,r\}^W\cap K_H$ ($S\subseteq W$ independent in $H$), a face $F_{A,B}=\{x\in[0,r]^W:x_i=r\ (i\in A),\ x_j\in[0,r]\ (j\in B),\ x_k=0\ (k\notin A\cup B)\}$ ($A\cap B=\emptyset$, $A\cup B$ independent in $H$) contains $v_S$ if and only if $A\subseteq S\subseteq A\cup B$. Putting $B_1=S\setminus A\subseteq S$ and $B_2=B\setminus S\subseteq W\setminus S$, the directions leaving $v_S$ in $F_{A,B}$ are $\{-e_i:i\in B_1\}\sqcup\{+e_j:j\in B_2\}$, and $F_{A,B}\subseteq K_H$ if and only if $S\cup B_2$ is independent in $H$. Since $K_H\subset[0,r]^W$, the link $\operatorname{Lk}(v_S,K_H)$ is a simplicial complex on vertex set $U_-\sqcup U_+$, where $U_-=\{-e_i:i\in S\}$ and $U_+=\{+e_j:j\in W\setminus S,\ S\cup\{j\}\text{ independent in }H\}$, and a nonempty subset $U'=\{-e_i:i\in B_1\}\sqcup\{+e_j:j\in B_2\}$ spans a simplex if and only if $S\cup B_2$ is independent in $H$. If $U'$ is a clique in the $1$-skeleton of $\operatorname{Lk}(v_S,K_H)$, then $S$ is independent, no edge of $H$ joins $S$ to $B_2$ (by definition of $U_+$), and no edge joins two vertices of $B_2$ (since each pair spans a $1$-simplex); hence $S\cup B_2$ is independent and $U'$ spans a simplex. Every vertex link is therefore a flag complex, so $(K_H,d_{K_H})$ is CAT(0) by Gromov's link condition~\cite[II.5.20]{BH} and the Cartan--Hadamard theorem~\cite[II.4.1]{BH}.

Let $u\ne v$ in $W$. If $uv\notin F$, the segment $[re_u,re_v]$ lies in $[0,r]^{\{u,v\}}\subseteq K_H$ and has length $r\sqrt2$, while the $1$-Lipschitz inclusion $K_H\hookrightarrow\R^W$ gives $d_{K_H}(re_u,re_v)\ge\|re_u-re_v\|_2=r\sqrt2$. If $uv\in F$, the path $re_u\to0\to re_v$ in $[0,r]^{\{u\}}\cup[0,r]^{\{v\}}\subseteq K_H$ has length $2r$. Conversely, no independent set of $H$ contains both $u$ and $v$, so every $x\in K_H$ satisfies $x_ux_v=0$. For any piecewise-linear path $\gamma\colon[0,1]\to K_H$ (a finite concatenation of segments inside single cubes) from $re_u$ to $re_v$, the intermediate value theorem applied to $\gamma(t)_u-\gamma(t)_v$ gives $t_0\in[0,1]$ with $\gamma(t_0)_u=\gamma(t_0)_v=0$. Splitting $\gamma$ at $t_0$ and applying the $1$-Lipschitz projection $\pi_{uv}(x)=(x_u,x_v)$ to $\R^2$ gives $\operatorname{length}_{K_H}(\gamma)\ge\|(0,0)-(r,0)\|_2+\|(0,r)-(0,0)\|_2=2r$. Taking the infimum over such paths~\cite[I.7.4]{BH} yields $d_{K_H}(re_u,re_v)=2r$.

\emph{Part~\textup{(2)}.} With $H=\Lambda(X)$ and $r=\frac s{4(s-1)}$, we have $d_2=2r=\frac s{2(s-1)}$ and $d_2/d_1=\sqrt2$, so $\beta=2+\frac1{\sqrt2-1}=3+\sqrt2<5\le s$. By Lemma~\ref{gr:lem:tfquad} and the identity above, $\Cq(d)=1$, while $\sum_{E(\Lambda(X))}d=t\binom s2 d_2=\frac{s^2}4t$.
\end{proof}

\begin{proposition}\label{gr:prop:starprod}
For every finite nonempty simple triangle-free $s$-regular graph $X$ on $t$ vertices with $s\ge7$, equality $\kappa(\Lambda(X))=\frac{s^2}4t$ is already attained inside a finite $\ell_2$-product of metric stars $\mathcal Y=\prod_{v\in V(X)}T_v$.
\end{proposition}

\begin{proof}
Let each $T_v$ be a metric star with centre $o_v$ and $s$ legs of length $r=\frac s{2\sqrt6(s-1)}$ indexed by the edges at $v$; then $\mathcal Y$ is CAT(0)~\cite[II.1.15, II.1.16]{BH}. Map $e=uv\in E(X)$ to $p(e)\in\mathcal Y$ at the tip of leg $e$ in $T_u$ and $T_v$, and at $o_w$ for $w\notin\{u,v\}$. Adjacent distinct edges in $X$ have distance $\sqrt{(2r)^2+r^2+r^2}=r\sqrt6=\frac s{2(s-1)}=d_2$, while disjoint edges have distance $\sqrt{4r^2}=2r=\sqrt{2/3}\,d_2=d_1$. Here $\beta=2+\frac1{\sqrt{3/2}-1}=4+\sqrt6<7\le s$, so Lemma~\ref{gr:lem:tfquad} gives $\Cq(d)=1$ and $\sum_{E(\Lambda(X))}d=\frac{s^2}4t$.
\end{proof}

\begin{theorem}\label{gr:thm:kssharp}
For every odd integer $s\ge5$, let $a=\frac{s+1}2$ if $s\equiv1\pmod4$ and $a=\frac{s+3}2$ if $s\equiv3\pmod4$. There is an explicit connected triangle-free $s$-regular graph $X_s$ on $t_s=5as+1$ vertices (for example $t_5=76$ and $t_7=176$) with no odd $k$-factor ($1\le k<s$). Its line graph satisfies
\[
L(\Lambda(X_s)),\,\kappa_{\mathrm{tree}}(\Lambda(X_s)),\,\kappa_{\mathrm{Hilb}}(\Lambda(X_s)),\,\kappa_{\mathbb H}(\Lambda(X_s))<\frac{s^2}4\,t_s=\kappa(\Lambda(X_s))=\kappa_P(\Lambda(X_s)).
\]
\end{theorem}

\begin{proof}
Put $d=2a-s\in\{1,3\}$ and $h=\frac{a-1}2$; note that $a\ge3$ is odd, and when $d=3$ we have $a\ge5$ and $h\ge2$. Start from the balanced blow-up of $C_5$ with classes $V_c=\{(c,i):i\in\Z_a\}$ ($c\in\Z_5$, $5a$ vertices, $2a$-regular, triangle-free), where every $(c,i)$ is joined to every $(c+1,j)$. Delete the edges:
\begin{itemize}
\item $(0,i)\text{--}(1,i)$ and $(2,i)\text{--}(3,i)$ for $0\le i\le h$;
\item $(1,i)\text{--}(2,i)$ and $(3,i)\text{--}(4,i)$ for $h+1\le i\le a-1$;
\item $(4,i)\text{--}(0,i+h)$ for $0\le i\le h$;
\item and, when $d=3$, the $2$-factor $\{(c,i)\text{--}(c+1,i+1\bmod a):c\in\Z_5,\ i\in\Z_a\}$.
\end{itemize}
In the third bullet $h\le i+h\le 2h=a-1$, so no wrap-around occurs; when $d=3$, $h\ge2$ makes the $+1$ shift disjoint from shifts $0$ and $+h$, so no edge is deleted twice. In the first three bullets $(0,h)$ loses two edges ($(0,h)\text{--}(1,h)$ and $(4,0)\text{--}(0,h)$) and every other vertex loses one; adding the $2$-factor when $d=3$ increases every deleted degree by~$2$. Between $V_c$ and $V_{c+1}$ every vertex keeps at least $a-1>a/2$ neighbours ($d=1$) or $a-2>a/2$ neighbours ($d=3$), so by pigeonhole each adjacent bipartite slice is connected, and thus the remaining graph $B_s$ is connected, simple and triangle-free, with degree $s-1$ at $(0,h)$ and degree~$s$ at the other $5a-1$ vertices.

Form $X_s$ on $t_s=5as+1$ vertices by taking $s$ disjoint copies $B_s^{(1)},\dots,B_s^{(s)}$ of $B_s$ and joining a new vertex $v_0$ to the unique degree-$(s-1)$ vertex of each copy by a bridge $e_j$. Then $X_s$ is connected, simple, triangle-free and $s$-regular. If $H\subseteq X_s$ were a $k$-factor with $k$ odd and $1\le k<s$, then in each odd component $B_s^{(j)}$ (of odd order $5a$) the sum of $H$-degrees $5ak$ would be odd, forcing the unique bridge $e_j$ to lie in $H$ for all $j=1,\dots,s$ and hence $\deg_H(v_0)=s>k$, a contradiction. Corollary~\ref{gr:cor:oddline} therefore gives the strict inequalities, while Proposition~\ref{gr:prop:cubical}\textup{(2)} gives the equalities (and Proposition~\ref{gr:prop:starprod} realizes $\kappa(\Lambda(X_s))$ in $\prod_v T_v$ for $s\ge7$).
\end{proof}

Unlike $\Lambda(X_5)$, in $J(7,3)$ every vertex of a $15$-vertex star $S_a\cong\Lambda(K_6)$ outside a pair clique $K_{ab}$ has two edges to $K_{ab}$, so the cubical construction of Proposition~\ref{gr:prop:cubical} fails there (uniform mass on $S_a$ gives $\Cq(d)\ge\frac23+\frac1{2\sqrt2}>1$). We now prove, without~\ref{H:calc}--\ref{H:rect}, that $\kappa_P(J(7,3))<\frac{525}4$. Write $t_+:=\max(0,t)$ for $t\in\R$.

\begin{lemma}\label{gr:lem:mat33}
Let $E=(E_{ij})_{1\le i,j\le3}\in\R_{\ge0}^{3\times3}$ have row sums $r_i=\sum_{j=1}^3E_{ij}$, column sums $c_j=\sum_{i=1}^3E_{ij}$, total sum $S=\sum_{i,j=1}^3E_{ij}>0$, and $M:=\max(\max_ir_i,\max_jc_j)$. If $M\le\frac12S$, then
\[
W_1(E):=\sum_{i=1}^3r_i^2+\sum_{j=1}^3c_j^2-2\sum_{i,j=1}^3E_{ij}^2\le 2M(S-M).
\]
Moreover, if $M=\frac12S$ and $W_1(E)=\frac12S^2$, then $\min_ir_i=0$ or $\min_jc_j=0$.
\end{lemma}

\begin{proof}
Since $3M\ge\sum_ir_i=S$, we have $\frac13S\le M\le\frac12S$.

\emph{Case~1: $\frac13S\le M\le\frac49S$.} Put $\widehat E_{ij}=\frac13(r_i+c_j)-\frac19S$. Expanding the squares using $\sum_jE_{ij}=r_i$, $\sum_iE_{ij}=c_j$ and $\sum_ir_i=\sum_jc_j=S$ gives
\[
\sum_{i,j=1}^3(E_{ij}-\widehat E_{ij})^2=\sum_{i,j=1}^3E_{ij}^2-\frac13\sum_{i=1}^3r_i^2-\frac13\sum_{j=1}^3c_j^2+\frac19S^2,
\]
and hence $W_1(E)\le\frac13\sum_ir_i^2+\frac13\sum_jc_j^2+\frac29S^2$. On $\{r\in[0,M]^3:\sum_ir_i=S\}$ with $\frac13S\le M\le\frac12S$, the convex function $\sum_ir_i^2$ is maximized at permutations of $(M,M,S-2M)$, giving $\sum_ir_i^2\le 2M^2+(S-2M)^2=S^2-4MS+6M^2$, and likewise for $\sum_jc_j^2$. Therefore
\[
W_1(E)\le\frac23(S^2-4MS+6M^2)+\frac29S^2=2M(S-M)-\frac29(3M-S)(4S-9M)\le 2M(S-M).
\]

\emph{Case~2: $\frac38S\le M\le\frac12S$.} Rescale $E$ so that $S=2$. Then $\frac34\le M\le1$, $2M(S-M)=2-2\delta^2$ where $\delta:=1-M\in[0,\frac14]$, and $u_i:=1-r_i$, $v_j:=1-c_j$ satisfy $\sum_iu_i=\sum_jv_j=1$ and $u_i,v_j\ge\delta$. Permuting rows and columns and transposing $E$ if necessary, we may assume $\delta\le u_1\le u_2\le u_3$, $\delta\le v_1\le v_2\le v_3$ and $u_3\ge v_3$.

For every $t\in\R$ and $e\ge0$, we have $2e^2-2te+\frac12t_+^2\ge0$ (it equals $2(e-\frac12t)^2$ if $t\ge0$ and $2e(e-t)$ if $t<0$), with equality if and only if $e=\frac12t_+$. Applying this to $e=E_{ij}$ and $t=1-u_i-v_j$, summing over all $i,j$, and using $r_i^2+2u_ir_i=1-u_i^2$ and $c_j^2+2v_jc_j=1-v_j^2$ yields
\[
W_1(E)\le 2-\sum_{i=1}^3u_i^2-\sum_{j=1}^3v_j^2+\frac12\sum_{i,j=1}^3(1-u_i-v_j)_+^2=2-\frac12\Delta,
\]
where, using $(1-s)_+^2=(1-s)^2-(s-1)_+^2$ and $\sum_{i,j}(1-u_i-v_j)^2=3\sum_iu_i^2+3\sum_jv_j^2-1$,
\[
\Delta:=2\sum_{i=1}^3u_i^2+2\sum_{j=1}^3v_j^2-\sum_{i,j=1}^3(1-u_i-v_j)_+^2=1-\sum_{i=1}^3u_i^2-\sum_{j=1}^3v_j^2+\sum_{i,j=1}^3(u_i+v_j-1)_+^2.
\]
We show $\Delta\ge4\delta^2$ (giving $W_1(E)\le2-2\delta^2=2M(2-M)$).
\begin{itemize}
\item If $u_3+v_3\le1$: from $(u_i-\delta)(u_3-u_i)\ge0$ we get $u_i^2\le(u_3+\delta)u_i-\delta u_3$, so $\sum_iu_i^2\le u_3+\delta-3\delta u_3$, and likewise $\sum_jv_j^2\le v_3+\delta-3\delta v_3$. Hence $\Delta\ge1-\sum_iu_i^2-\sum_jv_j^2\ge4\delta^2+(1-3\delta)(1-u_3-v_3)+\delta(1-4\delta)\ge4\delta^2$.
\item If $u_3+v_3>1$: using $\sum_iu_i^2=u_3^2+(1-u_3)^2-2u_1u_2$ and $\sum_jv_j^2=v_3^2+(1-v_3)^2-2v_1v_2$, retaining $(u_3+v_3-1)^2$ gives
\[
1-\sum_{i=1}^3u_i^2-\sum_{j=1}^3v_j^2+(u_3+v_3-1)^2=2u_1u_2+2v_1v_2-(u_3-v_3)^2.
\]
Substituting $v_3=1-v_1-v_2$ yields the two identities $2v_1v_2-(u_3-v_3)^2+(u_3+v_2-1)^2=v_1(2-2u_3-v_1)$ and $v_1(2-2u_3-v_1)+(u_3+v_1-1)^2=(1-u_3)^2$. Thus:
\begin{itemize}
\item if $u_3+v_1\ge1$ (so also $u_3+v_2\ge1$), retaining both extra squares gives $\Delta\ge 2u_1u_2+(1-u_3)^2\ge 2\delta^2+(2\delta)^2=6\delta^2\ge4\delta^2$;
\item if $u_3+v_2\ge1>u_3+v_1$, retaining $(u_3+v_2-1)^2$ gives $\Delta\ge 2u_1u_2+v_1\bigl((1-u_3)+(1-u_3-v_1)\bigr)\ge 2\delta^2+2\delta^2=4\delta^2$;
\item if $u_3+v_2<1$, write $u_i=\delta+x_i$, $v_j=\delta+y_j$ ($0\le x_1\le x_2$, $0\le y_1\le y_2$) and $X=x_1+x_2\ge0$. Then $u_3-v_3=y_1+y_2-X\ge0$ and $X>y_2-\delta$, and $\Delta-4\delta^2\ge 2x_1x_2+\phi(X)$, where $\phi(X):=2\delta X+2\delta(y_1+y_2)+2y_1y_2-(y_1+y_2-X)^2$. Since $\phi'(t)=2\delta+2(y_1+y_2-t)>0$ for all $t<X\le y_1+y_2$, $\phi$ is strictly increasing on $[0,X]$. If $y_2\le\delta$, then $\phi(X)\ge\phi(0)=y_1(2\delta-y_1)+y_2(2\delta-y_2)\ge0$. If $y_2>\delta$, then $X>y_2-\delta>0$, so $\phi(X)>\phi(y_2-\delta)=\delta(4y_2-3\delta)+y_1(2y_2-y_1)\ge\delta^2+y_1^2\ge0$.
\end{itemize}
\end{itemize}
Since $\frac38<\frac49$, Cases~1 and~2 cover all $M\in[\frac13S,\frac12S]$.

Finally, suppose $S=2$, $M=1$ ($\delta=0$) and $W_1(E)=2$. Equality in the first step forces $E_{ij}=\frac12(1-u_i-v_j)_+$ for all $i,j$, so $\sum_{i,j}(1-u_i-v_j)_+=2\sum_{i,j}E_{ij}=4$; since $t_+-(-t)_+=t$ and $\sum_{i,j}(1-u_i-v_j)=3$, this forces $\sum_{i,j}(u_i+v_j-1)_+=1$, together with $\Delta=0$. The branch $u_3+v_3\le1$ gives $\sum_{i,j}(u_i+v_j-1)_+=0\ne1$, impossible. In $u_3+v_3>1$: if $u_3+v_2<1$, then $v_2>0$ (else $v_3=1$, forcing $u_3=1$ and $u_3+v_2=1$), so $y_2=v_2>0=\delta$ and $\Delta\ge\phi(X)>\phi(v_2)\ge0$, impossible; if $u_3+v_1\ge1$, then $0=\Delta\ge(1-u_3)^2$, so $u_3=1$ and $r_3=0$; if $u_3+v_2\ge1>u_3+v_1$, then $0=\Delta\ge 2u_1u_2+v_1((1-u_3)+(1-u_3-v_1))$ with $1-u_3-v_1>0$ forces $v_1=u_1=0$, so $u=(0,1-u_3,u_3)$, $v=(0,1-v_3,v_3)$, and checking all nine pairs (using $u_3\ge v_3$ and $u_3+v_3>1$) gives $\sum_{i,j}(u_i+v_j-1)_+=(u_3+v_3-1)+(u_3-v_3)=2u_3-1=1$, whence $u_3=1$ (contradicting $1>u_3+v_1$). Undoing any transposition yields $\min_ir_i=0$ or $\min_jc_j=0$.
\end{proof}

\begin{lemma}\label{gr:lem:sixpt}
Let $d$ be a Ptolemaic pseudometric on a six-element index set $A\sqcup B$ with $A=\{a_1,a_2,a_3\}$ and $B=\{b_1,b_2,b_3\}$. Put $S_{AA}=\sum_{1\le i<j\le3}d(a_i,a_j)$, $S_{BB}=\sum_{1\le k<l\le3}d(b_k,b_l)$ and $S_{AB}=\sum_{i,k=1}^3d(a_i,b_k)$. Then
\[
S_{AA}+S_{BB}\le S_{AB}.
\]
Moreover, if $S_{AA}=S_{BB}=\frac12S_{AB}$, then there is a bijection $\pi\colon\{1,2,3\}\to\{1,2,3\}$ such that $d(a_i,b_{\pi(i)})=0$ for $i=1,2,3$.
\end{lemma}

\begin{proof}
Write $D_{ik}=d(a_i,b_k)\ge0$, $S=S_{AB}=\sum_{i,k}D_{ik}$, $P_\pi=\sum_{i=1}^3D_{i,\pi(i)}$ for $\pi\in S_3$, and $M=\max_{\pi\in S_3}P_\pi$. If $S=0$, then $D_{ik}=0$ for all $i,k$, so $S_{AA}=S_{BB}=0$ by the triangle inequality and any $\pi\in S_3$ works. Assume $S>0$.

For any $\pi\in S_3$ and $1\le i<j\le3$, letting $m$ be the unique index in $\{1,2,3\}\setminus\{i,j\}$, the triangle inequality gives $d(a_i,a_j)\le D_{i,\pi(m)}+D_{j,\pi(m)}$. Summing over the three pairs $\{i,j\}$ hits every entry $D_{r,\pi(s)}$ ($r\ne s$) once, giving $S_{AA}\le S-P_\pi$; symmetrically $S_{BB}\le S-P_\pi$. Maximizing over $\pi\in S_3$ yields $S_{AA}\le S-M$ and $S_{BB}\le S-M$.

If $M>\frac12S$, then $S_{AA}+S_{BB}\le 2(S-M)<S$ (and $S_{AA}=S_{BB}=\frac12S$ cannot occur). Assume $M\le\frac12S$. Ptolemy's inequality~\eqref{gr:eq:ptolemy} on each of the nine quadruples $\{a_i,a_j,b_k,b_l\}$ ($1\le i<j\le3$, $1\le k<l\le3$) sums to
\[
S_{AA}\,S_{BB}\le\sum_{1\le i<j\le3}\sum_{1\le k<l\le3}(D_{ik}D_{jl}+D_{il}D_{jk}).
\]
Arrange the nine entries of $D$ into the matrix
\[
E:=\begin{pmatrix} D_{11}&D_{22}&D_{33}\\ D_{23}&D_{31}&D_{12}\\ D_{32}&D_{13}&D_{21}\end{pmatrix}\in\R_{\ge0}^{3\times3}.
\]
Its row sums $r_1,r_2,r_3$ are $P_\pi$ for the three even permutations in $S_3$, and its column sums $c_1,c_2,c_3$ are $P_\pi$ for the three odd permutations, so $\sum_{i,j}E_{ij}=S$ and $\max(\max_ir_i,\max_jc_j)=M\le\frac12S$. Every unordered pair $\{D_{ik},D_{jl}\}$ ($i\ne j$, $k\ne l$) extends uniquely to a permutation in $S_3$ and thus corresponds to a unique pair of distinct entries of $E$ sharing a row or a column; hence twice the right-hand side above equals $W_1(E)$. Lemma~\ref{gr:lem:mat33} therefore gives
\[
S_{AA}\,S_{BB}\le\frac12W_1(E)\le M(S-M).
\]
If $S_{AA}\le M$, then $S_{AA}+S_{BB}\le M+(S-M)=S$. Otherwise $M<S_{AA}\le S-M$, so $S_{AA}>0$ and $(S-M-S_{AA})(S_{AA}-M)\ge0$, i.e., $M(S-M)\le S_{AA}(S-S_{AA})$; dividing $S_{AA}S_{BB}\le S_{AA}(S-S_{AA})$ by $S_{AA}>0$ gives $S_{AA}+S_{BB}\le S$.

If $S_{AA}=S_{BB}=\frac12S$, then $M\le S-S_{AA}=\frac12S$ and $\frac14S^2=S_{AA}S_{BB}\le\frac12W_1(E)\le M(S-M)\le\frac14S^2$, forcing $M=\frac12S$ and $W_1(E)=\frac12S^2$. By Lemma~\ref{gr:lem:mat33}, some row sum $r_i$ or column sum $c_j$ vanishes, so $P_\pi=0$ for some $\pi\in S_3$; since $D_{ik}\ge0$, $d(a_i,b_{\pi(i)})=0$ for $i=1,2,3$.
\end{proof}

The inequality $S_{AA}+S_{BB}\le S_{AB}$ is the balanced $(+1,+1,+1,-1,-1,-1)$ special case of Ercan's theorem that every six-point Ptolemaic metric space is of negative type~\cite[Theorem~9.1]{gr:Erc26}; Lemma~\ref{gr:lem:sixpt} proves this case directly and establishes its equality characterization.

For a pseudometric $d$ on a finite set $V$, let $Q=V/{\sim}$ be the metric quotient by $u\sim v\iff d(u,v)=0$, writing $[v]\in Q$ for the class of $v$. The line graph $\Lambda(K_6)$ has vertex set $E(K_6)=\binom{[6]}2$ ($15$ vertices), $60$ edges $E(\Lambda(K_6))$ partitioned into the six vertex stars $K_v=\{e\in E(K_6):v\in e\}\cong K_5$ ($v\in[6]$), and $45$ non-edges $\overline E(\Lambda(K_6))$ (disjoint pairs of edges of $K_6$).

\begin{proposition}\label{gr:prop:lk6}
Let $d$ be a Ptolemaic pseudometric on $V(\Lambda(K_6))=E(K_6)$ with $\Cq(d)=1$ and $\sum_{e\in E(\Lambda(K_6))}d(e)=\frac{75}2$. Then all six vertex stars $K_1,\dots,K_6$ induce the same pushforward uniform measure on the metric quotient $Q=E(K_6)/{\sim}$. In particular, $|Q|\in\{3,4,5\}$, and the multiplicity $k_x:=|\{e\in K_v:[e]=x\}|$ is independent of $v\in[6]$ and lies in $\{1,2\}$ for every $x\in Q$.
\end{proposition}

\begin{proof}
Put $D=(d(e,f))_{e,f\in E(K_6)}$ and, for each $v\in[6]$, let $\mu_v=\frac15\mathbf 1_{K_v}$. Then $2\mu_v^{\mathsf T}D\mu_v=\frac4{25}\sum_{E(K_v)}d\le1$, so $\sum_{E(K_v)}d\le\frac{25}4$. Since the six stars partition $E(\Lambda(K_6))$ and $\sum_{E(\Lambda(K_6))}d=\frac{75}2=6\cdot\frac{25}4$, we have $2\mu_v^{\mathsf T}D\mu_v=1$ for every $v\in[6]$. For each $f\in E(K_6)$ and $\varepsilon\in(0,1)$, expanding $2\lambda_\varepsilon^{\mathsf T}D\lambda_\varepsilon\le1$ at $\lambda_\varepsilon=(1-\varepsilon)\mu_v+\varepsilon\mathbf 1_{\{f\}}$ as $\varepsilon\to0^+$ gives $\sum_{g\in K_v}d(f,g)\le\frac52$. Summing over all $90$ pairs $(v,f)$ in $[6]\times E(K_6)$ counts every unordered pair $\{f,g\}$ ($f\ne g$) four times, giving
\[
4\sum_{E(\Lambda(K_6))}d+4\sum_{\overline E(\Lambda(K_6))}d\le 90\cdot\frac52=225,
\]
whence $2\sum_{\overline E(\Lambda(K_6))}d\le\frac{75}2=\sum_{E(\Lambda(K_6))}d$, with equality if and only if $\sum_{g\in K_v}d(f,g)=\frac52$ for every $(v,f)\in[6]\times E(K_6)$.

Let $\mathcal P$ be the set of $10$ unordered partitions $\{A,B\}$ of $[6]$ into two $3$-element sets, and write $E(A)=\binom A2$, $E(B)=\binom B2$, $S_{AA}=\sum_{\{e,f\}\subset E(A)}d(e,f)$, $S_{BB}=\sum_{\{e,f\}\subset E(B)}d(e,f)$ and $S_{AB}=\sum_{e\in E(A),\,f\in E(B)}d(e,f)$. Each of the $60$ edges $\{e,f\}\in E(\Lambda(K_6))$ spans a unique $3$-set $e\cup f$ and so lies inside $E(A)$ or $E(B)$ for a unique $\{A,B\}\in\mathcal P$. Each of the $45$ non-edges $\{e,f\}\in\overline E(\Lambda(K_6))$ spans a $4$-set $e\cup f$, and assigning the two remaining vertices one to each side gives exactly two partitions in $\mathcal P$ separating $e$ and $f$ into $E(A)$ and $E(B)$. By Lemma~\ref{gr:lem:sixpt}, $S_{AB}-S_{AA}-S_{BB}\ge0$ for every $\{A,B\}\in\mathcal P$, so
\[
0\le\sum_{\{A,B\}\in\mathcal P}(S_{AB}-S_{AA}-S_{BB})=2\sum_{\overline E(\Lambda(K_6))}d-\sum_{E(\Lambda(K_6))}d\le0.
\]
Hence $S_{AB}=S_{AA}+S_{BB}$ for every $\{A,B\}\in\mathcal P$, and $\sum_{g\in K_v}d(f,g)=\frac52$ for all $v\in[6]$ and $f\in E(K_6)$.

Fix $\{A,B\}\in\mathcal P$, let $E(A,B)$ be the nine edges of $K_6$ between $A$ and $B$, and put $X=\sum_{e\in E(A),\,w\in E(A,B)}d(e,w)$. Summing $\sum_{g\in K_v}d(e,g)=\frac52$ over $v\in A$, $e\in E(A)$ counts each $g\in E(A)$ twice (giving $4S_{AA}$) and each $w\in E(A,B)$ once (giving $X$), so $4S_{AA}+X=\frac{45}2$. Summing over $v\in B$, $e\in E(A)$ counts each $g\in E(B)$ twice (giving $2S_{AB}$) and each $w\in E(A,B)$ once (giving $X$), so $2S_{AB}+X=\frac{45}2$. Subtracting yields $S_{AB}=2S_{AA}$, and with $S_{AB}=S_{AA}+S_{BB}$ we get $S_{AA}=S_{BB}=\frac12S_{AB}$. By Lemma~\ref{gr:lem:sixpt}, there is a bijection $\pi\colon E(A)\to E(B)$ with $d(e,\pi(e))=0$ for all $e\in E(A)$. Writing $m_F(x)=|\{e\in F:[e]=x\}|$ for $F\subseteq E(K_6)$ and $x\in Q$, this says $m_{E(A)}(x)=m_{E(B)}(x)$ for every $\{A,B\}\in\mathcal P$ and $x\in Q$.

Now fix distinct $u,v\in[6]$ and $x\in Q$, and set $W=[6]\setminus\{u,v\}$. Summing $m_{E(A)}(x)-m_{E(B)}(x)=0$ over the $\binom42=6$ partitions $A=\{u\}\cup S$, $B=\{v\}\cup(W\setminus S)$ ($S\in\binom W2$) counts every $\{u,w\}$ ($w\in W$) $+3$ times, every $\{v,w\}$ $-3$ times, every $\{w_1,w_2\}\subset W$ once in $E(A)$ and once in $E(B)$ (cancelling), and $\{u,v\}$ zero times. Adding and subtracting $3\,\mathbf 1_{[\{u,v\}]=x}$ gives $3(m_{K_u}(x)-m_{K_v}(x))=0$, so $m_{K_u}(x)=m_{K_v}(x)$ for all $u,v\in[6]$ and $x\in Q$.

Every $x\in Q$ equals $[e]$ for some $e\in E(K_6)$, so its common star multiplicity $k_x:=m_{K_v}(x)$ satisfies $k_x\ge1$ and $\sum_{x\in Q}k_x=5$. Since $d(e,f)\le\Cq(d)=1$ for all $e,f$, choosing $e\in K_v$ with $[e]=x$ gives $\frac52=\sum_{f\in K_v}d(e,f)=\sum_{y\ne x}k_yd(x,y)\le 5-k_x$, whence $k_x\in\{1,2\}$ for every $x\in Q$ and $|Q|\in\{3,4,5\}$.
\end{proof}

\begin{theorem}[computer-assisted]\label{gr:thm:j73full}
For the Johnson graph $J(7,3)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa(J(7,3))\le\kappa_P(J(7,3))<\frac{525}4=\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))$;
\item assuming~\ref{H:calc}, \ref{H:field}, \ref{H:geod} and~\ref{H:cat}, we have $\tau(J(7,3))<\frac{525}4$ over every field.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $V=\binom{[7]}3$ ($|V|=35$). As in Corollary~\ref{gr:cor:j73}, the $21$ pair cliques $K_{ab}\cong K_5$ partition $E(J(7,3))$ and $\mathrm{SDP}(J(7,3))=\kappa_m(J(7,3))=\frac{525}4$. By positive homogeneity, $\kappa_P(J(7,3))=\sup_{d\in\mathcal K_P}\sum_{E(J(7,3))}d$, where $\mathcal K_P$ is the set of Ptolemaic pseudometrics on $V$ with $\Cq(d)=1$. Since $d\mapsto\Cq(d)$ is continuous, the pseudometric and Ptolemy constraints are closed, $0\le d\le\Cq(d)=1$ gives boundedness, and $\mathcal K_P$ is nonempty (containing every scaled nonzero cut pseudometric), $\mathcal K_P$ is compact. Hence the linear objective $\sum_{E(J(7,3))}d$ attains $\kappa_P(J(7,3))\le\frac{525}4$ at some $d\in\mathcal K_P$.

Suppose for contradiction that $\sum_{E(J(7,3))}d=\frac{525}4$. Testing $\mu_{ab}=\frac15\mathbf 1_{K_{ab}}$ gives $\sum_{E(K_{ab})}d\le\frac{25}4$ for each of the $21$ pair cliques, so equality $\sum_{E(K_{ab})}d=\frac{25}4$ and $2\mu_{ab}^{\mathsf T}D\mu_{ab}=1$ hold for every $\{a,b\}\in\binom{[7]}2$. For each $a\in[7]$, let $S_a=\{T\in V:a\in T\}$ ($|S_a|=15$). The bijection $T\mapsto T\setminus\{a\}$ is a graph isomorphism $J(7,3)[S_a]\xrightarrow{\sim}\Lambda(K_6)$ taking the six pair cliques $K_{ab}$ ($b\ne a$) onto the six vertex stars of $K_6$. Hence the restricted Ptolemaic pseudometric $d|_{S_a}$ satisfies $\sum_{E(S_a)}d=6\cdot\frac{25}4=\frac{75}2$ and $1=2\mu_{ab}^{\mathsf T}D|_{S_a}\mu_{ab}\le\Cq(d|_{S_a})\le\Cq(d)=1$, so $\Cq(d|_{S_a})=1$.

Applying Proposition~\ref{gr:prop:lk6} to each $d|_{S_a}$ and pushing forward along the canonical injection $S_a/{\sim}_{d|_{S_a}}\hookrightarrow Q:=V/{\sim}_d$ shows that for every $a\in[7]$, all six pair cliques $K_{ab}$ ($b\ne a$) induce the same pushforward uniform measure $\tilde\mu_{ab}$ on $Q$. Any two pairs $\{a,b\}$ and $\{c,d\}$ either meet (and lie in a common star $S_a$) or are linked by $\{a,c\}$ ($\tilde\mu_{ab}=\tilde\mu_{ac}=\tilde\mu_{cd}$), so all $21$ pair cliques induce the same pushforward uniform measure on $Q$. Hence every $x\in Q$, being $[T]$ for some $T\in K_{bc}$, lies in the support of every $\tilde\mu_{ab}$, and each injection $S_a/{\sim}_{d|_{S_a}}\hookrightarrow Q$ is a bijection, so $|Q|\in\{3,4,5\}$ and every $x\in Q$ has common multiplicity $k_x\in\{1,2\}$ across all $21$ pair cliques (ordered profile $(2,2,1)$, $(2,1,1,1)$ or $(1,1,1,1,1)$). Merging two classes of size~$1$ for $(2,1,1,1)$, or two disjoint pairs of classes of size~$1$ for $(1,1,1,1,1)$, and composing with $V\to Q$ yields a map $V\to\{1,2,3\}$ giving every $K_{ab}$ the same fixed ordered profile $(2,2,1)$, which does not exist (Corollary~\ref{gr:cor:j73}). Thus $\kappa_P(J(7,3))<\frac{525}4$, and $\kappa(J(7,3))\le\kappa_P(J(7,3))$ gives~\textup{(i)}. Part~\textup{(ii)} follows from~\textup{(i)} and Proposition~\ref{gr:prop:upper}.
\end{proof}

An explicit $3$-partition of $V(J(7,3))$ with cross-class weights $(90,36,36)$ gives $L(J(7,3))\ge\frac{648}5$. The ancillary script \texttt{verify\_ks\_odd.py} verifies this partition together with all algebraic and combinatorial identities of Lemmas~\ref{gr:lem:mat33} and~\ref{gr:lem:sixpt}, Proposition~\ref{gr:prop:lk6} and Theorem~\ref{gr:thm:j73full}. Under the hypotheses of Theorem~\ref{thm:D}, $\tau(J(7,3))$ therefore lies in $[\frac{648}5,\frac{525}4)$.

\subsection{Network coding and tensor capacity}\label{gr:subsec:netcode}
\begin{remark}[Network coding and tensor capacity]\label{gr:rem:netcode}
Let $G=(V,E)$ be a multigraph with capacities $c\colon E\to\mathbb Z_{\ge1}$ and let $(s_1,t_1),\dots,(s_k,t_k)$ be
sessions with demands $D_1,\dots,D_k$, where $s_i\ne t_i$. The \emph{demand graph} has an edge $s_it_i$ for each
session. Put $\mathcal W=\bigotimes_{e=ab\in E}E_{ab}(2)^{\otimes c(e)}$ and $Y=\bigotimes_iE_{s_it_i}(2)^{\otimes D_i}$, and
let the \emph{tensor capacity} $\mathrm{cap}_\kk$ be the supremum of the rates $r$ with
$Y^{\otimes\lfloor rm\rfloor}\lesssim\mathcal W^{\otimes m}$ asymptotically over $\kk$, where $\lesssim$ denotes restriction. By Strassen's
theorem~\cite{Strassen88},
\[
\mathrm{cap}_\kk=\min_F\frac{\sum_{e\in E}c(e)\,d_F(e)}{\sum_iD_i\,d_F(s_i,t_i)},
\]
the minimum over the spectral points $F$ on $V$ over $\kk$. The same minimum over all pseudometrics on $V$ is the
maximum concurrent flow (routing rate) $\lambda$, by linear programming duality. Flattening ranks bound
$\mathrm{cap}_\kk$ by the cut bound. Hence $\lambda\le\mathrm{cap}_\kk\le$ cut bound.

\emph{Codes give restrictions.} Consider a deterministic zero-error network code. It runs on a fixed schedule,
independent of the data. Each use of an edge has one designated sender, and the symbol sent depends only on the
sender's own messages and on symbols it received strictly earlier. Then each tuple of messages has exactly one
consistent transcript. The 0/1 maps $\lvert\text{received},\text{sent}\rangle\mapsto\sum[\text{consistent}]\,
\lvert\text{messages},\text{outputs}\rangle$ at the vertices therefore restrict the product of the used wires
exactly to the product of the demanded wires, with coefficients $0$ and $1$. This holds for nonlinear codes and in
every characteristic. Thus the coding rate is at most $\mathrm{cap}_\kk$ for every field $\kk$. Over $\mathbb C$,
classical network codes are known to yield perfect quantum network coding even by local operations and classical
communication~\cite{gr:KLNR09,gr:KLNR10}.

\emph{(a) Characterization.} Call a demand graph $H$ \emph{cut-sufficient} if $H\subseteq K_4$, $H\subseteq C_5$, or
$H$ has vertex cover number at most two (a union of two stars). By Papernov, Lomonosov and
Seymour~\cite{gr:Pap76,gr:Lom85,gr:Sey80}, these are exactly the demand graphs for which the cut condition
suffices for routing on every supply graph. We have $\mathrm{cap}_\kk=\lambda$ on every network with demand graph
$H$, over every field, if and only if $H$ is cut-sufficient.
\begin{itemize}
\item The ``if'' direction follows from the cut bound.
\item For ``only if'', every demand graph that is not cut-sufficient contains $3K_2$ or $K_3\sqcup K_2$ as a
  subgraph. This follows from the Tutte--Berge formula by a short case analysis; the ancillary files check all
  graphs on at most seven vertices.
\item For $3K_2$ take a network-coding counterexample with three sessions on six distinct terminals, such as the
  $24$-vertex witness of~\cite{gr:iQua26}. Its code shows $\mathrm{cap}_\kk>\lambda$ in every characteristic.
\item For $K_3\sqcup K_2$ take the Okamura--Seymour instance $K_{2,3}$, where $\lambda=3/4$ and
  $\mathrm{cap}_\kk>3/4$~\cite{gr:Whet26,gr:Wil26,gr:Pav26}.
\item To pass from a subgraph to $H$, give the remaining sessions demand $\varepsilon$, attach the remaining
  vertices of $H$ as pendant leaves, and join components by bridges of small capacity $\eta$. Routing does not
  increase by more than $O(\eta)$. The formula above gives
  $\mathrm{cap}_\kk\ge(1/\mathrm{cap}'+\varepsilon\,k/\min(1,\eta))^{-1}$, where $\mathrm{cap}'$ is the tensor
  capacity of the witness, so the strict inequality survives for small $\varepsilon$.
\end{itemize}
By contrast, network coding and routing have the same capacity region on every network with demand graph $H$
whenever $H$ has matching number at most two~\cite{gr:CC26}. Therefore on demand graphs such as $K_3\sqcup K_2$, tensor
capacity exceeds both on some network, while coding never beats routing.

\emph{(b) Size of the gap.} The following rests on~\cite[Theorem~7.1 and Corollary~8.2]{OAI:F}: for every
$\alpha>1/2$, polynomials of degree less than $n$ can be multiplied by division-free circuits with
$O(n(1+\log n)^\alpha)$ operations, uniformly over all fields. Over $\mathbb F_2$, convolution with a fixed one-hot
vector $e_j$ is a cyclic shift. We keep the inputs for $e_j$ as vertices that send fixed bits, replace fan-out by
binary copy trees, and attach the outputs as pendant vertices. This gives, for every shift $j$, a unit-capacity
network of maximum degree three on $N=O(n(\log n)^\alpha)$ vertices with a rate-one code for the sessions
$x_i\to y_{i+j}$. A vertex of a graph of maximum degree three has fewer than $3\cdot2^r$ vertices within distance
$r$. Averaging over $j$ as in~\cite{gr:AFKL19} therefore gives a shift with
$\sum_id(x_i,y_{i+j})\ge\frac34 n(\log_2n-5)$, and hence $\lambda=O((\log n)^{\alpha-1})$. Consequently, for every
$\varepsilon>0$ there are bounded-degree networks on $N$ vertices on which network coding, and hence tensor
capacity in every characteristic, exceeds routing by a factor $\Omega((\log N)^{1/2-\varepsilon})$. Earlier, amplifying a finite counterexample gave factors $(\log N)^c$ for some unspecified $c>0$~\cite{gr:ZLL26}.
\end{remark}

\section{Odd-cycle complements in the Shannon spectrum}\label{sec:shannon}

This section concerns the complements $\Cb{q}$ of the odd cycles $C_q$, $q=2n+1\ge7$. For every such $q$,
\[
2<\Theta(\Cb{q})\le\vartheta(\Cb{q})=1+\frac{1}{\cos(\pi/q)}
\]
by Lovász~\cite{sh:Lovasz79} and Bohman and Holzman~\cite{sh:BohmanHolzman03}. For $q=7$ the upper bound is $2.1099\ldots$. Bohman and Holzman proved the strict lower bound by an independent set of size $2^k+1$ in a suitable power $\Cb{q}^{\boxtimes k}$. For $\Cb{7}$ they found $17$ vertices in the fourth power, so that $\Theta(\Cb{7})\ge17^{1/4}$. Their construction uses dimension $k=2^{n-1}$. Zhu~\cite{sh:Zhu25} lowered the dimension to the number $r_n$ of partitions of $2(n-1)$ into powers of two, which is $\exp(O(\log^2 n))$, through \emph{good boxes} (defined in Subsection~\ref{sh:subsec:boxes}). His bound $(2^{r_n}+1)^{1/r_n}$ improved the previous records from $q=9$ on, for instance to $65^{1/6}$ for $\Cb{9}$. For $q=7$ it coincides with the bound of Bohman and Holzman.

\subsection{Results}
The computations are described in Subsections~\ref{sh:subsec:comp4} and~\ref{sh:subsec:boxes}, and their run statistics are in the ancillary files.

\begin{theorem}\label{sh:thm:record}
$\alpha(\Cb{7}^{\boxtimes5})\ge35$. Consequently $\Theta(\Cb{7})\ge35^{1/5}=2.03616\ldots$, beyond the bound $17^{1/4}=2.03054\ldots$ of Bohman and Holzman.
\end{theorem}

Larger values have been reported by others (Section~\ref{subsec:intro-shannon}). The independent set of Theorem~\ref{sh:thm:record} is explicit and has an algebraic description: it is a union of five cosets of a cyclic subgroup of $\Z_7^5$ of order $7$ (Subsection~\ref{sh:subsec:record}). By Theorem~\ref{sh:thm:4d} below, $35>2\cdot17=\alpha(\Cb{7})\,\alpha(\Cb{7}^{\boxtimes4})$, so the set is not a product with a set of lower dimension. The next theorem shows that four dimensions cannot do better than Bohman and Holzman did.

\begin{theorem}[computer-assisted for $q\in\{7,9\}$]\label{sh:thm:4d}
$\alpha(\Cb{7}^{\boxtimes4})=17$, and $\alpha(\Cb{2n+1}^{\boxtimes4})=16$ for every $n\ge4$.
\end{theorem}

For $n\ge5$ the proof is a short counting argument (Proposition~\ref{sh:prop:counting}). For $\Cb{7}$ and $\Cb{9}$ it is a two-level exhaustive search. Thus, among the complements of odd cycles of length at least $7$, only $\Cb{7}$ has a fourth power with independence number above the trivial value $2^4$. As a consequence, the standard bound $\alpha(G^{\boxtimes(d+1)})\le\alpha(G^{\boxtimes d})\,q/n$ (Lemma~\ref{sh:lem:window}) gives $\alpha(\Cb{7}^{\boxtimes5})\le39$ and $\alpha(\Cb{9}^{\boxtimes5})\le36$.

For $\Cb{9}$, an independent set of size $33$ in the fifth power would give $\Theta(\Cb{9})\ge33^{1/5}$. Zhu's construction has a rigid shape, which we call orthant type (Definition~\ref{sh:def:orthant}). In five dimensions this shape is impossible.

\begin{theorem}[computer-assisted]\label{sh:thm:orthant}
$\Cb{9}^{\boxtimes5}$ has no independent set of size $33$ of orthant type. Equivalently, Zhu's box $B(4,4,4,4,4)$ is not good (Subsection~\ref{sh:subsec:boxes}).
\end{theorem}

\begin{corollary}\label{sh:cor:zhu}
The box $B(4^k)$ is good if and only if $k\ge6$. In particular, six dimensions are optimal for Zhu's method on $\Cb{9}$.
\end{corollary}

Subsection~\ref{sh:subsec:stars} improves Zhu's lower bounds: for $\Cb{9}$ (Theorem~\ref{sh:thm:stars}) and, through his chain of boxes, for every $\Cb{2n+1}$ with $n\ge5$ (Theorem~\ref{sh:thm:alln} and Corollary~\ref{sh:cor:zhustrict}).

\subsection{Conventions and two elementary bounds}\label{sh:subsec:conv}
Write $q=2n+1$. Multiplication by $n$ maps $\{\pm1\}$ onto $\{\pm n\}$ in $\Z_q$, so $C_q$ is the Cayley graph of $\Z_q$ with connection set $\{\pm n\}$. We use this labeling throughout. Thus two distinct vertices of $\Cb{q}$ are non-adjacent exactly when they differ by $\pm n$. For $x,y\in\Z_q^d$ we say that coordinate $i$ \emph{separates} $x$ and $y$ if $x_i-y_i\equiv\pm n$. Otherwise $x$ and $y$ are \emph{near} in coordinate $i$. A set $P\subseteq\Z_q^d$ is independent in $\Cb{q}^{\boxtimes d}$ exactly when every two distinct points of $P$ are separated by some coordinate. Geometrically, $P$ is independent exactly when the cubes $x+\{0,\dots,n-1\}^d$, $x\in P$, are pairwise disjoint in the torus $\Z_q^d$. Packings of this kind go back to Baumert et al.~\cite{sh:Baumert71}. The automorphisms we use are the maps $x_i\mapsto\pm x_i+t$ of single coordinates and the permutations of coordinates.

A \emph{window} is a set of $n$ cyclically consecutive residues. It is a clique of $\Cb{q}$, and the $q$ windows cover every residue $n$ times. The \emph{profile} of $P$ in coordinate $i$ is the vector $(a_j)_{j\in\Z_q}$ with $a_j=|\{x\in P:x_i=j\}|$. We write $\alpha_d=\alpha(\Cb{q}^{\boxtimes d})$.

\begin{lemma}[window bound]\label{sh:lem:window}
Let $P$ be independent in $\Cb{q}^{\boxtimes d}$, and let $W_1,\dots,W_m$ be windows in $m$ distinct coordinates $i_1,\dots,i_m$. Then at most $\alpha_{d-m}$ points $x\in P$ satisfy $x_{i_l}\in W_l$ for all $l$. In particular the profile of $P$ in each coordinate has all window sums at most $\alpha_{d-1}$, and $\alpha_d\le\lfloor\alpha_{d-1}q/n\rfloor$.
\end{lemma}

\begin{proof}
Two such points are near in each of the coordinates $i_1,\dots,i_m$. So they are separated by another coordinate, and deleting the coordinates $i_1,\dots,i_m$ maps them injectively onto an independent set of $\Cb{q}^{\boxtimes(d-m)}$. Summing the $q$ window sums of a profile counts every point $n$ times.
\end{proof}

We use $\alpha_1=2$, $\alpha_2=4$ and $\alpha_3=8$ for all $q\ge7$. The lower bounds come from the product of the pair $\{0,n\}$ with itself. For the upper bounds, $\vartheta(\Cb{q})^2<5$ for all $q\ge7$ and $\vartheta(\Cb{q})^3<9$ for all $q\ge9$, since $\vartheta(\Cb{9})^3=8.795\ldots$ and $\vartheta(\Cb{q})$ decreases in $q$. The remaining value $\alpha(\Cb{7}^{\boxtimes3})=8$ follows from an exhaustive search: the vertex-transitive graph $\Cb{7}^{\boxtimes3}$ has no independent set of size $9$ containing $0$. The ancillary files contain two independent versions of this search.

For a set $P$ and a coordinate $i$, let $F_i(P)$ be the number of pairs of points of $P$ separated by coordinate $i$. In terms of the profile, $F_i(P)=\sum_{j\in\Z_q}a_ja_{j+n}$.

\begin{lemma}[pair count]\label{sh:lem:paircount}
If $P$ is independent in $\Cb{q}^{\boxtimes d}$, then $\sum_{i=1}^dF_i(P)\ge\binom{|P|}{2}$.
\end{lemma}

\begin{proof}
Every pair of points is separated by at least one coordinate.
\end{proof}

\begin{proposition}\label{sh:prop:counting}
$\alpha(\Cb{2n+1}^{\boxtimes4})=16$ for every $n\ge5$.
\end{proposition}

\begin{proof}
The product of four pairs $\{0,n\}$ gives $16$. Suppose $P$ is independent of size $17$. If $n\ge9$, Lemma~\ref{sh:lem:window} gives $|P|\le\lfloor8(2n+1)/n\rfloor=16$, a contradiction. Let $5\le n\le8$ and fix a coordinate with profile $(a_j)$. The complement of a residue $j$ is the union of two disjoint windows, so $a_j\ge17-2\cdot8=1$ by Lemma~\ref{sh:lem:window}. Write $a_j=1+e_j$ with $e_j\ge0$ and $\sum_je_j=16-2n$. The pairs $\{j,j+n\}$ form a cycle of length $q\ge11$, which has no triangles. By the theorem of Motzkin and Straus~\cite{sh:MotzkinStraus65}, $\sum_je_je_{j+n}\le\frac14\bigl(\sum_je_j\bigr)^2$. Hence
\[
F_i(P)=\sum_j(1+e_j)(1+e_{j+n})\le q+2(16-2n)+(8-n)^2=33-2n+(8-n)^2 .
\]
For $n=5,6,7,8$ the right side equals $32,25,20,17$. In each case $4F_i(P)<136=\binom{17}{2}$ for every coordinate, which contradicts Lemma~\ref{sh:lem:paircount}.
\end{proof}

For $n=4$ the same bound gives $F_i\le41$ and $4\cdot41\ge136$, and for $\Cb{7}$ with $18$ points it gives $4\cdot48\ge153$. The counting is then not decisive, and we turn to computation.

\subsection{An independent set of size \texorpdfstring{$35$}{35} for \texorpdfstring{$\Cb{7}$}{the complement of C7}}\label{sh:subsec:record}
Let $C=\{kg:k\in\Z_7\}\le\Z_7^5$ be the cyclic group generated by $g=(3,2,2,1,1)$, and let
\[
R=\{(0,0,0,0,0),\ (0,0,1,0,3),\ (0,0,3,1,0),\ (0,3,0,0,1),\ (0,3,2,1,5)\}.
\]

\begin{proof}[Proof of Theorem~\ref{sh:thm:record}]
Let $P=R+C$. Table~\ref{sh:tab:35} lists its $35$ elements; row $r$ contains $r+kg$ for $k=0,\dots,6$. Two distinct elements of $P$ differ by a vector in $C\setminus\{0\}$ or in a coset $(r-r')+C$ with $r\ne r'$. The six nonzero multiples of $g$ are $(3,2,2,1,1)$, $(6,4,4,2,2)$, $(2,6,6,3,3)$, $(5,1,1,4,4)$, $(1,3,3,5,5)$ and $(4,5,5,6,6)$. Each has a coordinate equal to $3$ or $4$, so each pair inside one coset is separated. For the ten unordered pairs $r\ne r'$, all seven vectors of $(r-r')+C$ also have a coordinate equal to $3$ or $4$. This is a finite check of $70$ vectors. Thus $P$ is independent in $\Cb{7}^{\boxtimes5}$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{l@{\quad}ccccccc}
\toprule
$r$ & $k=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
$00000$ & 00000 & 32211 & 64422 & 26633 & 51144 & 13355 & 45566\\
$00103$ & 00103 & 32314 & 64525 & 26036 & 51240 & 13451 & 45662\\
$00310$ & 00310 & 32521 & 64032 & 26243 & 51454 & 13665 & 45106\\
$03001$ & 03001 & 35212 & 60423 & 22634 & 54145 & 16356 & 41560\\
$03215$ & 03215 & 35426 & 60630 & 22141 & 54352 & 16563 & 41004\\
\bottomrule
\end{tabular}
\caption{The $35$ vectors of $P=R+C\subseteq\Z_7^5$. Two vertices of $\Cb{7}$ are non-adjacent exactly when they differ by $\pm3$; in the usual labeling, multiply every entry by $5$.}\label{sh:tab:35}
\end{table}

\begin{remark}\label{sh:rem:code}
Each coset of $C$ is itself independent, because $C$ is a \emph{separating} code: every nonzero codeword has an entry $\pm3$. Equivalently, every nonzero codeword has entries in all three classes $\{\pm1\},\{\pm2\},\{\pm3\}$, since multiplication by $2$ permutes these classes cyclically.\footnote{Subgroups alone cannot give the bound of Theorem~\ref{sh:thm:record}, in any dimension. A subgroup of $\Z_7^d$ that is independent in $\Cb{7}^{\boxtimes d}$ has order at most $7^{d/3}$, by a theorem of Guruswami and Riazanov~\cite[Theorem~1]{sh:GuruswamiRiazanov21}, who note that this bound already appears in~\cite[Corollary~2.1]{sh:CFGLS93}. Since $7^{1/3}=1.9129\ldots<17^{1/4}$, subgroups do not even reach the bound of Bohman and Holzman~\cite{sh:BohmanHolzman03}. The bound is attained for $d=3$, by the subgroup generated by $(1,2,3)$.} Unions of cosets of separating codes are close in spirit to the subgroup and lattice constructions of Buys, Polak and Zuiddam for fraction graphs~\cite{sh:BuysPolakZuiddam25}, of which $\Cb{7}$ is the case $7/3$.
\end{remark}

\subsection{Four dimensions: the computations}\label{sh:subsec:comp4}
We prove that $\Cb{7}^{\boxtimes4}$ has no independent set of size $N=18$ and that $\Cb{9}^{\boxtimes4}$ has none of size $N=17$. Together with the explicit set of size $17$ of Bohman and Holzman (an alternative one is in the ancillary files), the product set of size $16$ and Proposition~\ref{sh:prop:counting}, this proves Theorem~\ref{sh:thm:4d}. Let $P$ be a hypothetical independent set of size $N$. The proof normalizes $P$ by automorphisms in four steps and then refutes every remaining case by an exact search.

\emph{Step 1: profiles.} By Lemma~\ref{sh:lem:window}, every profile of $P$ sums to $N$ and has all window sums at most $\alpha_3=8$. For $q=7$, $N=18$ there are $28$ such profiles. Up to the dihedral group of $\Z_7$ they form $4$ classes, with representatives $(2,2,2,4,2,2,4)$, $(2,2,3,3,2,2,4)$, $(2,2,3,3,2,3,3)$ and $(2,3,2,3,2,3,3)$. For $q=9$, $N=17$ there are $495$ profiles in $35$ classes. Applying a map $x_i\mapsto\pm x_i+t$ in each coordinate, we may assume that every profile is a fixed class representative.

\emph{Step 2: pairing.} Let $E_{12}$ be the number of pairs of points near in both coordinates $1$ and $2$, and define $E_{34}$ in the same way. A pair counted by both would be near in all four coordinates, which is impossible. Hence $E_{12}+E_{34}\le\binom N2$. Exchanging the coordinate pairs $\{1,2\}$ and $\{3,4\}$ if necessary, we may assume $E_{12}\le\lfloor\binom N2/2\rfloor$. This is $76$ for $q=7$ and $68$ for $q=9$.

\emph{Step 3: first level.} The \emph{count matrix} of $P$ is the $q\times q$ matrix $M$ with $M_{jk}=|\{x\in P:(x_1,x_2)=(j,k)\}|$. Its row sums are the profile $a$ of coordinate $1$, and its column sums are the profile $b$ of coordinate $2$. By Lemma~\ref{sh:lem:window} with $m=2$, every cyclic $n\times n$ window of $M$ has sum at most $\alpha_2=4$. Moreover $E_{12}$ is determined by $M$. Swapping coordinates $1$ and $2$, we order the classes of $a$ and $b$. The automorphisms that preserve the normalization so far are generated by the reflections of $\Z_q$ that fix $a$ (acting on rows), those that fix $b$ (acting on columns), and the transposition when $a=b$. We may therefore assume that $M$ is lexicographically minimal in its orbit under this group. The canonical count matrices satisfying all these conditions number $1{,}456{,}271$ for $q=7$ (over $10$ class pairs) and $12{,}744{,}052$ for $q=9$ (over $630$ class pairs).

\emph{Step 4: second level.} Given $M$, the points have prescribed pairs $(x_1,x_2)$, and it remains to choose $(x_3,x_4)\in\Z_q^2$ for each point. Two points whose cells are near in both coordinates must be separated by coordinate $3$ or $4$. Moreover, the profiles of coordinates $3$ and $4$ must sum to $N$ and have window sums at most $8$. As in the proof of Proposition~\ref{sh:prop:counting}, this forces every entry of such a profile to be at least $N-16$, since the complement of a residue is the union of two windows. It also forces every entry to be at most $8-(n-1)(N-16)$, since a window containing the residue has $n-1$ further entries. The search uses these per-value bounds, which are $[2,4]$ for $q=7$ and $[1,5]$ for $q=9$. The translations and reflections of $\Z_q^2$ and the exchange of coordinates $3$ and $4$ preserve these conditions. We therefore fix the values of one point to $(0,0)$, restrict a second point, alone in its cell and near the first, to orbit representatives of the stabilizer of $(0,0)$, and order points with equal $(x_1,x_2)$ by their values. An exact depth-first search with bitset domains, forward checking and a most-constrained-first rule decides every case. No count matrix admits a completion.

\emph{Verification.}
\begin{itemize}[leftmargin=*]
\item A second program, written independently with a different algorithm (rows chosen from precomputed compositions), reproduces the canonical matrix lists exactly, as sets, for all class pairs and both values of $q$.
\item For $q=7$, a second implementation of the completion search, written for general $q$ with $128$-bit domains, repeats it on all $1{,}456{,}271$ count matrices and again finds no completion. It implements the same algorithm, so it guards against programming errors rather than against a flaw in the method.
\item The completion search agrees with an independent SAT encoding, solved with CaDiCaL~\cite{sh:CaDiCaL} through PySAT~\cite{sh:PySAT}, on random samples of count matrices for $q=7$ and $q=9$, part of them without any symmetry breaking. For $q=9$ the completion search has no second implementation; these samples and the two checks below are its cross-checks.
\item It agrees with the SAT encoding instance by instance on samples where both outcomes occur, for $17$ points of $\Cb{7}^{\boxtimes4}$ and $16$ points of $\Cb{9}^{\boxtimes4}$.
\item For known independent sets of these sizes, the normalizations produce a count matrix that occurs in the enumerated list, and the search finds a completion of it.
\end{itemize}

\subsection{Five dimensions: Zhu's boxes}\label{sh:subsec:boxes}
\begin{definition}\label{sh:def:orthant}
For $c\in\{0,1\}^k$ let $O_c\subseteq\Z_q^k$ be the set of $x$ with $x_i\in\{1,\dots,n\}$ when $c_i=0$ and $x_i\in\{n+1,\dots,2n\}$ when $c_i=1$. An independent set of $\Cb{q}^{\boxtimes k}$ is of \emph{orthant type} if it has the form $\{0\}\cup\{x_c:c\in\{0,1\}^k\}$ with $x_c\in O_c$.
\end{definition}

Write $x_{c,i}=\mu_{c,i}$ when $c_i=0$ and $x_{c,i}=-\mu_{c,i}$ when $c_i=1$, with $\mu_{c,i}\in\{1,\dots,n\}$. Two points in the same half of a coordinate are near in that coordinate. Hence the set is independent if and only if
\begin{enumerate}[label=(\roman*)]
\item every $\mu_c$ has an entry equal to $n$ (so $x_c$ is separated from $0$), and
\item for all $c\ne d$ there is a coordinate $i$ with $c_i\ne d_i$ and $\mu_{c,i}+\mu_{d,i}\in\{n,n+1\}$.
\end{enumerate}
We recall Zhu's definitions~\cite[Section~2]{sh:Zhu25}. The box $B(n_1,\dots,n_k)$ is $\prod_i\{1,\dots,2n_i\}$, and its boundary consists of the points with some coordinate $i$ equal to $1$ or $2n_i$. A \emph{skeleton} is a set of $2^k$ boundary points, every two of which differ by exactly one in some coordinate, and the box is \emph{good} if it has a skeleton. Distinct points of a skeleton differ in parity in some coordinate, so a skeleton has exactly one point in each parity class $c\in\{0,1\}^k$. The points $s_{c,i}=2\mu_{c,i}$ for $c_i=0$ and $s_{c,i}=2n+1-2\mu_{c,i}$ for $c_i=1$ lie in $B(n^k)$. Condition (i) says exactly that they lie on the boundary, and condition (ii) says exactly that every two of them differ by one in some coordinate. Thus orthant-type sets of size $2^k+1$ correspond to skeletons of $B(n^k)$, so they exist exactly when $B(n^k)$ is good. They are the sets that Zhu's proof of $\alpha(\Cb{2n+1}^{\boxtimes k})\ge2^k+1$ builds from a skeleton of $B(n^k)$, by adding the vertex $0$.

\begin{lemma}\label{sh:lem:mono}
If $B(n^k)$ is good, then so is $B(n^{k+1})$.
\end{lemma}

\begin{proof}
Given $\mu$ satisfying (i) and (ii) in dimension $k$, put $\mu'_{(c,0)}=(\mu_c,n)$ and $\mu'_{(c,1)}=(\mu_c,1)$. Condition (i) holds because $\mu_c$ contains $n$. Pairs with $c\ne d$ are separated as before, and the pair $(c,0),(c,1)$ is separated by the last coordinate, since $n+1\in\{n,n+1\}$.
\end{proof}

The conditions (i) and (ii) are invariant under the translations $c\mapsto c\oplus e$ of $\{0,1\}^k$, which correspond to the reflections $x_i\mapsto-x_i$ for $i$ in the support of $e$. They are also invariant under permutations of coordinates acting on classes and entries simultaneously. Hence we may assume that the sorted vector of $\mu_0$ is lexicographically minimal among the sorted vectors $\mu_c$, and that $\mu_0$ itself is sorted. This leaves $35$ cases for $\mu_0\in\{1,\dots,4\}^5$ when $n=4$, $k=5$. In each case every class $c$ is restricted to $\operatorname{sort}(\mu_c)\ge_{\mathrm{lex}}\mu_0$.

\begin{proof}[Proof of Theorem~\ref{sh:thm:orthant}]
We encode (i), (ii) and the normalization for $n=4$, $k=5$ as a propositional formula. Of the $35$ cases, $31$ are unsatisfiable. The other four cases are $\mu_0=(1,1,1,2,4)$, $(1,1,1,3,4)$, $(1,1,2,2,4)$ and $(1,1,2,3,4)$. We split them by the values $\mu_{e_i,i}$ for the unit vectors $e_i$, which are forced into $\{4-\mu_{0,i},5-\mu_{0,i}\}$ by the pair $(0,e_i)$, and sort these values over coordinates where $\mu_0$ has equal entries. This gives $37$ subcases. Each of them is unsatisfiable, one after a further split into four parts by the value of a single entry; the four parts cover the subcase, since the formula forces every entry to take exactly one value. Thus the theorem rests on $71$ unsatisfiable formulas, for $31$ cases and $40$ subcases. For each of them CaDiCaL~\cite{sh:CaDiCaL} produces a proof of unsatisfiability in the LRAT format~\cite{sh:LRAT}, and the formally verified checker \texttt{cake\_lpr}~\cite{sh:cakelpr} accepts all $71$ proofs. The ancillary files contain the script that generates the formulas and the $71$ formulas, with hashes of the formulas and of the proofs; the proofs are not included because of their size and can be regenerated with the solver version recorded there.

The encoding and its normalization reproduce Zhu's classification of good boxes in dimension at most $4$~\cite{sh:Zhu25}: $B(3^3)$ and $B(4^4)$ are not good, and $B(3^4)$ is good, with independent sets of size $17$ in $\Cb{7}^{\boxtimes4}$ that we verify directly. A second solver, a bitset depth-first search, agrees on all these cases. That $B(3^4)$ is good also follows from Zhu's good box $B(3,3,3,5)$, since decreasing a side preserves goodness~\cite[Section~2]{sh:Zhu25}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{sh:cor:zhu}]
Zhu shows that $B(4^6)$ is good, and Lemma~\ref{sh:lem:mono} extends this to every $k\ge6$. By Theorem~\ref{sh:thm:orthant} and Lemma~\ref{sh:lem:mono}, $B(4^k)$ is not good for any $k\le5$.
\end{proof}

\subsection{Star patterns and Zhu's lower bounds}\label{sh:subsec:stars}

Write $a_m=\alpha(G^{\boxtimes m})$ for a graph $G$, with $a_0=1$. Lower bounds on $\Theta(G)$ need not come from a single power:
a finite configuration can feed a linear recursion for $(a_m)$. We use the simplest such device, star patterns. For complements
of odd cycles it was used in an entry of 14 December 2026 on the tracker~\cite{sh:Mergen26tracker}, for $\Cb{7}$;
recursive constructions of a related kind give the recent lower bounds for $C_7$~\cite{sh:Gao26}.

\begin{definition}\label{sh:def:pattern}
Let $q=2n+1$. A \emph{pattern} of length $d$ is a word $P\in(\Z_q\cup\{\ast\})^d$; its \emph{stars} are the positions
$J(P)=\{i:P_i=\ast\}$. Two patterns $P,Q$ are \emph{compatible} if some coordinate $i\notin J(P)\cup J(Q)$ has $P_i-Q_i=\pm n$,
i.e.\ the two letters are distinct and non-adjacent in $\Cb{q}$, in the labelling of Subsection~\ref{sh:subsec:conv}.
\end{definition}

\begin{lemma}\label{sh:lem:pattern}
Let $\mathcal F$ be a nonempty family of pairwise compatible patterns of length $d$ over $\Z_q$, each with fewer than $d$ stars, and let $c_j$ be the number of members
with exactly $j$ stars ($0\le j<d$). Then, with $a_m=\alpha(\Cb{q}^{\boxtimes m})$,
\[
a_{t+d}\ \ge\ \sum_{j=0}^{d-1}c_j\,a_{t+j}\qquad(t\ge0),
\]
and $\Theta(\Cb{q})\ge r$, where $r$ is the unique positive root of $x^d=\sum_{j<d}c_jx^j$.
\end{lemma}

\begin{proof}
For $P\in\mathcal F$ with stars $p_1<\dots<p_j$, let $E_P$ map a word $w\in\Z_q^{\,t+j}$ to the word of length $d+t$ that has
$w_1,\dots,w_j$ at the positions $p_1,\dots,p_j$, the letters of $P$ at the other positions $\le d$, and $w_{j+1},\dots,w_{j+t}$ at
positions $d+1,\dots,d+t$. Apply $E_P$ to a maximum independent set of $\Cb{q}^{\boxtimes(t+j)}$, for every $P\in\mathcal F$.
Two words coming from the same $P$ are separated (some coordinate differs by $\pm n$) because their preimages are. Two words
coming from different patterns $P,Q$ are separated at a coordinate where $P$ and $Q$ carry non-adjacent letters. Separated words
are distinct, so we obtain an independent set of size $\sum_P a_{t+|J(P)|}$ in dimension $t+d$.

For the second claim, put $b_m=a_m/r^m$. The weights $c_jr^{\,j-d}$ are non-negative and sum to $1$, so
$b_{t+d}\ge\min_{j<d}b_{t+j}$, hence $b_m\ge\min(b_0,\dots,b_{d-1})>0$ for all $m$. Thus $a_m\ge c\,r^m$ for a constant $c>0$, and
$\Theta(\Cb{q})=\lim_m a_m^{1/m}\ge r$.
\end{proof}

Filling every star of every pattern with the two non-adjacent letters $0$ and $n$ shows $a_d\ge\sum_j2^jc_j$; the point of the
lemma is that a star is worth $x>2$, not $2$, in the limit. Near $x=2$ a pattern with $j$ stars gains $x^j-2^j\approx j2^{j-1}(x-2)$
over its $2^j$ fillings, so patterns with two stars are about four times, and patterns with three stars about twelve times, as
valuable as patterns with one.

\begin{theorem}[computer-assisted]\label{sh:thm:stars}
$\Theta(\Cb{9})\ge r_9=2.00635180569938\ldots$, the positive root of $x^6=2x^3+3x^2+37$. This improves Zhu's bound
$65^{1/6}=2.00517\ldots$~\cite{sh:Zhu25} and the values reported on the tracker (Remark~\ref{sh:rem:stars}).
\end{theorem}

\begin{proof}
The $42$ patterns of length $6$ in Table~\ref{sh:tab:stars} are pairwise compatible, with $(c_0,c_1,c_2,c_3)=(37,0,3,2)$.
This is a finite check of $\binom{42}{2}$ pairs, which the script \texttt{check\_stars.py} in the ancillary directory
\texttt{shannon/c9bar\_stars/} carries out. Lemma~\ref{sh:lem:pattern} with $q=9$ and $d=6$ gives
\[
a_{t+6}\ \ge\ 37a_t+3a_{t+2}+2a_{t+3}\qquad(t\ge0).
\]
At $z=65^{1/6}>2$ the polynomial $x^6-2x^3-3x^2-37$ takes the value $28-2z^3-3z^2<0$, so $r_9>65^{1/6}$. Exact rational bisection, also done by the script, gives
\[
2.006351805699389<r_9<2.006351805699390.\qedhere
\]
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{l}
\toprule
\emph{two stars:}\quad $51\ast\ast66,\ 61\ast\ast25,\ 65\ast1\ast6$\\
\emph{three stars:}\quad $\ast566\ast\ast,\ \ast625\ast\ast$\\
\midrule
\emph{37 words:}\quad 243123 643131 284123 684131 437231 837241 478131 878141 212523 612531 416631\\
\phantom{\emph{37 words:}}\quad 816641 122364 522372 163164 563172 316472 716481 357272 757281 121764 521772\\
\phantom{\emph{37 words:}}\quad 315872 715881 243117 284117 237225 278125 212517 216625 122358 163158 116466\\
\phantom{\emph{37 words:}}\quad 157266 121758 115866 000000\\
\bottomrule
\end{tabular}
\caption{A pairwise compatible family of $42$ patterns in $(\Z_9\cup\{\ast\})^6$, giving $a_{t+6}\ge37a_t+3a_{t+2}+2a_{t+3}$
for $\Cb{9}$. Two letters are non-adjacent in $\Cb{9}$ exactly when they differ by $\pm4$; in the usual labelling, multiply every
letter by $7$. Filling each star with $0$ or $4$ gives a $65$-element independent set of $\Cb{9}^{\boxtimes6}$; filling it with $4$ or $8$ gives one of orthant type (Definition~\ref{sh:def:orthant}).}\label{sh:tab:stars}
\end{table}

\begin{remark}\label{sh:rem:stars}
\emph{Comparison.} On the tracker~\cite{sh:Mergen26tracker}, entries of 13 and 14 December 2026, marked unverified, reported families of
$s$ single words and $c$ cycle gadgets in dimension $6$ with $s+2c=65$, giving $x^6=cx+s$; the largest value listed there was the
root $2.0056069304\ldots$ of $x^6=15x+35$. Theorem~\ref{sh:thm:stars} exceeds it, and structurally so:
$(2x^3+3x^2+37)-(15x+35)=(x-2)(2x^2+7x-1)>0$ for $x>2$, so the family of Table~\ref{sh:tab:stars} beats every family of type
$(35,15)$; the margin is $r_9-2.0056069\ldots\approx7.4\cdot10^{-4}$, and $r_9-65^{1/6}\approx1.2\cdot10^{-3}$.

\emph{How the family was found.} In Zhu's orthant framework (Definition~\ref{sh:def:orthant}, in $\mu$-form) we add Boolean
variables that merge a sub-cube of orthant classes into one pattern, with constraints for equal $\mu$-values off the star set, for
separation from all other classes and from the corner $0$ off the star set, and for pairwise compatibility of the merged patterns;
a weighted cardinality constraint (weight $j2^{j-1}$ for $j$ stars, a slight undercount of the gain
$x^j-2^j$ in units of $x-2$) asks for enough of them. Plain CDCL does not even reproduce $B(4^6)$ quickly, but with phase hints
from Zhu's $65$-set, CaDiCaL~\cite{sh:CaDiCaL} (through PySAT~\cite{sh:PySAT}) climbs: each solution is used as the warm start
for a slightly higher target. Raising the target step by step gave a sequence of strictly better families;
Table~\ref{sh:tab:stars} shows the last one.

\end{remark}

\medskip
\noindent\emph{Larger odd cycles.} For $n=7$ and every $n\ge9$, higher-arity expansions of good boxes, first posted by Davis~\cite{Dav26}, give lower bounds whose excess over $2$ exceeds that of Zhu's by a factor above $2^{r_n-d_n}$, where $d_n<r_n$ is the dimension of their good boxes; this factor tends to infinity with $n$~\cite[Theorem~2.4 and Corollary~2.5]{Tom26gb}. Here we work with Zhu's bounds
$\Theta(\Cb{2n+1})\ge(2^{r_n}+1)^{1/r_n}$, where $r_n$ is the number of binary partitions of $2(n-1)$, so $r_5=10$ and
$r_6=14$~\cite{sh:Zhu25}. They come from skeletons of $B(n^{r_n})$ (Subsection~\ref{sh:subsec:boxes}), which Zhu builds from
smaller boxes by replacing one coordinate with two. Star patterns survive this process, so one pattern in a small box improves
the bound.

Let $S$ be a skeleton of $B(n_1,\dots,n_k)$ and $J\subseteq\{1,\dots,k\}$. A \emph{mergeable pattern} of $S$ with star set $J$ is
a set $P\subseteq S$ of $2^{|J|}$ points that agree outside $J$, such that some point of $P$ lies on the boundary in a coordinate
outside $J$, and every point of $S\setminus P$ differs by exactly one from every point of $P$ in some coordinate outside $J$
(equivalently from one of them, since they agree outside $J$). A
family of disjoint mergeable patterns is \emph{compatible} if any two of its members differ by exactly one in a coordinate
outside both star sets. A mergeable pattern with $|J|=1$ is a \emph{mergeable line}.

\begin{lemma}\label{sh:lem:chain}
Let $S$ be a skeleton of $B(n_1,\dots,n_k)$ with a compatible family $\mathcal P$ of mergeable patterns, and let $a=n_j$.
\begin{enumerate}[label=(\alph*)]
\item Let $E_j(S)$ consist of the points $(x_{-j},t,2t)$ and $(x_{-j},t+2,2t-1)$ for $x\in S$ and $t=x_j$, where $x_{-j}$ omits
coordinate $j$. Then $E_j(S)$ is a skeleton of the box with sides $n_{-j},a+1,2a$. The images of a pattern $P\in\mathcal P$ with
star set $J$ form two mergeable patterns with star set $J$ if $j\notin J$, and one mergeable pattern with star set $J\setminus\{j\}$
together with the two new coordinates if $j\in J$. These patterns form a compatible family.
\item If $a\ge2$, let $D_j(S)$ be obtained by replacing $x_j$ with $x_j-2$ whenever $x_j>2a-2$. Then $D_j(S)$ is a skeleton of
the box with $n_j$ replaced by $a-1$, and the images of the members of $\mathcal P$ form a compatible family with the same star
sets.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x,y\in S$ with $t=x_j$ and $u=y_j$. The two images of $x$ differ by one in the last coordinate. If $|t-u|=1$, say
$u=t+1$, then the four pairs formed by $(t,2t),(t+2,2t-1)$ and $(t+1,2t+2),(t+3,2t+1)$ differ by one in the first or in the second
new coordinate; the case $u=t-1$ is symmetric. If $x$ and $y$ differ by one in a coordinate other than $j$, so do their images.
Thus any two points of $E_j(S)$ differ by one somewhere. If $x$ lies on the boundary in coordinate $j$, then $t\in\{1,2a\}$ and the
images $(1,2),(3,1),(2a,4a),(2a+2,4a-1)$ lie on the boundary of the new coordinates; boundary coordinates other than $j$ are
kept. Thus $E_j(S)$ is a skeleton, with $2^{k+1}$ distinct points; the two images of $x$ have parities $0$ and $1$ in the last
coordinate and the parity of $t$ in the other new one, so $E_j(S)$ has one point in each parity class. The same computation shows that if $x$ differs by one from $y$ in
coordinate $j$, then every image of $x$ differs by one from every image of $y$ in a new coordinate.

Let $P\in\mathcal P$ have star set $J$. If $j\notin J$, all points of $P$ have the same $t$, and their images with new
coordinates $(t,2t)$, respectively $(t+2,2t-1)$, form two sets $P^{(1)},P^{(2)}$ that agree outside $J$; they differ from each
other by one in the last coordinate. If $j\in J$, the images of $P$ agree outside $(J\setminus\{j\})\cup\{k,k+1\}$, where $k$ and
$k+1$ are the new coordinates. In both cases the boundary condition is inherited, because a boundary coordinate outside $J$
is either kept or, if it is $j$, replaced by a boundary coordinate among the new ones. Every other point of $E_j(S)$ is an
image of a point $y$ that differs by one from $P$ in some coordinate $l\notin J$; if $l\ne j$ this persists, and if $l=j$ it becomes
a difference of one in a new coordinate, which lies outside the new star sets. Compatibility follows in the same way.

(b) The map $v\mapsto v$ for $v\le2a-2$ and $v\mapsto v-2$ for $v\in\{2a-1,2a\}$ preserves parity, sends values that differ by
one to values that differ by one, and sends $\{1,2a\}$ to $\{1,2a-2\}$. Therefore any two points of $D_j(S)$ still differ by one in some coordinate,
in particular they stay distinct, and $D_j(S)$ is a skeleton; the patterns keep their properties.
\end{proof}

By the correspondence of Subsection~\ref{sh:subsec:boxes}, a skeleton of $B(n^K)$ with a compatible family $\mathcal P$ of
mergeable patterns gives a family of pairwise compatible patterns of length $K$ over $\Z_{2n+1}$. Take each point of
$S\setminus\bigcup\mathcal P$ and the vertex $0$ as words, and each $P\in\mathcal P$ as the pattern with stars on its star set and
the common letters of $P$ elsewhere. Points that differ by one in a coordinate carry letters that differ by $\pm n$ there, and
points on the boundary are separated from $0$.

\begin{theorem}\label{sh:thm:c11c13}
$\Theta(\Cb{11})\ge2.00020282668503\ldots$, the positive root of $x^{10}=16x^3+897$, and $\Theta(\Cb{13})\ge2.00000904197208\ldots$,
the positive root of $x^{14}=128x^4+14337$. These improve Zhu's bounds $1025^{1/10}=2.00019522\ldots$ and
$16385^{1/14}=2.00000871\ldots$.
\end{theorem}

\begin{proof}
The $16$ points of Table~\ref{sh:tab:b3335} form a skeleton of $B(3,3,3,5)$: each lies on the boundary, and any two differ by
exactly one in some coordinate. The points $x_8$ and $x_9$ form a mergeable line in coordinate $1$: they differ only there,
$x_8$ lies on the boundary in coordinate $3$, and each of the other $14$ points differs from $x_8$ by one in coordinate $2$, $3$ or
$4$.

For $n=5$, apply $E$ to each coordinate of side $3$, then to each new coordinate of side $4$, and finally $D$ to every side larger
than $5$. This gives a skeleton of $B(5^{10})$. By Lemma~\ref{sh:lem:chain}, the line becomes $16$ mergeable patterns with three
stars each: coordinate~$1$ is expanded into coordinates of sides $4$ and $6$, and that side-$4$ coordinate into coordinates of
sides $5$ and $8$; these two expansions add two stars, and the other four expansions double the number of patterns. They cover $128$ points, so we obtain $16$ patterns with three stars and $1025-128=897$ words. For $n=6$,
expand also the four coordinates of side $5$ before reducing to $B(6^{14})$; one of them is the side-$5$ coordinate obtained
from coordinate~$1$ in the second expansion, which adds a fourth star, and the other three double the number of patterns; the line becomes $128$ patterns with four stars, covering $2048$ points, and $16385-2048=14337$ words remain.
Lemma~\ref{sh:lem:pattern} gives $x^{10}=16x^3+897$ and $x^{14}=128x^4+14337$.
At Zhu's values $z=1025^{1/10}$ and $z'=16385^{1/14}$, both larger than $2$, the polynomials $x^{10}-16x^3-897$ and
$x^{14}-128x^4-14337$ take the values $16(8-z^3)<0$ and $128(16-z'^4)<0$, so the roots exceed Zhu's values. Exact rational
bisection gives the decimals.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rl@{\qquad}rl@{\qquad}rl@{\qquad}rl}
\toprule
$c$ & $x_c$ & $c$ & $x_c$ & $c$ & $x_c$ & $c$ & $x_c$\\
\midrule
$0$ & $(6,2,4,6)$ & $4$ & $(2,6,5,2)$ & $8$ & $(6,2,6,5)$ & $12$ & $(6,2,5,3)$\\
$1$ & $(5,4,6,6)$ & $5$ & $(1,4,5,2)$ & $9$ & $(5,2,6,5)$ & $13$ & $(5,4,5,1)$\\
$2$ & $(4,1,4,8)$ & $6$ & $(6,5,3,4)$ & $10$ & $(2,1,4,7)$ & $14$ & $(4,1,3,3)$\\
$3$ & $(3,3,2,10)$ & $7$ & $(5,5,1,6)$ & $11$ & $(1,3,2,9)$ & $15$ & $(3,3,1,5)$\\
\bottomrule
\end{tabular}
\caption{A skeleton of $B(3,3,3,5)$; the point $x_c$ has $x_{c,i}\equiv c_i\pmod2$, where $c=\sum_ic_i2^{i-1}$. The points $x_8$ and
$x_9$ form a mergeable line in coordinate $1$.}\label{sh:tab:b3335}
\end{table}

Zhu's construction expands every side $a<n$ into the sides $a+1$ and $2a$ (the map $E$ above is his
expansion~\cite[Proposition~2.6]{sh:Zhu25}) and then reduces all sides to $n$ (by the map $D$, as
in~\cite[Proposition~2.3]{sh:Zhu25}). Let $f_n(a)$ be the number of coordinates that
descend from one coordinate of side $a$: $f_n(a)=1$ for $a\ge n$ and $f_n(a)=f_n(a+1)+f_n(2a)$ for $a<n$. It does not depend on the
order of the expansions, and Zhu's proof shows $f_n(1)=r_n$~\cite[proof of Theorem~1.1]{sh:Zhu25}. We may therefore start the
chain at any box reached from $B(1)$ by these expansions in some order, with any skeleton of that box.

\begin{theorem}\label{sh:thm:alln}
For every $n\ge5$, $\Theta(\Cb{2n+1})>(2^{r_n}+1)^{1/r_n}$. More precisely, with $m=f_n(8)$, the capacity $\Theta(\Cb{2n+1})$ is at
least the positive root of $x^{r_n}=2^{r_n-4-m}x^m+2^{r_n}+1-2^{r_n-4}$.
\end{theorem}

\begin{proof}
The $32$ points of Table~\ref{sh:tab:b33458} form a skeleton of $B(3,3,4,5,8)$, and $x_{12},x_{28}$ form a mergeable line in
coordinate $5$: they differ only there, $x_{12}$ lies on the boundary in coordinate $3$, and every other point differs from
$x_{12}$ by one in one of the coordinates $1$ to $4$. Expand every coordinate of side smaller than $n$ by $E$ and then reduce
every side to $n$ by $D$. The result is a skeleton of $B(n^K)$ with $K=2f_n(3)+f_n(4)+f_n(5)+f_n(8)$. Since $f_n(4)=f_n(5)+f_n(8)$,
$f_n(2)=f_n(3)+f_n(4)$ and $f_n(1)=2f_n(2)$ for $n\ge5$, we get $K=f_n(1)=r_n$. Each of the $r_n-5$ expansions doubles the points,
so the descendants of the line are $2^{r_n-4}$ points; by Lemma~\ref{sh:lem:chain} they form $2^{r_n-4-m}$ mergeable patterns
with $m$ stars, the coordinates descending from coordinate $5$. Lemma~\ref{sh:lem:pattern} gives the equation. At
$z=(2^{r_n}+1)^{1/r_n}>2$ the polynomial $x^{r_n}-2^{r_n-4-m}x^m-(2^{r_n}+1-2^{r_n-4})$ takes the value $2^{r_n-4-m}(2^m-z^m)<0$, so
its positive root exceeds $z$.
\end{proof}

\begin{corollary}\label{sh:cor:zhustrict}
Zhu's bound $(2^{r_n}+1)^{1/r_n}$ equals $\Theta(\Cb{2n+1})$ for $n\le2$ and is strict for every $n\ge3$.
\end{corollary}

\begin{proof}
For $n=1$ the graph $\Cb{3}$ has no edges and $\Theta=3=(2^1+1)^1$; for $n=2$, $\Cb{5}\cong C_5$ and $\Theta=\sqrt5=(2^2+1)^{1/2}$
by Lov\'asz~\cite{sh:Lovasz79}. For $n=3$, Theorem~\ref{thm:E} gives $35^{1/5}>17^{1/4}$; for $n=4$, Theorem~\ref{sh:thm:stars} gives
$2.006\ldots>65^{1/6}$; for $n\ge5$ use Theorem~\ref{sh:thm:alln}.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rl@{\quad}rl@{\quad}rl@{\quad}rl}
\toprule
$c$ & $x_c$ & $c$ & $x_c$ & $c$ & $x_c$ & $c$ & $x_c$\\
\midrule
$0$ & $(2,4,8,4,8)$ & $8$ & $(4,6,2,3,6)$ & $16$ & $(2,4,8,6,7)$ & $24$ & $(4,6,2,5,5)$\\
$1$ & $(1,2,4,2,4)$ & $9$ & $(3,2,4,1,2)$ & $17$ & $(1,2,4,4,3)$ & $25$ & $(3,2,4,3,1)$\\
$2$ & $(6,3,6,2,4)$ & $10$ & $(4,5,6,1,2)$ & $18$ & $(6,3,6,4,3)$ & $26$ & $(4,5,6,3,1)$\\
$3$ & $(5,3,8,6,12)$ & $11$ & $(5,1,2,5,10)$ & $19$ & $(5,3,8,8,11)$ & $27$ & $(5,1,2,7,9)$\\
$4$ & $(2,6,7,4,8)$ & $12$ & $(2,4,1,5,6)$ & $20$ & $(2,6,7,6,7)$ & $28$ & $(2,4,1,5,5)$\\
$5$ & $(3,2,3,8,16)$ & $13$ & $(1,4,3,7,14)$ & $21$ & $(3,2,3,10,15)$ & $29$ & $(1,4,3,9,13)$\\
$6$ & $(4,5,5,8,16)$ & $14$ & $(6,5,5,7,14)$ & $22$ & $(4,5,5,10,15)$ & $30$ & $(6,5,5,9,13)$\\
$7$ & $(3,1,7,6,12)$ & $15$ & $(5,3,1,5,10)$ & $23$ & $(3,1,7,8,11)$ & $31$ & $(5,3,1,7,9)$\\
\bottomrule
\end{tabular}
\caption{A skeleton of $B(3,3,4,5,8)$, with $x_{c,i}\equiv c_i\pmod2$ for $c=\sum_ic_i2^{i-1}$. The points $x_{12}$ and $x_{28}$
form a mergeable line in coordinate $5$.}\label{sh:tab:b33458}
\end{table}

\section{Open problems}\label{sec:open}

We collect the open problems of the three parts.

\subsection{Tensors}\label{subsec:treeplane}
The configurations on the cone $\Pi\times\R^2$ described in Section~\ref{subsec:floor} do not obstruct~\cite[Section~2.2]{YG26}, and $\Exact$ is known (Section~\ref{subsec:intro-exact}).

Singh's conjecture~\eqref{eq:singh} remains open beyond flat and tree hulls, already for four parties, and the following configuration shows where the price bounds that we know stop. OpenAI's Lean library proves that the planar book $\Pi\times\R$, the product of a tripod and a line, carries spectral prices over every field, from~\ref{H:euclid} and~\ref{H:cat}~\cite{OAIbook}. Place three sites at height $1$ on the three pages above a point $c$ of the spine, and a fourth site on the spine at distance $L>1/\sqrt3$ from $c$. The face of the first three sites has Steiner length $3$, and each of the other faces is a flat triangle with Steiner length $L+\sqrt3$, so $B=3(1+\sqrt3+L)$. Any two pages span a plane, so the price $\delta$ of the four sites is at least the half-perimeter $1+\sqrt{1+L^2}$ of each of the three triangles through the spine site, by~\ref{H:patch}. Adding the point $c$, submodularity for $\{P_1,P_2,Q,c\}$ and $\{P_3,c,Q\}$, where $P_1,P_2,P_3$ are the three sites on the pages and $Q$ the site on the spine, each set lying in a plane of two pages, and~\ref{H:patch} give $\delta\le\frac12(3+3\sqrt{1+L^2}-L)$. The other lower bounds that we can apply do not reach $B/4$: Zhou's quadratic mass inequality, which here is also the tree lower bound of~\cite{Gre26b} since the four distances form a tree metric, the tripod principle, the three-site variance theorem of~\cite{YG26} on each triple, and, numerically, the weighted bounds of~\cite[Theorem~2.1]{YG26}. At $L=\sqrt3$ the best of them gives $\delta\ge3$, the upper bound is $3.634\ldots$, and~\eqref{eq:singh} needs $\delta\ge B/4=3.348\ldots$.

\begin{question}\label{q:book}
Is $\delta\ge\frac34(1+\sqrt3+L)$ for these four sites, for every spectral price system on $\Pi\times\R$ and every $L>1/\sqrt3$?
\end{question}

A negative answer disproves Singh's conjecture for four parties. On the tree with the same four distances, a star, Grenfell's price system attains Zhou's bound, but there the medians are tree medians and~\eqref{eq:singh} holds~\cite[Theorem~7]{Sin26}. A positive answer therefore needs a lower bound which sees that prices near Zhou's bound force tree-like hulls.

\subsection{Graph tensors}\label{gr:subsec:open}

We return to the odd cycle complements $\Cb{2m+1}$ of Section~\ref{gr:subsec:cbar}, with $L_m=(m-1)(2m+3)^2/(4(m+1))$ as there.

Grenfell proved the second assertion of the following conjecture~\cite{Gre26c}; under the hypotheses of Theorem~\ref{thm:D}, the first follows (see the end of this discussion).

\begin{conjecture}\label{gr:q:cbar}
For every $m\ge2$, $\tau(\Cb{2m+1})=L_m$ over every field. Moreover, every configuration of $\Z/(2m+1)$ in a CAT(0) space satisfies $\sum_{E(\Cb{2m+1})}d\le L_m\,\Cq(d)$.
\end{conjecture}

In terms of the number $n=2m+1$ of vertices, $L_m=(n-3)(n+2)^2/(4(n+1))$. By Proposition~\ref{gr:prop:Lcbar}, $L_m=L(\Cb{2m+1})$ for every $m$, so the first statement says that the grouping bound is exact for all odd cycle complements. Under the hypotheses of Theorem~\ref{thm:D}, the second statement implies the first. The second statement holds for $m\le7$ by Theorems~\ref{gr:thm:six} and~\ref{gr:thm:cbar} (for $m=2$ since $\Cb5\cong C_5$), so, under the hypotheses of Theorem~\ref{thm:D}, $\tau(\Cb n)=(n-3)(n+2)^2/(4(n+1))$ for $n=5,7,9,11,13$ and $15$. For every $m$, Lemma~\ref{gr:lem:cbarpart}, Proposition~\ref{gr:prop:metriccbar}(b) and Propositions~\ref{gr:prop:lower} and~\ref{gr:prop:upper} give
\[
L_m\le\tau(\Cb{2m+1})\le L_m+\frac{m-1}{2m(m+1)},
\]
where the lower bound assumes~\ref{H:rect} and the upper bound assumes~\ref{H:field}. The constant $L_m$ in the second statement cannot be lowered: by the proof of Lemma~\ref{gr:lem:tripod} and by Proposition~\ref{gr:prop:Lcbar}, the configuration on a metric tripod with legs $2m+1$, $2m+1$ and $1$ that maps the classes $A$, $B$ and $\{2m\}$ of Lemma~\ref{gr:lem:cbarpart} to the ends of these legs, respectively, satisfies $\sum_{E(\Cb{2m+1})}d=L_m\,\Cq(d)$. So the second statement says that, for these graphs, no configuration in a CAT(0) space has a larger ratio $\sum_Ed/\Cq(d)$ than this three-cluster configuration. By Proposition~\ref{gr:prop:metriccbar}(b) the second statement cannot be proved for any $m$ from the triangle inequality alone. We reduce it to an inequality for convex polygons in the plane.

For $k\in\Z/(2m+1)$ let $\lambda^{(k)}$ be the probability vector with mass $1/(2m+3)$ at $k$ and $(m+1)/(m(2m+3))$ at every other vertex. Its class masses on the partition of Lemma~\ref{gr:lem:cbarpart}, rotated so that $\{k\}$ is the singleton class, are those of the optimal tripod. For a pseudometric $d$ let $S$ be the sum of $d$ over the sides, $E_d$ its sum over the edges of $\Cb{2m+1}$, $R_k=\sum_jd(k,j)$, and
\[
F_k(d)=(m^2-1)\,S-E_d-(m-1)\,R_k.
\]
Since $4L_m\lambda^{(k)}_u\lambda^{(k)}_v$ equals $1-1/m^2$ for $u,v\ne k$ and $(m-1)/m$ for pairs containing $k$, collecting terms gives
\begin{equation}\label{gr:eq:Fk}
m^2\Bigl(4L_m\sum_{u<v}\lambda^{(k)}_u\lambda^{(k)}_vd(u,v)-E_d\Bigr)=F_k(d).
\end{equation}
Hence $\max_kF_k(d)\ge0$ implies $E_d\le L_m\,\Cq(d)$. A side has coefficient $m^2-1$ or $m^2-m$ in $F_k$, and an edge has coefficient $-1$ or $-m$.

\begin{proposition}\label{gr:prop:planar}
Let $m\ge2$, and suppose that every convex $(2m+1)$-gon $(p_0,\dots,p_{2m})$ in the plane, degenerate ones included, has a vertex $k$ with $F_k\ge0$ for its pseudometric $|p_up_v|$. Then every configuration of $\Z/(2m+1)$ in a CAT(0) space satisfies $E_d\le L_m\,\Cq(d)$.
\end{proposition}

\begin{proof}
The completion of a CAT(0) space is CAT(0)~\cite[II.3.9]{BH}, so we may assume that the space is complete. Let $x_i$ be the image of $i$, and let $\Gamma$ be the closed curve made of the geodesics $[x_i,x_{i+1}]$. By Reshetnyak's majorization theorem~\cite{gr:Reshetnyak68,gr:AKP} there are a compact convex set $K\subset\R^2$ and a $1$-Lipschitz map $f\colon K\to Y$ that maps the boundary curve of $K$, parametrized by arc length, onto $\Gamma$, parametrized by arc length. Let $y_i$ be the boundary point with the parameter of $x_i$. The boundary arc from $y_i$ to $y_{i+1}$ has length $d(x_i,x_{i+1})$, and $f$ maps its ends to $x_i$ and $x_{i+1}$. Thus $d(x_i,x_{i+1})\le|y_iy_{i+1}|\le d(x_i,x_{i+1})$, every such arc is a segment, and the boundary of $K$ is the convex polygon $(y_0,\dots,y_{2m})$. Its sides equal those of $d$, and $|y_uy_v|\ge d(x_u,x_v)$ for all $u,v$ since $f$ is $1$-Lipschitz. By the signs of the coefficients, $F_k(d)\ge F_k(|y_uy_v|)$ for every $k$, and the hypothesis gives some $k$ with $F_k(d)\ge0$.
\end{proof}

The hypothesis of Proposition~\ref{gr:prop:planar} is a purely planar statement, which we call $\mathrm{MAX}(m)$. By Crofton's formula it has an integral form. Give $p_k$ the mass $m$ and the other vertices mass $1$, and for a line $\ell$ that meets the polygon and avoids its vertices let $t_\ell$ be the mass on one side of $\ell$. With the invariant measure $\mu$ on lines, normalized so that the lines meeting a segment have measure twice its length, we have $|p_up_v|=\frac12\mu\{\ell:\ell\text{ separates }p_u,p_v\}$ and $S=\mu\{\ell:\ell\text{ meets the polygon}\}$. Since $F_k=m^2S-\sum_{u<v}w_uw_v|p_up_v|$ for these masses $w$, this gives
\begin{equation}\label{gr:eq:crofton}
2F_k=\int(t_\ell-m)(t_\ell-2m)\,d\mu(\ell),
\end{equation}
the integral over the lines that meet the polygon. Only lines with $m<t_\ell<2m$ contribute negatively. Moreover $\sum_kF_k=(2m+1)m^2S-(4m-1)D$, where $D$ is the sum of all distances, so $\mathrm{MAX}(m)$ holds unless $(2m+1)m^2S<(4m-1)D$. We write $H_m$ for the set of convex $(2m+1)$-gons with this property.

For $m=2$, $\mathrm{MAX}(2)$ holds with $k$ the vertex opposite a longest side. This is the pentagon inequality of~\cite[Theorem~1.1]{gr:Anand26}. For $m\ge6$ this choice of $k$ does not always work. For example, put $x=\lfloor m/2\rfloor$ and place $p_0,\dots,p_x$ at $0$, the vertices $p_{x+1},\dots,p_m$ and $p_{2m}$ at $1$, and $p_{m+1},\dots,p_{2m-1}$ at $2$ on a line. This degenerate polygon has four sides of length $1$, including the side $p_mp_{m+1}$ opposite $p_0$, and $F_0=-(m^2-4m-4)/4$ for even $m$ and $F_0=-(m-5)(m+1)/4$ for odd $m$. Moving $p_{m+1}$ to $2+\varepsilon$ keeps the polygon degenerate convex and makes $p_mp_{m+1}$ its unique longest side, and $F_0$ stays negative for small $\varepsilon>0$ by continuity. Therefore the vertex $k$ in $\mathrm{MAX}(m)$ must depend on the shape of the polygon.

The strongest general result we know concerns splits. A \emph{split} of a convex $(2m+1)$-gon $P$ divides its vertices into a far block $f_1,\dots,f_m$ of consecutive vertices and a cap $b_1,\dots,b_{m+1}$, in cyclic order, with $f_m$ adjacent to $b_1$ and $b_{m+1}$ adjacent to $f_1$. For a point $x$ of the far chain $f_1f_2\cdots f_m$ let $\delta(x)$ be the angle at $x$ subtended by the segment $[b_1,b_{m+1}]$, and let $g_l=[f_l,f_{l+1}]$. Let $A$ be the set of far vertices $f$ with $|fb_1|\le|fb_{m+1}|$, let $B$ be the set of the other far vertices, and put $e_f=\bigl||fb_1|-|fb_{m+1}|\bigr|$. Let $\mathcal L_1$ be the set of lines that separate two far vertices but no two vertices of the cap, with $j_\ell$ the number of far vertices on the side of $\ell$ without the cap, and let $\mathcal L_2$ be the set of lines that separate two far vertices and two vertices of the cap, with $j_\ell$ the number of far vertices on either side. Put
\begin{gather*}
I=\int_{\mathcal L_1}(m-j_\ell)(2m-j_\ell)\,d\mu(\ell)-\int_{\mathcal L_2}j_\ell(m-j_\ell)\,d\mu(\ell),\\
E_{\mathrm{bal}}=\frac I2-\frac{m-1}m\Bigl(|A|\sum_{f\in B}e_f+|B|\sum_{f\in A}e_f\Bigr).
\end{gather*}

\begin{remark}[Balanced collapse]\label{gr:rem:thmB}
We state the following inequalities without proof. For every split of every convex $(2m+1)$-gon,
\begin{equation}\label{gr:eq:thmB}
\max\bigl(F_{b_1},F_{b_{m+1}}\bigr)\ \ge\ E_{\mathrm{bal}}\ \ge\ \sum_{l=1}^{m-1}l(m-l)\int_{g_l}\Bigl(1-\frac{4m-2}m\sin\frac{\delta(x)}2\Bigr)dx.
\end{equation}
A proof would combine an identity that compares $F_k(P)$ with the polygons obtained by moving the whole far block to one of its vertices, an estimate of $I$ through the angles $\delta(x)$, and the inequality $F_{b_1}\ge0$ (respectively $F_{b_{m+1}}\ge0$) for polygons whose far block is a single point $f$ with $|fb_1|\le|fb_{m+1}|$ (respectively $|fb_{m+1}|\le|fb_1|$). In numerical tests, both inequalities hold on more than $6\cdot10^4$ random splits of polygons with $m\le10$. If~\eqref{gr:eq:thmB} holds, then $\mathrm{MAX}(m)$ holds for every polygon with a split whose far chain sees the segment $[b_1,b_{m+1}]$ under angles at most $2\arcsin\frac m{4m-2}$, which is more than $28.9^\circ$ for every $m$.
\end{remark}

\begin{conjecture}\label{gr:conj:E}
For every $m\ge2$, every convex $(2m+1)$-gon in $H_m$ has a split with $E_{\mathrm{bal}}\ge0$.
\end{conjecture}

If the first inequality of~\eqref{gr:eq:thmB} holds, then, by the averaging bound, Conjecture~\ref{gr:conj:E} for a given $m$ implies $\mathrm{MAX}(m)$, and hence, by Proposition~\ref{gr:prop:planar}, the second statement of Conjecture~\ref{gr:q:cbar} for that $m$. Adversarial searches over $H_m$ for $m\le30$, and searches over structured families of $H_m$ up to $m=80$, give no counterexample, and for the best split they give $E_{\mathrm{bal}}\ge0.89\,W$, where $W=\sum_ll(m-l)|g_l|$. The weaker angle form, that the right side of~\eqref{gr:eq:thmB} is nonnegative for some split, fails in numerical computations for explicit polygons with $m\in\{20,22,24,26\}$. What is missing is a structure theorem for the polygons of $H_m$. In these searches their vertices form two clusters near the ends of a diameter, and for each $k$ most of the chords $p_ip_{i+k}$ have nearly the same direction. A quantitative form of this concentration, uniform in $m$, is the step that this approach to Conjecture~\ref{gr:conj:E} lacks for large $m$. For small $m$ the box method of Section~\ref{gr:subsec:box} applies directly, at a cost that grows with $m$: the certificate trees of Theorem~\ref{gr:thm:cbar} have $119$, $737$, $1495$, $2906$ and $11764$ leaves in total for $m=3,4,5,6,7$, with $2(2m-1)$ coordinates per box.

Grenfell~\cite{Gre26c} proved the second assertion of Conjecture~\ref{gr:q:cbar} for every $m\ge2$, in the stronger form that $\max_kF_k(d)\ge0$ for every configuration of $\Z/(2m+1)$ in a CAT(0) space, together with Conjecture~\ref{gr:conj:E} and the inequalities of Remark~\ref{gr:rem:thmB}; by Propositions~\ref{gr:prop:upper}, \ref{gr:prop:lower} and~\ref{gr:prop:Lcbar}, the first assertion follows under the hypotheses of Theorem~\ref{thm:D}. He also proves $\kappa_P(\Cb{2m+1})=L_m$ for every $m\ge2$~\cite{Gre26d}, with other probability vectors: there are Ptolemaic pseudometrics with $\max_kF_k(d)<0$. Yorganc{\i} has also proved the second assertion of Conjecture~\ref{gr:q:cbar} for $m\ge8$, by an inequality for convex polygons, and so, with the cases $m\le7$ above, for every $m$, together with Conjecture~\ref{gr:conj:E} for $2\le m\le6$ and for $m\ge27$~\cite{Yor26}.

\emph{Expanders and class two.} By Remark~\ref{gr:cor:negtype}, Zhou's question whether $\tau(G)\le\mathrm{SDP}(G)$ for every graph would determine $\tau$ of expanders up to a relative error $O(\sigma/r)$. Under the hypotheses of Proposition~\ref{gr:prop:upper} it would suffice to know that $\kappa(G)\le\mathrm{SDP}(G)$ for every graph $G$, that is, that every configuration of $V$ in a CAT(0) space satisfies $\sum_Ed\le\mathrm{SDP}(G)\,\Cq(d)$, or, more modestly, that $\kappa(G)\le(\frac12+O(\frac\sigma r))|E|$ for every $r$-regular graph whose adjacency eigenvalues other than $r$ lie in $[-\sigma,\sigma]$: by Proposition~\ref{gr:prop:upper}, the first would give $\tau(G)\le\mathrm{SDP}(G)$, and the second $\tau(G)=(\frac12+O(\frac\sigma r))|E|$. Grenfell has shown that neither holds~\cite{Gre26e}: along every sequence of regular graphs with $\sigma/r\to0$ and girth tending to infinity, $\kappa(G)/|E|$ and $\kappa_P(G)/|E|$ tend to $1/\sqrt2$, while $\mathrm{SDP}(G)/|E|\le\frac12(1+\frac\sigma r)$ tends to $\frac12$. So prices of configurations in CAT(0) spaces alone do not settle Zhou's question for expanders. In the other direction, Winters proved $\kappa_P(G)\le\sqrt2\,\maxcut(G)$ for every graph~\cite{Win26c}. He also showed that $\tau(G)\le(\frac12+O(\rho))|E|$ uniformly in the graph and the field, where $\rho$ is the absolute norm of the random walk on $G$ off the constants~\cite{Win26d}. For a connected $r$-regular graph $\rho\le\sigma/r$, so this gives the bounds of Remark~\ref{gr:cor:negtype}, up to the constant in $O(\sigma/r)$, without Zhou's question. For graphs with at most seven vertices the first does hold, since the proof of~\cite[Theorem~5.6]{Zhou26b} uses only Ptolemy's inequality, \cite[Theorem~9.1]{gr:Erc26} and~\cite[Lemma~5.5]{Zhou26b} and so even gives $\kappa_P(G)\le\mathrm{SDP}(G)$, and whenever $\kappa(G)=L(G)$, since $L(G)\le\mathrm{SDP}(G)$. Zhou's example for triangle-free graphs, recalled in Remark~\ref{gr:cor:negtype}, already shows that neither holds for all pseudometrics. If configurations in CAT(0) spaces were of negative type, Theorem~\ref{gr:thm:negtype} would give the first. Configurations of at most six points are, since they are Ptolemaic (Section~\ref{gr:subsec:setup}) and Ptolemaic metric spaces with at most six points are of negative type~\cite[Theorem~9.1]{gr:Erc26}. Seven points need not be. Let $T_3$ and $T_4$ be metric stars with three and four legs of length $9$ and centres $o$ and $o'$, and let $T_3\times T_4$ carry the $\ell_2$ product metric, which is CAT(0)~\cite[II.1.15, II.1.16]{BH}. Give weight $4$ to each of the three points $(a_i,o')$, where $a_i$ lies on leg $i$ of $T_3$ at distance $8$ from $o$, and weight $-3$ to each of the four points $(o,b_j)$, where $b_j$ lies on leg $j$ of $T_4$ at distance $9$ from $o'$. The weights sum to $0$, and $\sum w_aw_bd(a,b)=1740-144\sqrt{145}>0$, the sum over unordered pairs. It is not known whether such configurations occur as wire prices of spectral points.

\emph{Configurations in CAT(0) spaces and in $L_1$.} The seven-point configuration above is not of negative type, so it does not embed isometrically into an $L_1$ space. Configurations that lie both in a CAT(0) space and in $L_1$ already go beyond the grouping bound, as we show next. In the notation $\kappa_{\mathcal M}$ of Section~\ref{gr:subsec:oddcliques}, write $\kappa_{L_1}(G)$ when $\mathcal M$ is the class of all $L_1$ spaces, and $\kappa_{\mathrm{CAT}(0)\cap L_1}(G)$ when $\mathcal M$ is the class of metric spaces that embed isometrically both into a CAT(0) space and into an $L_1$ space. Let $\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(G)$ be the supremum of $\sum_Ed/\Cq(d)$ over the nonzero pseudometrics $d$ of negative type that are induced by configurations in CAT(0) spaces. For $S\subseteq V$ let $\delta_S$ be the cut pseudometric, with $\delta_S(u,v)=1$ if exactly one of $u,v$ lies in $S$ and $\delta_S(u,v)=0$ otherwise, and let $e(S)$ be the number of edges of $G$ with exactly one end in $S$. The pseudometrics induced by maps into $L_1$ spaces are the nonnegative combinations of cut pseudometrics~\cite{gr:DL97}. Finite subsets of real trees embed isometrically into $L_1$, and pseudometrics of $L_1$ are of negative type, so, by Lemma~\ref{gr:lem:tripod} and Theorem~\ref{gr:thm:negtype},
\[
L(G)\le\kappa_{\mathrm{tree}}(G)\le\kappa_{\mathrm{CAT}(0)\cap L_1}(G)\le\min\bigl(\kappa_{L_1}(G),\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(G)\bigr)\le\mathrm{SDP}(G)
\]
and $\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(G)\le\kappa(G)$.

\begin{lemma}\label{gr:lem:twodist}
Let $G=(V,E)$ be a graph and let $a\ge b>0$ with $a\le\sqrt2\,b$. The pseudometric on $V$ that equals $a$ on the edges and $b$ on the non-edges of $G$ is induced by a configuration in a CAT(0) space.
\end{lemma}

\begin{proof}
Put $\rho^2=(a^2-b^2)/2$ and $c^2=2b^2-a^2\ge0$. If $\rho>0$, Proposition~\ref{gr:prop:cubical}(1) with $H=G$ and $r=\rho$ gives points $x_v$ in a CAT(0) cubical complex $K_G$ with $d(x_u,x_v)=2\rho$ on edges and $\rho\sqrt2$ on non-edges; if $\rho=0$, let $K_G$ be a point. Let $y_v\in\R^V$ be the vertices of a regular simplex with edge length $c$. The $\ell_2$ product $K_G\times\R^V$ is CAT(0)~\cite[II.1.15, II.1.16]{BH}, and the points $(x_v,y_v)$ have distances $(4\rho^2+c^2)^{1/2}=a$ on edges and $(2\rho^2+c^2)^{1/2}=b$ on non-edges.
\end{proof}

\begin{lemma}\label{gr:lem:Lone}
Let $\Gamma$ be a group of automorphisms of $G$ that acts transitively on $V$, $N=|V|$, and for $\emptyset\ne S\subsetneq V$ let $D_S$ be the average of $\delta_{g(S)}$ over $g\in\Gamma$. Then $\Cq(D_S)=4|S|(N-|S|)/N^2$, and
\[
\kappa_{L_1}(G)=\max_{\emptyset\ne S\subsetneq V}\frac{N^2\,e(S)}{4|S|(N-|S|)},
\]
attained by $D_S$ for every maximizing $S$. In particular $\kappa_{L_1}(G)$ is rational.
\end{lemma}

\begin{proof}
Let $d$ be a nonzero pseudometric of $L_1$ and $\bar d$ the average of $d(g\cdot,g\cdot)$ over $g\in\Gamma$. Then $\sum_E\bar d=\sum_Ed$, and $\Cq(\bar d)\le\Cq(d)$ since $\Cq$ is convex and invariant under automorphisms. Writing $d=\sum_Sc_S\delta_S$ with $c_S\ge0$ gives $\bar d=\sum_Sc_SD_S$. Every $\Gamma$-invariant pseudometric $d'$ of negative type has a concave and $\Gamma$-invariant quadratic form $\lambda\mapsto\lambda^{\mathsf T}D'\lambda$ on the simplex, so averaging a maximizer over $\Gamma$ shows that the uniform vector is a maximizer, and $\Cq(d')=2N^{-2}\sum_{u,v}d'(u,v)$. This applies to $\bar d$ and to each $D_S$. Hence $\Cq$ is linear on the cone spanned by the $D_S$, and $\sum_E\bar d/\Cq(\bar d)\le\max_S\sum_ED_S/\Cq(D_S)$. Finally $\sum_ED_S=e(S)$ and $\sum_{u,v}D_S(u,v)=2|S|(N-|S|)$.
\end{proof}

From now on, $G$ is a primitive strongly regular graph, that is, $G$ and its complement are connected, with $N$ vertices and degree $r$. Let $p>0>-t$ be its restricted eigenvalues, the eigenvalues of $A_G$ on $\mathbf 1^\perp$, let $E_{-t}$ be the eigenspace of $-t$, and let $c=r-pt\ge1$ be the number of common neighbours of two non-adjacent vertices. A set $S$ with $\mathbf 1_S-\frac{|S|}N\mathbf 1\in E_{-t}$ is called $E_{-t}$-intriguing. Primitivity gives $t>1$. The standard relations~\cite[Section~1.3]{gr:BCN89} give the identities
\[
N-1-r=\frac{r(p+1)(t-1)}c,\qquad N-r-t=\frac{p(t-1)(r+t)}c>0.
\]

\begin{lemma}\label{gr:lem:srg}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $\emptyset\ne S\subsetneq V$, $e(S)\le\frac{r+t}N|S|(N-|S|)$, with equality if and only if $S$ is $E_{-t}$-intriguing.
\item If $p\ge1$, the pseudometric $M=(J-I)+\frac1pA_G$, equal to $1+\frac1p$ on edges and $1$ on non-edges, is of negative type, and $\sum_EM/\Cq(M)=\frac N4(r+t)=\mathrm{SDP}(G)$. Hence $\kappa_{L_1}(G)\le\mathrm{SDP}(G)=\frac N4(r+t)$, and if $p\ge1+\sqrt2$, then $\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(G)=\mathrm{SDP}(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $w=\mathbf 1_S-\frac{|S|}N\mathbf 1$, so $\|w\|^2=|S|(N-|S|)/N$ and $\mathbf 1_S^{\mathsf T}A_G\mathbf 1_S=r|S|^2/N+w^{\mathsf T}A_Gw\ge r|S|^2/N-t\|w\|^2$, with equality if and only if $w\in E_{-t}$. Insert this into $e(S)=r|S|-\mathbf 1_S^{\mathsf T}A_G\mathbf 1_S$.

(2) On $\mathbf 1^\perp$, $-M=I-\frac1pA_G$ has the eigenvalues $0$ and $1+\frac tp$, so $M$ is of negative type. Its row sums are all equal to $N-1+\frac rp$, so the concave quadratic form $\lambda^{\mathsf T}M\lambda$ is stationary on the simplex at the uniform vector, and $\Cq(M)=\frac2N(N-1+\frac rp)$. With $\sum_EM=(1+\frac1p)\frac{Nr}2$ this gives $\sum_EM/\Cq(M)=N^2r(p+1)/(4(p(N-1)+r))$. By these identities and $c=r-pt$,
\[
Nr(p+1)-(r+t)\bigl(p(N-1)+r\bigr)=r(N-r-t+p)-pt(N-1)=rp(1-t)+\frac{rp(t-1)(r-pt)}c=0,
\]
so this ratio is $\frac N4(r+t)$. By Theorem~\ref{gr:thm:negtype} it is at most $\mathrm{SDP}(G)\le\frac{|E|}2(1+\frac tr)=\frac N4(r+t)$. Hence $\mathrm{SDP}(G)=\frac N4(r+t)$, and $\kappa_{L_1}(G)\le\mathrm{SDP}(G)$ since pseudometrics of $L_1$ are of negative type. If $p\ge1+\sqrt2$, then $1+\frac1p\le\sqrt2$, so $M$ is induced by a configuration in a CAT(0) space by Lemma~\ref{gr:lem:twodist}, and $\mathrm{SDP}(G)\le\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(G)\le\mathrm{SDP}(G)$.
\end{proof}

A strongly regular graph is a rank-$3$ graph if its automorphism group acts transitively on the vertices, on the ordered edges and on the ordered non-edges.

\begin{theorem}\label{gr:thm:rankthree}
Let $G$ be a primitive strongly regular graph whose automorphism group acts transitively on the vertices, on the unordered edges and on the unordered non-edges, for instance a primitive rank-$3$ graph, with restricted eigenvalues $p>0>-t$. For $\emptyset\ne S\subsetneq V$ let $D_S$ be the average of $\delta_{g(S)}$ over $g\in\operatorname{Aut}(G)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $e(S)\ge\frac r{N-1}|S|(N-|S|)$, in particular if $S$ maximizes $e(S)/(|S|(N-|S|))$, then $D_S$ takes a nonzero value $d_{\mathrm{edge}}$ on the edges and a nonzero value $d_{\mathrm{non}}$ on the non-edges of $G$, and
\[
1\le\frac{d_{\mathrm{edge}}}{d_{\mathrm{non}}}\le1+\frac1p,
\]
with equality on the right if and only if $S$ is $E_{-t}$-intriguing.
\item If $p\ge1+\sqrt2$, then for every maximizer $S^*$ of $e(S)/(|S|(N-|S|))$ the pseudometric $D_{S^*}$ is induced by a configuration in a CAT(0) space, and
\[
\kappa_{\mathrm{CAT}(0)\cap L_1}(G)=\kappa_{L_1}(G).
\]
\end{enumerate}
Part~\textup{(2)} applies to all primitive rank-$3$ graphs with integral eigenvalues and $p\ge3$ and to all rank-$3$ conference graphs with $N\ge37$. Examples are the Paley graphs $P_q$ for prime powers $q\equiv1\pmod4$ with $q\ge37$, the $q$-Kneser graphs $KG_q(n,2)$ for prime powers $q\ge3$ and $n\ge5$ (Theorem~\ref{gr:thm:qkneser}), the triangular graphs $J(n,2)$ for $n\ge7$, the Schl\"afli graph, the collinearity graphs of the generalized quadrangles $H(3,4)$ and $Q(4,q)$ for prime powers $q\ge4$, and the complements of the Gewirtz, $M_{22}$, Higman--Sims and McLaughlin graphs.
\end{theorem}

\begin{proof}
(1) By transitivity, $D_S(u,v)$ depends only on whether $uv$ is an edge. Each $\delta_{g(S)}$ has sum $e(S)$ over the $Nr/2$ edges and $|S|(N-|S|)-e(S)$ over the $N(N-1-r)/2$ non-edges, so $d_{\mathrm{edge}}=2e(S)/(Nr)$ and $d_{\mathrm{non}}=2(|S|(N-|S|)-e(S))/(N(N-1-r))$. Put $x=e(S)/(|S|(N-|S|))$. By Lemma~\ref{gr:lem:srg}(1) and the identities before it, $x\le\frac{r+t}N<1$, so $d_{\mathrm{non}}>0$, and
\[
\frac{d_{\mathrm{edge}}}{d_{\mathrm{non}}}=\frac{N-1-r}r\cdot\frac x{1-x}\le\frac{N-1-r}r\cdot\frac{r+t}{N-r-t}=\frac{p+1}p
\]
by the same identities, with equality if and only if $x=\frac{r+t}N$. The ratio is at least $1$ if and only if $x\ge\frac r{N-1}$, and a single vertex has $x=\frac r{N-1}$, so every maximizer satisfies the hypothesis.

(2) By Lemma~\ref{gr:lem:Lone}, $D_{S^*}$ attains $\kappa_{L_1}(G)$. By part~(1), $1\le d_{\mathrm{edge}}/d_{\mathrm{non}}\le1+\frac1p\le\sqrt2$, so Lemma~\ref{gr:lem:twodist} applies. As an average of cut pseudometrics, $D_{S^*}$ is a pseudometric of $L_1$, so $\kappa_{L_1}(G)\le\kappa_{\mathrm{CAT}(0)\cap L_1}(G)\le\kappa_{L_1}(G)$. For the examples, $p\ge1+\sqrt2$ holds for integral $p\ge3$, and a conference graph has $p=(\sqrt N-1)/2$, which is at least $1+\sqrt2$ when $N\ge17+12\sqrt2$, so when $N\ge37$. The restricted eigenvalue $p$ is $n-4$ for $J(n,2)$, $4$ for the Schl\"afli graph, $3$ for $H(3,4)$, $q-1$ for $Q(4,q)$, and $3$, $5$, $7$ and $27$ for the four complements~\cite{gr:BCN89}.
\end{proof}

For a prime power $q$ put $[m]_q=(q^m-1)/(q-1)$, let $\binom nk_q$ be the Gaussian binomial coefficient, and let $KG_q(n,2)$ be the $q$-Kneser graph whose vertices are the $2$-dimensional subspaces of $\mathbb F_q^n$, two of them adjacent when they meet in $0$. For such a subspace $U$ let $\mathcal P(U)$ be the set of the $[2]_q$ points of the projective space $\mathrm{PG}(n-1,q)$ that lie on $U$. A Boolean function on the vertices is of \emph{degree~$1$} if it lies in the sum of the constants and the first eigenspace of the Grassmann scheme, equivalently, if it is a linear combination of the indicator functions of the point stars $\{U:P\in\mathcal P(U)\}$; Filmus and Ihringer call it \emph{trivial} if it or its complement is $0$, a point star, the set $\{U:U\subseteq H\}$ for a hyperplane $H$, or the union of the last two for a point $P\notin H$~\cite{gr:FI19}.

\begin{theorem}\label{gr:thm:qkneser}
Let $q\ge3$ be a prime power and $n\ge5$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The graph $KG_q(n,2)$ is a primitive rank-$3$ strongly regular graph on $\binom n2_q$ vertices with restricted eigenvalues $p=q$ and $-t=-q^2[n-3]_q$. The pseudometric
\[
d_{\mathrm{SDP}}(U,W)=\frac{[n]_q}{4[2]_q([n]_q-[2]_q)}\bigl\|\mathbf 1_{\mathcal P(U)}-\mathbf 1_{\mathcal P(W)}\bigr\|_1
\]
of $\ell_1^{[n]_q}$ has $\Cq(d_{\mathrm{SDP}})=1$ and ratio $1+\frac1q\le\frac43<\sqrt2$ between its values on edges and on non-edges, so it belongs to the class defining $\kappa_{\mathrm{CAT}(0)\cap L_1}$, and
\[
\kappa_{\mathrm{CAT}(0)\cap L_1}\bigl(KG_q(n,2)\bigr)=\kappa_{L_1}\bigl(KG_q(n,2)\bigr)=\mathrm{SDP}\bigl(KG_q(n,2)\bigr)=\sum_Ed_{\mathrm{SDP}}.
\]
\item If all Boolean degree-$1$ functions on the $2$-dimensional subspaces of $\mathbb F_q^n$ are trivial, in particular for $q\in\{3,4,5\}$ and all $n\ge5$~\cite{gr:FI19}, and for every $q\ge3$ and all $n\ge n_0(2,q)$~\cite{gr:Ihr24}, then
\[
L\bigl(KG_q(n,2)\bigr)<\kappa_{\mathrm{CAT}(0)\cap L_1}\bigl(KG_q(n,2)\bigr)=\kappa_{L_1}\bigl(KG_q(n,2)\bigr)=\mathrm{SDP}\bigl(KG_q(n,2)\bigr).
\]
\end{enumerate}
The smallest instance is $KG_3(5,2)$, with $1210$ vertices, degree $1053$, ratio $\frac43$ and $\mathrm{SDP}=\frac{658845}2$.
\end{theorem}

\begin{proof}
(1) Since $n\ge4$, the group $\mathrm{GL}(n,q)$ acts transitively on the ordered pairs of $2$-spaces $(U,W)$ with $\dim(U\cap W)=i$, for each $i\in\{0,1\}$, so the graph is a rank-$3$ graph. It is the complement of the Grassmann graph $J_q(n,2)$, whose eigenvalues are $q[2]_q[n-2]_q$, $q^2[n-3]_q-1$ and $-[2]_q$~\cite[Theorem~9.3.3]{gr:BCN89}. Thus $N=\binom n2_q$, $r=q^4[n-2]_q[n-3]_q/[2]_q$, $p=q$ and $t=q^2[n-3]_q>1$, and $c=r-pt=q^3[n-3]_q(q[n-2]_q-[2]_q)/[2]_q>0$; since $c>0$ and $p>0$, both $G$ and its complement are connected, so $G$ is primitive. Fix a point $P$ and let $S$ be its star. Two members of $S$ meet in $P$, so $e(S)=r|S|$, and $|S|=[n-1]_q$. Since $q^2[n-2]_q+[2]_q=[n]_q$, we have $r+t=q^2[n-3]_q[n]_q/[2]_q$ and $Nt/(r+t)=[n-1]_q=|S|$, so $e(S)=r|S|=\frac{r+t}N|S|(N-|S|)$. By Lemma~\ref{gr:lem:srg}(1), $S$ is $E_{-t}$-intriguing and maximizes $e(S)/(|S|(N-|S|))$. Let $\Gamma=\mathrm{PGL}(n,q)$. Since $g(P)$ is uniformly distributed over the points as $g$ runs over $\Gamma$, the average $D$ of $\delta_{g(S)}$ over $g\in\Gamma$ is $D(U,W)=|\mathcal P(U)\triangle\mathcal P(W)|/[n]_q$. By Lemma~\ref{gr:lem:Lone} for this $\Gamma$, with $|S|/N=[2]_q/[n]_q$, we get $d_{\mathrm{SDP}}=D/\Cq(D)$ and $\Cq(d_{\mathrm{SDP}})=1$. The two values of $\|\mathbf 1_{\mathcal P(U)}-\mathbf 1_{\mathcal P(W)}\|_1$ are $2[2]_q$ on edges and $2q$ on non-edges, with ratio $1+\frac1q$. By Lemmas~\ref{gr:lem:Lone} and~\ref{gr:lem:srg}(2), $\sum_Ed_{\mathrm{SDP}}=\frac{N^2e(S)}{4|S|(N-|S|)}=\frac N4(r+t)=\mathrm{SDP}(G)\ge\kappa_{L_1}(G)$, and Theorem~\ref{gr:thm:rankthree}(2) applies since $q\ge3>1+\sqrt2$. For $KG_3(5,2)$, $N=1210$, $r=1053$, $t=36$ and $\frac N4(r+t)=\frac{658845}2$.

(2) Suppose that $L(G)=\mathrm{SDP}(G)=\frac N4(r+t)$, let $\pi$ attain $L(G)$, and let $d$ be the tripod configuration of Lemma~\ref{gr:lem:tripod}. If $\omega(w_{12}(\pi),w_{13}(\pi),w_{23}(\pi))$ is given by the first case of Definition~\ref{gr:def:L}, then, by the proof of Lemma~\ref{gr:lem:tripod}, all three classes $S_i=\pi^{-1}(i)$ are nonempty, all arms $\alpha_i$ are positive and $d=\sum_i\alpha_i\delta_{S_i}$. Otherwise $d=\delta_S$ for a class $S$ with $\emptyset\ne S\subsetneq V$. With $D$ the distance matrix of $d$ and $\mu$ the uniform vector, Lemma~\ref{gr:lem:srg}(1) gives
\[
\sum_Ed=\sum_i\alpha_ie(S_i)\le\frac{r+t}N\sum_i\alpha_i|S_i|(N-|S_i|)=\frac N4(r+t)\cdot2\mu^{\mathsf T}D\mu\le\frac N4(r+t)\,\Cq(d),
\]
and likewise for $d=\delta_S$. Since $\sum_Ed=L(G)\Cq(d)$, both inequalities are equalities. Therefore every $S_i$ (respectively $S$) is $E_{-t}$-intriguing, and $\mu$ maximizes $\lambda^{\mathsf T}D\lambda$. For $d=\delta_S$ the latter means $|S|=N/2$. In the first case the quadratic form depends only on the class masses and has the unique maximizer $\lambda_i=\frac12(1-h/\alpha_i)<\frac12$ there, with $h=(\sum_j\alpha_j^{-1})^{-1}$, so $|S_i|<N/2$ for all $i$. Now $E_{-t}$ is the first eigenspace of the Grassmann scheme~\cite[Theorem~9.3.3]{gr:BCN89}, so the indicator of an $E_{-t}$-intriguing set is a Boolean degree-$1$ function, and by hypothesis it is trivial. The nonconstant trivial functions have densities $\frac{[2]_q}{[n]_q}$, $\frac{[n-2]_q}{[n]_q}$ and $\frac{[2]_q+[n-2]_q}{[n]_q}$, all less than $\frac13$ because $3q^2+3q^{n-2}-5<9q^{n-2}\le q^n$, or densities greater than $\frac23$ for the complements. So no part has density $\frac12$, and three parts of density less than $\frac12$ have densities less than $\frac13$ each, which cannot sum to $1$. This contradiction gives $L(G)<\mathrm{SDP}(G)$, and part~(1) gives the rest.
\end{proof}

Hence for these graphs, the knowledge that the prices of every spectral point form a configuration that lies both in a CAT(0) space and in $L_1$ would not suffice to prove $\tau=L$ by the method of Proposition~\ref{gr:prop:upper}. On the Paley graphs of non-square order $q\ge37$, Theorem~\ref{gr:thm:paley} below separates $\kappa_{L_1}$ from $\kappa_{\mathrm{CAT}(0),\mathrm{neg}}$, and $\mathrm{SDP}$ from $\kappa$.

\begin{lemma}\label{gr:lem:sqrttwo}
Let $G$ be any $r$-regular graph on $N$ vertices, not necessarily strongly regular, whose second largest adjacency eigenvalue satisfies $p>1+\sqrt2$, and let $\omega$ be its clique number. The pseudometric $d$ equal to $\sqrt2$ on edges and $1$ on non-edges is induced by a configuration in a CAT(0) space, and
\[
\Cq(d)\le2\Bigl[1+\frac{r/p-1}N+\Bigl(\sqrt2-1-\frac1p\Bigr)\Bigl(1-\frac1\omega\Bigr)\Bigr].
\]
\end{lemma}

\begin{proof}
The first claim is Lemma~\ref{gr:lem:twodist}. Grenfell used this configuration and this bound to show $\kappa(G)>\mathrm{SDP}(G)$ for the Schl\"afli graph~\cite[Lemma~6.6 and Corollary~6.7]{Gre26a}, and for the complements of the collinearity graphs of generalized quadrangles of order $(s,t)$ with $t\ge3$ and no ovoid, for example those of $Q(5,q)$, with a realization in a two-dimensional CAT(0) cone~\cite[Proposition~4]{Gre26e}. For a probability vector $\lambda$ and the distance matrix $D$ of $d$, $\lambda^{\mathsf T}D\lambda=1+\lambda^{\mathsf T}(\frac1pA_G-I)\lambda+(\sqrt2-1-\frac1p)\lambda^{\mathsf T}A_G\lambda$. The matrix $\frac1pA_G-I$ is negative semidefinite on $\mathbf 1^\perp$ and has eigenvalue $\frac rp-1$ on $\mathbf 1$, so the second term is at most $(\frac rp-1)/N$. By the Motzkin--Straus theorem~\cite{sh:MotzkinStraus65}, $\lambda^{\mathsf T}A_G\lambda\le1-\frac1\omega$.
\end{proof}

\begin{theorem}\label{gr:thm:paley}
For every non-square prime power $q\equiv1\pmod4$ with $q\ge37$,
\[
\kappa_{\mathrm{CAT}(0)\cap L_1}(P_q)=\kappa_{L_1}(P_q)\in\Q\ <\ \kappa_{\mathrm{CAT}(0),\mathrm{neg}}(P_q)=\mathrm{SDP}(P_q)=\frac{q(q+\sqrt q)}8\notin\Q\ <\ \kappa(P_q).
\]
\end{theorem}

\begin{proof}
Put $s=\sqrt q$. The Paley graph $P_q$ is a primitive rank-$3$ graph, since $x\mapsto ax+b$ with $a$ a nonzero square acts transitively on ordered edges and ordered non-edges, with $N=q$, $r=\frac{q-1}2$, $p=\frac{s-1}2$ and $t=\frac{s+1}2$. Since $q\ge37>17+12\sqrt2$, $p>1+\sqrt2$. Theorem~\ref{gr:thm:rankthree}(2) and Lemma~\ref{gr:lem:Lone} give the first equality and rationality. Lemma~\ref{gr:lem:srg}(2) gives $\kappa_{\mathrm{CAT}(0),\mathrm{neg}}(P_q)=\mathrm{SDP}(P_q)=\frac q4(r+t)=\frac{q(q+s)}8$, which is irrational since $s$ is. As $\kappa_{L_1}\le\mathrm{SDP}$, the first inequality is strict. For the last one, let $d$ be the pseudometric of Lemma~\ref{gr:lem:sqrttwo}, which applies with $(\frac rp-1)/N=\frac1s$. Testing the uniform vector on a clique of size $k$ in $\lambda^{\mathsf T}(\frac1pA_G-I)\lambda\le\frac1s$ gives $k\le s$, so $\omega<s$. Since $\sqrt2|E|/\mathrm{SDP}(P_q)=2\sqrt2(1-\frac1s)$ and $\sqrt2(1-\frac1s)=1+\frac1s+(\sqrt2-1-\frac1p)(1-\frac1s)$,
\[
\frac{\sqrt2\,|E|}{\mathrm{SDP}(P_q)}-\Cq(d)\ge2\Bigl(\sqrt2-1-\frac1p\Bigr)\Bigl(\frac1\omega-\frac1s\Bigr)>0,
\]
so $\kappa(P_q)\ge\sqrt2|E|/\Cq(d)>\mathrm{SDP}(P_q)$.
\end{proof}

For example, on $P_{37}$ the set $S=\{2,4,5,7,9,10,11,13,15,19,21,24,26,27,28,29,33,34\}$ has $e(S)=198$, and $D_S$ has ratio $\frac{11}8$ and $\sum_ED_S/\Cq(D_S)=\frac{15059}{76}$, while $\mathrm{SDP}(P_{37})=\frac{37(37+\sqrt{37})}8\approx199.26$. The ancillary script \texttt{verify\_cat0\_l1.py} checks these numbers, the identities for $N-1-r$ and $N-r-t$ on a list of strongly regular graphs, the parameters of $KG_q(n,2)$ for small $q$ and $n$, and the graph $KG_3(5,2)$ itself. Under the hypotheses of Proposition~\ref{gr:prop:upper}, Theorem~\ref{gr:thm:paley} shows, as Grenfell's results do for graphs of large girth and for complements of generalized quadrangles~\cite{Gre26e}, that the CAT(0) relaxation does not give $\tau(G)\le\mathrm{SDP}(G)$ for the non-square Paley graphs with $q\ge37$.

Under the hypotheses of Proposition~\ref{gr:prop:upper}, Corollary~\ref{gr:cor:colour} and Proposition~\ref{gr:prop:uniformgap} give $\tau(\Lambda(X))\le\frac94|V(X)|-10^{-6}$ for every cubic graph $X$ of class two. Under~\ref{H:field} and~\ref{H:rect}, item~\ref{gr:item:line} gives $\tau(\Lambda(X))=\frac94|V(X)|$ for every cubic graph $X$ of class one. Under the hypotheses of Theorem~\ref{thm:D}, the exponent therefore separates the two classes by a uniform gap. We do not know the best constant, nor $\tau(\Lambda(X))$ exactly for any cubic graph $X$ of class two other than the Petersen graph. For the snarks mentioned at the end of Section~\ref{gr:subsec:expanders}, under~\ref{H:rect}, the grouping bound gives $\tau(\Lambda(X))\ge\frac94|V(X)|-\frac{3|V(X)|-2}{2(|V(X)|+2)}$. For the Petersen graph, Bronder proved $\kappa(\Lambda(P))=\kappa_P(\Lambda(P))=\frac{64}3=L(\Lambda(P))$~\cite{Bro26b}, after Lepiarz had bounded $\kappa_P(\Lambda(P))$ from above~\cite{gr:Lep26b}. Thus, under the hypotheses of Theorem~\ref{thm:D}, Propositions~\ref{gr:prop:upper} and~\ref{gr:prop:lower} give $\tau(\Lambda(P))=\frac{64}3$. The cubic case is special: for odd $r\ge5$, $r$-regular graphs of class two with a perfect matching ($r\equiv1\pmod 4$) or a $3$-factor ($r\equiv3\pmod4$) already have $L(\Lambda(X))=|V(X)|\,r^2/4$, and such graphs exist, by item~\ref{gr:item:line}. The Johnson graph $J(7,3)$, whose edges split into $21$ cliques of size $5$, is outside the reach of Theorem~\ref{gr:thm:colour}. Its clique-cover value $21\cdot5^2/4=\frac{525}4$ equals $\mathrm{SDP}(J(7,3))$ and $\kappa_m(J(7,3))$. The $21$ pair cliques partition the edges, so both are at most $\frac{525}4$, by Lemma~\ref{gr:lem:cliquecover} and the proof of Corollary~\ref{gr:cor:rainbow}. Equality holds for $d=5/8$ on pairs of $3$-subsets that meet in two or in no points and $d=5/12$ on pairs that meet in one point. For this metric $J-2D$ is $5/2$ times a projection, so $d$ is of negative type, $\Cq(d)\le1$ and $\sum_Ed=\frac{525}4$; for $\mathrm{SDP}$, apply Theorem~\ref{gr:thm:negtype}. On the other hand, $L(J(7,3))<\frac{525}4$. Suppose that $\pi$ attains $L(J(7,3))=\frac{525}4$. As in item~\ref{gr:item:line}, the uniform vector on each pair clique would then maximize $\sum_{i,j}\mu_i\mu_jd(p_i,p_j)=2\sum_i\alpha_i\mu_i(1-\mu_i)$ over the probability vectors $\mu$, where $d(p_i,p_j)=\alpha_i+\alpha_j$, with $\alpha_i\ge0$, is the configuration given by Lemma~\ref{gr:lem:tripod} and $\mu_i$ is the mass at the point of class~$i$. If some but not all $\alpha_i$ are $0$, every maximizer has a coordinate $\frac12$, which a clique of size $5$ does not give; otherwise the maximizer is unique. Therefore $\pi$ would give all pair cliques the same profile $k$, and then $L(J(7,3))=21\,\omega(k_1k_2,k_1k_3,k_2k_3)$, which is less than $\frac{525}4$ unless $k$ is a permutation of $(2,2,1)$. No map gives all pair cliques the profile $(2,2,1)$, by an exhaustive search. Under the hypotheses of Proposition~\ref{gr:prop:upper}, Section~\ref{gr:subsec:oddcliques} shows that $\tau(J(7,3))<\frac{525}4$: while Theorem~\ref{gr:thm:kssharp} shows that Theorem~\ref{gr:thm:colour} does not extend to odd clique sizes $s\ge5$ for $\kappa$ or $\kappa_P$ in general, Theorem~\ref{gr:thm:j73full} proves $\kappa(J(7,3))\le\kappa_P(J(7,3))<\frac{525}4$ without~\ref{H:calc}--\ref{H:rect}, and hence $\tau(J(7,3))<\frac{525}4$ over every field. Under the hypotheses of Theorem~\ref{thm:D}, determining the exact value of $\tau(J(7,3))$ in $[\frac{648}5,\frac{525}4)$ remains open.

\subsection{Shannon capacity}\label{sh:subsec:open}
The current intervals are
\[
2.0559\ldots\le\Theta(\Cb{7})\le\vartheta(\Cb{7})=2.1099\ldots,\qquad 36\le\alpha(\Cb{7}^{\boxtimes5})\le39 ,
\]
and, for $\Cb{9}$, $2.0063518\ldots\le\Theta(\Cb{9})\le\vartheta(\Cb{9})=2.0641\ldots$ (Theorem~\ref{sh:thm:stars}) and $32\le\alpha(\Cb{9}^{\boxtimes5})\le36$. The bound $36\le\alpha(\Cb{7}^{\boxtimes5})$ was first posted by He~\cite{sh:He26}, and the bound $2.0559\ldots$ on the tracker~\cite{sh:Mergen26tracker} (Section~\ref{subsec:intro-shannon}); Theorem~\ref{sh:thm:record} gives $35$ and $35^{1/5}$. Theorem~\ref{sh:thm:orthant} excludes only orthant-type sets in the fifth power of $\Cb{9}$. Whether some other independent set of size $33$ exists, which would give $\Theta(\Cb{9})\ge33^{1/5}$, remains open. An exhaustive search in the style of Subsection~\ref{sh:subsec:comp4} is out of reach: the profiles of $33$ points already fall into $7105$ classes.

For $n\ge5$ our improvements of Zhu's bounds $(2^{r_n}+1)^{1/r_n}$ for $\Theta(\Cb{2n+1})$ (Corollary~\ref{sh:cor:zhustrict}) are small compared with the excess of these bounds over $2$. For $n=7$ and every $n\ge9$, \cite[Corollary~2.5]{Tom26gb} improves the excess by a factor that tends to infinity with $n$.

\begin{question}
Does $\Cb{9}^{\boxtimes5}$ contain an independent set of size $33$? Is $\alpha(\Cb{7}^{\boxtimes5})>36$?
\end{question}

\appendix
\section{Formulas used in the computation}\label{app:formulas}

Throughout, $w=(1,a,b)$, $r_2=1-\sigma$, $r_3=\sigma$, and $c_{ij}=\cos\theta_{ij}$. We use the three cancellation-free building blocks
\[
\operatorname{tri}(x,y,c)=\bigl((x-y)^2+2xy(1-c)\bigr)^{1/2}=|x\,u,\ y\,u'|\quad\text{when }\cos d(u,u')=c,
\]
\[
e_\mu(r,c)=\frac{r(\mu r-2c)}{1+\sqrt{(1-\mu r)^2+2\mu r(1-c)}},\qquad x_\nu(r,c)=\frac{r(\nu r+2c)}{1+\sqrt{(1-\nu r)^2+2\nu r(1+c)}}.
\]
For $\mu=1/R$ and $\nu=1/h$ they satisfy $e_\mu(r,c)=\operatorname{tri}(r,R,c)-R$ and $x_\nu(r,c)=\operatorname{tri}(r,h,-c)-h$. The library encloses each of them both in this form and in the form with the original radicand, and intersects the two enclosures (Section~\ref{subsec:enclosures}).

\subsection*{Chart F}
Here $r_1=\lambda$. The distances are $d_{ij}=\operatorname{tri}(r_i,r_j,c_{ij})$, the arms are $\alpha_i=\frac12(d_{ij}+d_{ik}-d_{jk})$, and
\[
G_{\Ds}=\Ds(\alpha)-(\lambda+ar_2+br_3),\qquad G_{ij}=d_{ij}-(\lambda+ar_2+br_3).
\]
For the side certificate on $[p_i,p_j]$ with far point $p_k$, the quantities $\rho,R_i,R_j,a_j$ are given by~\eqref{eq:sidegeom}, with $R_i=\operatorname{tri}(\rho,r_i,\cos\varphi)$ and $R_j=\operatorname{tri}(\rho,r_j,\cos(\theta-\varphi))$. For given $\zeta$, $h=\operatorname{tri}(\rho,r_k,\cos\zeta)$, $\cos a_k=(r_k\cos\zeta-\rho)/h$ and $\sin a_k=r_k\sin\zeta/h$. The bounds are $\mathcal W(R_i,R_j,h,\cos\beta_j)-(\lambda+ar_2+br_3)$ and $\mathcal W(R_j,R_i,h,\cos\beta_i)-(\lambda+ar_2+br_3)$ with~\eqref{eq:betas}.

\subsection*{Chart B}
Here $r_1=1/\mu$ and every displayed quantity is reduced by $r_1$.
\begin{itemize}
\item Distances: $e_{12}=d_{12}-r_1=e_\mu(r_2,c_{12})$ and $e_{13}=d_{13}-r_1=e_\mu(r_3,c_{13})$, while $d_{23}=\operatorname{tri}(r_2,r_3,c_{23})$.
\item Arms: $\alpha_1=r_1(1+\mu k_1)$ with $k_1=\frac12(e_{12}+e_{13}-d_{23})$, $\alpha_2=\frac12(e_{12}-e_{13}+d_{23})$ and $\alpha_3=\frac12(e_{13}-e_{12}+d_{23})$.
\item Tripod bound: $\Ds-r_1=\frac12(e_{12}+e_{13}+d_{23})-H$ with $H=\bigl(\mu/(1+\mu k_1)+\alpha_2^{-1}+\alpha_3^{-1}\bigr)^{-1}$, and $G_{\Ds}=\Ds-r_1-(ar_2+br_3)$. The distance bounds are $G_{1j}=e_{1j}-(ar_2+br_3)$.
\item Side $[p_2,p_3]$, far point $p_1$: $\rho,R_i,R_j,a_j$ as in chart~F. For given $\zeta$, $e_h=h-r_1=e_\mu(\rho,\cos\zeta)$, $\mu h=1+\mu e_h$, $\nu_h=\mu/(1+\mu e_h)$, $\cos a_k=(\cos\zeta-\mu\rho)/(\mu h)$ and $\sin a_k=\sin\zeta/(\mu h)$. Then
\[
\mathcal W(R_a,R_b,h,c)-r_1=\tfrac12\bigl[R_a+R_b+x_{\nu_h}(R_a,c)+x_{\nu_h}(R_b,-c)\bigr]+e_h.
\]
\item Sides $[p_i,p_1]$ with $i\in\{2,3\}$, far point $p_k$: with $\theta=\theta_{i1}$ and $\varphi=s\theta$,
\[
\rho=\frac{r_i\sin\theta}{\mu r_i\sin\varphi+\sin(\theta-\varphi)},\qquad e_j=R_j-r_1=e_\mu(\rho,\cos(\theta-\varphi)),\qquad \nu_j=\frac{\mu}{1+\mu e_j},
\]
$R_i=\operatorname{tri}(\rho,r_i,\cos\varphi)$, and with $m=1+\mu\,e_\mu(r_i,\cos\theta)=\mu d_{i1}$,
\[
\cos a_j=\frac{\cos(\theta-\varphi)-\mu r_i\cos\varphi}{m},\qquad \sin a_j=\frac{\sin(\theta-\varphi)+\mu r_i\sin\varphi}{m}.
\]
The far point is finite, so $h$ and $a_k$ are as in chart~F. Then
\[
\mathcal W(R_i,R_j,h,c)-r_1=\tfrac12\bigl[R_i+\operatorname{tri}(R_i,h,-c)+x_{\nu_j}(h,-c)\bigr]+e_j,
\]
\[
\mathcal W(R_j,R_i,h,c)-r_1=\tfrac12\bigl[R_i+x_{\nu_j}(h,c)+\operatorname{tri}(R_i,h,c)\bigr]+e_j.
\]
\end{itemize}
All of these extend continuously to $\mu=0$. Each formula is the corresponding expression of chart~F divided out by $r_1$, which can be checked by direct substitution.

\section{Formal verification in Lean}\label{app:lean}
\begin{sloppypar}

The verification announced in Section~\ref{subsec:dependence} is carried out in Lean~4 with Mathlib. It covers every theorem, proposition, lemma and corollary of the paper except Theorems~\ref{gr:thm:degtwo} and~\ref{gr:thm:seven}, Corollary~\ref{gr:cor:degtwo} and the auxiliary Lemmas~\ref{lem:H14-change-basis}--\ref{lem:H14-mult-adapted} of Appendix~\ref{app:zhou}, which Lean replaces by direct coordinate computations, and except the last sentence of Corollary~\ref{gr:cor:j73} and an elementary asymptotic remark in Lemma~\ref{lem:H14-types}. Also outside its scope are Theorem~\ref{thm:tetra}, Lemma~\ref{lem:tetralocal}, Corollary~\ref{cor:tetra}, Remarks~\ref{rem:tetragluing} and~\ref{rem:singhmatching}, the statements quoted from~\cite{Wan26b} in the examples after Corollary~\ref{gr:cor:rainbow}, the results of the paragraph on configurations in CAT(0) spaces and in $L_1$ in Section~\ref{gr:subsec:open}, and Theorem~\ref{gr:thm:eight}. Lemmas~\ref{lem:H14-elementary} and~\ref{lem:H14-basic} are formalized in part, Lemma~\ref{lem:H14-rank-C}, Proposition~\ref{prop:H14-separation} and Lemmas~\ref{lem:H14-two-block} and~\ref{lem:H14-three-sector} in the parts that the proof of Theorem~\ref{thm:H14-main} uses, Lemma~\ref{lem:H14-grouping} in the parts that the proof of Corollary~\ref{cor:H14-quadratic} uses, the equality case of Lemma~\ref{gr:lem:tfquad} in the form that some probability vector attains the bound, and Proposition~\ref{gr:prop:cubical}\textup{(1)} in the form that the proof of its part~\textup{(2)} uses: some CAT(0) space contains points at the stated distances. For Corollaries~\ref{gr:cor:hardness} and~\ref{gr:cor:cubichardness} it covers the gap-preserving reductions; the hardness results they are combined with~\cite{gr:AOTW14,gr:Petrank94}, and the model of computation, are not formal. The external results~\ref{H:calc}--\ref{H:rect} enter as named hypotheses, never as axioms: each is a Lean proposition stating the cited result in the special case used here. For~\ref{H:geod}, \ref{H:cat}, \ref{H:euclid} and~\ref{H:patch}, Lean also derives these propositions from restatements of theorems of OpenAI's Lean library~\cite{gr:OAILean} (at the commit recorded in the ancillary files), and it proves that OpenAI's spectral points, presented by their values on tensors, are the spectral points of this paper; the restatements themselves, and this presentation of spectral points defined on classes of tensors up to mutual restriction, are not formal. Lean proves Theorem~\ref{gr:thm:zhou} as Appendix~\ref{app:zhou} does, over infinite fields with no hypothesis and over every field from~\ref{H:field}, so the statements that use Theorem~\ref{gr:thm:zhou} hold with~\ref{H:field} in its place. Where the paper uses box certificates for the three disconnected graphs of Corollary~\ref{gr:cor:six}, Lean takes a special case of~\cite[Corollary~21]{WCLG26} as a named hypothesis instead. Apart from this substitution, from Theorem~\ref{gr:thm:zhou}, which Lean theorems take as a hypothesis that its Lean proof then discharges, and from the two cited theorems named below, each Lean theorem takes exactly the hypotheses its statement lists. Three computations enter as named propositions stating what the checkers verify: the interval certificates of Theorems~\ref{thm:A} and~\ref{thm:B}, the completion searches of Theorem~\ref{sh:thm:4d} and the unsatisfiability of the $71$ formulas of Theorem~\ref{sh:thm:orthant}; the reductions from them to the theorems are formalized, the computations themselves are not. One cited theorem also enters as a named hypothesis: the existence of large sets of Steiner triple systems~\cite{gr:Lu83,gr:Lu84,gr:Teirlinck91}, for the Johnson graphs among the examples after Corollary~\ref{gr:cor:rainbow}. Everything else is proved, including the classical results used, such as Strassen's duality theorem, Berestovskii's theorem, the CAT(1) property of spaces of directions and majorization of closed geodesic polygons in CAT(0) spaces by convex planar polygons; the box certificates of Theorems~\ref{gr:thm:six} and~\ref{gr:thm:cbar}, the census of graphs on at most six vertices, the independent set of Theorem~\ref{sh:thm:record}, the search showing $\alpha(\Cb{7}^{\boxtimes3})=8$ and the finite checks of Section~\ref{sh:subsec:stars}, of Corollary~\ref{gr:cor:j73} and of Theorem~\ref{gr:thm:j73full} are checked by the Lean kernel, while the certificates of Corollary~\ref{gr:cor:six} for the three disconnected graphs and of Theorems~\ref{gr:thm:degtwo} and~\ref{gr:thm:seven} are checked by the programs in the ancillary files. Version~2.7 of the code repository also checks the box certificates of Theorem~\ref{gr:thm:seven}\textup{(ii)} in the Lean kernel, as an independent check; the first formal proof of the values of all connected seven-vertex graphs is Rumiantsev's~\cite{Rum26c}. The development contains no \texttt{sorry}, no added axioms and no \texttt{native\_decide}; every proved statement depends only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The code is in the repository \url{https://github.com/tejasvi/euclidean-prices-tensors-graphs}, archived on Zenodo (\href{https://doi.org/10.5281/zenodo.24755184}{doi:10.5281/zenodo.24755184}), and in the ancillary files, whose file \texttt{FORMALIZATION.md} matches each result with its Lean statement and lists every difference in form. The file \texttt{FORMALIZATION.md} uses an earlier numbering of the results, which the ancillary file \texttt{V9\_NUMBERING.txt} matches with the numbering here. The Lean development also formalizes the bounds on nearly balanced formats and near the corner of $\Exact$ mentioned in Section~\ref{subsec:balanced}, whose derivations the text omits; in that part of the formalization, Liu's bound~\cite[Theorem~4.1]{Liu26} also enters as a named hypothesis, for a uniform bound on $\sigma_{2m+1}(\kk)$.
\end{sloppypar}

\providecommand{\K}{\mathbb{K}}
\providecommand{\R}{\mathbb{R}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\unit}[1]{\langle #1\rangle}
\providecommand{\kron}{\boxtimes}
\providecommand{\bsum}{\boxplus}
\providecommand{\Bsum}{\mathop{\textstyle\boxplus}\limits}
\providecommand{\rk}{\operatorname{R}}
\providecommand{\Str}{\operatorname{Str}}
\providecommand{\grp}{\operatorname{gr}}
\providecommand{\spn}{\operatorname{span}}

\section{Proof of Theorem~\ref{gr:thm:zhou}}\label{app:zhou}

This appendix proves Theorem~\ref{gr:thm:zhou}, Zhou's quadratic mass inequality~\cite[Lemma~5.1]{gr:Zhou26}, together with the bound $\tau(K_N)\le N^2/4$ of~\cite[Theorem~4.10]{gr:Zhou26} from which it follows. The proof is complete. It extends the three-party arguments of~\cite{OAI:upper} to $n$ parties along the route of~\cite{gr:Zhou26}, and remarks say where an argument follows Zhou's.

Throughout this appendix $\K$ is a field. The only property of $\K$ used in the proofs of Theorem~\ref{thm:H14-main} and Corollary~\ref{cor:H14-quadratic} is that
\begin{equation*}\tag{Inf}\label{eq:H14-infinite}
  \K \text{ is infinite.}
\end{equation*}
It is used at exactly two places: to choose $jL+1$ distinct nonzero interpolation points in the proof of degeneration monotonicity (Lemma~\ref{lem:H14-degen-monotone}), and to choose $D$ distinct interpolation points in the rank bound for polynomial multiplication (Lemma~\ref{lem:H14-rank-C}). In particular everything below holds over an algebraically closed field of arbitrary characteristic. Remark~\ref{rem:H14-fields} passes to arbitrary fields using~\ref{H:field}.

\paragraph{Statements.}
For $n\ge 2$ and distinct $i,j\in[n]=\{1,\dots,n\}$ let $E_{ij}(m)$ be the $n$-party tensor which is the $m\times m$ identity matrix on legs $i,j$ and has one-dimensional legs elsewhere (Definition~\ref{def:H14-edge}). For a spectral point $\varphi$ on $n$-party tensors over $\K$ (Definition~\ref{def:H14-spectral}) put $p_{ij}(\varphi)=\log_2\varphi(E_{ij}(2))$.
\begin{itemize}
\item[(T1)] Theorem~\ref{thm:H14-main}: $\sum_{1\le i<j\le n}p_{ij}(\varphi)\le n^2/4$.
\item[(C1)] Corollary~\ref{cor:H14-quadratic}: if $V$ is a finite set with $|V|\ge2$, $\varphi$ a spectral point on $V$-party tensors, $d(u,v)=p_{uv}(\varphi)$ for $u\ne v$ and $d(u,u)=0$, then $2\sum_{u,v\in V}\lambda_u\lambda_v d(u,v)\le 1$ for every probability vector $\lambda$ on $V$.
\end{itemize}
By Lemma~\ref{lem:H14-power}, $p_{uv}(\varphi)$ is the price $d_\varphi(u,v)$ of Section~\ref{gr:subsec:setup}, and $\delta_\varphi(V)=1$ since $\Delta_V(2)=\langle2\rangle$. So (C1) is Theorem~\ref{gr:thm:zhou}, and by~\eqref{gr:eq:tau}, (T1) with $n=N$ is the bound $\tau(K_N)\le N^2/4$.

\paragraph{Inputs.}
The proofs of (T1) and (C1) use only the following.
\begin{itemize}
\item[(I1)] Elementary linear algebra over $\K$, including Lagrange interpolation.
\item[(I2)] Elementary real analysis: Bernoulli's inequality $(1+x)^r\ge 1+rx$ for real $x\ge -1$, $r\ge 1$, and the estimate $m\ln m-m+1\le \ln m!\le m\ln m-m+1+\ln m$ for $m\ge1$, which we derive in Lemma~\ref{lem:H14-types}; besides these, only routine facts about limits, continuity and the density of rational points are used.
\item[(I3)] The arguments of~\cite{OAI:upper}, which proves the case $n=3$. We extend them to $n$ legs and write every proof out in full, so no statement of~\cite{OAI:upper} is used. In particular the interpolation argument of~\cite[Lemma~2.3]{OAI:upper}, stated there over $\mathbb C$, is reproved over $\K$ in Lemma~\ref{lem:H14-degen-monotone}.
\item[(I4)] Only in Remark~\ref{rem:H14-fields}, for the passage to arbitrary fields: the scalar extension~\ref{H:field}.
\item[(I5)] Only in Remark~\ref{rem:H14-duality}, for an alternative route to (C1) that the proof does not need: Strassen's duality $\widetilde{\rk}(T)=\max_\varphi\varphi(T)$~\cite{Strassen88}.
\end{itemize}

\paragraph{Logical structure.}
Framework: Lemmas~\ref{lem:H14-elementary}, \ref{lem:H14-basic} (restrictions and spectral points), \ref{lem:H14-power}, \ref{lem:H14-sum-ge-1} (edge exponents, $t>0$), \ref{lem:H14-degen-monotone} (degeneration monotonicity). Resource: Lemma~\ref{lem:H14-rank-C}. Separation and entropy: Proposition~\ref{prop:H14-separation} $\Rightarrow$ Corollary~\ref{cor:H14-entropy}. Profile: Lemmas~\ref{lem:H14-average}, \ref{lem:H14-profile}. Constraints on the profile: Lemmas~\ref{lem:H14-two-block}$\Rightarrow$\ref{lem:H14-concavity} (concavity) and \ref{lem:H14-three-sector}$\Rightarrow$\ref{lem:H14-tripling} (tripling), both using Corollary~\ref{cor:H14-entropy}. Analysis: Lemma~\ref{lem:H14-growth}. Conclusion: Theorem~\ref{thm:H14-main}; then Lemma~\ref{lem:H14-grouping} $\Rightarrow$ Corollary~\ref{cor:H14-quadratic}.

\paragraph{Notation.}
$\K^m$ has standard basis $e_0,\dots,e_{m-1}$ (indices start at $0$); more generally, for a finite set $I$, $\K^I$ has standard basis $(e_\iota)_{\iota\in I}$. For integers $x\le y$, $[x,y]$ denotes the integer interval $\{x,x+1,\dots,y\}$. We use $\ln$ for the natural logarithm, $\log_2$ for the binary one, and $0\ln 0=0$. For a probability vector $\theta=(\theta_1,\dots,\theta_s)$, $H(\theta)=-\sum_i\theta_i\ln\theta_i$. In this appendix $\kron$ is the tensor product of tensors with the factors grouped party by party (written $\otimes$ in Section~\ref{subsec:spectral}), and the letters $D$, $H$, $L$ and $t$ have meanings local to the appendix.

\begin{sloppypar}
\subsection{Tensors, restriction, and spectral points}\label{subsec:H14-tensors}

\begin{definition}[Tensors]\label{def:H14-tensors}
Fix $n\ge 1$.  An \emph{$n$-party tensor} is an element $T\in V_1\otimes\cdots\otimes V_n$, where
$V_1,\dots,V_n$ are finite-dimensional $\K$-vector spaces of positive dimension (the \emph{leg spaces}
of $T$, regarded as part of the data).  A \emph{simple} tensor is one of the form
$x_1\otimes\cdots\otimes x_n$.
\begin{enumerate}
\item \emph{Restriction.}  $S\in W_1\otimes\cdots\otimes W_n$ is a restriction of $T$, written $S\le T$,
  if $S=(f_1\otimes\cdots\otimes f_n)(T)$ for linear maps $f_i\colon V_i\to W_i$.  We write $S\cong T$
  (\emph{isomorphic}) if the $f_i$ can be chosen bijective, and $S\sim T$ (\emph{equivalent}) if
  $S\le T$ and $T\le S$.  Restriction is reflexive and transitive.
\item \emph{Direct sum.}  For $T\in\bigotimes_i V_i$ and $T'\in\bigotimes_i V'_i$,
  $T\oplus T'=(\bigotimes_i\iota_i)(T)+(\bigotimes_i\iota'_i)(T')\in\bigotimes_i(V_i\oplus V'_i)$,
  where $\iota_i,\iota_i'$ are the inclusions of $V_i,V_i'$ into $V_i\oplus V_i'$.  Finite direct
  sums $\bigoplus_{h\in H}T_h\in\bigotimes_i\bigl(\bigoplus_h V^{(h)}_i\bigr)$ are defined in the same
  way; $T^{\oplus m}$ is the direct sum of $m$ copies of $T$.
\item \emph{Kronecker product.}  $T\kron T'\in\bigotimes_i(V_i\otimes V'_i)$ is the image of
  $T\otimes T'$ under the canonical isomorphism
  $(\bigotimes_iV_i)\otimes(\bigotimes_iV'_i)\to\bigotimes_i(V_i\otimes V'_i)$; thus
  $(x_1\otimes\cdots\otimes x_n)\kron(x'_1\otimes\cdots\otimes x'_n)
  =(x_1\otimes x'_1)\otimes\cdots\otimes(x_n\otimes x'_n)$.  It is bilinear in $(T,T')$ and
  $\bigl((\bigotimes f_i)T\bigr)\kron\bigl((\bigotimes f'_i)T'\bigr)=\bigl(\bigotimes(f_i\otimes f'_i)\bigr)(T\kron T')$.
  Consequently $S\le T$ and $S'\le T'$ imply $S\kron S'\le T\kron T'$, and similarly for $\oplus$.
\item \emph{Unit tensors.}  $\unit m=\sum_{c=0}^{m-1}e_c\otimes\cdots\otimes e_c\in(\K^m)^{\otimes n}$ for
  $m\ge 1$.
\item \emph{Rank.}  $\rk(T)$ is the least $r\ge 0$ such that $T$ is a sum of $r$ simple tensors.  For
  $r\ge 1$, $T$ is a sum of $r$ simple tensors $\sum_{c}x_{1,c}\otimes\cdots\otimes x_{n,c}$ if and only
  if $T\le\unit r$ (take $f_i(e_c)=x_{i,c}$).  Rank does not increase under restriction.
\item \emph{One-dimensional legs.}  $\K^1=\K e_0$.  We identify $V\otimes \K^1$ and $\K^1\otimes V$ with
  $V$ via $v\otimes e_0\mapsto v$, $e_0\otimes v\mapsto v$.  This identification is a linear
  isomorphism on one leg, so it changes a tensor only up to $\cong$.
\item \emph{Leg permutations.}  For $\pi$ in the symmetric group $S_n$, $\pi\cdot T\in
  V_{\pi^{-1}(1)}\otimes\cdots\otimes V_{\pi^{-1}(n)}$ is the image of $T$ under the linear isomorphism
  determined by $x_1\otimes\cdots\otimes x_n\mapsto x_{\pi^{-1}(1)}\otimes\cdots\otimes x_{\pi^{-1}(n)}$;
  the factor in position $i$ moves to position $\pi(i)$.  One checks on simple tensors that
  $\pi\cdot(\sigma\cdot T)=(\pi\sigma)\cdot T$, $\pi\cdot(T\oplus T')=\pi\cdot T\oplus\pi\cdot T'$,
  $\pi\cdot(T\kron T')=\pi\cdot T\kron\pi\cdot T'$,
  $\pi\cdot\bigl((\bigotimes_i f_i)T\bigr)=(\bigotimes_k f_{\pi^{-1}(k)})(\pi\cdot T)$,
  $\pi\cdot\unit m=\unit m$, and $\rk(\pi\cdot T)=\rk(T)$.
\end{enumerate}
\end{definition}

\begin{definition}[Spectral points]\label{def:H14-spectral}
Let $n\ge 2$.  A \emph{spectral point} (tensor character) on $n$-party tensors over $\K$ is a map
$\varphi$ from nonzero $n$-party tensors to $\R_{>0}$ such that, for all nonzero $T,T'$:
$\varphi(T\oplus T')=\varphi(T)+\varphi(T')$; $\varphi(T\kron T')=\varphi(T)\varphi(T')$;
$\varphi(S)\le\varphi(T)$ whenever $0\ne S\le T$; and $\varphi(\unit m)=m$ for all $m\ge1$.
We extend $\varphi$ to all tensors by $\varphi(0)=0$.
\end{definition}

\begin{lemma}[Elementary restrictions]\label{lem:H14-elementary}
Let $T\in V_1\otimes\cdots\otimes V_n$.
\begin{enumerate}
\item[(a)] If $S\le 0$ then $S=0$.  If $T\ne0$ then $\unit1\le T$.  If $T=x_1\otimes\cdots\otimes x_n$
  with all $x_i\ne0$, then $T\sim\unit1$.
\item[(b)] \emph{(Subspaces.)}  If $U_i\subseteq V_i$ are subspaces of positive dimension and
  $T\in U_1\otimes\cdots\otimes U_n$, then $T$ regarded as a tensor with leg spaces $(U_i)$ is
  equivalent to $T$ regarded as a tensor with leg spaces $(V_i)$.
\item[(c)] \emph{(Internal direct sums.)}  Let $H$ be finite and, for each $i$, let
  $(V_i^{(h)})_{h\in H}$ be subspaces of $V_i$ of positive dimension whose sum is direct.  If
  $T=\sum_{h\in H}T_h$ with $T_h\in V_1^{(h)}\otimes\cdots\otimes V_n^{(h)}$, then
  $T\sim\bigoplus_{h\in H}T_h$, where each $T_h$ is regarded as a tensor with leg spaces
  $(V_i^{(h)})_i$.
\item[(d)] \emph{(Linear combinations.)}  If $T_1,\dots,T_m\in W_1\otimes\cdots\otimes W_n$ satisfy
  $T_r\le T$ for all $r$, and $c_1,\dots,c_m\in\K$, then $\sum_r c_rT_r\le T^{\oplus m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A linear map sends $0$ to $0$.  If $T\ne0$, choose bases $(b_{i,k})_k$ of the $V_i$ and expand
$T=\sum_{k}c_k\,b_{1,k_1}\otimes\cdots\otimes b_{n,k_n}$; some $c_{k^*}\ne0$.  Let
$f_i\colon V_i\to \K^1$ send $b_{i,k^*_i}$ to $e_0$ and the other basis vectors to $0$, and replace $f_1$
by $c_{k^*}^{-1}f_1$.  Then $(\bigotimes f_i)(T)=e_0\otimes\cdots\otimes e_0=\unit1$.  If
$T=x_1\otimes\cdots\otimes x_n$ with $x_i\ne0$, the maps $\K^1\to V_i$, $e_0\mapsto x_i$, give
$T\le\unit1$, and the previous sentence gives $\unit1\le T$.

(b) The inclusions $U_i\hookrightarrow V_i$ map $T$ to $T$.  Conversely choose complements
$V_i=U_i\oplus U_i'$ and let $P_i\colon V_i\to U_i$ be the projections along $U'_i$; they restrict to
the identity on $U_i$, so $(\bigotimes P_i)(T)=T$.

(c) Let $\hat V_i=\bigoplus_h V_i^{(h)}$ be the external direct sum, with inclusions
$\iota_{i,h}\colon V_i^{(h)}\to\hat V_i$, so that
$\bigoplus_hT_h=\sum_h(\bigotimes_i\iota_{i,h})(T_h)$.  The map $J_i\colon\hat V_i\to V_i$,
$(v_h)_h\mapsto\sum_hv_h$, is injective because the sum of the $V_i^{(h)}$ is direct, and
$J_i\circ\iota_{i,h}$ is the inclusion $V_i^{(h)}\subseteq V_i$.  Hence
$(\bigotimes_iJ_i)(\bigoplus_hT_h)=\sum_hT_h=T$, i.e.\ $T\le\bigoplus_hT_h$.  Since $J_i$ is
injective it has a linear left inverse $L_i\colon V_i\to\hat V_i$, and
$(\bigotimes L_i)(T)=(\bigotimes L_iJ_i)(\bigoplus_hT_h)=\bigoplus_hT_h$.

(d) Write $T_r=(f^{(r)}_1\otimes\cdots\otimes f^{(r)}_n)(T)$, and
$T^{\oplus m}=\sum_r(\bigotimes_i\iota_{i,r})(T)$, which lies in $\bigotimes_i V_i^{\oplus m}$.  Define
$F_1(v^{(1)},\dots,v^{(m)})=\sum_rc_rf^{(r)}_1(v^{(r)})$ and
$F_i(v^{(1)},\dots,v^{(m)})=\sum_rf^{(r)}_i(v^{(r)})$ for $i\ge2$.  Then
$F_1\circ\iota_{1,r}=c_rf_1^{(r)}$ and $F_i\circ\iota_{i,r}=f_i^{(r)}$ for $i\ge 2$, so
$(\bigotimes F_i)(T^{\oplus m})=\sum_rc_rT_r$.
\end{proof}

\begin{lemma}[Basic properties of spectral points]\label{lem:H14-basic}
Let $\varphi$ be a spectral point on $n$-party tensors.
\begin{enumerate}
\item[(a)] With $\varphi(0)=0$, additivity, multiplicativity and monotonicity hold for all tensors, and
  $\varphi(S)=\varphi(T)$ whenever $S\sim T$ (in particular whenever $S\cong T$).  Finite direct sums
  satisfy $\varphi(\bigoplus_hT_h)=\sum_h\varphi(T_h)$, and $\varphi(T^{\oplus m})=m\varphi(T)$.
\item[(b)] $1\le\varphi(T)\le\rk(T)$ for every $T\ne0$.
\item[(c)] In the situation of Lemma~\ref{lem:H14-elementary}(c),
  $\varphi(T)=\sum_h\varphi(T_h)$.
\item[(d)] For $\pi\in S_n$, the map $\varphi^\pi(T)=\varphi(\pi\cdot T)$ is a spectral point.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $T'=0$ then $T\oplus T'\in\bigotimes(V_i\oplus V_i')$ lies in $\bigotimes V_i$ (embedded),
so $T\oplus 0\sim T$ by Lemma~\ref{lem:H14-elementary}(b) when $T\ne0$, and $0\oplus0=0$; also
$T\kron0=0$.  Monotonicity with a zero tensor involved follows from Lemma~\ref{lem:H14-elementary}(a)
and $\varphi\ge0$.  Equivalent tensors have equal values by monotonicity in both directions.  The
statement on finite sums follows by induction, since $(T_1\oplus T_2)\oplus T_3\cong
T_1\oplus T_2\oplus T_3$ by the obvious identification of leg spaces.
(b) $\unit1\le T$ by Lemma~\ref{lem:H14-elementary}(a), so $\varphi(T)\ge\varphi(\unit1)=1$; and
$T\le\unit{\rk(T)}$ gives $\varphi(T)\le\rk(T)$.
(c) Combine Lemma~\ref{lem:H14-elementary}(c) with (a).
(d) By the identities in Definition~\ref{def:H14-tensors}(7), $T\mapsto\pi\cdot T$ preserves
nonvanishing, direct sums, Kronecker products, restriction, and unit tensors.
\end{proof}

\subsection{Edge tensors and edge exponents}\label{subsec:H14-edges}

\begin{definition}[Edge tensors]\label{def:H14-edge}
Let $n\ge2$, let $i\ne j$ in $[n]$, and $m\ge1$.  Put
\[
  E_{ij}(m)=\sum_{c=0}^{m-1}w_{1,c}\otimes\cdots\otimes w_{n,c},\qquad
  w_{k,c}=\begin{cases}e_c\in \K^m,& k\in\{i,j\},\\ e_0\in \K^1,& k\notin\{i,j\}.\end{cases}
\]
Thus $E_{ij}(m)=E_{ji}(m)$.  For a spectral point $\varphi$ put $p_{ij}(\varphi)=\log_2\varphi(E_{ij}(2))$.
When $n=2$, $E_{12}(m)=\unit m$.
\end{definition}

\begin{lemma}[Edge power law]\label{lem:H14-power}
Let $\varphi$ be a spectral point on $n$-party tensors, $n\ge2$, and $i\ne j$.  Then
$0\le p_{ij}(\varphi)\le1$ and $\varphi(E_{ij}(m))=m^{p_{ij}(\varphi)}$ for every $m\ge1$.  Moreover
$\pi\cdot E_{ij}(m)=E_{\pi(i)\pi(j)}(m)$, hence $p_{ij}(\varphi^\pi)=p_{\pi(i)\pi(j)}(\varphi)$, for
every $\pi\in S_n$.
\end{lemma}

\begin{proof}
(This is the argument of \cite[\S2.1]{OAI:upper}.)  Put $f(m)=\varphi(E_{ij}(m))$.  The bijection
$[0,m-1]\times[0,m'-1]\to[0,mm'-1]$, $(c,c')\mapsto cm'+c'$, induces bijective linear maps
$\K^m\otimes \K^{m'}\to \K^{mm'}$ on legs $i$ and $j$, and identifies $E_{ij}(m)\kron E_{ij}(m')$ with
$E_{ij}(mm')$ (legs $k\notin\{i,j\}$ are $\K^1\otimes \K^1=\K^1$).  Hence $f(mm')=f(m)f(m')$.  For
$m\le m'$, the projections $\K^{m'}\to \K^m$ fixing $e_0,\dots,e_{m-1}$ and killing the other basis vectors
restrict $E_{ij}(m')$ to $E_{ij}(m)$, so $f$ is nondecreasing.  $E_{ij}(m)$ is a sum of $m$ simple
tensors, so $1\le f(m)\le m$ by Lemma~\ref{lem:H14-basic}(b); in particular $f(1)=1$ and
$0\le p_{ij}=\log_2f(2)\le1$.  Let $m\ge2$, $r\ge1$, and $\ell=\lfloor r\log_2m\rfloor$, so
$2^\ell\le m^r<2^{\ell+1}$.  Monotonicity and multiplicativity give
$f(2)^\ell\le f(m)^r\le f(2)^{\ell+1}$, hence
$\frac{\ell}{r}p_{ij}\le\log_2f(m)\le\frac{\ell+1}{r}p_{ij}$.  Letting $r\to\infty$ gives
$\log_2f(m)=p_{ij}\log_2m$.
For the last claim, $\pi\cdot E_{ij}(m)=\sum_c w_{\pi^{-1}(1),c}\otimes\cdots\otimes
w_{\pi^{-1}(n),c}$, and $w_{\pi^{-1}(k),c}=e_c\in \K^m$ exactly when $k\in\{\pi(i),\pi(j)\}$.
\end{proof}

\begin{lemma}[Positivity of the total edge exponent]\label{lem:H14-sum-ge-1}
For every spectral point $\varphi$ on $n$-party tensors, $n\ge2$:
$\sum_{1\le i<j\le n}p_{ij}(\varphi)\ge1$.
\end{lemma}

\begin{proof}
Let $\mathcal P$ be the set of $2$-element subsets of $[n]$, fix an order on $\mathcal P$, and let
$G=\boxtimes_{P\in\mathcal P}E_P(m)$ (the complete graph tensor $GT(K_n,m)$).  By the definition of
$\kron$ and the identification of one-dimensional factors, the leg space of $G$ at vertex $k$ is
$G_k=\bigotimes_{P\ni k}\K^m$, with basis vectors $b^{(k)}_\gamma=\bigotimes_{P\ni k}e_{\gamma_P}$ indexed by
$\gamma=(\gamma_P)_{P\ni k}\in[0,m-1]^{\{P\in\mathcal P:\,P\ni k\}}$, and
\[
  G=\sum_{c\in[0,m-1]^{\mathcal P}}\ \bigotimes_{k=1}^n b^{(k)}_{(c_P)_{P\ni k}}.
\]
Let $\rho_k\colon G_k\to \K^m$ send $b^{(k)}_\gamma$ to $e_d$ if $\gamma_P=d$ for all $P\ni k$, and to $0$
if $\gamma$ is not constant.  The term of $G$ indexed by $c$ survives $\bigotimes_k\rho_k$ exactly when,
for every $k$, all $c_P$ with $P\ni k$ are equal, to $d_k$ say.  For $k\ne k'$ the pair $P=\{k,k'\}$
gives $d_k=c_P=d_{k'}$; hence all $c_P$ equal a common $d$, and conversely every constant $c$ survives.
Hence $(\bigotimes_k\rho_k)(G)=\sum_{d=0}^{m-1}e_d\otimes\cdots\otimes e_d=\unit m$, i.e.\ $\unit m\le G$.
By multiplicativity and Lemma~\ref{lem:H14-power},
$m=\varphi(\unit m)\le\varphi(G)=\prod_{P}m^{p_P(\varphi)}=m^{\sum_{i<j}p_{ij}(\varphi)}$.  Take $m=2$.
\end{proof}

\subsection{Degenerations}\label{subsec:H14-degen}

\begin{definition}[Weight degeneration]\label{def:H14-degen}
Let $T\in V_1\otimes\cdots\otimes V_n$.  Choose bases $\mathcal B_i$ of $V_i$ and integer-valued
functions $w_i\colon\mathcal B_i\to\Z$ (``weights''; negative values are allowed).  Expand
$T=\sum_{\beta\in\mathcal B_1\times\cdots\times\mathcal B_n}c_\beta\,\beta_1\otimes\cdots\otimes\beta_n$
and call $w(\beta)=\sum_iw_i(\beta_i)$ the weight of the term $\beta$.  Suppose
$w(\beta)\ge0$ whenever $c_\beta\ne0$.  The \emph{weight-zero part} of $T$ is
$T^{[0]}=\sum_{w(\beta)=0}c_\beta\,\beta_1\otimes\cdots\otimes\beta_n\in V_1\otimes\cdots\otimes V_n$.
We say that $T$ \emph{degenerates} to $T^{[0]}$ and write $T\rightsquigarrow T^{[0]}$.
\end{definition}

This is a special case of the elementary degenerations of \cite[\S2.2]{OAI:upper}, which also allow
non-invertible substitutions: here the change of bases is the ``fixed linear substitution'', and
$T^{[0]}$ consists of the terms of minimal total weight $0$.

\begin{lemma}[Degeneration monotonicity]\label{lem:H14-degen-monotone}
Assume \eqref{eq:H14-infinite}.  If $T\rightsquigarrow T^{[0]}$ as in
Definition~\ref{def:H14-degen}, then $\varphi(T^{[0]})\le\varphi(T)$ for every spectral point $\varphi$.
\end{lemma}

\begin{proof}
(This is the interpolation argument of \cite[Lemma~2.3]{OAI:upper}, going back to Bini.)  For $k\ge0$ let
$T_k=\sum_{w(\beta)=k}c_\beta\,\beta_1\otimes\cdots\otimes\beta_n$, and let $L$ be the largest weight of a
term with $c_\beta\ne0$ (put $L=0$ if $T=0$).  By hypothesis $T=\sum_{k=0}^LT_k$ and $T_0=T^{[0]}$.
For $\varepsilon\in\K^\times$ let $g_i(\varepsilon)\colon V_i\to V_i$ be the bijective linear map with
$g_i(\varepsilon)\beta_i=\varepsilon^{w_i(\beta_i)}\beta_i$ for $\beta_i\in\mathcal B_i$.  Then
\[
  F(\varepsilon):=\bigl(g_1(\varepsilon)\otimes\cdots\otimes g_n(\varepsilon)\bigr)(T)=\sum_{k=0}^L\varepsilon^kT_k ,
\]
and $F(\varepsilon)\cong T$ for every $\varepsilon\ne0$.  Fix $j\ge1$.  By bilinearity of $\kron$,
$F(\varepsilon)^{\kron j}=\sum_{e=0}^{jL}\varepsilon^eU_e$ with tensors $U_e$ in the fixed space
$\bigotimes_iV_i^{\otimes j}$ that do not depend on $\varepsilon$, and $U_0=T_0^{\kron j}$.  By
\eqref{eq:H14-infinite} choose distinct $\varepsilon_0,\dots,\varepsilon_{jL}\in\K^\times$, and let
$\ell_r(x)=\prod_{s\ne r}(x-\varepsilon_s)/(\varepsilon_r-\varepsilon_s)$ be the Lagrange basis
polynomials.  Every polynomial $G(x)=\sum_{e=0}^{jL}x^eU_e$ with vector coefficients satisfies
$G=\sum_r\ell_r\,G(\varepsilon_r)$ (apply scalar Lagrange interpolation to each coordinate); evaluating
at $x=0$ gives
\[
  T_0^{\kron j}=U_0=\sum_{r=0}^{jL}\ell_r(0)\,F(\varepsilon_r)^{\kron j}.
\]
Each $F(\varepsilon_r)^{\kron j}\cong T^{\kron j}$, so by Lemma~\ref{lem:H14-elementary}(d),
$T_0^{\kron j}\le(T^{\kron j})^{\oplus(jL+1)}$, and Lemma~\ref{lem:H14-basic}(a) gives
$\varphi(T_0)^j\le(jL+1)\varphi(T)^j$.  Taking $j$-th roots and letting $j\to\infty$ (with $L$ fixed)
gives $\varphi(T_0)\le\varphi(T)$.
\end{proof}

\subsection{Polynomial multiplication tensors}\label{subsec:H14-poly}

\begin{definition}[Polynomial multiplication]\label{def:H14-C}
Let $n\ge2$ and let $a=(a_1,\dots,a_{n-1})$ be positive integers.  Put
$D(a)=1+\sum_{j=1}^{n-1}(a_j-1)$ and, for $i=(i_1,\dots,i_{n-1})$, $|i|=i_1+\cdots+i_{n-1}$.  Define
\[
\begin{aligned}
  C_n(a)=C_n(a_1,\dots,a_{n-1})&=\sum_{i\in[0,a_1-1]\times\cdots\times[0,a_{n-1}-1]}
  e_{i_1}\otimes\cdots\otimes e_{i_{n-1}}\otimes e_{|i|}\\
  &\in\ \K^{a_1}\otimes\cdots\otimes \K^{a_{n-1}}\otimes \K^{D(a)}.
\end{aligned}
\]
(Note $0\le|i|\le D(a)-1$.)  Legs $1,\dots,n-1$ are the \emph{input legs} and leg $n$ is the
\emph{output leg}.  Identifying $(\K^{a_j})^*$ with binary forms of degree $a_j-1$ and $\K^{D(a)}$ with
forms of degree $D(a)-1$ via monomials, $C_n(a)$ is the structure tensor of the multiplication of $n-1$
binary forms (cf.\ \cite[(4.1)]{OAI:upper} for $n=3$); this interpretation is made precise in
Subsection~\ref{subsec:H14-concavity} where it is needed.
\end{definition}

\begin{lemma}[Rank of polynomial multiplication]\label{lem:H14-rank-C}
If $\K$ has at least $D(a)$ elements (in particular under \eqref{eq:H14-infinite}), then
$\rk(C_n(a))=D(a)$.  In particular $C_n(a)\le\unit{D(a)}$.
\end{lemma}

\begin{proof}
(For $n=3$ this is \cite[(4.2)]{OAI:upper}; for general $n$ cf.~\cite[Lemma~3.2]{gr:Zhou26}.)
Write $D=D(a)$.  \emph{Upper bound.}  Choose distinct $\xi_1,\dots,\xi_D\in\K$ and let
$\ell_r(x)=\prod_{s\ne r}(x-\xi_s)/(\xi_r-\xi_s)=\sum_{k=0}^{D-1}\lambda_{r,k}x^k$.  For
$0\le m\le D-1$ the polynomials $x^m$ and $\sum_r\xi_r^m\ell_r(x)$ have degree $\le D-1$ and agree at the
$D$ points $\xi_s$ (as $\ell_r(\xi_s)=\delta_{rs}$), so they are equal; comparing coefficients,
$\sum_{r=1}^D\xi_r^m\lambda_{r,k}=\delta_{mk}$ for $0\le m,k\le D-1$.  Put
$v_{j,r}=\sum_{i=0}^{a_j-1}\xi_r^ie_i\in \K^{a_j}$ and $c_r=\sum_{k=0}^{D-1}\lambda_{r,k}e_k\in \K^D$.  Then
\[
  \sum_{r=1}^Dv_{1,r}\otimes\cdots\otimes v_{n-1,r}\otimes c_r
  =\sum_{i}\sum_{k=0}^{D-1}\Bigl(\sum_r\xi_r^{|i|}\lambda_{r,k}\Bigr)e_{i_1}\otimes\cdots\otimes e_{i_{n-1}}\otimes e_k
  =C_n(a),
\]
so $\rk(C_n(a))\le D$, and $C_n(a)\le\unit D$ by Definition~\ref{def:H14-tensors}(5).
\emph{Lower bound.}  For any tensor $T=\sum_{c=1}^rx_{1,c}\otimes\cdots\otimes x_{n,c}$, the linear map
$\Phi_T\colon(\K^D)^*\to \K^{a_1}\otimes\cdots\otimes \K^{a_{n-1}}$, $\xi\mapsto(\mathrm{id}\otimes\cdots\otimes\mathrm{id}\otimes\xi)(T)$,
has image in $\spn\{x_{1,c}\otimes\cdots\otimes x_{n-1,c}\}$, so $\operatorname{rank}\Phi_T\le r$.  For
$T=C_n(a)$, $\Phi_T(e_k^*)=\sum_{|i|=k}e_{i_1}\otimes\cdots\otimes e_{i_{n-1}}$.  For each
$k\in[0,D-1]$ the set $\{i:|i|=k\}$ is nonempty (since $0\le k\le\sum_j(a_j-1)$, take
$i_j=\min(a_j-1,\,k-\sum_{j'<j}i_{j'})$), and these sets are pairwise disjoint.  So the vectors
$\Phi_T(e_k^*)$ are nonzero with pairwise disjoint supports in the product basis, hence linearly
independent, and $\operatorname{rank}\Phi_T=D\le\rk(C_n(a))$.
\end{proof}

\begin{lemma}[Two identities]\label{lem:H14-C-identities}
\begin{enumerate}
\item[(a)] $C_n(1,\dots,1,b)=E_{n-1,n}(b)$ for every $b\ge1$ (with $\K^1=\K e_0$ as in
  Definition~\ref{def:H14-edge}).
\item[(b)] If $\tau\in S_n$ and $\tau(n)=n$, then
  $\tau\cdot C_n(a_1,\dots,a_{n-1})=C_n(a_{\tau^{-1}(1)},\dots,a_{\tau^{-1}(n-1)})$.  Consequently, for
  every rearrangement $a'$ of $a$ there is $\tau\in S_n$ with $\tau(n)=n$ and $C_n(a')=\tau\cdot C_n(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $i_1=\dots=i_{n-2}=0$, $|i|=i_{n-1}$ and $D=b$, so
$C_n(1,\dots,1,b)=\sum_{c=0}^{b-1}e_0\otimes\cdots\otimes e_0\otimes e_c\otimes e_c=E_{n-1,n}(b)$.
(b) By Definition~\ref{def:H14-tensors}(7),
$\tau\cdot C_n(a)=\sum_ie_{i_{\tau^{-1}(1)}}\otimes\cdots\otimes e_{i_{\tau^{-1}(n-1)}}\otimes e_{|i|}$ with
$e_{i_{\tau^{-1}(k)}}\in \K^{a_{\tau^{-1}(k)}}$.  Substituting $\jmath_k=i_{\tau^{-1}(k)}$, so that
$\jmath=(\jmath_1,\dots,\jmath_{n-1})$ runs over $\prod_k[0,a_{\tau^{-1}(k)}-1]$ with $|\jmath|=|i|$, gives
$C_n(a_{\tau^{-1}(1)},\dots,a_{\tau^{-1}(n-1)})$.
If $a'_k=a_{\kappa(k)}$ for a permutation $\kappa$ of $[n-1]$, take $\tau=\kappa^{-1}$ extended by
$\tau(n)=n$.
\end{proof}

\subsection{Separating \texorpdfstring{$n-2$}{n-2} shared legs}\label{subsec:H14-separation}

From now on, unless said otherwise, $n\ge3$ and $\ell=n-2\ge1$.

\begin{definition}[Matched-block sums]\label{def:H14-matched}
Let $X_1,\dots,X_\ell,Y,Z$ be finite-dimensional spaces of positive dimension, $H$ a finite nonempty set,
and $Y=\bigoplus_{h\in H}Y_h$, $Z=\bigoplus_{h\in H}Z_h$ internal direct sum decompositions into subspaces
of positive dimension.  A tensor $T\in X_1\otimes\cdots\otimes X_\ell\otimes Y\otimes Z$ is a
\emph{matched-block sum with blocks $(A_h)_{h\in H}$} if
\[
  T=\sum_{h\in H}A_h,\qquad A_h\in X_1\otimes\cdots\otimes X_\ell\otimes Y_h\otimes Z_h .
\]
Each block $A_h$ is regarded as an $n$-party tensor with leg spaces $X_1,\dots,X_\ell,Y_h,Z_h$.  We write
$T=\Bsum_{h\in H}A_h$ (or $A_1\bsum A_2\bsum\cdots$), the decompositions of $Y$ and $Z$ being
understood.
\end{definition}

The first $\ell$ legs are \emph{shared}: all blocks live on the same spaces $X_1,\dots,X_\ell$.  Legs
$n-1$ and $n$ separate the blocks, and there are no terms between $Y_h$ and $Z_{h'}$ for $h\ne h'$
(``matched sectors'').  For $n=3$ this is the situation of \cite[Proposition~3.1]{OAI:upper}.  In general
$\varphi(T)\ne\sum_h\varphi(A_h)$; the following proposition is the substitute.

\begin{proposition}[Separation]\label{prop:H14-separation}
Assume \eqref{eq:H14-infinite}.  Let $T=\Bsum_{h\in H}A_h$ be a matched-block sum, $M=|H|$,
$D_M=1+(n-1)(M-1)$, and $C=C_n(M,\dots,M)$ ($n-1$ entries).  Then:
\begin{enumerate}
\item[(a)] $T\kron C\le T\kron\unit{D_M}\cong T^{\oplus D_M}$;
\item[(b)] $T\kron C\rightsquigarrow T_0$ for a weight degeneration whose weight-zero part satisfies
  $T_0\sim\bigoplus_{h\in H}\bigl(A_h\kron E_{n-1,n}(M)\bigr)$ (explicitly, $T_0$ is given in
  \eqref{eq:H14-T0} below);
\item[(c)] for every spectral point $\varphi$ on $n$-party tensors, with $p=p_{n-1,n}(\varphi)$,
\[
  D_M\,\varphi(T)\ \ge\ M^{p}\sum_{h\in H}\varphi(A_h).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Identify $H$ with $[0,M-1]$.  Choose bases $(x_{j,a})_{a\in I_j}$ of $X_j$, $(y_{h,b})_{b\in J_h}$ of $Y_h$
and $(z_{h,c})_{c\in L_h}$ of $Z_h$.  As the sums are direct, $(y_{h,b})_{h,b}$ is a basis of $Y$ and
$(z_{h,c})_{h,c}$ one of $Z$.  Put $I=I_1\times\cdots\times I_\ell$ and write
\[
  A_h=\sum_{a\in I,\ b\in J_h,\ c\in L_h}\alpha_{h,a,b,c}\;x_{1,a_1}\otimes\cdots\otimes x_{\ell,a_\ell}\otimes y_{h,b}\otimes z_{h,c}.
\]

\emph{Step 1 (resource; proof of (a)).}  $D(M,\dots,M)=D_M$, so $C\le\unit{D_M}$ by
Lemma~\ref{lem:H14-rank-C}, hence $T\kron C\le T\kron\unit{D_M}$.  Writing $V_i$ for the leg spaces of
$T$, we have $V_i\otimes\K^{D_M}=\bigoplus_{c}V_i\otimes e_c$ and
$T\kron\unit{D_M}=\sum_c T\kron(e_c\otimes\cdots\otimes e_c)$, where the $c$-th summand is the image of $T$
under the bijections $V_i\to V_i\otimes e_c$, $x\mapsto x\otimes e_c$; the canonical isomorphisms
$V_i\otimes\K^{D_M}\to V_i^{\oplus D_M}$ therefore map $T\kron\unit{D_M}$ to $T^{\oplus D_M}$.  For a
spectral point,
\begin{equation}\label{eq:H14-sep-step1}
  \varphi(T\kron C)\le\varphi(T)\,\varphi(\unit{D_M})=D_M\,\varphi(T).
\end{equation}

\emph{Step 2 (weight degeneration; proof of (b), first part).}  We have
$C=\sum_{g\in[0,M-1]^\ell}\sum_{u\in[0,M-1]}e_{g_1}\otimes\cdots\otimes e_{g_\ell}\otimes e_u\otimes e_{|g|+u}$,
where $|g|=g_1+\cdots+g_\ell$.  The leg spaces of $T\kron C$ are $X_j\otimes \K^M$ ($j\le\ell$),
$Y\otimes \K^M$ and $Z\otimes \K^{D_M}$, with bases
\[
  X_{j,a,g}=x_{j,a}\otimes e_g,\qquad Y_{h,b,u}=y_{h,b}\otimes e_u,\qquad Z_{h,c,v}=z_{h,c}\otimes e_v .
\]
By bilinearity of $\kron$,
\begin{equation}\label{eq:H14-sep-expansion}
  T\kron C=\sum_{h\in H}\ \sum_{a,b,c}\alpha_{h,a,b,c}\sum_{g\in[0,M-1]^\ell}\ \sum_{u=0}^{M-1}
  X_{1,a_1,g_1}\otimes\cdots\otimes X_{\ell,a_\ell,g_\ell}\otimes Y_{h,b,u}\otimes Z_{h,c,|g|+u}.
\end{equation}
The tuple $(h,a,b,c,g,u)$ can be read off from the basis tensor it indexes (from the $X$-factors one
reads $a,g$; from the $Y$-factor $h,b,u$; from the $Z$-factor $c$), so \eqref{eq:H14-sep-expansion} is
the expansion of $T\kron C$ in the product basis.  Give the basis vectors the integer weights
\[
  w(X_{j,a,g})=g^2,\qquad w(Y_{h,b,u})=2hu+\ell h^2,\qquad w(Z_{h,c,v})=-2hv .
\]
The term indexed by $(h,a,b,c,g,u)$ has weight
\[
  \sum_{j=1}^\ell g_j^2+2hu+\ell h^2-2h(|g|+u)=\sum_{j=1}^\ell(g_j-h)^2\ \ge0,
\]
with equality if and only if $g_1=\cdots=g_\ell=h$ (which is an admissible value, as $h\in[0,M-1]$).
These are integer identities; no reduction modulo the characteristic occurs.  By
Definition~\ref{def:H14-degen}, $T\kron C\rightsquigarrow T_0$, where
\begin{equation}\label{eq:H14-T0}
  T_0=\sum_{h\in H}T_0^{(h)},\qquad
  T_0^{(h)}=\sum_{a,b,c}\alpha_{h,a,b,c}\sum_{u=0}^{M-1}X_{1,a_1,h}\otimes\cdots\otimes X_{\ell,a_\ell,h}\otimes Y_{h,b,u}\otimes Z_{h,c,\ell h+u}.
\end{equation}

\emph{Step 3 (identification; proof of (b), second part).}  For $h\in H$ let
$X_j^{(h)}=\spn\{X_{j,a,h}:a\in I_j\}$, $Y^{(h)}=\spn\{Y_{h,b,u}:b\in J_h,\,u\in[0,M-1]\}$ and
$Z^{(h)}=\spn\{Z_{h,c,\ell h+u}:c\in L_h,\,u\in[0,M-1]\}$ (note $\ell h+u\le(\ell+1)(M-1)=D_M-1$).
On each leg the subspaces for different $h$ are spanned by pairwise disjoint subsets of one basis, so
their sum is direct, and $T_0^{(h)}\in X_1^{(h)}\otimes\cdots\otimes X_\ell^{(h)}\otimes Y^{(h)}\otimes Z^{(h)}$.
By Lemma~\ref{lem:H14-elementary}(c), $T_0\sim\bigoplus_hT_0^{(h)}$.  Next,
\[
  A_h\kron E_{n-1,n}(M)=\sum_{a,b,c}\alpha_{h,a,b,c}\sum_{u=0}^{M-1}(x_{1,a_1}\otimes e_0)\otimes\cdots\otimes(x_{\ell,a_\ell}\otimes e_0)\otimes(y_{h,b}\otimes e_u)\otimes(z_{h,c}\otimes e_u),
\]
and the linear maps $X_j\otimes \K^1\to X_j^{(h)}$, $x_{j,a}\otimes e_0\mapsto X_{j,a,h}$;
$Y_h\otimes \K^M\to Y^{(h)}$, $y_{h,b}\otimes e_u\mapsto Y_{h,b,u}$; and $Z_h\otimes \K^M\to Z^{(h)}$,
$z_{h,c}\otimes e_u\mapsto Z_{h,c,\ell h+u}$, map bases bijectively onto bases and send
$A_h\kron E_{n-1,n}(M)$ to $T_0^{(h)}$.  Hence $T_0^{(h)}\cong A_h\kron E_{n-1,n}(M)$, and
$T_0\sim\bigoplus_h\bigl(A_h\kron E_{n-1,n}(M)\bigr)$.  This proves (b).

\emph{Step 4 (proof of (c)).}  By Lemma~\ref{lem:H14-degen-monotone}, (b), Lemma~\ref{lem:H14-basic}(a)
and Lemma~\ref{lem:H14-power},
$\varphi(T\kron C)\ge\varphi(T_0)=\sum_h\varphi(A_h)\varphi(E_{n-1,n}(M))=M^p\sum_h\varphi(A_h)$.
Combine with \eqref{eq:H14-sep-step1}.
\end{proof}

\begin{remark}[Credit and comparison]\label{rem:H14-sep-credit}
The construction in this proof is Zhou's simultaneous separation~\cite[Theorem~3.4]{gr:Zhou26}: the
auxiliary polynomial multiplication tensor records the sum $|g|$ of the tentative labels $g_j$ of the
shared legs on the output leg, which ``knows'' $h$, and this lets the cross terms $-2hg_j$ be paid by the
two separated legs.  We use it over an infinite field, where $C\le\unit{D_M}$ is a restriction
(Lemma~\ref{lem:H14-rank-C}); Zhou instead uses a degeneration valid over every field.  For $n=3$ the
statement is a variant of \cite[Proposition~3.1]{OAI:upper}, which uses a finite Fourier transform with a primitive
$5M$-th root of unity and $5M$ source copies instead of the resource $C_3(M,M)$ and $D_M=2M-1$
copies; only the linear growth of the number of copies in $M$ matters below.
\end{remark}

\subsection{The shared-leg entropy inequality}\label{subsec:H14-entropy}

\begin{lemma}[Counting words of a given type]\label{lem:H14-types}
Let $s\ge1$, let $\theta=(\theta_1,\dots,\theta_s)$ be a probability vector with rational entries, and let
$N\ge1$ be such that every $N\theta_i$ is an integer.  The number of words $w\in[s]^N$ in which each
letter $i$ occurs exactly $N\theta_i$ times is $M_N=N!/\prod_i(N\theta_i)!$, and
\[
  \bigl|\ln M_N-NH(\theta)\bigr|\le(s+1)\bigl(1+\ln(N+1)\bigr).
\]
In particular $N^{-1}\ln M_N\to H(\theta)$ as $N\to\infty$ through such integers.
\end{lemma}

\begin{proof}
The count is the multinomial coefficient.  For $k\ge1$, monotonicity of $\ln$ gives
$\int_{k-1}^k\ln x\,dx\le\ln k\le\int_k^{k+1}\ln x\,dx$.  For $m\ge1$, summing the left inequality over
$2\le k\le m$, and the right one over $1\le k\le m-1$ and adding $\ln m$, gives
$m\ln m-m+1\le\ln m!\le m\ln m-m+1+\ln m$.  Hence $\ln m!=m\ln m-m+\rho(m)$ with
$0\le\rho(m)\le1+\ln(m+1)$ for all $m\ge0$ (for $m=0$, $\rho(0)=0$ with $0\ln0=0$).  Using
$\sum_iN\theta_i=N$ and $N\theta_i\ln(N\theta_i)=N\theta_i\ln N+N\theta_i\ln\theta_i$ (both sides $0$ if
$\theta_i=0$),
\[
  \ln M_N=N\ln N-N+\rho(N)-\sum_i\bigl(N\theta_i\ln(N\theta_i)-N\theta_i+\rho(N\theta_i)\bigr)
  =NH(\theta)+\rho(N)-\sum_i\rho(N\theta_i),
\]
and $0\le\rho(N),\rho(N\theta_i)\le1+\ln(N+1)$.
\end{proof}

\begin{corollary}[Shared-leg entropy inequality]\label{cor:H14-entropy}
Assume \eqref{eq:H14-infinite}.  Let $T=A_1\bsum\cdots\bsum A_s$ be a matched-block sum (with shared
legs $1,\dots,n-2$) whose blocks are all nonzero.  For every spectral point $\varphi$, with
$p=p_{n-1,n}(\varphi)$, and every probability vector $\theta$ on $[s]$,
\[
  \varphi(T)\ \ge\ e^{pH(\theta)}\prod_{i=1}^s\varphi(A_i)^{\theta_i}.
\]
\end{corollary}

\begin{proof}
(This is the argument of \cite[Corollary~3.2]{OAI:upper} with Proposition~\ref{prop:H14-separation} in place of
\cite[Proposition~3.1]{OAI:upper}; the $n$-leg version is~\cite[Corollary~3.5]{gr:Zhou26}.)  Let $T\in X_1\otimes\cdots\otimes X_\ell\otimes Y\otimes Z$ with
$Y=\bigoplus_iY_i$, $Z=\bigoplus_iZ_i$.

\emph{Rational $\theta$.}  Let $N\ge1$ with all $N\theta_i\in\Z$.  For a word
$w=(w_1,\dots,w_N)\in[s]^N$ put $Y_w=Y_{w_1}\otimes\cdots\otimes Y_{w_N}\subseteq Y^{\otimes N}$ and
$Z_w=Z_{w_1}\otimes\cdots\otimes Z_{w_N}\subseteq Z^{\otimes N}$.  Expanding tensor powers of direct sums,
$Y^{\otimes N}=\bigoplus_{w\in[s]^N}Y_w$ and $Z^{\otimes N}=\bigoplus_{w}Z_w$ (internal direct sums).
By multilinearity of the $N$-fold Kronecker product,
\[
  T^{\kron N}=\sum_{w\in[s]^N}A_w,\qquad A_w:=A_{w_1}\kron\cdots\kron A_{w_N}\in X_1^{\otimes N}\otimes\cdots\otimes X_\ell^{\otimes N}\otimes Y_w\otimes Z_w .
\]
Let $W_N$ be the set of words in which each letter $i$ occurs exactly $N\theta_i$ times, so
$|W_N|=M_N$.  Let $P_Y$ be the projection of $Y^{\otimes N}$ onto $Y'=\bigoplus_{w\in W_N}Y_w$ along
$\bigoplus_{w\notin W_N}Y_w$, and $P_Z$ the analogous projection onto $Z'=\bigoplus_{w\in W_N}Z_w$.  Then
$(\mathrm{id}\otimes\cdots\otimes\mathrm{id}\otimes P_Y\otimes P_Z)(A_w)$ equals $A_w$ for $w\in W_N$ and
$0$ otherwise.  Hence
\[
  T_N:=\sum_{w\in W_N}A_w\ \le\ T^{\kron N},
\]
and, by Lemma~\ref{lem:H14-elementary}(b), we may regard $T_N$ as a tensor with leg spaces
$X_j^{\otimes N}$, $Y'$, $Z'$, in which it is a matched-block sum with the $M_N$ blocks
$(A_w)_{w\in W_N}$.  Each $A_w$ is nonzero, and by multiplicativity
$\varphi(A_w)=\prod_{r=1}^N\varphi(A_{w_r})=\prod_{i=1}^s\varphi(A_i)^{N\theta_i}=:c_N$ for $w\in W_N$.
Proposition~\ref{prop:H14-separation}(c) with $M=M_N$, together with $D_{M_N}\le(n-1)M_N$ and
$\varphi(T_N)\le\varphi(T^{\kron N})=\varphi(T)^N$, gives
\[
  (n-1)M_N\,\varphi(T)^N\ \ge\ D_{M_N}\varphi(T_N)\ \ge\ M_N^{p}\sum_{w\in W_N}\varphi(A_w)=M_N^{1+p}c_N .
\]
Thus $\varphi(T)\ge(n-1)^{-1/N}M_N^{p/N}\prod_i\varphi(A_i)^{\theta_i}$.  Letting $N\to\infty$ through
multiples of the common denominator of the $\theta_i$, Lemma~\ref{lem:H14-types} gives
$M_N^{p/N}\to e^{pH(\theta)}$, and the claim follows.  (For each fixed $N$ the degeneration in
Proposition~\ref{prop:H14-separation} is fixed, so Lemma~\ref{lem:H14-degen-monotone} applies; no
uniformity in $N$ is needed.)

\emph{General $\theta$.}  The right-hand side equals
$\exp\bigl(pH(\theta)+\sum_i\theta_i\ln\varphi(A_i)\bigr)$, which is continuous on the probability
simplex, because $x\ln x\to0$ as $x\downarrow0$ and each $\ln\varphi(A_i)$ is finite
($\varphi(A_i)\ge1$).  Rational probability vectors are dense in the simplex.
\end{proof}

\subsection{The symmetrized profile}\label{subsec:H14-profile}

\begin{definition}[Profile]\label{def:H14-profile}
Let $n\ge3$ and let $\varphi$ be a spectral point on $n$-party tensors.  Put
\[
  t(\varphi)=\binom n2^{-1}\sum_{1\le i<j\le n}p_{ij}(\varphi),
\]
the average edge exponent; $t(\varphi)\ge\binom n2^{-1}>0$ by Lemma~\ref{lem:H14-sum-ge-1}.  For positive
integers $a=(a_1,\dots,a_{n-1})$ define
\[
  P_\varphi(a)=\Bigl(\prod_{\pi\in S_n}\varphi\bigl(\pi\cdot C_n(a)\bigr)\Bigr)^{1/(n!\,t(\varphi))}.
\]
\end{definition}

For $n=3$ this is the profile $P(a,b)$ of \cite[(4.4)]{OAI:upper} (there $\lambda_\pi(A)$ is the value after
permuting the legs, $t=(p_X+p_Y+p_Z)/3$, and $3!\,t=6t$).  The $n$-leg profile and its normalization by
the average edge exponent are Zhou's~\cite[Definition~4.1, equation~(5), and Lemma~4.2]{gr:Zhou26}.

\begin{lemma}[Averaging over leg permutations]\label{lem:H14-average}
For $n\ge3$ and every spectral point $\varphi$,
\[
  \sum_{\pi\in S_n}p_{n-1,n}(\varphi^\pi)=n!\,t(\varphi).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:H14-power}, $p_{n-1,n}(\varphi^\pi)=p_{\pi(n-1)\pi(n)}(\varphi)$.  For a fixed
$2$-element set $\{i,j\}\subseteq[n]$ there are exactly $2\,(n-2)!$ permutations with
$\{\pi(n-1),\pi(n)\}=\{i,j\}$ (two choices for the images of $n-1,n$ and $(n-2)!$ for the rest).  Hence
the sum is $2(n-2)!\sum_{i<j}p_{ij}(\varphi)=2(n-2)!\binom n2t(\varphi)=n!\,t(\varphi)$.
\end{proof}

\begin{lemma}[Properties of the profile]\label{lem:H14-profile}
Assume \eqref{eq:H14-infinite}, $n\ge3$, and let $\varphi$ be a spectral point, $t=t(\varphi)$.  For all
positive integers $a_1,\dots,a_{n-1},b$:
\begin{enumerate}
\item[(a)] $P_\varphi(a)\ge1$.
\item[(b)] $P_\varphi(a')=P_\varphi(a)$ for every rearrangement $a'$ of $a$.
\item[(c)] $P_\varphi(1,\dots,1,b)=b$; in particular $P_\varphi(1,\dots,1)=1$.
\item[(d)] $P_\varphi(a)\le D(a)^{1/t}=\bigl(1+\sum_{j=1}^{n-1}(a_j-1)\bigr)^{1/t}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each factor is $\ge1$ by Lemma~\ref{lem:H14-basic}(b), and the exponent is positive.
(b) By Lemma~\ref{lem:H14-C-identities}(b), $C_n(a')=\tau\cdot C_n(a)$ for some $\tau\in S_n$; then
$\pi\cdot C_n(a')=(\pi\tau)\cdot C_n(a)$, and $\pi\mapsto\pi\tau$ is a bijection of $S_n$, so the product
in Definition~\ref{def:H14-profile} is unchanged.
(c) By Lemma~\ref{lem:H14-C-identities}(a) and Lemma~\ref{lem:H14-power} applied to the spectral point
$\varphi^\pi$,
$\varphi(\pi\cdot C_n(1,\dots,1,b))=\varphi^\pi(E_{n-1,n}(b))=b^{p_{n-1,n}(\varphi^\pi)}$.  By
Lemma~\ref{lem:H14-average} the product over $\pi$ is $b^{n!t}$, and $P_\varphi(1,\dots,1,b)=b$.
(d) By Lemma~\ref{lem:H14-basic}(b), Definition~\ref{def:H14-tensors}(7) and
Lemma~\ref{lem:H14-rank-C}, $\varphi(\pi\cdot C_n(a))\le\rk(\pi\cdot C_n(a))=\rk(C_n(a))=D(a)$ for each
$\pi$.  Multiply the $n!$ inequalities and take the power $1/(n!t)$.
\end{proof}

\subsection{Discrete concavity: the determinant filtration}\label{subsec:H14-concavity}

\paragraph{Structure tensors.}
Let $P_1,\dots,P_{n-1},W$ be finite-dimensional spaces with bases indexed by finite sets,
$\mathfrak a_j=(\alpha_{j,\kappa})_{\kappa\in I_j}$ of $P_j$ and $\mathfrak b=(\beta_\rho)_{\rho\in R}$ of $W$;
for $x\in W$ write $[x]_\rho$ for its $\beta_\rho$-coordinate.  For a multilinear map
$\mu\colon P_1\times\cdots\times P_{n-1}\to W$ put
\[
\begin{aligned}
  \Str(\mu;\mathfrak a_1,\dots,\mathfrak a_{n-1};\mathfrak b)
  &=\sum_{\kappa\in I_1\times\cdots\times I_{n-1}}\ \sum_{\rho\in R}
  \bigl[\mu(\alpha_{1,\kappa_1},\dots,\alpha_{n-1,\kappa_{n-1}})\bigr]_\rho\;
  e_{\kappa_1}\otimes\cdots\otimes e_{\kappa_{n-1}}\otimes e_\rho\\
  &\in\ \K^{I_1}\otimes\cdots\otimes\K^{I_{n-1}}\otimes\K^{R}.
\end{aligned}
\]

\begin{lemma}[Change of bases]\label{lem:H14-change-basis}
Let $\mathfrak a'_j=(\alpha'_{j,\lambda})_{\lambda\in I'_j}$ and $\mathfrak b'=(\beta'_\varsigma)_{\varsigma\in R'}$ be
further bases of $P_j$ and $W$.  There are bijective linear maps $g_j\colon\K^{I_j}\to\K^{I'_j}$
($j\le n-1$) and $g_n\colon\K^R\to\K^{R'}$, with $g_j=\mathrm{id}$ whenever $\mathfrak a'_j=\mathfrak a_j$, such that
$\Str(\mu;\mathfrak a';\mathfrak b')=(g_1\otimes\cdots\otimes g_n)\bigl(\Str(\mu;\mathfrak a;\mathfrak b)\bigr)$.
\end{lemma}

\begin{proof}
Write $\alpha'_{j,\lambda}=\sum_\kappa G_j(\kappa,\lambda)\alpha_{j,\kappa}$ with $G_j$ an invertible
$I_j\times I'_j$ matrix, and let $\Theta$ be the invertible $R'\times R$ matrix with
$[x]'_\varsigma=\sum_\rho\Theta(\varsigma,\rho)[x]_\rho$ for all $x\in W$ (coordinates with respect to
$\mathfrak b'$ and $\mathfrak b$).  By multilinearity,
$[\mu(\alpha'_{1,\lambda_1},\dots,\alpha'_{n-1,\lambda_{n-1}})]'_\varsigma
=\sum_{\kappa,\rho}\prod_jG_j(\kappa_j,\lambda_j)\,\Theta(\varsigma,\rho)\,[\mu(\alpha_{1,\kappa_1},\dots)]_\rho$.
Let $g_j(e_\kappa)=\sum_\lambda G_j(\kappa,\lambda)e_\lambda$ and $g_n(e_\rho)=\sum_\varsigma\Theta(\varsigma,\rho)e_\varsigma$;
their matrices are $G_j^{\mathsf T}$ and $\Theta$, so they are bijective.  Expanding
$(g_1\otimes\cdots\otimes g_n)(\Str(\mu;\mathfrak a;\mathfrak b))$ gives exactly the coefficients just computed.
If $\mathfrak a'_j=\mathfrak a_j$ then $G_j$ is the identity matrix and $g_j=\mathrm{id}$.
\end{proof}

\paragraph{Binary forms.}
In the polynomial ring $\K[u,v,s,w]$ let $V_d$ ($d\ge0$) be the space of homogeneous polynomials of
degree $d$ in $u,v$, with monomial basis $\mathfrak m_d=(m_{d,i})_{i\in[0,d]}$, $m_{d,i}=u^{d-i}v^i$, and let
$U_d=V_ds\oplus V_dw$ (the sum is direct, the monomials being distinct), of dimension $2(d+1)$, with
monomial basis $\mathfrak m^U_d=(m_{d,i}s_\alpha)_{(i,\alpha)\in[0,d]\times\{0,1\}}$, where $s_0=s$, $s_1=w$.

Fix $n\ge3$, positive integers $a'=(a_1,\dots,a_{n-2})$, $S=\sum_{j=1}^{n-2}(a_j-1)\ge0$, and $b\ge2$.  The
map
\[
  \mu\colon V_{a_1-1}\times\cdots\times V_{a_{n-2}-1}\times U_{b-1}\to U_{S+b-1},\qquad
  \mu(f_1,\dots,f_{n-2},\Phi)=f_1\cdots f_{n-2}\,\Phi,
\]
is well defined and multilinear.  For a shared index tuple $i'=(i_1,\dots,i_{n-2})$ write
$|i'|=i_1+\cdots+i_{n-2}\in[0,S]$ and $e_{i'}=e_{i_1}\otimes\cdots\otimes e_{i_{n-2}}$; note
\begin{equation}\label{eq:H14-shared-product}
  m_{a_1-1,i_1}\cdots m_{a_{n-2}-1,i_{n-2}}=u^{S-|i'|}v^{|i'|} .
\end{equation}

\begin{lemma}[Monomial structure tensor]\label{lem:H14-monomial-str}
\[
\Str(\mu;\mathfrak m_{a_1-1},\dots,\mathfrak m_{a_{n-2}-1},\mathfrak m^U_{b-1};\mathfrak m^U_{S+b-1})\cong
C_n(a',b)\kron E_{n-1,n}(2).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:H14-shared-product},
$\mu(m_{a_1-1,i_1},\dots,m_{a_{n-2}-1,i_{n-2}},m_{b-1,i}s_\alpha)=m_{S+b-1,|i'|+i}\,s_\alpha$, a single
basis vector.  So the structure tensor is
$\sum_{i',i,\alpha}e_{i'}\otimes e_{(i,\alpha)}\otimes e_{(|i'|+i,\alpha)}$.  The bijections
$e_{(i,\alpha)}\mapsto e_i\otimes e_\alpha$ from $\K^{[0,d]\times\{0,1\}}$ to $\K^{d+1}\otimes \K^2$ (for
$d=b-1$ on leg $n-1$ and $d=S+b-1$ on leg $n$) map it to
$\sum_{i',i,\alpha}e_{i'}\otimes(e_i\otimes e_\alpha)\otimes(e_{|i'|+i}\otimes e_\alpha)$, which is
$C_n(a',b)\kron E_{n-1,n}(2)$ (with $\K^{a_j}\otimes \K^1=\K^{a_j}$, and $D(a',b)=S+b=\dim V_{S+b-1}$).
\end{proof}

\begin{lemma}[Adapted bases]\label{lem:H14-adapted}
For $d\ge1$ put $q_{d,i}=m_{d,i}s$ ($0\le i\le d$), $q_{d,d+1}=m_{d,d}w=v^dw$, and
$k_{d,j}=(uw-vs)\,m_{d-1,j}$ ($0\le j\le d-1$).  Then
\begin{equation}\label{eq:H14-mw}
  m_{d,j}w=k_{d,j}+q_{d,j+1}\qquad(0\le j\le d-1),
\end{equation}
and $\mathfrak{qk}_d=(q_{d,0},\dots,q_{d,d+1},k_{d,0},\dots,k_{d,d-1})$ is a basis of $U_d$.
\end{lemma}

\begin{proof}
$k_{d,j}=u^{d-j}v^jw-u^{d-1-j}v^{j+1}s=m_{d,j}w-q_{d,j+1}$, which is \eqref{eq:H14-mw}.  Hence the span of
$\mathfrak{qk}_d$ contains every $m_{d,i}s=q_{d,i}$ and every $m_{d,j}w$ (by \eqref{eq:H14-mw} for $j<d$, and
$m_{d,d}w=q_{d,d+1}$), i.e.\ the monomial basis of $U_d$.  As $\mathfrak{qk}_d$ has $(d+2)+d=\dim U_d$
elements, it is a basis.
\end{proof}

(Under the substitution $s\mapsto u$, $w\mapsto v$, the $q_{d,i}$ map to the monomial basis of $V_{d+1}$ and
the $k_{d,j}$ span the kernel; this is the determinant exact sequence of \cite[(4.7)]{OAI:upper}.  We do not
need this interpretation.)

\begin{lemma}[Multiplication in adapted bases]\label{lem:H14-mult-adapted}
Let $b\ge2$, $0\le\nu\le S$, $f=u^{S-\nu}v^\nu$, $d=b-1$ and $d'=S+b-1$.  Then
\begin{enumerate}
\item[(i)] $f\,q_{d,i}=q_{d',i+\nu}$ for $0\le i\le b-1$;
\item[(ii)] $f\,q_{d,b}=q_{d',b+\nu}$ if $\nu=S$, and $f\,q_{d,b}=q_{d',b+\nu}+k_{d',b-1+\nu}$ if
  $\nu<S$;
\item[(iii)] $f\,k_{d,j}=k_{d',j+\nu}$ for $0\le j\le b-2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $fu^{d-i}v^is=u^{d'-(i+\nu)}v^{i+\nu}s$ and $0\le i+\nu\le d'$.
(iii) $f(uw-vs)u^{d-1-j}v^j=(uw-vs)u^{d'-1-(j+\nu)}v^{j+\nu}=(uw-vs)m_{d'-1,j+\nu}$ and
$0\le j+\nu\le d'-1$.
(ii) $fv^dw=u^{S-\nu}v^{\nu+b-1}w=m_{d',\nu+b-1}w$.  If $\nu=S$ this is
$v^{d'}w=q_{d',d'+1}$ and $d'+1=b+\nu$.  If $\nu<S$ then $\nu+b-1\le d'-1$, and
\eqref{eq:H14-mw} for $d'$ gives $m_{d',\nu+b-1}w=k_{d',\nu+b-1}+q_{d',\nu+b}$.
\end{proof}

\begin{lemma}[Two-block degeneration]\label{lem:H14-two-block}
Let $n\ge3$, $a'$, $S$, $b\ge2$ be as above.  There is a tensor $T'\cong C_n(a',b)\kron E_{n-1,n}(2)$ and a
weight degeneration $T'\rightsquigarrow T'_0$ such that $T'_0=A_+\bsum A_-$ is a matched-block sum (shared
legs $1,\dots,n-2$) with $A_+\cong C_n(a',b+1)$ and $A_-\cong C_n(a',b-1)$.
\end{lemma}

\begin{proof}
Let $T'=\Str(\mu;\mathfrak m_{a_1-1},\dots,\mathfrak m_{a_{n-2}-1},\mathfrak{qk}_{b-1};\mathfrak{qk}_{S+b-1})$.  By
Lemmas~\ref{lem:H14-monomial-str} and \ref{lem:H14-change-basis} (only the bases on legs $n-1$ and $n$
change), $T'\cong C_n(a',b)\kron E_{n-1,n}(2)$.  Denote the standard basis vectors of legs $n-1$ and $n$
of $T'$ by
\[
\begin{aligned}
  &\hat y_i=e_{q_{b-1,i}}\ (0\le i\le b),&\qquad &\check y_j=e_{k_{b-1,j}}\ (0\le j\le b-2),\\
  &\hat z_r=e_{q_{S+b-1,r}}\ (0\le r\le S+b),&\qquad &\check z_r=e_{k_{S+b-1,r}}\ (0\le r\le S+b-2).
\end{aligned}
\]
By \eqref{eq:H14-shared-product} and Lemma~\ref{lem:H14-mult-adapted} (with $\nu=|i'|$), the
expansion of $T'$ in the product basis is
\begin{equation}\label{eq:H14-Tprime}
  T'=\sum_{i'}e_{i'}\otimes\Bigl(\sum_{i=0}^{b}\hat y_i\otimes\hat z_{i+|i'|}
  +\sum_{j=0}^{b-2}\check y_j\otimes\check z_{j+|i'|}
  +[|i'|<S]\;\hat y_b\otimes\check z_{b-1+|i'|}\Bigr),
\end{equation}
the sum over $i'\in[0,a_1-1]\times\cdots\times[0,a_{n-2}-1]$.  (All displayed basis tensors are distinct,
so the coefficients are $1$.)  In particular no term $\check y_j\otimes\hat z_r$ occurs: multiplication
never maps the $k$-part into the $q$-part.  Give weight $0$ to all basis vectors of the shared legs and
to the $\hat y_i$ and $\hat z_r$, weight $-1$ to the $\check y_j$, and weight $+1$ to the $\check z_r$.
The three kinds of terms in \eqref{eq:H14-Tprime} have weights $0$, $0$, and $1$.  Hence
$T'\rightsquigarrow T'_0=A_++A_-$, where
\[
  A_+=\sum_{i'}\sum_{i=0}^{b}e_{i'}\otimes\hat y_i\otimes\hat z_{i+|i'|},\qquad
  A_-=\sum_{i'}\sum_{j=0}^{b-2}e_{i'}\otimes\check y_j\otimes\check z_{j+|i'|} .
\]
With $Y_+=\spn\{\hat y_i\}$, $Y_-=\spn\{\check y_j\}$, $Z_+=\spn\{\hat z_r\}$, $Z_-=\spn\{\check z_r\}$
(all of positive dimension since $b\ge2$), $T'_0$ is a matched-block sum with blocks
$A_\pm\in\bigotimes_j\K^{a_j}\otimes Y_\pm\otimes Z_\pm$.  The bijections $\hat y_i\mapsto e_i\in \K^{b+1}$,
$\hat z_r\mapsto e_r\in \K^{S+b+1}$ map $A_+$ to $C_n(a',b+1)$ (note $D(a',b+1)=S+b+1$), and
$\check y_j\mapsto e_j\in \K^{b-1}$, $\check z_r\mapsto e_r\in \K^{S+b-1}$ map $A_-$ to $C_n(a',b-1)$ (note
$D(a',b-1)=S+b-1$).
\end{proof}

\begin{lemma}[Discrete concavity]\label{lem:H14-concavity}
Assume \eqref{eq:H14-infinite} and $n\ge3$.  For every spectral point $\varphi$, all positive integers
$a'=(a_1,\dots,a_{n-2})$ and every $b\ge2$,
\[
  2P_\varphi(a',b)\ \ge\ P_\varphi(a',b+1)+P_\varphi(a',b-1).
\]
\end{lemma}

\begin{proof}
Fix $\pi\in S_n$ and $\theta\in[0,1]$, and put $p_\pi=p_{n-1,n}(\varphi^\pi)$.  The map $\varphi^\pi$ is a
spectral point (Lemma~\ref{lem:H14-basic}(d)).  By Lemma~\ref{lem:H14-two-block},
Lemma~\ref{lem:H14-degen-monotone} and Corollary~\ref{cor:H14-entropy} (applied to $\varphi^\pi$ and the
matched-block sum $T'_0$, whose separated legs are $n-1,n$),
\begin{align*}
  2^{p_\pi}\varphi^\pi(C_n(a',b))&=\varphi^\pi\bigl(C_n(a',b)\kron E_{n-1,n}(2)\bigr)=\varphi^\pi(T')\ \ge\ \varphi^\pi(T'_0)\\
  &\ge e^{p_\pi H(\theta,1-\theta)}\,\varphi^\pi(C_n(a',b+1))^{\theta}\,\varphi^\pi(C_n(a',b-1))^{1-\theta}.
\end{align*}
Multiply over $\pi\in S_n$, use $\sum_\pi p_\pi=n!\,t(\varphi)$ (Lemma~\ref{lem:H14-average}), and take
the power $1/(n!\,t(\varphi))$:
$2P_\varphi(a',b)\ge e^{H(\theta,1-\theta)}A^\theta B^{1-\theta}$ with $A=P_\varphi(a',b+1)$ and
$B=P_\varphi(a',b-1)$, both positive.  Choose $\theta=A/(A+B)\in(0,1)$.  Since
$e^{H(\theta,1-\theta)}=\theta^{-\theta}(1-\theta)^{-(1-\theta)}$,
$e^{H(\theta,1-\theta)}A^\theta B^{1-\theta}=(A/\theta)^\theta(B/(1-\theta))^{1-\theta}=A+B$.
By Lemma~\ref{lem:H14-profile}(b) the same inequality holds with the varying argument in any of the
$n-1$ positions.
\end{proof}

\begin{remark}\label{rem:H14-concavity-credit}
This is \cite[Lemma~4.1]{OAI:upper} with the single shared input replaced by $n-2$ shared inputs, as in~\cite[Lemmas~4.3--4.5]{gr:Zhou26}.  The only point to check is that the filtration is compatible with multiplication by
\emph{every} product of shared basis vectors simultaneously; since these products are monomials
$u^{S-\nu}v^\nu$, Lemma~\ref{lem:H14-mult-adapted} does this explicitly.
\end{remark}

\subsection{Shifted tripling: three sectors}\label{subsec:H14-tripling}

Let $\sigma\in S_n$ denote the transposition of $n-1$ and $n$.

\begin{lemma}[Three-sector degeneration]\label{lem:H14-three-sector}
Let $n\ge3$, let $a'=(a_1,\dots,a_{n-2})$ and $h$ be positive integers, $S=\sum_{j=1}^{n-2}(a_j-1)$,
$B=3h+S$, and $C=C_n(a',h)$.  Then $C_n(a',B)\rightsquigarrow T_0$, where $T_0=A_0\bsum A_1\bsum A_2$ is a
matched-block sum (shared legs $1,\dots,n-2$) with $A_0\cong A_2\cong C$ and $A_1\cong\sigma\cdot C$.
\end{lemma}

\begin{proof}
(This is \cite[Lemma~4.2]{OAI:upper} with $n-2$ shared inputs; cf.~\cite[Lemma~4.7]{gr:Zhou26}.)  The supported terms of
$C_n(a',B)$ are $e_{i'}\otimes e_y\otimes e_z$ with $i'\in\prod_j[0,a_j-1]$, $y\in[0,B-1]$ and
$z=y+|i'|$, where $|i'|=\sum_ji_j\in[0,S]$ and $e_{i'}=e_{i_1}\otimes\cdots\otimes e_{i_{n-2}}$;
the output index $z$ lies in $[0,B+S-1]$.  Partition the leg-$(n-1)$ and leg-$n$ index sets:
\[
\begin{array}{lll}
  Y_0=[0,h-1], & Y_1=[h,\,2h+S-1], & Y_2=[2h+S,\,3h+S-1],\\
  Z_0=[0,h+S-1], & Z_1=[h+S,\,2h+S-1], & Z_2=[2h+S,\,3h+2S-1],
\end{array}
\]
of sizes $h,h+S,h$ and $h+S,h,h+S$ respectively.  These partition $[0,B-1]$ and $[0,B+S-1]$.  Since $0\le|i'|\le S$: if $y\in Y_0$ then
$z\in[0,h-1+S]=Z_0$; if $y\in Y_2$ then $z\in[2h+S,3h+2S-1]=Z_2$.  Hence $z\in Z_1$ forces $y\in Y_1$.

Give weight $0$ to the basis vectors of the shared legs, weight $1$ to $e_y$ for $y\in Y_1$ and $0$ for
other $y$, and weight $-1$ to $e_z$ for $z\in Z_1$ and $0$ for other $z$.  If $z\in Z_1$, then $y\in Y_1$
and the term has weight $0$.  If $z\notin Z_1$, the weight is $1$ for $y\in Y_1$ and $0$ for
$y\in Y_0\cup Y_2$, in which case $z\in Z_0$, resp.\ $z\in Z_2$.  Thus all weights are $\ge0$, and the
weight-zero terms are exactly those with $(y,z)\in Y_r\times Z_r$ for some $r\in\{0,1,2\}$.  So
$C_n(a',B)\rightsquigarrow T_0=A_0+A_1+A_2$ with
\[
  A_r=\sum_{\substack{i',\ y\in Y_r,\ z\in Z_r\\ z=y+|i'|}}e_{i'}\otimes e_y\otimes e_z
  \ \in\ \bigotimes_j\K^{a_j}\otimes\K^{Y_r}\otimes\K^{Z_r},
\]
where $\K^{Y_r}=\spn\{e_y:y\in Y_r\}\subseteq \K^B$ and $\K^{Z_r}=\spn\{e_z:z\in Z_r\}\subseteq \K^{B+S}$.  As
$\K^B=\bigoplus_r\K^{Y_r}$ and $\K^{B+S}=\bigoplus_r\K^{Z_r}$, $T_0$ is a matched-block sum with blocks
$A_0,A_1,A_2$.

\emph{Outer blocks.}  For $y\in Y_0$ the condition $z=y+|i'|\in Z_0$ is automatic, so
$A_0=\sum_{i'}\sum_{y=0}^{h-1}e_{i'}\otimes e_y\otimes e_{y+|i'|}=C$ (with $\K^{Y_0}=\K^h$,
$\K^{Z_0}=\K^{h+S}$, and $D(a',h)=h+S$).  Writing $y=2h+S+y'$ and $z=2h+S+z'$, the same holds for $A_2$:
the bijections $e_{2h+S+y'}\mapsto e_{y'}$ and $e_{2h+S+z'}\mapsto e_{z'}$ map $A_2$ to $C$.

\emph{Middle block.}  Write $y=h+y'$ with $y'\in[0,h+S-1]$ and $z=h+S+r$ with $r\in[0,h-1]$; the
condition $z=y+|i'|$ becomes $y'+|i'|=S+r$.  Apply to $A_1$ alone the bijections
$e_{h+y'}\mapsto e_{y'}$ ($\K^{Y_1}\to \K^{h+S}$), $e_{h+S+r}\mapsto e_r$ ($\K^{Z_1}\to \K^h$), and on each
shared leg $j$ the reversal $e_i\mapsto e_{a_j-1-i}$.  Put $\bar\imath_j=a_j-1-i_j$, so
$|\bar\imath'|=S-|i'|$ and the condition becomes $y'=r+|\bar\imath'|$.  For every
$\bar\imath'\in\prod_j[0,a_j-1]$ and $r\in[0,h-1]$ this determines $y'\in[0,h-1+S]$, and conversely; so the
image of $A_1$ is
$\sum_{\bar\imath'}\sum_{r=0}^{h-1}e_{\bar\imath'}\otimes e_{r+|\bar\imath'|}\otimes e_r=\sigma\cdot C$.
Thus $A_1\cong\sigma\cdot C$ as an individual tensor.  (The reversal is applied to the block $A_1$ in
isolation; it is not a restriction of $T_0$, and it is not needed to be one, because
Corollary~\ref{cor:H14-entropy} uses only the values $\varphi(A_r)$ of the individual blocks.)
\end{proof}

\begin{lemma}[Shifted tripling]\label{lem:H14-tripling}
Assume \eqref{eq:H14-infinite} and $n\ge3$.  For every spectral point $\varphi$ and all positive integers
$a'=(a_1,\dots,a_{n-2})$ and $h$, with $S=\sum_j(a_j-1)$,
\[
  P_\varphi(a',3h+S)\ \ge\ 3P_\varphi(a',h).
\]
\end{lemma}

\begin{proof}
Let $B=3h+S$, $C=C_n(a',h)$, and for $\pi\in S_n$ put $p_\pi=p_{n-1,n}(\varphi^\pi)$.  By
Lemma~\ref{lem:H14-three-sector}, Lemma~\ref{lem:H14-degen-monotone}, and Corollary~\ref{cor:H14-entropy}
applied to the spectral point $\varphi^\pi$ with $\theta=(\frac13,\frac13,\frac13)$ (so
$H(\theta)=\ln3$),
\[
  \varphi^\pi(C_n(a',B))\ \ge\ \varphi^\pi(T_0)\ \ge\ 3^{p_\pi}\varphi^\pi(A_0)^{1/3}\varphi^\pi(A_1)^{1/3}\varphi^\pi(A_2)^{1/3}
  =3^{p_\pi}\varphi(\pi\cdot C)^{2/3}\varphi\bigl((\pi\sigma)\cdot C\bigr)^{1/3},
\]
using $\pi\cdot A_1\cong\pi\cdot(\sigma\cdot C)=(\pi\sigma)\cdot C$.  Since $\pi\mapsto\pi\sigma$ is a
bijection of $S_n$, $\prod_\pi\varphi((\pi\sigma)\cdot C)=\prod_\pi\varphi(\pi\cdot C)$.  Multiplying over
$\pi$ and using Lemma~\ref{lem:H14-average},
$\prod_\pi\varphi(\pi\cdot C_n(a',B))\ge3^{n!t(\varphi)}\prod_\pi\varphi(\pi\cdot C)$.  Take the power
$1/(n!\,t(\varphi))$.  By Lemma~\ref{lem:H14-profile}(b) the same inequality holds with the tripled
argument in any of the $n-1$ positions ($S$ being the sum of $a_k-1$ over the other arguments).
\end{proof}

\subsection{Diagonal growth}\label{subsec:H14-growth}

\begin{lemma}[Diagonal growth]\label{lem:H14-growth}
Let $n\ge3$ and let $F\colon\Z_{>0}^{n-1}\to\R_{>0}$ satisfy:
\begin{enumerate}
\item[(i)] $F(a')=F(a)$ whenever $a'$ is a rearrangement of $a$;
\item[(ii)] $F(1,\dots,1)=1$;
\item[(iii)] $2F(c,b)\ge F(c,b+1)+F(c,b-1)$ for all $c\in\Z_{>0}^{n-2}$ and $b\ge2$;
\item[(iv)] $F(c,3h+S(c))\ge3F(c,h)$ for all $c\in\Z_{>0}^{n-2}$ and $h\ge1$, where
  $S(c)=\sum_{k=1}^{n-2}(c_k-1)$.
\end{enumerate}
Then $F(a,\dots,a)\ge a^{2(n-1)/n}$ for every integer $a\ge1$.
\end{lemma}

\begin{proof}
(We follow Zhou's path argument~\cite[Lemma~4.9]{gr:Zhou26}; for $n=3$, \cite[Lemma~5.1]{OAI:upper} gives the same exponent
$4/3$ by a different recursion.)  Put $D_a=F(a,\dots,a)$ and fix $a\ge1$.  For $1\le j\le n-1$ let
$c^{(j)}\in\Z_{>0}^{n-2}$ consist of $j-1$ entries $a+1$ followed by $n-1-j$ entries $a$, put
$F_j(b)=F(c^{(j)},b)$ for $b\ge1$, and
\[
  S_j=S(c^{(j)})=(j-1)a+(n-1-j)(a-1)\le(n-2)a .
\]
\emph{One step.}  Let $\Delta(b)=F_j(b+1)-F_j(b)$.  By (iii), $\Delta(b)\le\Delta(b-1)$ for $b\ge2$; hence
$\Delta(b)\le\Delta(a)$ for every $b\ge a$.  By (iv) with $h=a$, $F_j(3a+S_j)\ge3F_j(a)$, so
\[
  2F_j(a)\le F_j(3a+S_j)-F_j(a)=\sum_{b=a}^{3a+S_j-1}\Delta(b)\le(2a+S_j)\,\Delta(a).
\]
As $F_j(a)>0$ and $2a+S_j\le na$, we get $\Delta(a)\ge2F_j(a)/(na)$, i.e.\
\begin{equation}\label{eq:H14-step}
  F_j(a+1)\ge\Bigl(1+\frac2{na}\Bigr)F_j(a)\qquad(1\le j\le n-1).
\end{equation}
\emph{Chaining.}  $F_1(a)=F(a,\dots,a)=D_a$ and $F_{n-1}(a+1)=F(a+1,\dots,a+1)=D_{a+1}$.  For
$1\le j\le n-2$, the arguments of $F_j(a+1)$ and of $F_{j+1}(a)$ are both rearrangements of
($j$ entries $a+1$, $n-1-j$ entries $a$), so $F_j(a+1)=F_{j+1}(a)$ by (i).  Applying
\eqref{eq:H14-step} for $j=n-1,n-2,\dots,1$ gives
$D_{a+1}\ge(1+\frac2{na})^{n-1}D_a$.

\emph{Exponent.}  Bernoulli's inequality with $r=n/2\ge1$ and $x=2/(na)>0$ gives
$(1+\frac2{na})^{n/2}\ge1+\frac1a$.  Raising to the positive power $2(n-1)/n$,
$(1+\frac2{na})^{n-1}\ge(\frac{a+1}a)^{2(n-1)/n}$.  Hence
$D_{a+1}\ge(\frac{a+1}{a})^{2(n-1)/n}D_a$ for all $a\ge1$; with $D_1=1$ from (ii), induction gives
$D_a\ge a^{2(n-1)/n}$.
\end{proof}

For $n=3$ the exponent is $2\cdot2/3=4/3$, as in \cite[Lemma~5.1]{OAI:upper}.

\subsection{Proof of the main theorem}\label{subsec:H14-main}

\begin{theorem}\label{thm:H14-main}
Assume \eqref{eq:H14-infinite}.  For every $n\ge2$ and every spectral point $\varphi$ on $n$-party
tensors over $\K$,
\[
  \sum_{1\le i<j\le n}p_{ij}(\varphi)\ \le\ \frac{n^2}4 .
\]
\end{theorem}

\begin{proof}
If $n=2$, then $E_{12}(2)=\unit2$, so $p_{12}(\varphi)=1=n^2/4$.  Let $n\ge3$ and $t=t(\varphi)>0$.  The
function $F=P_\varphi$ maps into $\R_{>0}$ and satisfies (i), (ii) of Lemma~\ref{lem:H14-growth} by
Lemma~\ref{lem:H14-profile}(a)--(c), (iii) by Lemma~\ref{lem:H14-concavity}, and (iv) by
Lemma~\ref{lem:H14-tripling}.  By Lemma~\ref{lem:H14-growth} and Lemma~\ref{lem:H14-profile}(d), for every
$a\ge1$,
\[
  a^{2(n-1)/n}\ \le\ P_\varphi(a,\dots,a)\ \le\ \bigl(1+(n-1)(a-1)\bigr)^{1/t}\ \le\ \bigl((n-1)a\bigr)^{1/t}.
\]
For $a\ge2$ take logarithms and divide by $\ln a>0$:
$\frac{2(n-1)}n\le\frac1t\bigl(1+\frac{\ln(n-1)}{\ln a}\bigr)$.  Letting $a\to\infty$ gives
$t\le\frac n{2(n-1)}$, hence
$\sum_{i<j}p_{ij}(\varphi)=\binom n2t\le\frac{n(n-1)}2\cdot\frac n{2(n-1)}=\frac{n^2}4$.
\end{proof}

For $n=3$ this is the character bound of~\cite{OAI:upper}: there $B_X(m)=E_{23}(m)$, $B_Y(m)=E_{13}(m)$,
$B_Z(m)=E_{12}(m)$, and $p_X+p_Y+p_Z\le 9/4$.

\subsection{Grouping and the quadratic mass inequality}\label{subsec:H14-grouping}

For a finite set $V$ with $|V|\ge2$, \emph{$V$-party tensors} are tensors $T\in\bigotimes_{u\in V}G_u$ with
legs indexed by $V$; after fixing an enumeration of $V$ they are $|V|$-party tensors, and all definitions
and results above apply verbatim (with $E_{uv}(m)$ and $p_{uv}$ for $u\ne v$ in $V$).

\begin{definition}[Grouping]\label{def:H14-grouping}
Let $N\ge2$, let $V$ be a finite set, and let $\kappa\colon[N]\to V$ be \emph{surjective}; put
$C_u=\kappa^{-1}(u)\ne\emptyset$.  For an $N$-party tensor $T\in W_1\otimes\cdots\otimes W_N$ let
$\grp_\kappa(T)$ be the $V$-party tensor with leg spaces $G_u=\bigotimes_{i\in C_u}W_i$ (factors in
increasing order of $i$) which is the image of $T$ under the canonical reordering isomorphism
$\bigotimes_{i\in[N]}W_i\to\bigotimes_{u\in V}G_u$; on simple tensors,
$\grp_\kappa(x_1\otimes\cdots\otimes x_N)=\bigotimes_{u\in V}\bigl(\bigotimes_{i\in C_u}x_i\bigr)$.
\end{definition}

\begin{lemma}[Grouping]\label{lem:H14-grouping}
Let $\kappa\colon[N]\to V$ be surjective, $N\ge2$, $|V|\ge2$.
\begin{enumerate}
\item[(a)] $\grp_\kappa\bigl((\bigotimes_if_i)T\bigr)=\bigl(\bigotimes_u\bigotimes_{i\in C_u}f_i\bigr)\,\grp_\kappa(T)$
  for linear maps $f_i$; hence $S\le T$ implies $\grp_\kappa(S)\le\grp_\kappa(T)$.  Also $\grp_\kappa(T)\ne0$ iff $T\ne0$.
\item[(b)] $\grp_\kappa(T\kron T')\cong\grp_\kappa(T)\kron\grp_\kappa(T')$.
\item[(c)] $\grp_\kappa(T\oplus T')\sim\grp_\kappa(T)\oplus\grp_\kappa(T')$.
\item[(d)] $\grp_\kappa(\unit m)\sim\unit m$ (unit tensors with $N$, resp.\ $V$, parties).
\item[(e)] For $i\ne j$ in $[N]$: $\grp_\kappa(E_{ij}(m))\cong E_{\kappa(i)\kappa(j)}(m)$ if
  $\kappa(i)\ne\kappa(j)$, and $\grp_\kappa(E_{ij}(m))\sim\unit1$ if $\kappa(i)=\kappa(j)$.
\end{enumerate}
Consequently, for every spectral point $\varphi$ on $V$-party tensors, $\psi=\varphi\circ\grp_\kappa$ is a
spectral point on $N$-party tensors, and for $i\ne j$,
$p_{ij}(\psi)=p_{\kappa(i)\kappa(j)}(\varphi)$ if $\kappa(i)\ne\kappa(j)$ and $p_{ij}(\psi)=0$ if
$\kappa(i)=\kappa(j)$.
\end{lemma}

\begin{proof}
(a) Check on simple tensors and extend linearly; $\grp_\kappa$ is a linear isomorphism of the underlying
spaces.
(b) Both sides are images of $T\otimes T'$ under canonical reorderings; explicitly, the canonical
isomorphisms $\bigotimes_{i\in C_u}(W_i\otimes W'_i)\to(\bigotimes_{i\in C_u}W_i)\otimes(\bigotimes_{i\in C_u}W'_i)$
map $\grp_\kappa(x\kron x')=\bigotimes_u\bigotimes_{i\in C_u}(x_i\otimes x'_i)$ to
$\grp_\kappa(x)\kron\grp_\kappa(x')=\bigotimes_u\bigl((\bigotimes_{i\in C_u}x_i)\otimes(\bigotimes_{i\in C_u}x'_i)\bigr)$
for simple $x,x'$.
(c) Let $\iota_i\colon W_i\to W_i\oplus W'_i$ and $\iota'_i\colon W'_i\to W_i\oplus W'_i$ be the inclusions,
so $T\oplus T'=(\bigotimes\iota_i)T+(\bigotimes\iota'_i)T'$.  By (a),
$\grp_\kappa(T\oplus T')=(\bigotimes_u\iota_u)\grp_\kappa(T)+(\bigotimes_u\iota'_u)\grp_\kappa(T')$ with
$\iota_u=\bigotimes_{i\in C_u}\iota_i$ and $\iota'_u=\bigotimes_{i\in C_u}\iota'_i$, both injective.  Expanding,
$\bigotimes_{i\in C_u}(W_i\oplus W_i')=\bigoplus_{Q\subseteq C_u}\bigotimes_{i\in C_u}W_i^{Q}$ with
$W_i^Q=\iota_i(W_i)$ for $i\in Q$ and $W_i^Q=\iota'_i(W'_i)$ for $i\notin Q$; the image of $\iota_u$ is the
summand $Q=C_u$ and that of $\iota'_u$ the summand $Q=\emptyset$.  \emph{Since $C_u\ne\emptyset$} these
are different summands, so $\iota_u(G_u)$ and $\iota'_u(G'_u)$ are independent subspaces.
Lemma~\ref{lem:H14-elementary}(c) then gives
$\grp_\kappa(T\oplus T')\sim(\bigotimes_u\iota_u)\grp_\kappa(T)\oplus(\bigotimes_u\iota'_u)\grp_\kappa(T')
\cong\grp_\kappa(T)\oplus\grp_\kappa(T')$.
(d) $\grp_\kappa(\unit m)=\sum_{c=0}^{m-1}\bigotimes_uf_{u,c}$ with
$f_{u,c}=\bigotimes_{i\in C_u}e_c\in(\K^m)^{\otimes C_u}$.  \emph{Since $C_u\ne\emptyset$}, for each $u$ the
vectors $f_{u,0},\dots,f_{u,m-1}$ are distinct elements of a product basis, hence linearly independent;
let $h_u\colon \K^m\to(\K^m)^{\otimes C_u}$, $e_c\mapsto f_{u,c}$, and let $h'_u$ be a linear left inverse.
Then $(\bigotimes_uh_u)\unit m=\grp_\kappa(\unit m)$ and $(\bigotimes_uh'_u)\grp_\kappa(\unit m)=\unit m$.
(e) $\grp_\kappa(E_{ij}(m))=\sum_c\bigotimes_u\bigotimes_{k\in C_u}w_{k,c}$ with $w_{k,c}$ as in
Definition~\ref{def:H14-edge}.  If $\kappa(i)=u\ne v=\kappa(j)$, then, after identifying the
one-dimensional factors $\K^1$ (Definition~\ref{def:H14-tensors}(6)), $G_u=\K^m$, $G_v=\K^m$, the other
$G_{u'}=\K^1$, and the tensor becomes $\sum_ce_c\otimes e_c$ on legs $u,v$, i.e.\ $E_{uv}(m)$.  If
$\kappa(i)=\kappa(j)=u$, the tensor is $x_u\otimes\bigotimes_{u'\ne u}e_0$ with
$x_u=\sum_c\bigotimes_{k\in C_u}w_{k,c}\ne0$, a simple tensor with nonzero factors, so it is
$\sim\unit1$ by Lemma~\ref{lem:H14-elementary}(a).

For the consequence: $\psi$ is positive on nonzero tensors by (a), additive by (c) and
Lemma~\ref{lem:H14-basic}(a), multiplicative by (b), monotone by (a), and normalized by (d).
Finally $p_{ij}(\psi)=\log_2\varphi\bigl(\grp_\kappa(E_{ij}(2))\bigr)$, which is evaluated by (e) and
$\varphi(\unit1)=1$.
\end{proof}

\begin{corollary}[Zhou's quadratic mass inequality]\label{cor:H14-quadratic}
Assume \eqref{eq:H14-infinite}.  Let $V$ be a finite set with $|V|\ge2$, let $\varphi$ be a spectral point
on $V$-party tensors over $\K$, and put $d(u,v)=p_{uv}(\varphi)$ for $u\ne v$ and $d(u,u)=0$.  Then for
every probability vector $\lambda=(\lambda_u)_{u\in V}$,
\[
  2\sum_{u,v\in V}\lambda_u\lambda_v\,d(u,v)\ \le\ 1 .
\]
\end{corollary}

\begin{proof}
(Zhou~\cite[Lemma~5.1]{gr:Zhou26} proves the same inequality by grouping vertices of a complete graph, via the duality
route of Remark~\ref{rem:H14-duality}(2).)
\emph{Positive rational $\lambda$.}  Write $\lambda_u=k_u/N$ with positive integers $k_u$ and
$N=\sum_uk_u\ge|V|\ge2$.  Choose a map $\kappa\colon[N]\to V$ with $|\kappa^{-1}(u)|=k_u\ge1$ for all $u$;
it is surjective.  By Lemma~\ref{lem:H14-grouping}, $\psi=\varphi\circ\grp_\kappa$ is a spectral point on
$N$-party tensors with $p_{ij}(\psi)=d(\kappa(i),\kappa(j))$ for all $i\ne j$ (using $d(u,u)=0$).
Theorem~\ref{thm:H14-main} for $N$ parties gives
\[
  \frac{N^2}4\ \ge\ \sum_{1\le i<j\le N}d(\kappa(i),\kappa(j))=\frac12\sum_{i,j\in[N]}d(\kappa(i),\kappa(j))
  =\frac12\sum_{u,v\in V}k_uk_v\,d(u,v),
\]
where the diagonal terms $i=j$ vanish because $d(u,u)=0$, $d$ is symmetric because $E_{uv}=E_{vu}$, and for each $(u,v)$ there are exactly
$k_uk_v$ pairs $(i,j)$ with $\kappa(i)=u$, $\kappa(j)=v$.  Dividing by $N^2/4$ gives the claim.

\emph{General $\lambda$.}  The left side is a polynomial in $\lambda$, hence continuous, and probability
vectors with positive rational entries are dense in the simplex.
\end{proof}

For uniform $\lambda$ on $V=[n]$, Corollary~\ref{cor:H14-quadratic} is Theorem~\ref{thm:H14-main}; the
statement is equivalent to $4\sum_{\{u,v\}}\lambda_u\lambda_vd(u,v)\le1$, the sum over unordered pairs.
(For $|V|=1$ there are no spectral points, as the $1$-party tensor $\unit2$ is $\sim\unit1$.)

\begin{remark}[Which grouping argument is valid]\label{rem:H14-duality}
(1) The composite $\varphi\circ\grp_\kappa$ need not be a spectral point when some class is empty
(it is one when \emph{every class is nonempty}, by Lemma~\ref{lem:H14-grouping}).  If $C_u=\emptyset$, then $G_u=\K$ (empty tensor product) and $\grp_\kappa(\unit m)$ has a
one-dimensional leg $u$, so it is not equivalent to $\unit m$ for $m\ge2$: the rank of the flattening
$G_u^*\to\bigotimes_{u'\ne u}G_{u'}$ (cf.\ the proof of Lemma~\ref{lem:H14-rank-C}) does not increase
under restriction, and it is $1$ for $\grp_\kappa(\unit m)$ but $m$ for $\unit m$.  The additivity
argument in Lemma~\ref{lem:H14-grouping}(c) fails as well (for $C_u=\emptyset$ the summands $Q=C_u$ and
$Q=\emptyset$ coincide).  So the general argument breaks down, which is why the proof treats positive $\lambda$ first and uses
continuity for the boundary of the simplex.

(2) The duality route (as in~\cite[Lemma~5.1]{gr:Zhou26}) is also valid and allows empty classes, but it uses (I5).
Here $\grp_\kappa$ is defined for an arbitrary map $\kappa$ by the same formula, an empty class giving the
one-dimensional leg $G_u=\K$:
Theorem~\ref{thm:H14-main} for all $N$-party spectral points and Strassen's duality give
$\widetilde\rk(G_N)\le2^{N^2/4}$ for $G_N=\boxtimes_{i<j}E_{ij}(2)$ and the asymptotic rank
$\widetilde\rk(T)=\lim_k\rk(T^{\kron k})^{1/k}$; grouping maps a decomposition into simple tensors to
one with the same number of terms, so $\rk(\grp_\kappa T)\le\rk(T)$ and, by (b),
$\widetilde\rk(\grp_\kappa G_N)\le\widetilde\rk(G_N)$; finally
$\varphi(\grp_\kappa G_N)\le\widetilde\rk(\grp_\kappa G_N)$ because
$\varphi(T)^k=\varphi(T^{\kron k})\le\rk(T^{\kron k})$, while (b) and (e) (whose proofs do not use
nonemptiness) give $\varphi(\grp_\kappa G_N)=2^{\sum_{u<v}k_uk_vd(u,v)}$.  We do not need this route.
\end{remark}

\begin{remark}[Arbitrary fields]\label{rem:H14-fields}
Assume~\ref{H:field}. Then Theorem~\ref{thm:H14-main} and Corollary~\ref{cor:H14-quadratic} hold over \emph{every} field $k$.  If $k$
is infinite this is what was proved.  In general let $L\supseteq k$ be an algebraic closure (any infinite
extension would do).  Let $\varphi$ be a spectral point on $V$-party tensors over $k$.  The edge tensors
$E_{uv}(2)$ ($u\ne v$) have coefficients $0,1$, so they are defined over $k$, and their scalar extensions
to $L$ are the edge tensors $E_{uv}(2)$ over $L$.  By~\ref{H:field} applied to the finite family
$\{E_{uv}(2)\}_{u\ne v}$, there is a spectral point $\varphi_L$ on $V$-party tensors over $L$ with
$\varphi_L(E_{uv}(2))=\varphi(E_{uv}(2))$ for all $u\ne v$, i.e.\ $p_{uv}(\varphi_L)=p_{uv}(\varphi)$.
Applying Theorem~\ref{thm:H14-main} and Corollary~\ref{cor:H14-quadratic} over $L$ to $\varphi_L$ gives the
same inequalities for $\varphi$.
\end{remark}
\end{sloppypar}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}